\documentclass[11pt,reqno]{amsart}
\numberwithin{equation}{section}
\usepackage[T1]{fontenc}
\usepackage{times}
\usepackage{enumitem}
\usepackage{amsmath,amsfonts,amssymb,amsthm,mathtools}
\usepackage{txfonts}
\usepackage{mathrsfs}
\usepackage{microtype}
\usepackage{tikz}
\usepackage{xurl}
\usepackage[letterpaper,textwidth=6.5in,textheight=8.5in,
            left=1in,top=1.5in,headheight=8pt,headsep=28pt,footskip=28pt]{geometry}
\usepackage{cite}
\usepackage[colorlinks=true,linkcolor=blue!55!black,citecolor=blue!55!black,urlcolor=blue!55!black]{hyperref}

\ifdefined\pdfglyphtounicode
    \InputIfFileExists{glyphtounicode-cmex.tex}{}{}
    \pdfglyphtounicode{nequal}{2260}
    \pdfglyphtounicode{nelement}{2209}
    \pdfglyphtounicode{nequivalence}{2262}
    \pdfglyphtounicode{simequal}{2245}
\fi

\newcommand{\uf}{\mathfrak{F}}
\newcommand{\la}{\Lambda}
\newcommand{\dd}{\,\mathrm{d}}
\newcommand{\loc}{\mathrm{loc}}
\newcommand{\id}{\mathrm{id}}

\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\diam}{diam}
\DeclareMathOperator{\inj}{inj}
\DeclareMathOperator{\sing}{sing}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\spec}{spec}
\DeclareMathOperator{\divergence}{div}
\DeclareMathOperator{\sgn}{sgn}

\DeclareMathOperator{\Real}{Re}
\DeclareMathOperator{\Imag}{Im}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\ev}{ev}
\DeclareMathOperator{\Dom}{Dom}
\DeclareMathOperator{\ElDiag}{ElDiag}
\DeclareMathOperator{\Res}{Res}
\DeclareMathOperator{\rad}{rad}

\newcommand{\dC}{\mathbb{C}}
\newcommand{\dF}{\mathbb{F}}
\newcommand{\dK}{\mathbb{K}}
\newcommand{\dN}{\mathbb{N}}
\newcommand{\dQ}{\mathbb{Q}}
\newcommand{\dR}{\mathbb{R}}
\newcommand{\dS}{\mathbb{S}}
\newcommand{\dZ}{\mathbb{Z}}

\newcommand{\ba}{\mathbf{a}}
\newcommand{\bA}{\mathbf{A}}
\newcommand{\bG}{\mathbf{G}}

\newcommand{\cA}{\mathcal{A}}
\newcommand{\cB}{\mathcal{B}}
\newcommand{\cC}{\mathcal{C}}
\newcommand{\cD}{\mathcal{D}}
\newcommand{\cE}{\mathcal{E}}
\newcommand{\cF}{\mathcal{F}}
\newcommand{\cH}{\mathcal{H}}
\newcommand{\cI}{\mathcal{I}}
\newcommand{\cJ}{\mathcal{J}}
\newcommand{\cK}{\mathcal{K}}
\newcommand{\cL}{\mathcal{L}}
\newcommand{\cM}{\mathcal{M}}
\newcommand{\cN}{\mathcal{N}}
\newcommand{\cO}{\mathcal{O}}
\newcommand{\cP}{\mathcal{P}}
\newcommand{\cR}{\mathcal{R}}
\newcommand{\cS}{\mathcal{S}}
\newcommand{\cT}{\mathcal{T}}
\newcommand{\cU}{\mathcal{U}}
\newcommand{\cV}{\mathcal{V}}
\newcommand{\cW}{\mathcal{W}}
\newcommand{\cZ}{\mathcal{Z}}

\newcommand{\sC}{\mathscr{C}}
\newcommand{\sE}{\mathscr{E}}
\newcommand{\sG}{\mathscr{G}}
\newcommand{\sH}{\mathscr{H}}
\newcommand{\sL}{\mathscr{L}}
\newcommand{\sN}{\mathscr{N}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\setlist[enumerate]{label=\textup{(\roman*)},ref=\roman*,leftmargin=2em}

\hypersetup{
    bookmarksdepth=2,
    pdftitle={Discreteness of the energy spectrum of harmonic two-spheres in closed analytic manifolds},
    pdfauthor={Chang Li and Wenyou Yu},
    pdfsubject={Harmonic maps and the energy spectrum},
    pdfkeywords={harmonic two-spheres, bubble trees, energy identity}
}

\makeatletter
\renewcommand{\@settitle}{%
    \begin{center}
    \baselineskip14pt\relax
    \bfseries\@title
    \end{center}}
\makeatother

\title[Energy spectrum of harmonic two-spheres]{Discreteness of the energy spectrum of harmonic two-spheres\\ in closed analytic manifolds}

\begin{document}

\begin{abstract}
Let $(N,g)$ be a closed real-analytic Riemannian manifold. We prove that the energy spectrum of harmonic two-spheres in $N$ is locally finite, as conjectured by Lin.
In fact, if a sequence of harmonic maps $u_j:\dS^2\to N$ converges to a bubble tree with components $\omega_1,\ldots,\omega_k$, then $E(u_j)=\sum_{i=1}^k E(\omega_i)$ for all sufficiently large $j$.
As a consequence, the densities of defect measures for stationary harmonic maps into $N$ lie almost everywhere in a locally finite set depending only on $(N,g)$.
\end{abstract}

\author{Chang Li and Wenyou Yu}

\address[Chang Li]{School of Mathematics, Renmin University of China, Beijing 100872, China}
\email{chang\_li@ruc.edu.cn}

\address[Wenyou Yu]{School of Mathematical Sciences, Zhejiang University, Hangzhou 310058, China}
\email{wenyouyu1202@zju.edu.cn}

\maketitle

\begingroup
\hypersetup{linkcolor=black}
\tableofcontents
\endgroup
\clearpage

\section{Introduction}\label{s:intro}

Let $(N,g)$ be a closed Riemannian manifold and let $h$ be the standard metric on the unit sphere $\dS^2$. A smooth map $u:\dS^2\to N$ is harmonic if it is a critical point of the Dirichlet energy
\begin{align}\label{e:sphere_energy}
    E(u)=\frac12\int_{\dS^2}|du|_{h,g}^2\dd v_h,
\end{align}
or equivalently if $\tau_h(u)=\tr_h\nabla du=0$. We are interested in the energy spectrum
\begin{align}\label{e:spectrum}
    \sE(N,g)=\{E(u):u\in C^\infty(\dS^2,N),\ \tau_h(u)=0\}.
\end{align}
Recall that the Hopf differential of a harmonic map is holomorphic and hence vanishes identically on $\dS^2$. Thus $\sE(N,g)\setminus\{0\}$ consists of the areas of branched minimal two-spheres in $N$, counted with multiplicity.

Lin \cite[Conjecture~5.7]{Lin1999} conjectured that $\sE(N,g)$ is discrete for real-analytic $(N,g)$. This conjecture is also attributed to Leon Simon \cite{RupflinLow2025}. More precisely, can harmonic spheres $u_j$ satisfy
\begin{align}\label{e:intro:accumulation}
    E(u_j)\ne E_*\quad\text{for all }j,\qquad \lim_{j\to\infty} E(u_j)=E_*<\infty\,?
\end{align}
Here $E_*$ need not be a critical value. The conjecture asserts finiteness in every bounded interval.

Let us first take $N$ to be the unit two-sphere. Every nonconstant harmonic map $\dS^2\to\dS^2$ is holomorphic or antiholomorphic. By the area formula and the existence of rational maps of every positive degree we have
\begin{align}
    E(u)=4\pi|\deg u|,\qquad \sE(\dS^2,h)=4\pi\dN_0.
\end{align}
The spectrum is the same for all unit spheres $\dS^m$, $m\geq2$, by Calabi and Barbosa \cite{Calabi1967,Barbosa1975} and the inclusion of an equatorial $\dS^2$. For $U(m)$ with the metric induced by $\langle A,B\rangle=-\tr(AB)$, Valli \cite{Valli1988} used Uhlenbeck's work \cite{Uhlenbeck1989} to show that every energy is a multiple of $8\pi$.

In these examples there is even a uniform gap between distinct energies. This already fails on a product of round spheres of areas $a,b$. Its spectrum contains $a\dN_0\cup b\dN_0$, so if $a/b$ is irrational there are arbitrarily small gaps at large energies.

For smooth targets one can even have \eqref{e:intro:accumulation} with $u_j$ converging smoothly. Indeed in a warped product with round two-spheres as fibers, the fiber over a critical point of the warping function is totally geodesic.
Its area is proportional to the square of the critical value, and for a smooth positive function these values may accumulate, see \cite[Section~4]{LiWang2015} and \cite{RupflinLow2025}.

Let us see where analyticity enters. Fix a harmonic sphere $\omega$ in a real-analytic $(N,g)$ and let $K$ be its space of Jacobi fields. Following Simon \cite{Simon1983}, we solve the equation in the directions orthogonal to $K$ and restrict $E$ to the resulting family.
This gives an analytic function $A$ near $0$ in $K$ with $A(0)=E(\omega)$. Since $\dim K<\infty$, the gradient inequality of \L{}ojasiewicz \cite{Lojasiewicz1993} gives, for some $\theta\in[1/2,1)$,
\begin{align}
    |A(k)-A(0)|^\theta\leq C|\nabla A(k)|\quad (|k|<r).
\end{align}
For harmonic $u$ near $\omega$ we have $\nabla A(k)=0$ at the corresponding $k$, so $E(u)=A(k)=A(0)=E(\omega)$.

We did not need to know which Jacobi fields come from families of harmonic maps. Lemaire and Wood proved integrability of all Jacobi fields along harmonic spheres in $\dC P^2$ with the Fubini--Study metric \cite{LemaireWood2002} and found nonintegrable ones even for round $\dS^3$ and $\dS^4$ \cite[Corollary~3.20]{LemaireWood2009}.

How much can the energy change if we perturb $\omega$ through maps which need not be harmonic? The \L{}ojasiewicz--Simon inequality bounds this change in terms of the tension. More precisely, there are $C,r>0$ and $\theta\in[1/2,1)$ depending on $\omega$ and the fixed geometric data such that
\begin{align}\label{e:intro:Simon}
    \|u-\omega\|_{W^{2,2}}<r\quad\Longrightarrow\quad |E(u)-E(\omega)|^\theta\leq C\|\tau_h(u)\|_{L^2(\dS^2)}.
\end{align}
We use a fixed real-analytic isometric embedding of $N$ to take differences of maps. For \eqref{e:intro:Simon} see Section~\ref{ss:prelim:gradient} and \cite[Theorem~5]{FeehanMaridakis2019}. If both maps are harmonic it suffices to have $W^{1,2}$ closeness. Indeed on any closed surface Feehan \cite[Theorem~1]{Feehan2018} proved that
\begin{align}
    \|u-\omega\|_{L^2}+\|d(u-\omega)\|_{L^2}<\epsilon(\omega) \quad\Longrightarrow\quad E(u)=E(\omega).
\end{align}
Feehan also announced a global discreteness theorem for closed surfaces in \cite[Theorem~3.4]{FeehanIAS2016}, where the corresponding paper is listed as in preparation.

If the space of harmonic spheres of energy at most $\la$ were compact in $W^{1,2}$, a finite covering by these neighborhoods would prove Lin's conjecture. Even the reparametrizations of one nonconstant harmonic sphere $\omega$ prevent this. Indeed, in stereographic coordinates put $u_\lambda(z)=\omega(z/\lambda)$. Then
\begin{align}
    u_\lambda\longrightarrow\omega(\infty)\ \text{locally smoothly off }0,
        \quad E(u_\lambda)=E(\omega)>0\quad(\lambda\downarrow0).
\end{align}
In this example we simply write $z=\lambda w$ to recover $\omega$. In general, even at one point of the domain, several changes of scale may be needed to recover all the energy.

Let $u_j$ be harmonic maps of uniformly bounded energy on a fixed closed surface. By the small energy regularity theorem of Sacks and Uhlenbeck \cite{SacksUhlenbeck1981}, after passing to a subsequence we have smooth convergence away from finitely many points.
Rescaling at a maximum of $|du_j|$ near a concentration point gives a nonconstant finite energy harmonic map on $\dR^2$, which extends across infinity to a harmonic sphere. For the regularity of weakly harmonic maps from surfaces see H\'elein \cite{Helein1991} and Rivi\`ere \cite{Riviere2007}.

For $u_j:\dS^2\to N$, the energy identity of Jost \cite[Lemma~4.3.1]{Jost1991} and Parker's bubble tree theorem \cite[Theorem~2.2]{Parker1996} give, on a subsequence,
\begin{align}\label{e:intro:energy}
    \lim_{j\to\infty}E(u_j)=E_*:=\sum_{v\in\cV}E(\omega_v).
\end{align}
The $\omega_v$ are the weak limit and the limits obtained by successive rescalings, with constant components included when necessary. Adjacent spheres agree at their point of attachment.

For almost harmonic maps these questions arise naturally in the harmonic map heat flow, see \cite{Struwe1985,Qing1995,DingTian1995,Wang1996,QingTian1997,LinWang1998}. On a fixed closed surface Wang, Wei and Zhang \cite{WangWeiZhang2017} proved the energy identity and the no-neck theorem for bounded energy and tension bounded in $L^p$, $p>1$.

Let us see how far the local argument takes us. Suppose $\omega$ is the only nonconstant component in \eqref{e:intro:energy}. Writing $v_j$ for $u_j$ in the coordinates of $\omega$, we already have smooth convergence $v_j\to\omega$ away from the attaching points.
Since $\omega$ accounts for all the energy, there can be no concentration at these points. Indeed, if $\Omega_\rho$ is the union of disjoint disks of radius $\rho$ about them, then by conformal invariance,
\begin{align}
    \lim_{j\to\infty} E(v_j;\Omega_\rho)
        &=\lim_{j\to\infty}\bigl(E(u_j)-E(v_j;\dS^2\setminus \Omega_\rho)\bigr) \notag\\
    &=E(\omega;\Omega_\rho)\leq C(\omega)\rho^2.
\end{align}
Take $\rho$ small and then $j$ large. We may now apply \eqref{e:prelim:small_energy} on each disk, giving smooth convergence on all of $\dS^2$ up to a subsequence. By \eqref{e:intro:Simon} we have $E(u_j)=E(v_j)=E(\omega)$ for all large $j$ on this subsequence.

Recall that by the energy gap theorem of Sacks and Uhlenbeck \cite[Theorem~3.3]{SacksUhlenbeck1981} every nonconstant harmonic sphere has energy at least $\epsilon_*=\epsilon_*(N,g)>0$. Assuming such spheres exist, put
\begin{align}
    E_{\min}=\inf\bigl(\sE(N,g)\setminus\{0\}\bigr)\geq\epsilon_*.
\end{align}
In a minimizing sequence for $E_{\min}$ there is room for just one nonconstant sphere in the limit, so $E_{\min}$ is attained. Now consider a sequence as in \eqref{e:intro:accumulation}. By the energy gap $E_*>0$ and by the preceding argument at least two components are nonconstant. Omitting the constant components we have
\begin{align}\label{e:intro:first_bubble}
    E_*=\sum_{i=1}^k E(\omega_i)\geq kE_{\min},\qquad k\geq2,\quad E(\omega_i)>0.
\end{align}
In particular $\sE(N,g)\cap[0,\la]$ is finite for every $\la<2E_{\min}$, as observed in \cite{RupflinSimple2025,RupflinLow2025}.

At $2E_{\min}$ there may be two nonconstant components. For instance, composing a least-energy sphere $\omega$ with suitable rational maps of degree two gives two copies of $\omega$ in the limit. Of course all these maps have energy $2E_{\min}$. It remains to rule out the same limiting tree with $E(u_j)\ne2E_{\min}$.

One approach has been to look for an analogue of \eqref{e:intro:Simon} near a bubble tree. Let $u_j:\dS^2\to N$ have bounded energy and $\cT_j=\|\tau_h(u_j)\|_{L^2}\to0$, and suppose the limiting tree has energy $E_*$. An estimate of the form
\begin{align}\label{e:intro:tension}
    |E(u_j)-E_*|\leq C\cT_j^\gamma
\end{align}
with any $\gamma>0$ would suffice for Lin's conjecture, since $\cT_j=0$ for harmonic maps. For the harmonic map flow the exponent matters. Put $f(t)=E(u(t))-E_*$ with $E_*=\lim_{t\to\infty}E(u(t))$.
If \eqref{e:intro:tension} holds with $\gamma>1$ for all large times, then on $\{f>0\}$ the identity $-f'=\|\partial_tu\|_2^2$ gives $-(f^{1-1/\gamma})'\geq(1-1/\gamma)C^{-1/\gamma}\|\partial_tu\|_2$. In particular $\int^\infty\|\partial_tu\|_2\,dt<\infty$.

For maps between round two-spheres, the degree gives the lower bound $E(u)\geq4\pi|\deg u|$. Topping \cite{Topping1997} proved that near this lower bound one has
\begin{align}
    E(u)-4\pi|\deg u|<\epsilon\quad\Longrightarrow\quad E(u)-4\pi|\deg u|\leq C\|\tau_h(u)\|_{L^2}^2.
\end{align}
Liu and Yang \cite[Lemma~3.3]{LiuYang2010} proved a corresponding estimate for compact K\"ahler targets with nonnegative holomorphic bisectional curvature.

For maps between round two-spheres the energies of bubbles of opposite orientations add while their degrees may cancel. The points of attachment now enter the estimate. Suppose the weak limit is holomorphic and at each concentration point either all bubbles are holomorphic, or all are antiholomorphic and the weak limit is regular there with nonzero differential.
Topping \cite[Theorem~1.2]{Topping2004} obtained \eqref{e:intro:tension} with $\gamma=2$ on a subsequence. The estimate may fail at a branch point \cite{ToppingBranch2004}.

For an arbitrary tree Waldron \cite[Theorem~1.1]{Waldron2026} proved
\begin{align}
    \dist(E(u),4\pi\dN_0)\leq C(\la)\|\tau_h(u)\|_{L^2}, \qquad u\in W^{2,2}(\dS^2,\dS^2),\quad E(u)\leq\la.
\end{align}
The exponent improves if the energy on a fixed domain is small but bounded away from zero. More precisely, there are $L=L(\la)\in\dN_0$ and $\epsilon_0=\epsilon_0(\la)>0$ such that for open sets $D\Subset D'\subset\dS^2$ and $1<\gamma<(2L+2)/(2L+1)$,
\begin{align}
    0<\kappa\leq E(u;D)\leq E(u;D')<\epsilon_0
        \quad\Longrightarrow\quad \dist(E(u),4\pi\dN_0)\leq C\|\tau_h(u)\|_{L^2}^\gamma,
\end{align}
where $C=C(\la,\kappa,\gamma,D,D')$.

On a surface of positive genus even one bubble over a constant map presents a difficulty, since we can no longer bring it to scale one by a conformal reparametrization.
For instance, by concentrating in a small disk, degree one maps from a torus to the round sphere can approach the infimum $4\pi$. By Eells and Wood \cite{EellsWood1976} no harmonic map of degree one exists.

Here it is useful to let the center and scale of the bubble vary. For the $H$-functional Malchiodi, Rupflin and Sharp \cite{MalchiodiRupflinSharp2024} estimated the second variation normal to such a family and the first variation along it. Rupflin \cite{RupflinSimple2025} applied this idea to the Dirichlet energy.

More precisely, let $(\Sigma,h)$ be a closed oriented surface of positive genus and $N$ a closed analytic target. Assume $u_j:\Sigma\to N$ have bounded energy, $\cT_j=\|\tau_h(u_j)\|_{L^2(\Sigma)}\to0$, and converge to a constant with one bubble $\omega$. If $d\omega$ is nonzero at the point of attachment, Theorem~1.1 of \cite{RupflinSimple2025} gives
\begin{align}
    \lambda_j\leq C\cT_j|\log\cT_j|^{1/2},\quad |E_h(u_j)-E(\omega)|\leq C\bigl(\cT_j|\log\cT_j|^{1/2}\bigr)^\gamma.
\end{align}
Here $\lambda_j\downarrow0$ is the concentration radius, reciprocal to the scale in \cite{RupflinSimple2025}, and $\gamma=1/\theta$ with $\theta$ as in \eqref{e:intro:Simon} at $\omega$.
Both right hand sides tend to zero with $\cT_j$. For harmonic maps the first estimate alone rules out this configuration, since it would give $\lambda_j=0$. No integrability of the Jacobi fields along $\omega$ is required.

Thus below $2E_{\min}$ bubbling for harmonic maps requires either a nonconstant base map or a branch point at the point of attachment on the bubble.
Let $E_\Sigma$ and $E_{\mathrm{br}}$ be the infima of the energies of nonconstant harmonic maps from $(\Sigma,h)$ and of nonconstant branched harmonic spheres, respectively, with $\inf\emptyset=+\infty$. This gives Rupflin's discreteness result \cite[Corollary~1.3]{RupflinSimple2025} below
\begin{align}
    \min\{2E_{\min},E_\Sigma+E_{\min},E_{\mathrm{br}}\}.
\end{align}
For the flow into a compact real-analytic target, Rupflin, Waldron and Woodward \cite[Theorem~1.2]{RupflinWaldronWoodward2026} proved continuity of the body map at a finite-time singularity under their isolated bubble assumption.

Let us come back to $\dS^2$. If $E_*=2E_{\min}$ in \eqref{e:intro:accumulation}, then \eqref{e:intro:first_bubble} gives exactly two nonconstant components, both of least energy. Taking one as the base we may assume after reparametrization that
\begin{align}
    u_j(z)\to\omega_0(z)\quad(z\ne0),\qquad u_j(z_j+\lambda_j w)\to\omega_1(w)\quad(w\ne\infty),
\end{align}
locally smoothly, where $z_j\to0$, $\lambda_j\downarrow0$, $\omega_0(0)=\omega_1(\infty)$ and $E(\omega_i)=E_{\min}$.

Rupflin \cite[Theorem~1.1]{RupflinLow2025} proved that $2E_{\min}$ is isolated for closed analytic three-manifolds provided all least-energy spheres are unbranched and nondegenerate modulo conformal reparametrization, and all intersections and self-intersections of their images are transverse. Here nondegeneracy means that
\begin{align}
    \ker J_\omega=\{d\omega(X):X\text{ is a conformal vector field on }\dS^2\}.
\end{align}
More precisely, if the two spheres parametrize the same sheet with the same orientation, $u_j$ is a double cover for all large $j$ and hence $E(u_j)=2E_{\min}$. If the orientations are opposite or the tangent planes are distinct, no such sequence of harmonic maps exists.

To see how branching enters the more general estimates of \cite{RupflinLow2025}, let $U:\dS^2\to N$ be harmonic with $dU(0)\ne0$. For nonconstant rational maps $q_i$ vanishing to order $m_i$ at zero, put
\begin{align}
    \omega_0(z)=U(q_0(z)),\qquad \omega_1(w)=U(q_1(1/w)).
\end{align}
Assume that every Jacobi field along either cover is induced by varying the corresponding rational map. Consider almost harmonic maps on the fixed round sphere with $\cT_j\to0$ and, in an isometric embedding,
\begin{align}
    u_j-\omega_0-\omega_1\bigl((\,\cdot-z_j)/\lambda_j\bigr)+\omega_1(\infty)
    \longrightarrow0\quad\text{in }\dot H^1\cap L^\infty(\dC).
\end{align}
It matters here that we have fixed the coordinates, as the $L^2$ norm of the tension field changes under conformal reparametrization. Theorem~1.3 and Corollary~1.4 of \cite{RupflinLow2025} give
\begin{align}
    |E(u_j)-E(\omega_0)-E(\omega_1)|\leq C\cT_j^2.
\end{align}
Reversing the orientation of the second cover replaces $1/w$ by $1/\bar w$. Under the same nondegeneracy assumption Theorem~1.5 gives in particular
\begin{align}\label{e:intro:repulsion}
    \lambda_j^{\min\{m_0,m_1\}}\leq C\|dE(u_j)\|_* \leq C'\cT_j,
\end{align}
where $\|\cdot\|_*$ is the weighted dual norm of Remark~4.1 there. For harmonic maps \eqref{e:intro:repulsion} would force $\lambda_j=0$. Both estimates hold for smooth targets of any dimension.

In an analytic three-manifold, take two harmonic spheres $U_0,U_1$ with $U_0(0)=U_1(0)$, $dU_i(0)\ne0$ and distinct tangent planes there. Theorem~1.7 of \cite{RupflinLow2025} gives \eqref{e:intro:repulsion} for $\omega_0=U_0\circ q_0$ and $\omega_1(w)=U_1(q_1(1/w))$ even if the $U_i$ have nonintegrable Jacobi fields.
For $\deg q_i>1$ one assumes that each Jacobi field along $U_i\circ q_i$ is a sum of a field pulled back from $U_i$ and one obtained by varying $q_i$.

In dimension four the two limiting spheres can intersect transversely, see Rupflin \cite[Remark~1.8 and the example following it]{RupflinLow2025}. Notice however that in her example each energy is already the sum of the limiting energies.
For Lin's conjecture this is all we need. We will prove $E(u_j)=E_*$ for all large $j$ in \eqref{e:intro:energy} without restrictions on the number of spheres, their Jacobi fields or the way they meet.

The energies of harmonic two-spheres also arise in the compactness theory of stationary harmonic maps in higher dimensions. Recall that a weakly harmonic map is stationary if it is also critical under variations of the domain. Write $\lambda^k$ for $k$-dimensional Hausdorff measure, normalized to agree with Lebesgue measure on $k$-planes.
For a stationary harmonic map on a domain in $\dR^d$, $d\geq3$, Evans \cite{Evans1991} and Bethuel \cite{Bethuel1993} showed that
\begin{align}
    \lambda^{d-2}(\sing u)=0.
\end{align}
For minimizing maps the singular set has dimension at most $d-3$ and is $(d-3)$-rectifiable \cite{SchoenUhlenbeck1982,SchoenUhlenbeck1983,NaberValtorta2017}. For a sequence of smooth harmonic maps, on the other hand, energy can concentrate on a whole $(d-2)$-plane even when the weak limit is a constant.

Let $u_j:B_2\subset\dR^d\to N$ be stationary harmonic maps of uniformly bounded energy, with $u_j\rightharpoonup u$ in $W^{1,2}$. Write $\mu_u=\frac12|du|^2\dd x$. Lin \cite{LinBlowup1999} proved that, after passing to a subsequence, on $B_1$ we have
\begin{align}\label{e:intro:defect}
    \mu_{u_j}\rightharpoonup\mu_u+\nu,\qquad \nu=\Theta\,\lambda^{d-2}|_{S},
\end{align}
where $S$ is countably $(d-2)$-rectifiable and we may take $\Theta>0$ on $S$. At $\lambda^{d-2}$-a.e. $x\in S$, blowing up in the two directions normal to the approximate tangent plane gives harmonic spheres. The energy identity says that finitely many of them account for the full density of $\nu$,
\begin{align}\label{e:intro:density}
    \Theta(x)=\sum_{\ell=1}^{L(x)}E(\omega_{x,\ell}),
\end{align}
with the normalization in \eqref{e:sphere_energy}. Lin and Rivi\`ere \cite{LinRiviere2002} proved \eqref{e:intro:density} for round spheres $\dS^k$, $k\geq2$, and Naber and Valtorta \cite{NaberValtortaEnergy2026} established the energy identity for general closed smooth targets.
Here it is important that the energies on the right hand side are those of maps from $\dS^2$. Already for harmonic self-maps of the round $\dS^3$ the total energies can accumulate, see Bizo\'n \cite{Bizon1995} and Corlette and Wald \cite{CorletteWald2001}.

Suppose now that $\Theta(x)\leq\la$. We can bound the number of spheres in \eqref{e:intro:density} by $\la/\epsilon_*(N,g)$. If we could also restrict each summand to a fixed finite set, the same would hold for the densities, up to a set of measure zero.
Conversely, as we will see below, every positive sphere energy occurs as a density. Thus this finiteness question for defect measures is equivalent to Lin's conjecture.
\vspace{.5cm}

\subsection{Main results}

\begin{theorem}\label{t:main}
Let $(N,g)$ be a closed real-analytic Riemannian manifold. Then for every $0\leq\la<\infty$,
\begin{align}
    \#\bigl(\sE(N,g)\cap[0,\la]\bigr)<\infty.
\end{align}
\end{theorem}

In fact we prove the following strengthening of the energy identity. If $u_j:\dS^2\to N$ are harmonic and converge to a bubble tree $(\omega_v)_{v\in\cV}$ as in Definition~\ref{d:bubble_tree_convergence}, then by Proposition~\ref{p:tree_energy},
\begin{align}\label{e:intro:energy_equality}
    E(u_j)=\sum_{v\in\cV}E(\omega_v)\qquad\text{for every }j\geq j_0.
\end{align}
Together with \eqref{e:intro:density}, Theorem~\ref{t:main} gives the following consequence for defect measures.

\begin{corollary}\label{c:defect_density}
Let $(N,g)$ be closed and real analytic. For each $0\leq\la<\infty$ there is a finite set $F_\la=F_\la(N,g)\subset[0,\la]$ such that for every sequence as in \eqref{e:intro:defect},
\begin{align}
    \Theta(x)\leq\la\quad\Longrightarrow\quad\Theta(x)\in F_\la \qquad\text{for }\lambda^{d-2}\text{-a.e. }x\in S.
\end{align}
\end{corollary}

\begin{proof}
Put $\sE_\la=\sE(N,g)\cap(0,\la]$. At every point where \eqref{e:intro:density} holds and $\Theta(x)\leq\la$, the energy gap gives
\begin{align}
    E(\omega_{x,\ell})\in\sE_\la,\qquad L(x)\epsilon_*\leq\Theta(x)\leq\la.
\end{align}
Thus we may take
\begin{align}
    F_\la=[0,\la]\cap \bigcup_{k=0}^{\lfloor\la/\epsilon_*\rfloor} \{e_1+\cdots+e_k:e_i\in\sE_\la\},
\end{align}
where the empty sum is zero. By Theorem~\ref{t:main} this set is finite.
\end{proof}

\begin{remark}\label{r:realized_density}
To see the converse, fix a nonconstant harmonic sphere $\omega$ and a $(d-2)$-plane $P$ through the origin in $\dR^d$, $d\geq3$. Concentrating $\omega$ in the two directions normal to $P$ gives smooth harmonic maps converging weakly to a constant with defect measure $E(\omega)\,\lambda^{d-2}|_{P}$, see \cite[Example~1.1]{LinBlowup1999}.
Hence every choice of $F_\la$ in Corollary~\ref{c:defect_density} contains $\sE(N,g)\cap(0,\la]$. Taking a rational cover of degree $k$ gives the density $kE(\omega)$.
\end{remark}

It is natural to ask which sums of different sphere energies can occur in this way. For a related restriction on the simultaneous appearance of self-dual and anti-self-dual bubbles for Yang--Mills connections see Theorem~1.2 of \cite{WaldronYin2026}.

\vspace{.25cm}
\noindent\emph{Question.}
Fix $d\geq3$, a $(d-2)$-plane $P$ through the origin and a connected closed real-analytic target $N$. Given nonconstant harmonic spheres $\omega_1,\ldots,\omega_k:\dS^2\to N$, when does there exist a sequence of smooth harmonic maps $B_2\to N$ of uniformly bounded energy which converge weakly to a constant and whose defect measure on $B_1$ satisfies
\begin{align}
    \nu=\bigl(E(\omega_1)+\cdots+E(\omega_k)\bigr)\,\lambda^{d-2}|_{P}\,?
\end{align}

\vspace{.5cm}
\subsection{Outline of the proof}\label{ss:outline}

Let $u_j:\dS^2\to N$ be harmonic maps converging to a bubble tree $(\omega_v)_{v\in\cV}$. By the energy identity we have
\begin{align}
    \lim_{j\to\infty}E(u_j)=E_*=\sum_{v\in\cV}E(\omega_v).
\end{align}
We would like to show that $E(u_j)=E_*$ for all large $j$.

Suppose for the moment $u_j\to\omega$ smoothly. We already know the conclusion from \eqref{e:intro:Simon}. Let us give another proof. Recall that Simon's reduction gives us an analytic function $A$ near $0$ in the space of Jacobi fields and critical points $k_j\to0$ such that $A(k_j)=E(u_j)$ and $A(0)=E(\omega)$.

If we could join each $k_j$ to $0$ by a smooth curve of critical points, we would be done. In fact we need much less. The function $A$ is constant along any smooth curve of critical points.
Thus the semianalytic set $\{k:dA(k)=0,\ A(k)\ne A(0)\}$ contains no analytic curve approaching $0$. By curve selection, $0$ is not in its closure. This proves $A(k_j)=A(0)$ for all large $j$ without having to find a curve through any of the $k_j$.

When bubbles form we can still make Simon's reduction at each $u_j$. This gives a different function for each $j$, possibly on smaller and smaller neighborhoods. Even if we could take the same neighborhood for all $j$, how would we compare the critical values of these functions?

We would like to have just one function with all the $E(u_j)$ as critical values, at least on a subsequence. To do this we allow the neck lengths to vary and have to show that the energy is stationary also with respect to these variations. The critical points now go to infinity in the length variables. We will need a curve selection lemma at infinity.

\vspace{.25cm}
\noindent\emph{Reduction near a bubble tree.}
For simplicity consider two spheres joined by one neck. Fix a small circle on each sphere about the point of attachment. In these coordinates $u_j$ converges smoothly on the two circles. On the original sphere they bound an annulus conformal to a cylinder of length $T_j\to\infty$.

Let $f_j=(f_{j,-},f_{j,+})$ be the traces on these circles. We would like to regard $E(u_j)$ as a critical value of a function $\cF(T,f)$ at $(T_j,f_j)$. What energy should we assign to $(T,f)$ if we move just one of the two traces, keeping the other trace and the length fixed?

We cut along the circles and solve the Dirichlet problem on each piece with the prescribed traces. Denote by $\cF(T,f)$ the sum of the three energies, suppressing the other geometric parameters. By local uniqueness we recover $u_j$ at $(T_j,f_j)$ and hence $\cF(T_j,f_j)=E(u_j)$.
For nearby data the maps agree along the cuts, but their normal derivatives need no longer match. By the first variation $D_f\cF$ is given on each circle by the sum of the two outward conormal densities. Thus the equation to solve is $D_f\cF=0$.

We want to solve this equation for all but finitely many boundary variables on a neighborhood independent of $T$. One might try to discard the cylinder by the no-neck theorem. Here, however, the circles are fixed.
By Lemma~\ref{l:fixed_cut_energy} the limiting energy between them is precisely the energy on the disks we cut out. Let us therefore compare the cylinder with the two harmonic disks spanning its ends.

For a harmonic function the boundary averages are the values at the centers of these disks. If they differ by $d$, the constant Fourier mode on the cylinder has slope $d/T$ and contributes $\pi|d|^2/T$ to the energy.
Thus we lose a factor of $T$ if we try to invert the Hessian in this direction. For maps into $N$ we keep the difference of the two center values in local coordinates as a parameter.

Let us see how large $d$ can be for $u_j$. Conformality and the decay of the angular energy give $|du_j|\leq C e^{-T_j/4}$ near the middle circle. In Section~\ref{s:centers} we compare each center value with the image of one point on this circle, losing at most a factor $C(1+T_j)$.
Thus $|d_j|\leq C(1+T_j)e^{-T_j/4}$. We can therefore write $d=Te^{-T/8}b$. Then $|b_j|\leq C(1+T_j^{-1})e^{-T_j/8}\to0$ and the center values remain exponentially close for $b$ in a fixed ball.

Replacing the cylinder by the two disks gives back two fixed spheres. On variations preserving equality of the center values the boundary Hessian is elliptic with finite-dimensional kernel.
We keep the kernel variables and use the implicit function theorem to solve the projected matching equation on the orthogonal complement. Since $u_j$ solves the full equation, it belongs to this family by uniqueness.

For a general tree we keep one such difference for each neck and solve the projected equation on all the circles at once. Write $T=(T_1,\ldots,T_n)$ for the lengths and $p$ for the bounded parameters. The reduced energy $e(T,p)$ is defined on a fixed ball in $p$ for all large lengths. By Theorem~\ref{t:reduction}, after passing to a subsequence,
\begin{align}
    e(T^{(j)},p_j)&=E(u_j), & de(T^{(j)},p_j)&=0, \notag\\
    \min_i T_i^{(j)}&\longrightarrow\infty, & p_j&\longrightarrow0. \label{e:intro:reduction}
\end{align}
Let us point out why we have $de=0$ also in the length directions. Varying a length changes both the maps on the pieces and the domain metric. At $u_j$ the boundary terms from the two sides of each cut cancel. The remaining term pairs the variation of the metric with the stress tensor of $u_j$, which vanishes by conformality.

\vspace{.25cm}
\noindent\emph{Curve selection.}
Suppose first that $T$ is the only variable. The expansion of $e'(T)$ in powers of $e^{-T/8}$ has coefficients meromorphic in $1/T$ and, by \eqref{e:reduction:constant}, no constant term. We will show that
\begin{align}\label{e:intro:leading_term}
    e'\equiv0\qquad\text{or}\qquad e'(T)=cT^m e^{-kT/8}(1+o(1)),\quad c\ne0,\quad m\in\dZ,\quad k\geq1.
\end{align}
The first nonzero term determines the sign of $e'$ for large $T$. If all coefficients vanish, the real estimates give only $e'(T)=O(e^{-NT})$ for every $N>0$. Here we use the estimates for complex lengths to conclude that $e'\equiv0$. In either case $e'(T_j)=0$ for $T_j\to\infty$ implies that $e$ is constant.

With $p$ fixed the same argument applies to $\partial_T e(T,p)$. However, our critical points have different $p_j$. As $p_j\to0$ the leading coefficient may tend to zero and the length beyond which it dominates may tend to infinity. It is more useful to ask for which $T$ the equations admit a solution in $p$.

For instance $p^2=G(T)$ has a solution in $[-1,1]$ precisely when $G$ and $1-G$ are nonnegative. If $G$ has an expansion as above, the signs of both functions are eventually fixed. Hence solvability along $T_j\to\infty$ gives a solution $p(T)=\sqrt{G(T)}$ for all large $T$.

When the roots approach one another it is easier to work with the coefficients of the polynomial. In general we use Weierstrass division, keeping the same neighborhood in the bounded variables at every order. This allows us to decide solvability by finitely many signs and to choose solutions analytically.

For several necks the reduction gives a useful separation of the lengths,
\begin{align}\label{e:intro:J}
    e(T,p)=\cJ\bigl(p,Z_1(T_1),\ldots,Z_n(T_n)\bigr),
\end{align}
where $\cJ$ is analytic and $Z_i$ consists of $T_i e^{-T_i/8}$ and the changes in normal derivatives and energy on replacing the two disks by the $i$-th cylinder. Thus we can expand in any length with the others free.

Take two necks with $T_2/T_1\to1$. We might try to use $T_1$ as the only large variable. But $T_2-T_1$ may go to infinity, and in $e^{-T_2/8}=e^{-T_1/8}e^{-(T_2-T_1)/8}$ the coefficient already involves a slower scale.
We introduce the scales successively, beginning with the slowest. Even a bounded shift in a length may destroy an equality, so in Section~\ref{s:selection_proof} we solve for the shifts along with $p$.

Let us now apply curve selection. Setting all the $Z_i$ equal to zero replaces the cylinders by pairs of disks. At $p=0$ we recover the limiting spheres. In particular
\begin{align}\label{e:intro:A0}
    \lim_{\min_i T_i\to\infty,\ p\to0}e(T,p)=E_*.
\end{align}
Along any smooth curve of critical points $\gamma(s)=(T(s),p(s))$ with $\min_iT_i(s)\to\infty$ and $p(s)\to0$,
\begin{align}\label{e:intro:constancy}
    (e\circ\gamma)'(s)=de_{\gamma(s)}[\gamma'(s)]=0,\qquad\text{so that}\quad e\circ\gamma\equiv E_*.
\end{align}
Thus the set
\begin{align}\label{e:intro:critical_set}
    \{(T,p):de(T,p)=0,\ e(T,p)\ne E_*\}
\end{align}
contains no curve with $\min_i T_i\to\infty$ and $p\to0$. By Theorem~\ref{t:curve_selection} it contains no sequence with these limits either. As in the smooth case the selected curve need not pass through any of our points.
This is why we keep the inequality $e\ne E_*$ in \eqref{e:intro:critical_set}, for \eqref{e:intro:constancy} alone gives only the energy along the curve. Since we may start with any subsequence in \eqref{e:intro:reduction}, this proves \eqref{e:intro:energy_equality}.

\vspace{.25cm}
\noindent\emph{Organization of the paper.}
After the preliminaries in Section~\ref{s:prelim} we deduce Theorem~\ref{t:main} in Section~\ref{s:completion} from the two results just outlined. Both use the expansions defined in Section~\ref{s:expansions}.
The geometric reduction occupies Sections~\ref{s:reduction}--\ref{s:centers}. In Section~\ref{s:gradient} we state the curve selection theorem and deduce a gradient estimate. Sections~\ref{s:hierarchies}--\ref{s:selection_proof} give the proof of curve selection.

\vspace{.25cm}
\noindent\textbf{AI usage.}
The authors made substantial use of AI in developing the proof and in writing this paper.
In particular, we used it to work out details of the reduction near a bubble tree and of the curve selection argument for the neck lengths.
The authors take full responsibility for the mathematical content and proofs.

\section{Geometric preliminaries}\label{s:prelim}

We recall some facts about convergence to a bubble tree. In the usual no-neck theorem one lets $j\to\infty$ and then shrinks the two circles to the nodes.
In Section~\ref{s:reduction} we have to solve a boundary value problem on the pieces cut out by these circles and will stop after the first limit. Lemma~\ref{l:fixed_cut_energy} describes what is left between the circles.

We write $m=\dim N$ and $\dN_0=\{0,1,\ldots\}$. In a normed space $H$ we denote by $B_r^H(q)$ the ball of radius $r$ centered at $q$. We use $\|\cdot\|_1$ for the $\ell^1$ norm on finite tuples. For positive functions, $f\ll g$ or $g\gg f$ means $f/g\to0$.

\subsection{Harmonic maps and local estimates}

Let $(\Sigma,h)$ be a Riemannian surface. For $u\in W^{1,2}(\Sigma,N)$ and $\Omega\subset\Sigma$ measurable, write
\begin{align}\label{e:prelim:energy_tension}
    E_h(u;\Omega)=\frac12\int_\Omega|du|_{h,g}^2\dd v_h,\qquad E_h(u)=E_h(u;\Sigma).
\end{align}
We omit $h$ when the metric is understood. The map $u$ is weakly harmonic if
\begin{align}
    \left.\frac{d}{dt}\right|_{t=0}E_h(u_t)=0
\end{align}
whenever $u_0=u$ and $\partial_tu_t(x)=Y(x,u_t(x))$, where $Y(x,\cdot)$ is a smooth family of vector fields on $N$ vanishing for $x$ outside a compact subset of the interior of $\Sigma$. For smooth $u$ this is equivalent to $\tau_h(u)=\tr_h\nabla du=0$.

We always take the unit normal to point out of the domain. Thus when two pieces meet along a circle, the matching condition is that the two boundary terms in the following formula add up to zero.

\begin{lemma}\label{l:first_variation}
Let $u_t$ be a smooth variation of $u$ on a compact domain $\Omega$ with smooth boundary and let $V=\partial_tu_t|_{t=0}$. With $\nu$ the outward unit normal we have
\begin{align}\label{e:first_variation}
    \left.\frac{d}{dt}\right|_{t=0}E_h(u_t;\Omega)
    =-\int_\Omega\langle\tau_h(u),V\rangle\dd v_h
    +\int_{\partial\Omega}\langle du(\nu),V\rangle\dd \sigma_h.
\end{align}
For every smooth $\varphi:\Sigma\to\dR$,
\begin{align}
    E_{e^{2\varphi}h}(u;\Omega)=E_h(u;\Omega).
\end{align}
Every harmonic sphere satisfies
\begin{align}\label{e:conformal_sphere}
    u^*g=\tfrac12|du|_h^2h.
\end{align}
\end{lemma}

\begin{proof}
Integrating $\langle\nabla V,du\rangle$ by parts gives \eqref{e:first_variation}. The factors $e^{-2\varphi}$ in $|du|^2$ and $e^{2\varphi}$ in the volume form cancel. For a harmonic map, in conformal coordinates $z=x+iy$ we have $4\nabla_{\bar z}u_z=\nabla_xu_x+\nabla_yu_y=0$, so
\begin{align}
    \partial_{\bar z}\langle u_z,u_z\rangle=2\langle\nabla_{\bar z}u_z,u_z\rangle=0.
\end{align}
On $\dS^2$ the holomorphic quadratic differential $\langle u_z,u_z\rangle\,dz^2$ vanishes. Thus $|u_x|=|u_y|$ and $\langle u_x,u_y\rangle=0$, giving \eqref{e:conformal_sphere} also at branch points.
\end{proof}

We take the sign of the Jacobi operator $J_\omega$ so that it represents the second variation at a harmonic map $\omega$. For $u_t=\exp_\omega(tV)$ and a local orthonormal frame $\{e_1,e_2\}$,
\begin{align}\label{e:jacobi_formula}
    J_\omega V=-\left.\nabla_t\tau_h(u_t)\right|_{t=0} =\nabla^*\nabla V-\sum_{i=1}^2 R^N(V,d\omega(e_i))\,d\omega(e_i).
\end{align}
Here $\nabla^*\nabla$ is nonnegative and $R(A,B)=[\nabla_A,\nabla_B]-\nabla_{[A,B]}$. On a smooth compact domain $\Omega$ let $J_\Omega^D$ denote the Dirichlet realization of $J_\omega$ with domain
\begin{align}
    \cD(J_\Omega^D)=H^2(\Omega,\omega^*TN)\cap H_0^1(\Omega,\omega^*TN).
\end{align}

Write $D_r=\{z\in\dC:|z|<r\}$ with its Euclidean metric.

\begin{theorem}\label{t:prelim:regularity}
Let $(N,g)$ be a closed Riemannian manifold. There are $\epsilon_*=\epsilon_*(N,g)>0$ and $C=C(N)$ such that for any $r>0$ and any smooth harmonic map $u:D_{2r}\to N$,
\begin{align}\label{e:prelim:small_energy}
    E(u;D_{2r})<\epsilon_* \Longrightarrow r^2\sup_{D_r}|du|^2\leq C E(u;D_{2r}).
\end{align}
Every smooth harmonic map $u:D_1\setminus\{0\}\to N$ of finite energy extends to a smooth harmonic map on $D_1$. The same $\epsilon_*$ gives an energy gap on $\dS^2$. For any smooth map $\omega:\dS^2\to N$,
\begin{align}\label{e:prelim:energy_gap}
    \tau(\omega)=0,\quad E(\omega)<\epsilon_* \Longrightarrow d\omega=0.
\end{align}
\end{theorem}

For the small energy estimate and the removable singularity theorem see Sacks and Uhlenbeck \cite{SacksUhlenbeck1981} and \cite[Proposition~1.1]{Parker1996}. To obtain \eqref{e:prelim:energy_gap} with the same $\epsilon_*$, write $\omega$ in stereographic coordinates.
If $E(\omega)<\epsilon_*$ we may apply \eqref{e:prelim:small_energy} on disks of arbitrarily large radius to get
\begin{align}
    \sup_{D_r}|d\omega|^2\leq Cr^{-2}E(\omega)\longrightarrow0\;(r\to\infty).
\end{align}
It follows that $\omega$ is constant.

\subsection{Gradient inequalities near a smooth critical point}\label{ss:prelim:gradient}

We will use the two gradient inequalities from the introduction in slightly different ways. For the finite-dimensional inequality we will need \eqref{e:Loj_linear}, where the constant in front of the gradient can be made as small as we please.

\begin{theorem}[\L{}ojasiewicz gradient inequality]\label{t:Loj}
Let $U\subset\dR^d$ be open, $A:U\to\dR$ real analytic, and $p_*\in U$ with $dA(p_*)=0$. There are $r,C>0$ and $\theta\in[1/2,1)$ such that $B_r(p_*)\subset U$ and
\begin{align}\label{e:Loj}
    |A(p)-A(p_*)|^\theta\leq C|\nabla A(p)|\;(p\in B_r(p_*)).
\end{align}
\end{theorem}

Here $|\cdot|$ denotes the Euclidean norm. See \cite{Lojasiewicz1993} and Theorem~1 of \cite{FeehanResolution2019}.

Since $1-\theta>0$, for any given $\epsilon>0$ we can decrease $r$ so that
\begin{align}
    C\sup_{B_r(p_*)}|A-A(p_*)|^{1-\theta}\leq\epsilon.
\end{align}
Multiplying \eqref{e:Loj} by $|A(p)-A(p_*)|^{1-\theta}$ gives
\begin{align}\label{e:Loj_linear}
    |A(p)-A(p_*)|\leq\epsilon\|\nabla A(p)\|_1\;(p\in B_r(p_*)).
\end{align}
In particular $dA(p)=0$ in this ball implies $A(p)=A(p_*)$.

For a closed real-analytic target $(N,g)$ fix a real-analytic isometric embedding $\iota:N\hookrightarrow\dR^q$ as in \cite{Nash1966}. For maps on a closed surface $(\Sigma,h)$ we use the convention
\begin{align}
    \|u-v\|_{W^{2,2}}=\|\iota\circ u-\iota\circ v\|_{W^{2,2}(\Sigma;\dR^q)}.
\end{align}

Let $\omega:\Sigma\to N$ be harmonic and put $K=\ker J_\omega$, with orthogonal complement taken in $L^2(\omega^*TN)$. We have
\begin{align}
    \|V\|_{H^2}&\leq C(\omega)\big(\|J_\omega V\|_2+\|V\|_2\big),\label{e:closed_elliptic}\\
    \|V\|_{H^2}&\leq C(\omega)\|J_\omega V\|_2\qquad(V\perp K).\label{e:closed_sphere_inverse}
\end{align}
By \eqref{e:closed_elliptic} and the compact embedding $H^2\hookrightarrow L^2$, any sequence in the unit ball of $K$ has a subsequence convergent in $H^2$. Thus $K$ is finite dimensional.
The same argument gives \eqref{e:closed_sphere_inverse}. Otherwise there would be $V_j\perp K$ with $\|V_j\|_{H^2}=1$ and $J_\omega V_j\to0$ in $L^2$, and a subsequence would converge in $H^2$ to a unit vector in $K\cap K^\perp$.

Thus by self-adjointness $J_\omega:H^2\cap K^\perp\to K^\perp$ is an isomorphism. In the reduction of Section~\ref{s:reduction} the corresponding operator on the boundary is obtained by linearizing the sum of the conormal derivatives on the two sides of each cut.

\begin{theorem}[\L{}ojasiewicz--Simon inequality for the energy]\label{t:Simon}
Let $\omega:(\Sigma,h)\to(N,g)$ be a smooth harmonic map from a closed surface to a closed real-analytic target. There are $r,C>0$ and $\theta\in[1/2,1)$ depending only on $\omega$ and the fixed geometric data such that for $u\in W^{2,2}(\Sigma,N)$,
\begin{align}\label{e:Simon}
    \|u-\omega\|_{W^{2,2}}<r \Longrightarrow |E_h(u)-E_h(\omega)|^\theta\leq C\|\tau_h(u)\|_{L^2(\Sigma)}.
\end{align}
\end{theorem}

See Simon \cite{Simon1983} and \cite[Theorem~5]{FeehanMaridakis2019} with $k=p=2$. In particular the only energy of a harmonic map in this neighborhood is $E_h(\omega)$. When several nonconstant components occur in the limit, no choice of coordinates gives smooth convergence on the whole sphere.

\subsection{Bubble trees and the energy identity}

To compare several bubbles at the same point we will write all the rescalings in one coordinate on the original sphere. Let $(\cV,\cE)$ be a finite tree rooted at $v_0$, with edges directed away from the root.
We write $e=(h,h')$ for an edge $e:v\to w$, where $h=(v,e)$ and $h'=(w,e)$ index its two points of attachment. Denote the set of half-edges by $\cH$ and write $h\sim v$ if $h=(v,e)$.

\begin{definition}\label{d:marked_bubble_tree}
A \emph{marked bubble tree} in $N$ consists of a finite rooted tree $(\cV,\cE)$, a harmonic map $\omega_v:\dS^2_v\to N$ for each vertex $v$, and a point $z_h\in\dS^2_v$ for each $h\sim v$ such that
\begin{align}
    z_h&\ne z_{\widetilde h} &&\text{if }h\ne\widetilde h,\quad h,\widetilde h\sim v, \notag\\
    \omega_v(z_h)&=\omega_w(z_{h'}) &&\text{if }e=(h,h'):v\to w. \label{e:tree:data}
\end{align}
We allow any of the maps $\omega_v$, including $\omega_{v_0}$, to be constant. Such a component is called a ghost. We may also mark points away from the nodes to fix the parametrizations.
\end{definition}

For example, suppose two bubbles have centers $a_j^\pm\to a$ and scales $r_j^\pm$ in a coordinate on the parent sphere, with
\begin{align}
    d_j=|a_j^+-a_j^-|\to0,\ (r_j^++r_j^-)/d_j\to0.
\end{align}
Attaching both bubbles at $a$ would violate \eqref{e:tree:data}. In the coordinate $(z-a_j^-)/(a_j^+-a_j^-)$ their centers are $0,1$ and both scales still go to zero. We keep this intermediate sphere even if its map is constant, attaching the parent at infinity.

Choose a stereographic coordinate $Z$ on the root so that none of the nodes is at infinity. On each other sphere choose a coordinate $\zeta_v$ with the node joining it to its parent at infinity. Two additional marked points fix the translation and complex dilation.
Put $\zeta_{v_0}=Z$, and for $e:v\to w$ denote the attaching point in the parent coordinate by $a_{e,*}=\zeta_v(z_{(v,e)})$.

\begin{definition}\label{d:bubble_tree_convergence}
We say that a sequence of harmonic maps $u_j:\dS^2\to N$ converges to the marked bubble tree $(\omega_v)_{v\in\cV}$ if there are affine maps
\begin{align}\label{e:tree:charts}
    \phi_{v,j}(\zeta_v)=A_{v,j}+\la_{v,j}\zeta_v,\qquad A_{v,j}\in\dC,\quad \la_{v,j}\in\dC\setminus\{0\},
\end{align}
with $\phi_{v_0,j}=\id$, satisfying the following properties.
\begin{enumerate}
    \item On each component,
    \begin{align}\label{e:tree:convergence}
        u_j\circ\phi_{v,j}\longrightarrow\omega_v
            \quad\text{in }C^\infty_{\loc}\bigl(\dS^2_v\setminus\{z_h:h\sim v\},N\bigr).
    \end{align}
    \item For each edge $e:v\to w$, writing $s_{v,j}=|\la_{v,j}|$, the center and scale of the child in the parent coordinate satisfy
    \begin{align}
        a_{e,j} &=\frac{A_{w,j}-A_{v,j}}{\la_{v,j}}\longrightarrow a_{e,*}, \notag\\
        \lambda_{e,j} &=\frac{\la_{w,j}}{\la_{v,j}},
            \qquad |\lambda_{e,j}|=\frac{s_{w,j}}{s_{v,j}}\longrightarrow0. \label{e:tree:scales}
    \end{align}
    \item We have the energy identity
    \begin{align}\label{e:tree:energy}
        \lim_{j\to\infty}E(u_j)=\sum_{v\in\cV}E(\omega_v).
    \end{align}
\end{enumerate}
\end{definition}

For $e:v\to w$ we can now pass directly from one component to the other. Equating $\phi_{v,j}(\zeta_v)=Z=\phi_{w,j}(\zeta_w)$ in \eqref{e:tree:charts} gives
\begin{align}\label{e:tree:node}
    \zeta_v-a_{e,j}=\lambda_{e,j}\zeta_w,\qquad (\zeta_v-a_{e,j})\,\frac{1}{\zeta_w}=\lambda_{e,j} \quad(\zeta_w\ne0).
\end{align}
Cut the parent at $|\zeta_v-a_{e,j}|=\rho$ and the child at $|1/\zeta_w|=\rho$. By \eqref{e:tree:data} there is $\rho_0>0$ such that, for each $0<\rho<\rho_0$, the node disks on each component are disjoint for all large $j$. In the original sphere the two cuts bound the annulus
\begin{align}\label{e:moving_annulus}
    A_{e,j}(\rho)=\left\{Z:\frac{s_{w,j}}{\rho}<|Z-A_{w,j}|<\rho s_{v,j}\right\}.
\end{align}
The two radii in \eqref{e:moving_annulus} are measured in the same chart. Put $R_-=\rho s_{v,j}$ and $R_+=s_{w,j}/\rho$, where $-$ refers to the parent and $+$ to the child. The change of coordinates in Figure~\ref{f:neck:annulus} is
\begin{align}\label{e:neck:cylinder_chart}
    Z=A_{w,j}+R_- e^{-s+i\theta},\ (s,\theta)\in(0,T_{e,j}(\rho))\times(\dR/2\pi\dZ).
\end{align}
In particular, the length of this cylinder is
\begin{align}\label{e:neck_length}
    T_{e,j}(\rho)=\log\frac{R_-}{R_+}=\log\frac{\rho^2s_{v,j}}{s_{w,j}}\longrightarrow\infty\;(j\to\infty).
\end{align}

\begin{figure}[htbp]
    \centering
    \begin{tikzpicture}[
        font=\small, >=stealth,
        parentcut/.style={draw=blue!50!black,line width=1pt},
        childcut/.style={draw=orange!65!black,line width=1pt,
                         dash pattern=on 3pt off 1.4pt},
        guide/.style={draw=black!65,thin}]
      \fill[blue!5,even odd rule] (0,0) circle (1.65) (0,0) circle (.62);
      \draw[parentcut] (0,0) circle (1.65);
      \draw[childcut] (0,0) circle (.62);
      \fill (0,0) circle (1.1pt) node[below=1pt] {$A_{w,j}$};
      \draw[guide] (135:1.65) -- (-1.7,1.52) node[left] {$R_-$};
      \draw[guide] (222:.62) -- (-1.75,-1.17) node[left] {$R_+$};
      \draw[->] (-1.54,0) -- (-.74,0) node[midway,above] {$s$};
      \draw[guide,dotted] (.62,0) -- (1.65,0);
      \draw[->] (2.06,0) -- (3.99,0) node[midway,above] {$(s,\theta)$};

      \fill[blue!5] (4.6,-1.02) rectangle (10.2,1.02);
      \foreach \y in {-1.02,1.02}{
        \draw[guide] (4.6,\y) -- (10.2,\y);
        \draw[->] (7.15,\y) -- (7.65,\y);
      }
      \draw[parentcut] (4.6,-1.02) -- (4.6,1.02)
        node[above=3pt,black] {parent};
      \draw[childcut] (10.2,-1.02) -- (10.2,1.02)
        node[above=3pt,black] {child};
      \node[below=3pt] at (4.6,-1.02) {$s=0$};
      \node[below=3pt] at (10.2,-1.02) {$s=T_{e,j}(\rho)$};
      \draw[->] (5.05,0) -- (9.75,0) node[midway,above] {$s$};
    \end{tikzpicture}
    \caption{The annulus in the original sphere and the cylinder cut
      along $\theta=0$. The outer circle corresponds to the parent.
      Moving inward increases $s$. The horizontal sides are identified.}
    \label{f:neck:annulus}
\end{figure}

\begin{remark}\label{r:prelim:neck_limits}
For a single bubble of scale $r_j$ centered at $A_j$ on the root, the coordinates are $Z$ and $\zeta=(Z-A_j)/r_j$. The annulus between the two circles is parametrized by
\begin{align}
    Z=A_j+\rho e^{-s+i\theta},\ 0<s<\log(\rho^2/r_j).
\end{align}
Indeed at the two ends we have $|Z-A_j|=\rho$ and $|\zeta|=\rho^{-1}$. The same description holds at any depth if we use the parent chart. Notice that the center $A_{w,j}$ corresponds to $a_{e,j}$ in this chart.
Moving the cut to the limiting center $a_{e,*}$ would translate the child coordinate by $(a_{e,*}-a_{e,j})/\lambda_{e,j}$, which need not be bounded. Also, for fixed $\rho$ the annulus may still contain parts of both limiting maps. This is why the two limits in \eqref{e:no_neck} occur in the indicated order.
\end{remark}

\begin{theorem}[Parker]\label{t:Parker}
Let $(N,g)$ be closed and smooth and fix the conformal structure on $\dS^2$. If $u_j\in C^\infty(\dS^2,N)$ satisfy
\begin{align}
    \tau(u_j)=0,\ \sup_j E(u_j)<\infty,
\end{align}
then a subsequence converges to a finite marked bubble tree in the sense of Definition~\ref{d:bubble_tree_convergence}.
\end{theorem}

We explain the use of affine coordinates in \eqref{e:tree:charts}. In Section~1 of \cite{Parker1996}, in the proof of Theorem~2.2, one translates a center $c_j$ to zero and rescales a disk of radius $\delta_j$ to the unit disk. Suppose we have chosen the affine coordinates on the parent.
Write $h_j$ for the change of coordinates from the oriented normal chart used in the rescaling to the parent chart near the new node, with $h_j\to h$ smoothly. Since $c_j\to0$ and $\delta_j\downarrow0$,
\begin{align}
    \frac{h_j(c_j+\delta_j\eta)-h_j(c_j)}{\delta_j} =\int_0^1 Dh_j(c_j+t\delta_j\eta)\eta\dd t \longrightarrow Dh(0)\eta
\end{align}
in $C^\infty$ on compact subsets of $\dC$. The limiting change of coordinates is conformal at the center, so $Dh(0)\eta=\lambda\eta$ for some $\lambda\in\dC\setminus\{0\}$.

Taking $a_{e,j}=h_j(c_j)$ and $\lambda_{e,j}=\delta_j\lambda$, we see that the change from the rescaled chart to $(\zeta_v-a_{e,j})/\lambda_{e,j}$ tends smoothly to the identity on compact sets. We therefore have the same smooth convergence off the new nodes in the affine chart.
Repeating this construction on the successive components and composing the affine maps gives \eqref{e:tree:scales}. At each stage we use $h_j(c_j)$ itself, since an error of $o(1)$ in the parent chart may be large compared with the scale of the next bubble.

In Parker's no-neck theorem (Lemma~2.1 of \cite{Parker1996}) both cuts approach the nodes. For fixed cuts we will need a decay estimate on the cylinder between them.

\subsection{Decay for a conformal harmonic cylinder}\label{ss:conformal_cylinder_decay}

Integrating $|du|\leq\epsilon$ along a cylinder of length $T$ gives a bound of order $T\epsilon$ for the oscillation. Even for a harmonic map this can be sharp. Indeed, take $u(s,\theta)=\gamma(s)$ for a geodesic of speed $\epsilon$ with $T\epsilon<\inj(N)$.
What decays away from the ends is the angular energy. In our case this controls the full energy by conformality. We follow Parker \cite[Section~3, Lemmas~3.1--3.2 and Proposition~3.3]{Parker1996}, keeping track of the decay at the middle circle.

Equip the cylinder with $ds^2+d\theta^2$. For a chart $\psi$ of $N$, $D^l u$ denotes the array $(\partial_s^i\partial_\theta^{l-i}(\psi\circ u))_{0\leq i\leq l}$. In cylinder coordinates the conformality identity \eqref{e:conformal_sphere} reads
\begin{align}
    u^*g&=\tfrac12|du|^2(ds^2+d\theta^2), \notag\\
    |u_s|^2&=|u_\theta|^2,\ \langle u_s,u_\theta\rangle=0. \label{e:cylinder:conformal}
\end{align}
We allow branch points throughout.

\begin{lemma}\label{l:conformal_neck_decay}
Let $N$ be a compact smooth Riemannian manifold. There exist $\epsilon_0=\epsilon_0(N)>0$ and $C=C(N)$ such that for any $T\geq4$ and any conformal harmonic map $u:[-2,T+2]\times\dS^1\to N$ with $\|du\|_\infty\leq\epsilon\leq\epsilon_0$ we have
\begin{align}
    \sup_{\theta\in\dS^1}|du(s,\theta)|&\leq C\epsilon\bigl(e^{-s/2}+e^{-(T-s)/2}\bigr)\qquad(0\leq s\leq T),\notag\\
    \diam u([0,T]\times\dS^1)&\leq C\epsilon .
\end{align}
Moreover, in normal coordinates at $u(0,0)$, for every integer $l\geq1$,
\begin{align}
    \sup_{\theta\in\dS^1}|D^lu(s,\theta)|\leq C(N,l)\epsilon\bigl(e^{-s/2}+e^{-(T-s)/2}\bigr)\qquad(0\leq s\leq T).
\end{align}
\end{lemma}

\begin{proof}
Put $v=u_\theta$ and $f(s)=\frac12\int_{\dS^1}|v|^2$. Rotating the cylinder gives a variation through harmonic maps with Jacobi field $v$. Since $R(v,u_\theta)=0$, by \eqref{e:jacobi_formula} we have
\begin{align}\label{e:cylinder:Jacobi}
    \nabla_s\nabla_s v+\nabla_\theta\nabla_\theta v+R(v,u_s)u_s=0.
\end{align}
Thus by \eqref{e:cylinder:Jacobi} and integration by parts in $\theta$,
\begin{align}
    f''(s)&=\int_{\dS^1}\bigl(|\nabla_s v|^2+|\nabla_\theta v|^2-\langle R(v,u_s)u_s,v\rangle\bigr)\notag\\
    &\geq\int_{\dS^1}|\nabla_\theta v|^2-C(N)\epsilon^2\int_{\dS^1}|v|^2.
\end{align}
To estimate the first term we need only work on one circle at a time. Take normal coordinates at $u(s,0)$. The image of this circle lies in $B_{2\pi\epsilon}(u(s,0))$, where
\begin{align}
    \|g-I\|_\infty &\leq C(N)\epsilon^2, \notag\\
    |\nabla_\theta v-\partial_\theta v| &\leq C(N)\epsilon |v|^2\leq C(N)\epsilon^2|v|.
\end{align}
In these coordinates each component of $v$ has average zero, being the derivative of a periodic function. Hence by the circle Poincar\'e inequality with constant one,
\begin{align}
    (1-C(N)\epsilon^2)\|v\|_{L^2(\dS^1)}\leq \|\nabla_\theta v\|_{L^2(\dS^1)}.
\end{align}
Taking $\epsilon_0$ sufficiently small depending only on $N$, we obtain
\begin{align}
    f''(s)&\geq\bigl((1-C(N)\epsilon^2)^2-C(N)\epsilon^2\bigr)\int_{\dS^1}|v|^2\notag\\
    &\geq(2-C(N)\epsilon^2)f(s)\geq f(s).
\end{align}
Since $f(-1),f(T+1)\leq\pi\epsilon^2$, comparison gives
\begin{align}
    f(s)\leq\pi\epsilon^2(e^{-1-s}+e^{s-T-1})\qquad(-1\leq s\leq T+1).
\end{align}

So far we have not used conformality. Now $|u_s|=|u_\theta|$, and hence on $Q_s=[s-\frac12,s+\frac12]\times\dS^1$, $-\frac12\leq s\leq T+\frac12$,
\begin{align}
    E(u;Q_s)=2\int_{s-1/2}^{s+1/2}f(t)\dd t\leq C\epsilon^2(e^{-s}+e^{s-T}).
\end{align}
Decrease $\epsilon_0$ so that $2Ce^{1/2}\epsilon_0^2<\epsilon_*$. Applying Theorem~\ref{t:prelim:regularity} on disks of radius $1/2$ in $Q_s$ yields
\begin{align}
    \sup_\theta |du(s,\theta)|\leq C E(u;Q_s)^{1/2}\leq C(N)\epsilon(e^{-s/2}+e^{-(T-s)/2}).
\end{align}
We may now integrate along the cylinder. Joining $(a,\theta)$ to $(b,\varphi)$ by a shorter arc and a segment parallel to the axis, for $-\frac12\leq a\leq b\leq T+\frac12$ we get
\begin{align}
    d_N(u(a,\theta),u(b,\varphi))
    &\leq\pi\sup_\omega|u_\theta(a,\omega)|+\int_a^b|u_s(t,\varphi)|\dd t\notag\\
    &\leq C(N)\epsilon\left(1+\int_{-1/2}^{T+1/2}(e^{-t/2}+e^{-(T-t)/2})\dd t\right)\notag\\
    &\leq C(N)\epsilon .
\end{align}
For $C(N)\epsilon_0<\inj(N)/2$ we can now work in one normal chart at $u(0,0)$. Fix $x=(s,\theta)$ with $0\leq s\leq T$. On $B_{1/4}(x)$ both $|u-u(x)|$ and $|Du|$ are bounded by $C E(u;Q_s)^{1/2}$ by the small energy estimate. Thus for $p>2$ the interior estimate for $\Delta u=-\Gamma(u)[Du,Du]$ gives
\begin{align}
    \|u-u(x)\|_{W^{2,p}(B_{1/8}(x))} &\leq C(N,p)\bigl(\|u-u(x)\|_{L^\infty(B_{1/4}(x))}
                 +\|Du\|_{L^\infty(B_{1/4}(x))}^2\bigr) \notag\\
    &\leq C(N,p) E(u;Q_s)^{1/2}.
\end{align}
By Sobolev embedding this gives the same bound in $C^{1,\alpha}$ for $0<\alpha<1-2/p$. Since every term obtained by differentiating $\Gamma(u)[Du,Du]$ contains at least two derivatives of $u$ as factors, interior Schauder estimates on smaller disks give, for $l\geq1$,
\begin{align}
    \sup_\theta|D^lu(s,\theta)|\leq C(N,l)E(u;Q_s)^{1/2}.
\end{align}
\end{proof}

Taking $s=T/2$ gives $\sup_\theta|du(T/2,\theta)|\leq C(N)\epsilon e^{-T/4}$. We will use this rate in Section~\ref{s:centers} when comparing the two disk centers.

\subsection{Energy and oscillation between fixed circles}\label{ss:fixed_cuts}

Let us now keep the radii of the two circles fixed in the component coordinates. Part of each limiting sphere still lies between the circles. We allow different radii on the two sides, since in Section~\ref{s:reduction} we will choose the cuts on each sphere separately.

For an edge $e:v\to w$ let $D_-(r)$ and $D_+(r')$ be the disks $|\zeta_v-a_{e,*}|<r$ and $|1/\zeta_w|<r'$. In the original sphere define
\begin{align}\label{e:unequal_cuts}
    A_{e,j}(r,r')=\{Z:s_{w,j}/r'<|Z-A_{w,j}|<rs_{v,j}\}.
\end{align}
Thus $A_{e,j}(\rho,\rho)=A_{e,j}(\rho)$. As in \eqref{e:neck:cylinder_chart} we use the flat cylinder metric in the coordinates $s=\log(rs_{v,j}/|Z-A_{w,j}|)$, $\theta=\arg(Z-A_{w,j})$. The length is $T=T_{e,j}(r,r')=\log(rr's_{v,j}/s_{w,j})$.

\begin{lemma}\label{l:fixed_cut_energy}
Let $u_j$ converge to a marked bubble tree as in Definition~\ref{d:bubble_tree_convergence}. Then for each edge $e:v\to w$ and all sufficiently small fixed $r,r'>0$ we have
\begin{align}\label{e:fixed_cut_energy}
    \lim_{j\to\infty}E(u_j;A_{e,j}(r,r'))=E(\omega_v;D_-(r))+E(\omega_w;D_+(r')).
\end{align}
Moreover,
\begin{align}\label{e:fixed_cut_oscillation}
    \limsup_{j\to\infty}\left(\sup_{[-2,T+2]\times \dS^1}|du_j|+\diam_N u_j(A_{e,j}(r,r'))\right)\leq C(r+r'),
\end{align}
where $C$ depends only on the tree, the fixed node charts and the target.
\end{lemma}

\begin{proof}
Fix $0<\sigma<\min\{r,r'\}$. For large $j$ the two annuli
\begin{align}
    \sigma<|\zeta_v-a_{e,j}|<r,\qquad \sigma<|1/\zeta_w|<r'
\end{align}
are disjoint in $A_{e,j}(r,r')$ since $s_{w,j}/s_{v,j}<\sigma^2$. On both annuli we have smooth convergence in the respective charts. Thus, using $a_{e,j}\to a_{e,*}$ and conformal invariance,
\begin{align}
    \liminf_{j\to\infty} E(u_j;A_{e,j}(r,r'))
    &\geq E(\omega_v;D_-(r)\setminus D_-(\sigma))\notag\\
    &\qquad + E(\omega_w;D_+(r')\setminus D_+(\sigma)).
\end{align}
Letting $\sigma\downarrow0$ gives the lower bound in \eqref{e:fixed_cut_energy}.

To see that we have equality, make the same cuts at every edge. On the $v$th sphere let $\Omega_{v,j}$ be the complement of the disks of radius $r$ about the outgoing centers $a_{e,j}$ and, for a nonroot sphere, the disk $|1/\zeta_v|<r'$. Denote the limiting domain by $\Omega_v$. For large $j$ the outgoing disks are disjoint and lie inside $|\zeta_v|<1/r'$ on each nonroot sphere. Hence the pieces $\phi_{v,j}(\Omega_{v,j})$ and the annuli $A_{e,j}(r,r')$ partition the original sphere up to their boundaries. By smooth convergence on the pieces and the energy identity \eqref{e:tree:energy},
\begin{align}\label{e:all_annuli_small}
    \lim_{j\to\infty}\sum_{e\in\cE} E(u_j;A_{e,j}(r,r'))
    &=\lim_{j\to\infty}\left(E(u_j)-\sum_{v\in\cV}E(u_j\circ\phi_{v,j};\Omega_{v,j})\right)\notag\\
    &=\sum_{v\in\cV}E(\omega_v;\dS^2_v\setminus\Omega_v)\leq C(r^2+(r')^2).
\end{align}
Here the inequality follows from smoothness at the nodes. The last sum in \eqref{e:all_annuli_small} is precisely the sum of the lower bounds just obtained. Since there are only finitely many edges, \eqref{e:fixed_cut_energy} follows for each of them.

To apply Lemma~\ref{l:conformal_neck_decay} we need two extra units at either end. Allowing one more for the small energy estimate amounts to replacing $(r,r')$ by $(e^3r,e^3r')$. Thus by \eqref{e:fixed_cut_energy}, for $r,r'$ sufficiently small,
\begin{align}
    \lim_{j\to\infty}E(u_j;[-3,T+3]\times\dS^1)
    \leq C(r^2+(r')^2)<\epsilon_*/2 .
\end{align}
Applying \eqref{e:prelim:small_energy} on unit disks centered in $[-2,T+2]\times\dS^1$ gives
\begin{align}
    \limsup_{j\to\infty}\sup_{[-2,T+2]\times \dS^1}|du_j|\leq C(r+r').
\end{align}
Take $C(r+r')<\epsilon_0$ in Lemma~\ref{l:conformal_neck_decay}. Applied with $\epsilon=\sup_{[-2,T+2]\times\dS^1}|du_j|$ for large $j$, its diameter bound proves \eqref{e:fixed_cut_oscillation}.
\end{proof}

Taking $r=r'=\rho$ gives the usual no-neck conclusion
\begin{align}\label{e:no_neck}
    \lim_{\rho\downarrow0}\limsup_{j\to\infty} \left(E(u_j;A_{e,j}(\rho))+ \diam_N u_j(A_{e,j}(\rho))\right)=0.
\end{align}

\section{Critical values near a limiting tree}\label{s:completion}

By \eqref{e:tree:energy} we already know the limit of the energies of a sequence converging to a bubble tree. What we have to show is that the sequence of energies is eventually constant. Let us first see how this follows from Theorems~\ref{t:reduction} and~\ref{t:curve_selection}.

Fixing all the lengths, one could apply the usual gradient inequality in the remaining parameters. Of course the critical value could then vary with the lengths. Here we will use the fact that at our critical points the length derivatives vanish as well.

As in Definition~\ref{d:compatible} denote the lengths by $X=(X_1,\ldots,X_n)$ and the bounded variables by $p\in P\subset\dC^d$. For $F$ with compatible expansions let
\begin{align}
    A_0(p)=\lim_{\min_i X_i\to\infty} F(X,p).
\end{align}
By Proposition~\ref{p:partial_limits} the limit is locally uniform for real $p$. For $n=0$ we put $A_0=F$.

\begin{corollary}\label{c:critical_value}
Let $F$ have compatible expansions and be real on real arguments. For any $p_0\in P\cap\dR^d$ there exist $r=r(F,p_0)>0$ and $R=R(F,p_0)>A$ such that if $(X,p)\in(R,\infty)^n\times B_r^{\dR^d}(p_0)$ and $dF(X,p)=0$, then
\begin{align}
    F(X,p)=A_0(p_0).
\end{align}
\end{corollary}

\begin{proof}
Let us first assume $n\geq1$. Along any differentiable curve $\gamma(s)=(X(s),p(s))$ of critical points we have
\begin{align}
    \frac{d}{ds}F(\gamma(s))
    =\sum_i\partial_{X_i}F(\gamma(s))X_i'(s)
      +\langle\nabla_pF(\gamma(s)),p'(s)\rangle=0.
\end{align}
If $\min_i X_i(s)\to\infty$ and $p(s)\to p_0$, it follows that this constant is $A_0(p_0)$, since by \eqref{e:partial_limit_estimate}
\begin{align}
    |F(\gamma(s))-A_0(p_0)|
    \leq C\sum_i X_i(s)^{-1}+|A_0(p(s))-A_0(p_0)|\longrightarrow0.
\end{align}

Now by Lemma~\ref{l:compatible_derivatives} we can apply Theorem~\ref{t:curve_selection} to
\begin{align}
    dF(X,p)=0,\qquad F(X,p)\ne A_0(p_0).
\end{align}
Any sequence of solutions with $\min_i X_i\to\infty$ and $p\to p_0$ would give a curve of solutions with the same limits. This proves the assertion for $n\geq1$. For $n=0$ use \eqref{e:Loj_linear} if $dF(p_0)=0$, and continuity of $dF$ otherwise.
\end{proof}

We apply this observation to the reduced energy of Section~\ref{s:reduction}.

\begin{proposition}\label{p:tree_energy}
Let $(N,g)$ be closed and real analytic. If a sequence of harmonic maps $u_j:\dS^2\to N$ converges to a marked bubble tree $(\omega_v)_{v\in\cV}$ as in Definition~\ref{d:bubble_tree_convergence}, then for all sufficiently large $j$,
\begin{align}
    E(u_j)=E_*:=\sum_{v\in\cV} E(\omega_v).
\end{align}
\end{proposition}

\begin{proof}
If the tree consists of a single sphere, the convergence in \eqref{e:tree:convergence} is smooth on all of $\dS^2$. By Theorem~\ref{t:Simon}, for $j$ large,
\begin{align}
    |E(u_j)-E_*|^\theta\leq C\|\tau_h(u_j)\|_{L^2}=0.
\end{align}

Suppose there is at least one neck. Given any subsequence, by Theorem~\ref{t:reduction} we can pass to a further subsequence and find a single function $e$ with compatible expansions such that
\begin{align}
    e(T^{(j)},p_j)&=E(u_j), & de(T^{(j)},p_j)&=0,\notag\\
    \min_i T_i^{(j)}&\longrightarrow\infty, & p_j&\longrightarrow0.
\end{align}
By Corollary~\ref{c:critical_value} with $p_0=0$ the energies on this subsequence are all equal to $A_0(0)$ for $j$ large. Thus by \eqref{e:tree:energy},
\begin{align}
    E(u_j)=A_0(0)=\lim_{k\to\infty}E(u_k)=E_* .
\end{align}
Since we could have started with any subsequence, the conclusion follows.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{t:main}]
An infinite set of energies in $[0,\la]$ would give harmonic spheres with pairwise distinct energies. By Theorem~\ref{t:Parker} a subsequence converges to a marked bubble tree, and by Proposition~\ref{p:tree_energy} its energies are eventually equal.
\end{proof}

\section{Compatible asymptotic expansions}\label{s:expansions}

Consider two necks of lengths $T_1,T_2\to\infty$. If $T_1/T_2\to\infty$, then for every fixed $N>0$,
\begin{align}
    \frac{e^{-T_1}}{e^{-NT_2}} =\exp\bigl(-(T_1/T_2-N)T_2\bigr)\longrightarrow0.
\end{align}
An expansion in $e^{-T_2}$ along this sequence would miss $e^{-T_1}$ at every order. This matters to us since we want to decide whether a derivative vanishes and $e^{-T_1}$ may be its only term. We can see it by expanding first in $T_1$ with $T_2$ free and then expanding the coefficients in $T_2$.

We do not know in advance which neck is longer. In view of the form of $\cJ$ in \eqref{e:intro:J}, it is natural to require that we can expand in either order and get the same coefficients, see Section~\ref{s:reduction}.

\subsection{Expansions in the neck lengths}

Already for one length $X$ we will need the whole coefficient $a_0(t,p)$ of order zero, where $t=1/X$. Indeed its contribution to the length derivative is
\begin{align}
    X^2\partial_X\bigl(a_0(1/X,p)\bigr)=-\partial_t a_0(1/X,p).
\end{align}
Thus the limit $a_0(0,p)$ alone tells us little about this derivative. For the reduced energy the right hand side vanishes by \eqref{e:reduction:constant}. This will allow us to remove the weights in Corollary~\ref{c:unweighted_reduced}.

For the cylinder, the pole at $t=0$ in the coefficient of $e^{-j\delta X}$ may grow in order with $j$. Denoting this coefficient by $A_j(t)$ and assuming the order is at most $Kj$, we write
\begin{align}\label{e:expansion_pole}
    e^{-j\delta X}A_j(t)=(X^K e^{-\delta X})^j\,t^{Kj}A_j(t).
\end{align}
We require $t^{Kj}A_j(t)$ to be bounded and holomorphic on the same disk for all $j$, allowing the bound to depend on $j$. A bound on the pole order alone would allow $A_j(t)=t^{-j}/(1+jt)$, for which $t^j A_j(t)$ still has a pole at $-1/j$.

For a complex domain $U$ and a complex Banach space $Y$ denote by $\cO(U;Y)$ and $H^\infty(U;Y)$ the holomorphic and bounded holomorphic maps into $Y$, respectively. We omit $Y$ in the scalar case. Fix a parameter polydisk $P\subset\dC^d$. For $A,C,\rho>0$ put
\begin{align}
    Q(A,C) &=\{z:\Real z>A,\ |\Imag z|<C(\Real z)^2\}, \notag\\
    D_\rho &=\{t:|t|<\rho\}.
\end{align}
We use $W(z)=1+|z|$. Let $H=\{1,\ldots,n\}$ index the lengths $X_i\in Q(A,C)$. For $K\in\dN$ and $\delta>0$ write
\begin{align}
    q_i &=q_i(X_i)=X_i^K e^{-\delta X_i}, \notag\\
    q_I^\gamma &=\prod_{i\in I}q_i^{\gamma_i}\quad(I\subset H).
\end{align}
After expanding in the lengths indexed by $S\subset H$ we regard the reciprocals $t_i$, $i\in S$, as independent variables in $D_\rho$. The coefficients still depend on $X_{S^c}$ and on $p\in P$.

Let us see what the first mixed coefficient should be for the reduced energy in \eqref{e:intro:J}. Consider two necks, taking $X_i=T_i$, $K=4$ and $\delta=1/8$ as in Proposition~\ref{p:reduced_expansion}. The expansions of the two $Z_i$ have no constant term. Denoting the coefficient of $q_i$ by $B_i(t_i)$, we need only retain
\begin{align}\label{e:mixed}
    \cJ\bigl(p,q_1 B_1(t_1),q_2 B_2(t_2)\bigr)
\end{align}
to compute the coefficient of $q_1q_2$. In fact, expanding first in $q_1$ with the second neck fixed and then in $q_2$ gives
\begin{align}
    C^{\{1\}}_1(t_1,X_2,p)&=D_{z_1}\cJ(p,0,Z_2(X_2))[B_1(t_1)],\notag\\
    C^{\{1,2\}}_{(1,1)}(t_1,t_2,p)
        &=D^2_{z_1z_2}\cJ(p,0,0)[B_1(t_1),B_2(t_2)]. \label{e:first_mixed_coefficient}
\end{align}
By symmetry we get the same answer in the opposite order. Notice that in the first line we can vary $t_1$ in a whole disk while expanding in the length of the second neck. We will need this disk to stay fixed as we take higher and higher coefficients.

In the following definition $S$ denotes the set of indices in which we have already expanded, and $I\subset S^c$ the set in which we expand next. We write $(\alpha,\gamma)$ for the combined multi-index on $S\cup I$ and $X_I^{-1}=(1/X_i)_{i\in I}$. For positive integers $N_i$, $i\in I$, the notation $\gamma<N$ means $0\leq\gamma_i<N_i$ for every $i\in I$.

\begin{definition}\label{d:compatible}
Let $F\in H^\infty(Q(A,C)^n\times P)$. We say that $F$ has \emph{compatible asymptotic expansions} if there exist $\delta,\rho>0$, $K\in\dN$ and functions $C^S_\alpha$ for $S\subset H$ and $\alpha\in\dN_0^S$, with $C^\varnothing_\varnothing=F$, satisfying the following.
\begin{enumerate}
    \item The coefficient $C^S_\alpha$ is holomorphic on $D_\rho^S\times Q(A,C)^{S^c}\times P$ and
    \begin{align}\label{e:expansion:coeff}
        \sup_{t_S,X_{S^c},p}|C^S_\alpha(t_S,X_{S^c},p)|\leq M^S_\alpha<\infty.
    \end{align}
    \item For each nonempty $I\subset S^c$ and each choice of the orders $N_i\geq1$, $i\in I$, we have
    \begin{align}\label{e:expansion:mixed}
        C^S_\alpha(t_S,X_{S^c},p)
        =\sum_{\gamma<N}q_I^\gamma
        C^{S\cup I}_{(\alpha,\gamma)}(t_S,X_I^{-1},X_{(S\cup I)^c},p)
        + R^{S,I}_{\alpha,N},
    \end{align}
    where for $X_I\in Q(A_N,C)^I$,
    \begin{align}\label{e:expansion:error}
        |R^{S,I}_{\alpha,N}| \leq C_N\sum_{i\in I}W(X_i)^{d_N}e^{-\delta N_i\Real X_i}.
    \end{align}
    Here $A_N>\max\{A,\rho^{-1}\}$ and $C_N,d_N\geq0$ may also depend on $S,I,\alpha$. The estimate is uniform in all the other variables on the domains in (i).
\end{enumerate}
\end{definition}

For $S=\varnothing$ the second condition gives the expansion of $F$ itself. For two lengths, taking $S=\{1\}$ and $I=\{2\}$, we require for every $j\geq0$ and $N\geq1$ that
\begin{align}
    \sup_{t_1\in D_\rho,\,p\in P}
    \left|C^{\{1\}}_j(t_1,X_2,p)
    -\sum_{k<N}q_2^k C^{\{1,2\}}_{(j,k)}(t_1,X_2^{-1},p)\right|
    \leq C_{j,N}W(X_2)^{d_{j,N}}e^{-\delta N\Real X_2}
\end{align}
for $\Real X_2$ large in $Q(A,C)$. The lower bound on $\Real X_2$ may depend on $j,N$, but $\rho$ is fixed and the same $C^{\{1,2\}}_{(j,k)}$ occurs in the reverse order.

We shall also use the coefficients of the ordinary exponentials,
\begin{align}
    A^S_\alpha=t_S^{-K\alpha}C^S_\alpha,\ t_S^{K\alpha}=\prod_{i\in S}t_i^{K\alpha_i},
\end{align}
so that upon setting $t_S=X_S^{-1}$ we have
\begin{align}
    q_S^\alpha C^S_\alpha=e^{-\delta\sum_{i\in S}\alpha_i X_i} A^S_\alpha.
\end{align}
If we increase $K$ by an integer $k\geq0$, the new powers and coefficients are
\begin{align}
    \widetilde q_i=X_i^kq_i,\quad
    \widetilde C^S_\alpha=t_S^{k\alpha}C^S_\alpha,\quad
    \widetilde R^{S,I}_{\alpha,N}=t_S^{k\alpha}R^{S,I}_{\alpha,N}.
\end{align}
Indeed the extra factor $X_I^{k\gamma}$ cancels against $(X_I^{-1})^{k\gamma}$ in each term. We can therefore take the same $K$ for finitely many functions with possibly different spacings $\delta$. For Banach-valued functions we understand all the estimates in the norm of the range.

We have put no restriction on the growth of $M^S_\alpha$ as $|\alpha|\to\infty$. In particular we will not use convergence of the expansion.

\begin{remark}
Even so, the coefficients determine $F$. It is here that the domain of the lengths matters. On the positive real axis, for instance, $e^{-X^2}$ has the zero expansion. But already at $z=x+2ix$, which belongs to $Q(A,C)$ for large $x$, we have $|e^{-z^2}|=e^{3x^2}$.

Suppose $F_1,F_2$ have the same expansion in $X_1$, possibly written with different spacings $\delta_1,\delta_2$. For $\lambda\in\delta_1\dN_0\cup\delta_2\dN_0$ put
\begin{align}
    B_{\ell,\lambda}=
    \begin{cases}
        A^{\{1\}}_{\ell,j},&\lambda=j\delta_\ell,\quad j\in\dN_0,\\
         0,&\lambda\notin\delta_\ell\dN_0.
    \end{cases}
\end{align}
Thus the assumption is that $B_{1,\lambda}=B_{2,\lambda}$ on the common domains for every $\lambda$. Fix all variables except $X_1$. Given $N>0$, take $L>N$ and truncate the two expansions at $m_\ell=\lfloor L/\delta_\ell\rfloor+1$. All terms through rate $L$ cancel. For $X_1=x>0$, \eqref{e:expansion:error} gives
\begin{align}
    e^{Nx}\|(F_1-F_2)(x,X_2,\ldots,p)\|
        \leq C_L (1+x)^{d_L}\sum_{\ell=1}^2 e^{-(m_\ell\delta_\ell-N)x}\longrightarrow 0.
\end{align}
Lemmas~\ref{l:iterated_common_domains} and~\ref{l:horn_uniqueness} give $F_1=F_2$ on a smaller domain, hence throughout the common domain by analytic continuation. For Banach-valued functions apply the argument to each bounded linear functional.
\end{remark}

To apply curve selection to the critical set we need compatible expansions for the first derivatives of $F$. The possible poles cause no loss here, since differentiation in $X_i$ acts on the coefficients by $-t_i^2\partial_{t_i}$.

\begin{lemma}\label{l:compatible_derivatives}
Let $F$ satisfy Definition~\ref{d:compatible}, let $P'\Subset P$ be a polydisk and let $\cI$ be a finite set of multi-indices in $(X,p)$. For some $A'>A$, $0<C'<C$ and $0<\rho'<\rho$, the functions
\begin{align}
    \partial^\beta F\quad(\beta\in\cI),\ X_i^{-1}\quad(i\in H)
\end{align}
satisfy Definition~\ref{d:compatible} on $Q(A',C')^n\times P'$ with the same $\delta,K$ and reciprocal disk $D_{\rho'}$.

If $D\subset\dC^m$ is a polydisk and $L:\dC^m\to\dC^d$ is complex linear with $L(D)\Subset P$, the same holds for $F(X,Lu)$ on $Q(A',C')^n\times D$.
\end{lemma}

\begin{proof}
It suffices to take one derivative at a time, shrinking the domains finitely many times. Fix $0<C'<C$ and take $r>0$ and $A'>A+r$ with
\begin{align}
    C'x^2+r<C(x-r)^2\quad(x>A'),\ r<\dist(P',\partial P).
\end{align}
We use the maximum norm in the parameter variables. For $z\in Q'=Q(A',C')$ we have $D(z,r)\subset Q(A,C)$, and on this disk
\begin{align}\label{e:remainder_disk_shift}
    W(w)\leq(1+r)W(z),\ e^{-\delta N\Real w}\leq e^{\delta Nr}e^{-\delta N\Real z}.
\end{align}

For $i\notin S$ we simply differentiate $C^S_\alpha$ in $X_i$. For $i\in S$ we must also differentiate the weight. With $t_i=X_i^{-1}$ we have
\begin{align}\label{e:expansion:derivative}
    \partial_{X_i}(q_i^k G(t_i))=q_i^k\cL_{i,k}G,\qquad \cL_{i,k}=k(Kt_i-\delta)-t_i^2\partial_{t_i}.
\end{align}
Thus in \eqref{e:expansion:mixed} differentiation commutes with further expansion. For $i\in S$ we apply $\cL_{i,\alpha_i}$ to both sides. For $i\in I$ differentiating in $X_i$ applies $\cL_{i,\gamma_i}$ to $C^{S\cup I}_{(\alpha,\gamma)}$ in the summand indexed by $\gamma$. All other derivatives act only on the coefficients.

Apply the same operators to $R=R^{S,I}_{\alpha,N}$. On $D_{\rho'}^S$ with $0<\rho'<\rho$, the operator $\cL_{i,k}$ has norm at most $k(K\rho'+\delta)+(\rho')^2/(\rho-\rho')$ from $H^\infty(D_\rho^S)$.
For a remaining length or parameter derivative $\partial$, Cauchy's inequality and \eqref{e:remainder_disk_shift} give, for $\min_{j\in I}\Real X_j>A_N+r$,
\begin{align}
    |\partial C^S_\alpha|&\leq M^S_\alpha/r,\\
    |\partial R|&\leq\frac{C_N(1+r)^{d_N}}{r}
    \sum_{j\in I}e^{\delta N_jr} W(X_j)^{d_N}e^{-\delta N_j\Real X_j}.
\end{align}
Taking the new threshold larger than both $A_N+r$ and $1/\rho'$ gives the required estimates.

For $X_i^{-1}$ the sole coefficient is of order zero, equal to $t_i$ if $i\in S$ and $X_i^{-1}$ otherwise. For $F(X,Lu)$ substitute $p=Lu$ in \eqref{e:expansion:mixed} and use $L(D)\Subset P$.
\end{proof}

For example, if $F$ is real on real data, its real and imaginary parts at $(X,x+iy)$, for $X,x,y$ real, are obtained from $F(X,x+iy)$ and $F(X,x-iy)$ by taking the half-sum and the difference divided by $2i$. Here we use $L(x,y)=x\pm iy$ on small polydisks for which both images lie in $P$.
In Theorem~\ref{t:gradient} the weighted derivative $X_i\partial_{X_i}F$ is the quotient of the two compatible functions $\partial_{X_i}F$ and $X_i^{-1}$.

\subsection{The limiting value and the length derivatives}

We will need a bound on $\partial_{X_i}F$ which improves as $X_i\to\infty$, regardless of the size of the other lengths. If we subtracted the limit in all lengths, the error would include terms of order $X_j^{-1}$ for $j\ne i$. These may be much larger than $X_i^{-1}$. We will instead subtract the limit in $X_i$ alone before applying Cauchy's inequality.

For the limit in all the lengths we put
\begin{align}\label{e:A0}
    A_0(p)=C_{\mathbf0}^H(0,p),\qquad H=\{1,\ldots,n\}.
\end{align}
For $n=0$ set $A_0=F$ as before. The next estimate identifies \eqref{e:A0} with the limit in Section~\ref{s:completion}.

\begin{proposition}\label{p:partial_limits}
Let $n\geq1$ and let $F$ satisfy Definition~\ref{d:compatible}. For each compact box $B\Subset P\cap\dR^d$ there are $R,M>0$ depending only on $B$ and the domains and bounds in that definition such that on $(R,\infty)^n\times B$,
\begin{align}
    |F-A_0|+\|\nabla_pF-\nabla A_0\|_1 &\leq M\sum_i X_i^{-1}, \notag\\
    |X_i\partial_{X_i}F| &\leq M X_i^{-1}\;(i\in H). \label{e:partial_limit_estimate}
\end{align}
\end{proposition}

\begin{proof}
Write $G_S=C^S_{\mathbf0}$. Taking $N_j=1$ for $j\in S$ in \eqref{e:expansion:error} leaves only the term of order zero. For $\min_{j\in S}\Real X_j$ sufficiently large, suppressing $X_{S^c},p$ on the right, we have
\begin{align}
    |F-G_S(0,X_{S^c},p)| &\leq |F-G_S(X_S^{-1})|+|G_S(X_S^{-1})-G_S(0)| \notag\\
    &\leq C_1\sum_{j\in S}W(X_j)^{d_1}e^{-\delta\Real X_j}
         +\frac{2M^S_{\mathbf0}}{\rho}\sum_{j\in S}|X_j|^{-1} \notag\\
    &\leq C_2\sum_{j\in S}|X_j|^{-1}.
\end{align}
Here we used $|\partial_{t_j}G_S|\leq2M^S_{\mathbf0}/\rho$ on the segment from $0$ to $X_S^{-1}$ in $D_{\rho/2}^S$, and $|z|\leq\Real z+C(\Real z)^2$ on $Q(A,C)$.

Taking $S=H$ gives the bound on $F-A_0$. Cauchy's inequality on parameter disks of radius $\frac12\dist(B,\partial P)$ gives the gradient bound in \eqref{e:partial_limit_estimate}.

For $\partial_{X_i}F$ take only $S=\{i\}$. The term subtracted is still independent of $X_i$, and now the bound is $C_2/|X_i|$ regardless of the other lengths. For $X_i$ real and large, the disk $|z-X_i|\leq X_i/2$ lies in $Q(A_{\mathbf1},C)$ and $|z|\geq X_i/2$ there. Hence
\begin{align}
    |\partial_{X_i}F| &\leq\frac{2}{X_i}\sup_{|z-X_i|\leq X_i/2}
    \big|F(X_1,\ldots,z,\ldots,X_n,p)-G_{\{i\}}(0,X_{\{i\}^c},p)\big|\leq\frac{4C_2}{X_i^2}.\qedhere
\end{align}
\end{proof}

\section{Reduction near a finite bubble tree}\label{s:reduction}

In order to apply Corollary~\ref{c:critical_value} we need to vary the neck lengths independently. Even if we change just one length of $u_j$ in Proposition~\ref{p:tree_energy}, there is no reason for the new data to come from a harmonic sphere. We would nevertheless like to define the energy for all these data and to have $u_j$ correspond to a critical point.

As in the introduction, we cut at the ends of the necks and solve the Dirichlet problem on each piece. What remains is an equation on the circles, namely that the two outward conormal densities add up to zero. It is to this equation that we apply Simon's reduction. At the limiting tree each cylinder is replaced by two disks. As we keep the difference $d_e$ of their center values as a parameter, we restrict the boundary Hessian to variations preserving equality of the centers.

For the second variation normal to families of adapted bubbles see Lemma~3.6 of \cite{MalchiodiRupflinSharp2024} and Lemma~3.2 of \cite{RupflinSimple2025}. For two harmonic spheres Rupflin \cite{RupflinLow2025} varies their scale and relative position.

Throughout this section $(N,g)$ is closed and real analytic. Write $T=(T_e)_{e\in\cE}$ for the lengths, $p$ for the bounded parameters and $S^c=\cE\setminus S$ for $S\subset\cE$. We use the maximum norm on finite products of parameter spaces and fix $C>0$ in the definition of $Q(A,C)$.

\begin{theorem}\label{t:reduction}
Let $u_j:\dS^2\to N$ be a sequence of harmonic maps converging to a marked bubble tree $(\omega_v)_{v\in\cV}$ as in Definition~\ref{d:bubble_tree_convergence}. Assume $\cE\ne\varnothing$. Then for some $D\in\dN_0$ and $A,r_p>0$ there is a function
\begin{align}
    e\in H^\infty(Q(A,C)^{\cE}\times B_{r_p}^{\dC^D}(0))
\end{align}
real on real arguments, with the following properties.
\begin{enumerate}
    \item After passing to a subsequence there exist real $(T^{(j)},p_j)$ such that
    \begin{align}
        e(T^{(j)},p_j)&=E(u_j), & de(T^{(j)},p_j)&=0, \notag\\
        \min_e T_e^{(j)}&\longrightarrow\infty, & p_j&\longrightarrow0. \label{e:reduction:sequence}
    \end{align}

    \item For $p\in B_{r_p}^{\dC^D}(0)$ the limit
    \begin{align}\label{e:reduction:A0}
        A_0(p)=\lim_{\substack{\min_e T_e\to\infty\\ T\in\dR^{\cE}}} e(T,p)
    \end{align}
    exists, is holomorphic in $p$ and satisfies
    \begin{align}\label{e:reduction:limit}
        A_0(0)=\sum_{v\in\cV}E(\omega_v),\qquad dA_0(0)=0.
    \end{align}

    \item The function $e$ has compatible expansions as in Definition~\ref{d:compatible} with $\delta=1/8$. Moreover, for each $i\in\cE$ the term of exponential order zero in $T_i$ satisfies
    \begin{align}\label{e:reduction:constant}
        \partial_{t_i} C^{\{i\}}_0(t_i,T_{\cE\setminus\{i\}},p)=0.
    \end{align}
\end{enumerate}
\end{theorem}

Of the two assertions in (iii), only compatibility is needed for Proposition~\ref{p:tree_energy}. The additional information in \eqref{e:reduction:constant} gives exponential decay of $\partial_{T_i}e$ in $T_i$, uniformly in the other lengths, see Corollary~\ref{c:unweighted_reduced}.

\subsection{Fixed component domains}\label{ss:fixed_component_domains}

Consider an edge $e:v\to w$ and write $h=(v,e)$, $h'=(w,e)$. In the affine coordinates of Section~\ref{s:prelim} the two attaching points are given by $\xi_h=0$ and $\xi_{h'}=0$, where
\begin{align}
    \xi_h=\zeta_v-a_{e,*},\qquad \xi_{h'}=1/\zeta_w.
\end{align}
For a choice of small radii $r=(r_h)_{h\in\cH}$ let
\begin{align}
    \Omega_v(r)=\dS^2_v\setminus\bigcup_{h\sim v}\{|\xi_h|<r_h\}.
\end{align}
We call $\Omega_v(r)$ the core of $v$ and denote the Dirichlet Jacobi operator of $\omega_v$ there by $J^D_{\Omega_v(r)}$.

We want to solve the Dirichlet problem both on $\Omega_v(r)$ and on the disks just removed. Fix an integer $\sigma\geq3$ and target charts at the nodes. In the coordinate $\xi_h$ write $\omega_{v,h,r}(z)=\omega_v(rz)$ on $D_1$. By smoothness,
\begin{align}
    \|\omega_{v,h,r}-\omega_v(0)\|_{H^{\sigma+3/2}(D_1)}
    +\|\omega_{v,h,r}|_{\dS^1}-\omega_v(0)\|_{H^{\sigma+1}(\dS^1)}
    \leq C(\omega_v,\sigma)r.
\end{align}
Thus Lemma~\ref{l:cap_analyticity} applies on the disks for small radii. By Lemma~\ref{l:fixed_cut_energy}, taking first the cuts small and then $j$ large makes $|du_j|$ small on the cylinders extended by two units at each end. We specify the bounds in Lemma~\ref{l:sequence}.

On the cores we need invertibility only for one choice of cuts. The inverse may well become large as we shrink the disks.

\begin{lemma}\label{l:core_cuts}
For any $\epsilon>0$ there are radii $0<r_h<\epsilon$ such that
\begin{align}
    0\notin\spec J^D_{\Omega_v(r)}\qquad(v\in\cV).
\end{align}
We may choose $0<\delta_h<r_h/2$ so that the collars $\cC_h=\{r_h-\delta_h<|\xi_h|<r_h+\delta_h\}$ are pairwise disjoint and contain no marked points.
\end{lemma}

\begin{proof}
Choose disjoint closed disks of radii $\rho_h$ about the nodes, avoiding the other marks, and take $r_h=s\rho_h$, $0<s<1$. Write $\lambda_k(s)$ for the Dirichlet eigenvalues on the resulting core $\Omega_v(s)$, in increasing order with multiplicity. We claim that
\begin{align}
    \lambda_k(s_1)<\lambda_k(s_2)\qquad(0<s_1<s_2<1).
\end{align}
Indeed, extend the first $k$ eigenfields on $\Omega_v(s_2)$ by zero to $\Omega_v(s_1)$. Since there are at most $k-1$ eigenvalues below $\lambda_k(s_1)$, we can choose a nonzero linear combination $w$ orthogonal to the corresponding eigenfields. Comparing the Rayleigh quotients gives
\begin{align}
    \lambda_k(s_1)\leq \cR_1(w)=\cR_2(w|_{\Omega_v(s_2)})\leq \lambda_k(s_2).
\end{align}
Equality would make $w$ an eigenfield on $\Omega_v(s_1)$. Every vertex has an incident edge, so the extension vanishes on an open annulus. Analytic elliptic regularity on the connected core would then give $w\equiv0$.

Thus each $v,k$ excludes at most one $s$. Take $s$ arbitrarily small outside this countable set and then choose the collars.
\end{proof}

Fix these radii and let the attaching points and scales vary as they do along our sequence. For $e:v\to w$ write $r_e=r_{(v,e)}$ and $r'_e=r_{(w,e)}$. If $w$ has center $a_e$ and scale $\lambda_e$ in the coordinates of $v$, then
\begin{align}
    z=\zeta_v-a_e,\qquad z'=1/\zeta_w,\qquad zz'=\lambda_e.
\end{align}
Hence for $0<|\lambda_e|<r_er'_e$ the region between the cuts and its conformal length are
\begin{align}\label{e:neck_length_ab}
    A_e=\{|\lambda_e|/r'_e<|z|<r_e\},\qquad T_e=\log\frac{r_er'_e}{|\lambda_e|}.
\end{align}
We use $z=r_e e^{-s+i\theta}$ on $A_e$. Along our sequence the new length differs from $T_{e,j}(\rho)$ by $\log(r_er'_e/\rho^2)$. Passing to a subsequence, let $\lambda_{e,j}/|\lambda_{e,j}|\to e^{i\vartheta_{e,*}}$ for every $e$. For nearby domains write
\begin{align}
    \lambda_e=r_er'_e e^{-T_e}\exp(i(\vartheta_{e,*}+\theta_e)).
\end{align}

On each sphere fix coordinates by auxiliary marks away from the nodes, keeping the parent node at infinity on each nonroot sphere. Denote the remaining marks, including the child attachments $a_e$, by $(m_i)_{i\in I}$. Together with the rotations at the ends of the cylinders their displacements give the parameter
\begin{align}
    a=\bigl((m_i-m_{i,*})_{i\in I},(\theta_e)_{e\in\cE}\bigr) \in\dC^I\times\dR^{\cE}\simeq\dR^{d_a},
        \qquad d_a=2|I|+|\cE|.
\end{align}
Let $\Omega_v(a)$ be the core obtained by moving the centers of the disks to the new points without changing their radii. The map $\iota_v(\zeta_v)=A_v+\la_v\zeta_v$ places this core on the original sphere, where $(A_{v_0},\la_{v_0})=(0,1)$ and
\begin{align}\label{e:reduction:affine_gluing}
    A_w=A_v+\la_va_e,\qquad \la_w=\la_v\lambda_e.
\end{align}
In the original coordinate $Z$ the neck is given by
\begin{align}\label{e:reduction:root_annulus}
    \cA_e=\left\{Z: |\la_w|/r'_e<|Z-A_w|<r_e|\la_v|\right\}.
\end{align}

\begin{lemma}\label{l:domains}
Let $a\in B_{r_a}^{\dR^{d_a}}(0)$ and $0<|\lambda_e|<\lambda_*$ with phases prescribed by $a$. For $r_a,\lambda_*>0$ sufficiently small the images of the cores are disjoint and the annuli fill their complement,
\begin{align}
    \iota_v(\Omega_v(a))\cap\iota_w(\Omega_w(a))&=\varnothing\quad(v\ne w), \notag\\
    \widehat{\dC}\setminus\bigcup_v\iota_v(\Omega_v(a))&=\bigsqcup_{e\in\cE}\cA_e.
\end{align}
In particular this holds for the centers and scales of \eqref{e:tree:scales} for all large $j$ along our subsequence.
\end{lemma}

\begin{proof}
Take $\lambda_*<\min_e r_er'_e$ and $r_a$ small enough that on each sphere the closed disks about the nodes remain disjoint. By \eqref{e:reduction:affine_gluing}, for $e:v\to w$ we have
\begin{align}
    \iota_v\{|\zeta_v-a_e|<r_e\}
    &=\{|Z-A_w|<|\la_v|r_e\} \notag\\
    &=\cA_e\sqcup\iota_w\{|\zeta_w|\leq1/r'_e\},
\end{align}
since $|\la_w|/r'_e<|\la_v|r_e$. Starting at the root and applying this identity successively to the disks about the children gives the decomposition. Along our sequence \eqref{e:reduction:affine_gluing} follows from \eqref{e:tree:scales}, and $a_j\to0$ by the choice of phases and marks.
\end{proof}

\subsection{Boundary energies and matching}\label{ss:boundary_energy_matching}

Varying the angle $\theta_e$ by rotating a trace would cost one derivative of the trace. Let us instead pull the metrics back to the fixed cores $\Omega_v=\Omega_v(0)$. For $a=0$ the circle on the child is parametrized by $z'=r'_e e^{i(\vartheta_{e,*}-\theta)}$.
Let $\chi_v,\chi_w$ be smooth radial cutoff functions supported in the disjoint collars of Lemma~\ref{l:core_cuts} and equal to one near the cuts. On the two collars corresponding to $e$ we use the maps
\begin{align}
    \zeta_v\mapsto\zeta_v+\chi_v(\zeta_v)(a_e-a_{e,*}),\qquad z'\mapsto e^{i\chi_w(z')\theta_e}z'.
\end{align}
Extending by the identity off the collars gives diffeomorphisms $\psi_{v,a}:\Omega_v\to\Omega_v(a)$ for small $a$. For each integer $l\geq1$ they depend analytically on $a$ in $C^l$, hence so do the pullbacks $\psi_{v,a}^*h$ of the analytic round metric in $C^{l-1}$.

Use the cylinder angle $\theta$ on both circles and the same target chart at the two ends. Write $f_*=(\omega_v|_{\partial_h\Omega_v})_{h\in\cH}$ for the limiting traces. For traces and normal derivatives we use respectively
\begin{align}
    \cB &=\bigoplus_{h\in\cH}H^{\sigma+1}(\dS^1,\dC^m), \notag\\
    \cZ &=\bigoplus_{h\in\cH}H^\sigma(\dS^1,\dC^m). \label{e:boundary_spaces}
\end{align}
We group the summands by vertices or edges, writing $f_v=(f_h)_{h\sim v}$ and $f_e=(f_h,f_{h'})$ for $e=(h,h')$. We pair in the Euclidean target coordinates, extending complex bilinearly. In particular the gradient defined by
\begin{align}
    D_fG[\dot f]=\sum_h\int_{\dS^1}\langle(\nabla_fG)_h,\dot f_h\rangle\dd \theta
\end{align}
includes the target metric when $G$ is the energy.

Write $B_a=B_{r_a}(0)$, $B_f=B_{r_f}^{\cB}(f_*)$ and let $B_{f_v}$ be the projection of $B_f$ to $\cB_v$. Take real $(a,f)\in B_a\times B_f$ and $\min_e T_e>R_0$.
On $(\Omega_v,\psi_{v,a}^*h)$ let $U_v(a,f_v)$ be the harmonic extension of $f_v$ near $\omega_v$, and on $[0,T_e]\times \dS^1$ let $u_e$ be the harmonic extension of $f_e$ with small image. Put
\begin{align}
    K_v(a,f_v) &=E_{\psi_{v,a}^*h}(U_v;\Omega_v), \notag\\
    \cN_e(T_e,f_e) &=E(u_e;[0,T_e]\times \dS^1).
\end{align}
Here $\cN_e$ is the cylinder energy of Section~\ref{s:cylinders}. By Lemma~\ref{l:domains} the joined map $u_{T,a,f}$ on $\dS^2$ has energy
\begin{align}\label{e:boundary_energy}
    \cF(T,a,f)=\sum_{v\in\cV}K_v(a,f_v)+\sum_{e\in\cE}\cN_e(T_e,f_e).
\end{align}
We use exponential coordinates along $\omega_v$ for maps on the core. The radii below may depend on the metrics, the marked tree, the cuts and collars, the charts and bundle trivializations, $f_*$ and $\sigma$.

\begin{lemma}\label{l:matching}
For $r_a,r_f$ small, $f_v$ has a unique harmonic extension $U_v$ near $\omega_v$ on $(\Omega_v,\psi_{v,a}^*h)$. In exponential coordinates we have the holomorphic extension
\begin{align}
    (U_v,K_v,\partial_\nu U_v)\in H^\infty\bigl(B_a\times B_{f_v}; H^{\sigma+3/2}(\Omega_v)\times\dC\times\cZ_v\bigr).
\end{align}
For real $(a,f)\in B_a\times B_f$ and $T_e>R_0$ on every edge, with $R_0$ sufficiently large, the matching condition is
\begin{align}\label{e:matching}
    D_f\cF(T,a,f)=0 \Longleftrightarrow u_{T,a,f}\in C^\infty(\dS^2,N),\ \tau(u_{T,a,f})=0.
\end{align}
\end{lemma}

\begin{proof}
Write $s=\sigma+3/2$. In exponential coordinates the negative tension field and the trace are analytic in the section and $a$ by Sobolev multiplication. At $(\omega_v,0)$ the derivative in the section is
\begin{align}
    (J_{\Omega_v},\tr):H^s(\Omega_v)\longrightarrow H^{s-2}(\Omega_v) \times\bigoplus_{h\sim v}H^{s-1/2}(\dS^1).
\end{align}
Let $E_v$ be a bounded extension of the traces. By Lemma~\ref{l:core_cuts} and the Dirichlet estimate,
\begin{align}
    (J_{\Omega_v},\tr)^{-1}(F,\varphi)
    &=E_v\varphi+(J^D_{\Omega_v})^{-1}(F-J_{\Omega_v}E_v\varphi), \notag\\
    \|(J_{\Omega_v},\tr)^{-1}(F,\varphi)\|_{H^s}
    &\leq C_v\big(\|F\|_{H^{s-2}}+\|\varphi\|_{H^{s-1/2}}\big).
\end{align}
The assertion for $U_v$ follows by the analytic implicit function theorem, and hence also that for $K_v$ and $\partial_\nu U_v$ since $s-3/2=\sigma$.
We chose the cuts so that the trace bounds of Lemma~\ref{l:cap_analyticity} and Theorems~\ref{t:cylinder} and~\ref{t:neck_expansion} hold strictly at $f_*$. Shrinking $B_f$ we may assume they hold on every edge. Thus by Theorem~\ref{t:cylinder}, for $A$ large,
\begin{align}
    \cF\in H^\infty(Q(A,C)^{\cE}\times B_a\times B_f).
\end{align}
The center condition in Theorem~\ref{t:neck_expansion} enters only in Lemma~\ref{l:reduction:neck_input}.

For real data choose an inward conformal coordinate $r$ on the core with $r=0$ at the cut. In $\partial_\nu U_v\dd \sigma=-\partial_r U_v\dd \theta$ the conformal factors cancel, and reversing the angular coordinate preserves the boundary measure. Thus Lemma~\ref{l:first_variation} gives, for $e=(h,h')$,
\begin{align}
    \cD_{e,h} &=-\partial_s u_e(0,\cdot),\quad \cD_{e,h'}=\partial_s u_e(T_e,\cdot), \notag\\
    (\nabla_f\cF)_h &=g(f_h)(-\partial_r U_v|_{r=0}+\cD_{e,h}).
\end{align}
Write $u=u_{T,a,f}$. Since the traces agree, $u\in W^{1,2}$. Integrating by parts on the cores and cylinders, for a variation $V$ along $u$ we get
\begin{align}
    \int_{\dS^2}\langle du,\nabla V\rangle\dd v_h
    =\sum_v\sum_{h\sim v}\int_{\dS^1}\langle(\nabla_f\cF)_h,V|_{\partial_h\Omega_v}\rangle\dd\theta.
\end{align}
We can prescribe the trace of $V$ on each cut independently by extending in a collar. Thus $D_f\cF=0$ is equivalent to weak harmonicity, and \eqref{e:matching} follows from \cite{Helein1991}.
\end{proof}

\subsection{The disk centers and the boundary Hessian}\label{ss:complementary_equation}

To linearize the matching equation at the limiting tree, fill each circle separately by the small harmonic disk $V_h(f_h)$ and put
\begin{align}
    C_h(f_h)=E(V_h;D_1),\qquad c_h(f_h)=V_h(f_h)(0).
\end{align}
By uniqueness in Lemma~\ref{l:cap_analyticity} we recover at $f_*$ precisely the disks removed from the spheres. Hence for $e=(h,h')$ joining $v$ to $w$,
\begin{align}
    q_e=c_h(f_{*,h})=\omega_v(z_h)=\omega_w(z_{h'})=c_{h'}(f_{*,h'}).
\end{align}
For nearby traces use a chart $\chi_e$ about $q_e$ and put
\begin{align}
    d_e(f_e)=\chi_e(c_{h'}(f_{h'}))-\chi_e(c_h(f_h)),\qquad d(f)=(d_e(f_e))_{e\in\cE}.
\end{align}
We will use $d$ as one of the coordinates on the space of traces. For the others we use
\begin{align}
    Y=\ker Dd(f_*)=\bigoplus_{e\in\cE}Y_e,\qquad Y_e=\ker Dd_e(f_{*,e}).
\end{align}

For constant end values in a flat target the slope on the cylinder is $d_e/T_e$. To make it exponentially small on a fixed parameter ball put
\begin{align}\label{e:center:scaling}
    d_e(T,b)=T_e e^{-\beta T_e}b_e,\qquad \beta=1/8,\quad b_e\in\dC^m.
\end{align}
We check in Lemma~\ref{l:sequence} that the corresponding $b_{e,j}$ tend to zero.

\begin{lemma}\label{l:centers}
There is a holomorphic parametrization $f=\Phi(y,d)$ of a neighborhood of $f_*$ by a neighborhood of $0$ in $Y\times(\dC^m)^{\cE}$, real on real arguments. It can be chosen separately on each edge so that
\begin{align}
    \Phi(y,d)_e&=\Phi_e(y_e,d_e), &d(\Phi(y,d))&=d, \notag\\
    \Phi(0,0)&=f_*, &D_y\Phi(0,0)&=\iota_Y. \label{e:center:chart}
\end{align}
Here $\iota_Y:Y\to\cB$ is the inclusion.
\end{lemma}

\begin{proof}
Consider one disk in the chart $\chi_e$. For a harmonic function the center value is just the average of the boundary data. For a harmonic map let us replace this average by the center value $c_\varphi$, keeping all the other Fourier modes. Thus
\begin{align}
    \bar\varphi &=\frac{1}{2\pi}\int_{\dS^1}\varphi\dd \theta,\ \varphi^\perp=\varphi-\bar\varphi, \notag\\
    \sC(\varphi) &=(c_\varphi,\varphi^\perp). \label{e:center:disk}
\end{align}
By Lemma~\ref{l:cap_analyticity} the map $\sC$ is holomorphic. At the constant $q_e$ the linearized equation is the Laplace equation. Thus by the mean value property
\begin{align}
    D\sC(q_e)v=(\bar v,v^\perp),\qquad (D\sC(q_e))^{-1}(a,w)=a+w\quad(\bar w=0).
\end{align}
It follows that $\sC$ is a chart near $q_e$. In particular, for some $\eta_e>0$ and all constant variations $\ba$,
\begin{align}\label{e:center:shift}
    \sup_{\|\varphi-q_e\|_{H^{\sigma+1}}<\eta_e} |Dc_\varphi[\ba]-a|\leq\tfrac12 |a|,\ \ba(\theta)=a.
\end{align}
Choose the cuts in Lemma~\ref{l:core_cuts} small enough that both reference loops lie in these charts. On the pair of circles replace the second center by the difference of the two, giving coordinates $\sC_e=(R_e,d_e)$ with $R_e=(c_{f_h},f_h^\perp,f_{h'}^\perp)$. As $Y_e=\ker Dd_e(f_{*,e})$, the restriction of $DR_e(f_{*,e})$ to $Y_e$ is an isomorphism onto the first factor. Hence putting
\begin{align}
    \Phi_e(y_e,d_e)=\sC_e^{-1} \big(R_e(f_{*,e})+DR_e(f_{*,e})[y_e],d_e\big)
\end{align}
gives \eqref{e:center:chart}. By uniqueness of the disk fillings $\Phi$ commutes with conjugation.
\end{proof}

With the cylinders replaced by pairs of disks, put
\begin{align}
    \cF_\infty(a,f) &=\sum_v K_v(a,f_v)+\sum_h C_h(f_h), \notag\\
    F_\infty(a,y) &=\cF_\infty(a,\Phi(y,0)). \label{e:equal_center_limit_energy}
\end{align}
At $(0,f_*)$ the conormal densities cancel on each circle since the core and its disks give back $\omega_v$.

For a subspace $W\subset\cB$ denote by $P_W$ the orthogonal projection onto its $L^2$ closure, taking real projections and then complexifying. Put
\begin{align}
    B=D_f\nabla_f\cF_\infty(0,f_*),\qquad L=P_Y B|_Y.
\end{align}
Since $\nabla_f\cF_\infty(0,f_*)=0$, the term containing $D_y^2\Phi$ drops out and \eqref{e:center:chart} gives
\begin{align}
    D_y^2F_\infty(0,0)[u,v]=\langle Lu,v\rangle_{L^2}\qquad (u,v\in Y).
\end{align}
To solve for the traces we keep the kernel of this Hessian as a parameter. Let
\begin{align}
    K=\ker L,\qquad X=Y\cap K^\perp,\qquad \cZ_X=P_X\cZ.
\end{align}

\begin{lemma}\label{l:boundary_Hessian}
The kernel $K$ is finite dimensional and consists of smooth sections. On its orthogonal complement in $Y$ we have the isomorphism
\begin{align}\label{e:complement_isomorphism}
    L_X=P_X B|_X:X\xrightarrow{\ \cong\ }\cZ_X.
\end{align}
\end{lemma}

\begin{proof}
Let us first ignore the constraint on the centers. Each circle contributes two Dirichlet-to-Neumann operators with the same leading term. To see this compare the Jacobi extension $V$ of $\varphi$ on either side with the harmonic extension in a collar. The Dirichlet problem is invertible by Lemma~\ref{l:core_cuts} on the core and by perturbation from a constant map on the disk.

Take inward conformal coordinates $(s,\theta)$ and put $P\varphi=\chi(s)e^{-s|D_\theta|}\varphi$ with $\chi=1$ near $0$ and supported in the collar. Integrating in $s$, we have for every integer $l\geq1$
\begin{align}
    \|P\varphi\|_{H^l}^2\leq C_l\left(|\varphi_0|^2+
    \sum_{n\ne0}\frac{(1+|n|)^{2l}}{2|n|}|\varphi_n|^2\right)
    \leq C'_l\|\varphi\|_{H^{l-1/2}}^2.
\end{align}
By interpolation $P:H^k\to H^{k+1/2}$ for integers $k\geq1$. In target coordinates write $J=b(\partial_s^2+\partial_\theta^2)+J_1$ with $J_1$ of order at most one. Only the terms supported away from the cut involve derivatives of $\chi$, so
\begin{align}
    JP\varphi &=b(\chi''-2\chi'|D_\theta|)e^{-s|D_\theta|}\varphi+J_1P\varphi,\notag\\
    \|JP\varphi\|_{H^{k-1/2}}
    &\leq C_k\big(\|\varphi\|_{L^2}+\|P\varphi\|_{H^{k+1/2}}\big)\leq C'_k\|\varphi\|_{H^k}.
\end{align}
Taking zero data on the other circles we have $V-P\varphi=0$ on the whole boundary, and hence
\begin{align}
    \|\partial_s(V-P\varphi)|_{\partial}\|_{H^k}
    \leq C_k\|V-P\varphi\|_{H^{k+3/2}}
    \leq C'_k\|JP\varphi\|_{H^{k-1/2}}\leq C''_k\|\varphi\|_{H^k}.
\end{align}
On either side $-\partial_sP\varphi|_{s=0}=|D_\theta|\varphi$. Differentiating the metric in $-g(f)\partial_sU(f)$ contributes only multiplication by a smooth matrix. Adding the two sides gives
\begin{align}
    B=2g(f_*)|D_\theta|+R,\qquad \|R\varphi\|_{H^k}\leq C_k\|\varphi\|_{H^k}.
\end{align}

What is the effect of projecting onto $Y$? On a disk $Dc_h(f_{*,h})[\varphi]=V(0)$, which by Green's formula is given by a smooth boundary kernel since the pole is at the center. Thus $D=Dd(f_*)$ extends to $L^2$ with $D^*$ taking values in smooth sections. As $D$ is onto by \eqref{e:center:chart},
\begin{align}
    Q=I-P_Y=D^*(DD^*)^{-1}D.
\end{align}
Indeed, projecting smooth approximations of any $u\in\ker_{L^2}D$ by $I-D^*(DD^*)^{-1}D$ gives approximations in $Y$.

Extend $L$ by the identity on $Y^\perp$ and put
\begin{align}\label{e:extended_hessian}
    \widetilde L=P_Y B P_Y+Q,\quad B_0=2g(f_*)(1+|D_\theta|).
\end{align}
Both $BQ$ and $QB=(BQ)^*$ have smooth kernels, where we used symmetry of the Hessian. Consequently
\begin{align}\label{e:Hessian:compact}
    \widetilde L-B_0=Q-QB-BQ+QBQ+R-2g(f_*):H^k\to H^k
\end{align}
is bounded for $k\geq1$ and compact from $\cB$ to $\cZ$. Since $B_0^{-1}=\tfrac12(1+|D_\theta|)^{-1}g(f_*)^{-1}$ gains one derivative, $\widetilde L$ is Fredholm of index zero. For $u\in\ker\widetilde L=K$ the same gain gives
\begin{align}
    \|u\|_{H^{k+1}}=\|B_0^{-1}(B_0-\widetilde L)u\|_{H^{k+1}}\leq C_k\|u\|_{H^k},
\end{align}
so $u$ is smooth by induction starting at $k=\sigma+1$.

Finally $\widetilde L\cB=\cZ\cap K^\perp$ by symmetry and equality of codimensions. For $h\in\cZ_X$ the unique solution $u\perp K$ of $\widetilde Lu=h$ satisfies $Qu=Qh=0$. Hence $u\in X$, where $\widetilde L=P_XB$ by symmetry, proving \eqref{e:complement_isomorphism}.
\end{proof}

\subsection{Solving the projected boundary equation}\label{ss:projected_equation}

In the coordinates of Lemma~\ref{l:centers} write $y=k+x$, $k\in K$, $x\in X$. Keeping the lengths $T$ and $p=(a,k,b)$ fixed, we want to solve
\begin{align}\label{e:projected}
    \cM_T(p,x):=P_X\nabla_f\cF\bigl(T,a,\Phi(k+x,d(T,b))\bigr)=0.
\end{align}
Observe that we test the matching equation against $v\in X$ itself. Differentiating the energy in $x$ would test it against $D_y\Phi(k+x,d)v$. These agree at the limiting tree, where the linearization in $x$ is $L_X$, and at $u_j$ we have the full matching equation in any case.

One would now like to apply the analytic implicit function theorem at $1/T_e=0$. But even for harmonic functions the first Fourier mode at one end contributes a factor $1/\sinh T_e$ to the normal derivative at the other. This factor is not analytic in $1/T_e$ at zero.

What do we need to know about each cylinder? Apart from \eqref{e:center:scaling} we only need the changes in the normal derivatives and energy when we replace two disks by a cylinder. We take these changes themselves as parameters. Since the traces are still unknown, our parameters will be functions of the boundary data.

For $e=(h,h')$ let
\begin{align}
    \mu(T_e)=T_e e^{-\beta T_e},\qquad f_e^0=\Phi_e(y_e,0),\qquad f_e^T=\Phi_e(y_e,\mu(T_e)b_e).
\end{align}
By our choice of cuts the traces $\Phi_e(y_e,\xi)$ satisfy the bound in Definition~\ref{d:neck:expansion_data} with some $\eta<\eta_0$ for $\|y_e\|<2r_y$, $|\xi|_\infty<r_d$ and $r_y,r_d$ small. Fix $r_b>0$ and increase $A$ so that
\begin{align}
    2r_b\sup_{T_e\in Q(A,C)}|\mu(T_e)|<r_d/2.
\end{align}
In the angular coordinates of the cylinder the two disks give
\begin{align}
    \cD_e^0(y_e) &=(\partial_\nu V_h(f_h^0),\partial_\nu V_{h'}(f_{h'}^0)), \notag\\
    \cN_e^0(y_e) &=C_h(f_h^0)+C_{h'}(f_{h'}^0).
\end{align}
Denote the corresponding pair of outward normal derivatives on the cylinder by $\cD_e$, as in \eqref{e:cylinder_boundary_operators}. We collect all the dependence on $T_e$ in
\begin{align}\label{e:reduction:neck_input}
    Z_e(T_e)=\bigl(\mu(T_e),\,\cD_e(T_e,f_e^T)-\cD_e^0,\,\cN_e(T_e,f_e^T)-\cN_e^0\bigr).
\end{align}
Regarding the last two entries as functions of $(y_e,b_e)$, we use the spaces
\begin{align}
    U_e=B_{r_y}^{Y_e}(0)\times B_{r_b}^{\dC^m}(0),\qquad \cW_e=\dC\times H^\infty(U_e;\cZ_e\times\dC).
\end{align}

\begin{lemma}\label{l:reduction:neck_input}
We have $Z_e\in H^\infty(Q(A,C);\cW_e)$ with no constant term in its expansion in $e^{-\delta T}$, $\delta=1/8$. More precisely, there are coefficients $Z_{e,j}$ and a common $\rho>0$ such that
\begin{align}
    t^{4j}Z_{e,j}(t)\in H^\infty(D_\rho;\cW_e)\qquad(j\geq1).
\end{align}
For each integer $N\geq1$ there are $A_N>\max\{A,\rho^{-1}\}$ and $C_N>0$ such that for $T\in Q(A_N,C)$,
\begin{align}\label{e:reduction:neck_remainder}
    \left\|Z_e(T)-\sum_{j=1}^{N-1}e^{-\delta j T}Z_{e,j}(1/T)\right\|_{\cW_e}\leq C_N W(T)^{4N}e^{-\delta N\Real T}.
\end{align}
\end{lemma}

\begin{proof}
Put $t=1/T$ and take $(f_-,f_+)=\Phi_e(y_e,\xi)$ in Definition~\ref{d:neck:expansion_data}, with $r_\xi=r_d$ and $P,P_+,P'$ the balls of radii $2r_y,3r_y/2,r_y$ in $Y_e$.
By \eqref{e:center:chart} the centers agree at $\xi=0$. Thus the order zero terms in \eqref{e:neck:zero_coefficients} cancel exactly in \eqref{e:reduction:neck_input}. Since $\mu(T)=t^{-1}e^{-\delta T}$, the coefficients are
\begin{align}
    Z_{e,j}(t)=\big(t^{-1}\mathbf1_{\{j=1\}},\,A^{\cD}_{\delta j}(t,\cdot),\,A^{\cN}_{\delta j}(t,\cdot)\big),\qquad j\geq1.
\end{align}
The bounds of Theorem~\ref{t:neck_expansion} on $t^{4j}Z_{e,j}$ are uniform in $U_e$, so Cauchy's formula in $t$ gives holomorphy in the supremum norm. The same applies to $Z_e$ in $T$. Expanding both operators through rate $\delta N$ in \eqref{e:neck:expansion}, for $A_N$ sufficiently large we obtain
\begin{align}
    \left\|Z_e(T)-\sum_{j=1}^{N-1}e^{-\delta jT}Z_{e,j}(t)\right\|_{\cW_e}
    &\leq e^{-\delta N\Real T}\big(2+\|Z_{e,N}(t)\|_{\cW_e}\big) \notag\\
    &\leq (2+C_N|T|^{4N})e^{-\delta N\Real T}.
\end{align}
Taking common radii and thresholds over all edges gives \eqref{e:reduction:neck_remainder}.
\end{proof}

Give $\cW=\prod_e\cW_e$ the maximum norm and replace $Z(T)=(Z_e(T_e))_e$ by any small $z\in\cW$. For $z_e=(\ell_e,D_e,H_e)$ and $y=k+x$ put
\begin{align}
    f_e(z) &=\Phi_e(y_e,\ell_e b_e), \notag\\
    n_e(z) &=\cD_e^0(y_e)+D_e(y_e,b_e), \notag\\
    I_e(z) &=\cN_e^0(y_e)+H_e(y_e,b_e). \label{e:reduction:free_inputs}
\end{align}
Write $f=f(z)$ and let $g(f_e)$ act on the two circles by multiplication by the respective metric matrices. Consider
\begin{align}
    \widehat{\cF}(p,x,z) &=\sum_v K_v(a,f_v)+\sum_e I_e(z), \notag\\
    \cM(p,x,z) &=P_X\left(\nabla_f\sum_v K_v(a,f_v)
        +\big(g(f_e)n_e(z)\big)_{e\in\cE}\right). \label{e:reduction:analytic_equation}
\end{align}
The core energies are differentiated before substituting $f=f(z)$. We need no relation between $D_e$ and the first variation of $H_e$ for general $z$. What matters is that by \eqref{e:neck:energy_boundary_form} and analytic continuation,
\begin{align}
    \cM(p,x,Z(T))=\cM_T(p,x),\quad \widehat{\cF}(p,x,Z(T))=\cF(T,a,\Phi(k+x,d(T,b))).
\end{align}
Using a real basis of $K$ and complexifying gives $p=(a,k,b)\in\dC^D$, $D=d_a+\dim K+m|\cE|$.

\begin{proposition}\label{p:projected_equation}
There are $r_p,r_z,r_x>0$ and a bounded holomorphic map
\begin{align}
    (\Xi,\cJ):B_{r_p}^{\dC^D}(0)\times B_{r_z}^{\cW}(0)\longrightarrow B_{r_x}^X(0)\times\dC
\end{align}
with $\Xi(0,0)=0$ such that
\begin{align}
    \cM(p,x,z)=0\quad &\Longleftrightarrow\quad x=\Xi(p,z)\qquad(\|x\|_X<r_x), \notag\\
    \cJ(p,z)&=\widehat{\cF}(p,\Xi(p,z),z).
\end{align}
For $A$ large and $T\in Q(A,C)^{\cE}$ the unique small solution of \eqref{e:projected} and its energy are
\begin{align}
    x(T,p) &=\Xi(p,Z(T)), \notag\\
    e(T,p) &=\cJ(p,Z(T)) \notag\\
    &=\cF(T,a,\Phi(k+x(T,p),d(T,b))). \label{e:reduced_energy_definition}
\end{align}
\end{proposition}

\begin{proof}
In view of Lemma~\ref{l:matching} and Sobolev multiplication, to see that \eqref{e:reduction:analytic_equation} is holomorphic into $\dC\times\cZ_X$ we need only check evaluation of $G=(D_e,H_e)$ at the varying point $u=(y_e,b_e)$. Take $u\in\tfrac12 U_e$ and $|\ell_e b_e|_\infty<r_d/2$ by shrinking the balls. For $\|v\|<s=\min\{r_y,r_b\}/2$ Cauchy's formula gives
\begin{align}
    G(u+v)=\sum_{j\geq0}\frac{D^jG(u)[v^j]}{j!},\qquad
    \frac{\|D^jG(u)[v^j]\|}{j!}\leq\|G\|_\infty(\|v\|/s)^j.
\end{align}
Hence the series converges locally uniformly in $(G,v)$, giving joint holomorphy.

At $z=0$ we have just the disks at each neck. Thus by cancellation of the conormals at $f_*$ and \eqref{e:center:chart},
\begin{align}
    \cM(p,x,0)&=P_X\nabla_f\cF_\infty(a,\Phi(k+x,0)),\notag\\
    \cM(0,0,0)&=0,\qquad D_x\cM(0,0,0)=P_XB|_X=L_X.
\end{align}
Lemma~\ref{l:boundary_Hessian} and the implicit function theorem give $x=\Xi(p,z)$, real on real data by uniqueness, with $\Xi,\cJ$ bounded on smaller balls. To substitute $Z(T)$ observe that $|T_e|\leq C'(1+\Real T_e)^2$, so by \eqref{e:reduction:neck_remainder} with $N=1$,
\begin{align}
    \sup_{T\in Q(A,C)^{\cE}}\|Z(T)\|_{\cW}\leq C''\sup_{s>A}(1+s)^8 e^{-\delta s}<r_z/4
\end{align}
for $A$ large. This gives \eqref{e:reduced_energy_definition}.
\end{proof}

\begin{definition}\label{d:reduced_energy}
We call $e$ in \eqref{e:reduced_energy_definition} the reduced energy. For $S\subset\cE$ write $Z^S_e=0$ for $e\in S$ and $Z^S_e=Z_e(T_e)$ otherwise. Replacing the cylinders in $S$ by pairs of disks gives the reduced energy
\begin{align}\label{e:partial_energy}
    e^S(T_{S^c},p)=\cJ(p,Z^S).
\end{align}
\end{definition}

Replacing even one cylinder can change the traces on every circle, as $x^S=\Xi(p,Z^S)$ solves the equation on the whole tree. However, the segment joining $Z$ to $Z^S$ lies in $B_{r_z/4}^{\cW}(0)$, so by Cauchy's estimate and \eqref{e:reduction:neck_remainder},
\begin{align}\label{e:reduction:exponential_comparison}
    \|x-x^S\|_X+|e-e^S|\leq C_1\|Z-Z^S\|_{\cW}\leq C_2\sum_{e\in S}W(T_e)^4 e^{-\delta\Real T_e}.
\end{align}
For $S=\cE$ the parameter $b$ drops out of \eqref{e:reduction:free_inputs}. Writing $x^{\cE}=x_0(a,k)$, we obtain the limit in \eqref{e:reduction:A0},
\begin{align}\label{e:reduction:all_disks}
    A_0(p)=e^{\cE}(p)=F_\infty(a,k+x_0(a,k)).
\end{align}

\begin{lemma}\label{l:A0}
With $f^0=\Phi(k+x_0(a,k),0)$ the limiting energy is independent of $b$ and is given by
\begin{align}\label{e:terminal_energy_formula}
    A_0(p)=\sum_v K_v(a,f_v^0)+\sum_h C_h(f_h^0).
\end{align}
At the limiting tree,
\begin{align}
    A_0(0)=\sum_v E(\omega_v),\qquad dA_0(0)=0.
\end{align}
\end{lemma}

\begin{proof}
Equation \eqref{e:terminal_energy_formula} follows from \eqref{e:equal_center_limit_energy} and \eqref{e:reduction:all_disks}. At $p=0$ we recover each $\omega_v$ with its full energy, and the boundary terms cancel on every circle. Thus
\begin{align}
    dA_0(0)[\dot p]
    &=D_f\cF_\infty(0,f_*)[Df^0(0)\dot p]+\sum_v D_aK_v(0,f_{*,v})[\dot a]\notag\\
    &=\sum_v D_aK_v(0,f_{*,v})[\dot a].
\end{align}
With the trace fixed the variation of $U_v$ contributes zero by harmonicity. Varying $h_a=\psi_{v,a}^*h$ gives
\begin{align}\label{e:compact_core_stress}
    D_aK_v[\dot a]=-\tfrac12\int_{\Omega_v} \left\langle U_v^*g-\tfrac12|dU_v|_{h_a}^2 h_a,\dot h_a\right\rangle_{h_a}\dd v_{h_a}.
\end{align}
This vanishes at $\omega_v$ by \eqref{e:conformal_sphere}, proving $dA_0(0)=0$.
\end{proof}

\subsection{Representation of the sequence and criticality}\label{ss:reduction:sequence}

Let $T^{(j)}=(T_{e,j})_e$ and $\cA_{e,j}$ be the lengths and annuli in \eqref{e:neck_length_ab} and \eqref{e:reduction:root_annulus}. On the fixed circles write the traces of $u_j$ in our coordinates,
\begin{align}
    f_j=\Phi(k_j+x_j,d_j),\quad b_{e,j}=e^{\beta T_{e,j}}d_{e,j}/T_{e,j}, \quad p_j=(a_j,k_j,b_j).
\end{align}
Smooth convergence at the cuts gives $d_j\to0$. But to have $b_j\to0$ we need $|d_{e,j}|=o(T_{e,j}e^{-T_{e,j}/8})$. For this we compare both disk centers with the image of the same point on the middle circle.

\begin{lemma}\label{l:sequence}
After passing to a subsequence the real parameters $(T^{(j)},p_j)$ of $u_j$ satisfy
\begin{align}
    p_j&\longrightarrow0, &\min_e T_{e,j}&\longrightarrow\infty, \notag\\
    x_j&=x(T^{(j)},p_j), & E(u_j)&=e(T^{(j)},p_j).
\end{align}
\end{lemma}

\begin{proof}
By Lemma~\ref{l:domains} and \eqref{e:tree:convergence}, $a_j\to0$, $\min_e T_{e,j}\to\infty$ and
\begin{align}
    u_j\circ\phi_{v,j}\circ\psi_{v,a_j}\longrightarrow\omega_v \quad\text{in }C^\infty(\Omega_v).
\end{align}
Thus on each core we have the solution of Lemma~\ref{l:matching}, and $f_j\to f_*$ in $\cB$ gives $(k_j,x_j)\to0$ by Lemma~\ref{l:centers}.

It remains to identify the cylinder solutions and estimate $b_j$. Let us specify how small the cuts in Section~\ref{ss:fixed_component_domains} should be. Take $r$ below the uniqueness radius of Corollary~\ref{c:cylinder:uniqueness} with $B_r(q_e)$ relatively compact in a convex coordinate chart at each node. With $\epsilon_d,C_d$ as in Lemma~\ref{l:conformal_neck_decay}, use the first three derivative bounds there in the chosen charts to fix $\epsilon_{\mathrm{cap}}$ in Theorem~\ref{t:centers} for $\alpha=1/2$. Choose
\begin{align}
    0<\epsilon<\min\{\epsilon_d,\epsilon_{\mathrm{cap}},r/(3C_d)\},\quad C_*(r_e+r'_e)<\epsilon/2,
\end{align}
where $C_*$ is from \eqref{e:fixed_cut_oscillation}. For all sufficiently small cuts the reference traces lie in $B_{r/3}(q_e)$ and satisfy the disk and cylinder bounds strictly, including the disk uniqueness bound below. Thus we are still free to apply Lemma~\ref{l:core_cuts}.

By \eqref{e:fixed_cut_oscillation}, for $j$ large we have $|du_j|\leq\epsilon$ on $[-2,T_{e,j}+2]\times \dS^1$. The end traces lie in $B_{2r/3}(q_e)$ by convergence at the cuts. Conformality and Lemma~\ref{l:conformal_neck_decay} give
\begin{align}
    \sup_{\cA_{e,j}}d_N(u_j,q_e) &\leq C_d\epsilon+2r/3<r, \notag\\
    |D^l u_j(s,\theta)| &\leq C_l\epsilon(e^{-s/2}+e^{-(T_{e,j}-s)/2}),\quad l\geq1.
\end{align}
The first inequality identifies the cylinder solution by Corollary~\ref{c:cylinder:uniqueness}. The second gives \eqref{e:centers:decay} with $\alpha=1/2$ in Theorem~\ref{t:centers}. To see that these are precisely our disks, let $\varphi$ be either end trace and use Lemma~\ref{l:cap_analyticity} and Sobolev embedding to get
\begin{align}
    \|u_\varphi-\varphi(0)\|_{C^{2,1/2}(\overline D_1)}
    &\leq C\big(\|u_\varphi-q_e\|_{H^{\sigma+3/2}(D_1)}+|\varphi(0)-q_e|\big) \notag\\
    &\leq C'\|\varphi-q_e\|_{H^{\sigma+1}}<r_H,
\end{align}
by our choice of cuts and trace convergence. Here $\varphi(0)$ is the value at angle zero and $r_H$ is the uniqueness radius in Lemma~\ref{l:small_disk}. We conclude from Theorem~\ref{t:centers} that
\begin{align}
    |d_{e,j}| &\leq C\epsilon(1+T_{e,j})e^{-T_{e,j}/4}, \notag\\
    |b_{e,j}| &=\frac{|d_{e,j}|}{T_{e,j}e^{-T_{e,j}/8}}
        \leq C\epsilon(1+T_{e,j}^{-1})e^{-T_{e,j}/8}\longrightarrow0. \label{e:center:sequence}
\end{align}

Thus $(p_j,x_j)\to0$. As $u_j$ is harmonic its traces satisfy \eqref{e:projected}, so uniqueness in Proposition~\ref{p:projected_equation} gives $x_j=x(T^{(j)},p_j)$ and hence $E(u_j)=e(T^{(j)},p_j)$.
\end{proof}

\begin{lemma}\label{l:criticality}
Each $(T^{(j)},p_j)$ in Lemma~\ref{l:sequence} is a critical point of $e$,
\begin{align}
    de(T^{(j)},p_j)=0.
\end{align}
\end{lemma}

\begin{proof}
At $(T^{(j)},p_j)$ we have more than \eqref{e:projected}. In fact $D_f\cF=0$ by \eqref{e:matching}. This is important since in varying $f=\Phi(k+x(T,p),d(T,b))$ the term $D_d\Phi[\dot d]$ need not belong to $X$. Differentiating \eqref{e:boundary_energy} in any real direction gives
\begin{align}
    de[\dot T,\dot p]
    &=D_f\cF[Df(\dot T,\dot p)]+\sum_v D_aK_v[\dot a]+\sum_e\partial_{T_e}\cN_e\,\dot T_e \notag\\
    &=\sum_e\partial_{T_e}\cN_e\,\dot T_e,
\end{align}
where we used \eqref{e:compact_core_stress} and conformality on the cores.

For the length variation fix the two traces. As in Lemma~\ref{l:cylinder:holomorphic} write $T=T_e$, leave a piece of length $\ell$ at each end unchanged and put $s=\ell+L\tau$, $L=T-2\ell$, on the middle cylinder. By harmonicity the map variation contributes only boundary terms, which cancel at the joins and vanish at the ends. Differentiating $L^{-1}|u_\tau|^2+L|u_\theta|^2$ with $u$ fixed we obtain
\begin{align}
    \partial_T\cN_e
    &=\tfrac12\int_0^1\!\!\int_{\dS^1}\big(|u_\theta|^2-L^{-2}|u_\tau|^2\big)\dd\theta\dd\tau\notag\\
    &=\tfrac12\int_0^1\!\!\int_{\dS^1}\big(|u_\theta|^2-|u_s|^2\big)\dd\theta\dd\tau=0
\end{align}
by conformality of $u_j$. The assertion follows by complex linearity.
\end{proof}

\subsection{Expansions of the reduced energy}\label{ss:partial_expansions}

Recall that in \eqref{e:first_mixed_coefficient} we needed only the first term in each neck expansion. More generally, to find the coefficient of $w_i^{\alpha_i}$, where $w_i=T_i^4e^{-\delta T_i}$, we can stop the expansion of $Z_i$ at order $\alpha_i$. Thus we need no convergence of these expansions. What we do need is a fixed disk in $t_i=1/T_i$ for all the coefficients.

\begin{proposition}\label{p:reduced_expansion}
The reduced energy $e$ satisfies Definition~\ref{d:compatible} with $\delta=1/8$ and $K=4$. In particular the pole order of $A^S_\alpha$ at $t_i=0$ is at most $4\alpha_i$ for every $i\in S\subset\cE$. The term of order zero is the reduced energy with the cylinders in $S$ replaced by disks,
\begin{align}\label{e:reduction:zero}
    C^S_{\mathbf0}(t_S,T_{S^c},p)=A^S_{\mathbf0}(t_S,T_{S^c},p)=e^S(T_{S^c},p)
    \qquad(t_S\in D_\rho^S).
\end{align}
\end{proposition}

\begin{proof}
Fix $i\in\cE$. In view of \eqref{e:expansion_pole} and Lemma~\ref{l:reduction:neck_input} we can write the truncation of $Z_i$ as a polynomial in $w_i$,
\begin{align}
    P_{i,N}(w_i,t_i)=\sum_{1\leq j<N}w_i^j\,t_i^{4j}Z_{i,j}(t_i),
    \qquad t_i^{4j}Z_{i,j}\in H^\infty(D_\rho;\cW_i).
\end{align}
For the moment take $w_i,t_i$ independent. Since $P_{i,N}(0,t_i)=0$, we can choose $s_{i,N}>0$ such that
\begin{align}
    \sup_{|w_i|\leq 2s_{i,N},\, |t_i|<\rho}\|P_{i,N}(w_i,t_i)\|<r_z/4.
\end{align}
Here $s_{i,N}$ may tend to zero with $N$, while $\rho$ stays fixed.

For $S\subset\cE$ and $\alpha\in\dN_0^S$ take any $N_i>\alpha_i$, $i\in S$, and put $P_{S,N}=(P_{i,N_i})_{i\in S}$. Keeping the arguments of $\cJ$ in their original order, define
\begin{align}
    G^S_\alpha(t_S,z_{S^c},p)&=[w_S^\alpha]\cJ(p,P_{S,N},z_{S^c}),\notag\\
    C^S_\alpha(t_S,T_{S^c},p)&=G^S_\alpha(t_S,Z_{S^c}(T_{S^c}),p). \label{e:reduction:Taylor}
\end{align}
Indeed, increasing $N_i$ changes the argument of $\cJ$ by a multiple of $w_i^{N_i}$ and hence leaves $G^S_\alpha$ unchanged. By Cauchy's formula on $|w_i|=s_{i,N_i}$, for $\|z_{S^c}\|<3r_z/4$ we have
\begin{align}
    \|C^S_\alpha\|_\infty\leq\|G^S_\alpha\|_\infty
    \leq\|\cJ\|_\infty\prod_{i\in S}s_{i,N_i}^{-\alpha_i}.
\end{align}
This proves \eqref{e:expansion:coeff}. Taking $\alpha=0$ gives \eqref{e:reduction:zero}, and $A^S_\alpha=t_S^{-4\alpha}C^S_\alpha$ gives the pole bound.

It remains to expand $C^S_\alpha$ in the lengths indexed by $\varnothing\ne I\subset S^c$. This includes $e$ itself when $S=\varnothing$. Put $J=(S\cup I)^c$, take $M_i\geq1$ for $i\in I$, and let $s=\min_{i\in I}s_{i,M_i}$. On $|w_I|_\infty\leq2s$ put
\begin{align}
    H(w_I)=G^S_\alpha(t_S,P_{I,M}(w_I,t_I),Z_J,p).
\end{align}
For $\gamma<M$ we may integrate first in $w_S$ or in $w_I$. Thus
\begin{align}
    [w_I^\gamma]H
        &=[w_{S\cup I}^{(\alpha,\gamma)}]\cJ(p,P_{S,N},P_{I,M},Z_J)\notag\\
        &=C^{S\cup I}_{(\alpha,\gamma)}(t_S,t_I,T_J,p).
\end{align}
This is precisely the compatibility in \eqref{e:expansion:mixed}.

For $i\in I$ now take $t_i=1/T_i$ and $w_i=T_i^4e^{-\delta T_i}$, leaving $t_S$ free. Since $|T_i|\leq C'(1+\Real T_i)^2$, we have $|w_i|\leq s/2$ for $\Real T_i$ sufficiently large. The error from replacing $Z_i$ by $P_{i,M_i}$ is bounded by Cauchy's estimate for $D_zG^S_\alpha$ on the $r_z/2$ ball and \eqref{e:reduction:neck_remainder},
\begin{align}
    |C^S_\alpha-H(w_I)|
    &\leq C_\alpha\sum_{i\in I}\|Z_i(T_i)-P_{i,M_i}(w_i,t_i)\| \notag\\
    &\leq C_{\alpha,M}\sum_{i\in I} W(T_i)^{4M_i}e^{-\delta M_i\Real T_i}.
\end{align}
For the Taylor remainder of $H$, sum first over $\gamma_i\geq M_i$ with the other indices unrestricted. By Cauchy's formula,
\begin{align}
    \sum_{\exists i:\,\gamma_i\geq M_i}|w_I^\gamma[w_I^\gamma]H|
    &\leq\|G^S_\alpha\|_\infty\sum_{i\in I}\left(\frac{|w_i|}s\right)^{M_i}
       \prod_{k\in I}\left(1-\frac{|w_k|}s\right)^{-1}\notag\\
    &\leq 2^{|I|}\|G^S_\alpha\|_\infty\sum_{i\in I}(|w_i|/s)^{M_i}.
\end{align}
Since $|w_i|^{M_i}=|T_i|^{4M_i}e^{-\delta M_i\Real T_i}$, adding the two estimates gives \eqref{e:expansion:error} with $d_M=4\max_{i\in I}M_i$, uniformly in $t_S\in D_\rho^S$ and in the remaining lengths and parameters.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{t:reduction}]
Take $e$ from Proposition~\ref{p:projected_equation}. Lemmas~\ref{l:sequence} and~\ref{l:criticality} give (i). For (ii) take $S=\cE$ in \eqref{e:reduction:exponential_comparison} and apply Lemma~\ref{l:A0}.
Finally Proposition~\ref{p:reduced_expansion} gives (iii), since $C^{\{i\}}_0=e^{\{i\}}$ is independent of $t_i$.
\end{proof}

\section{Harmonic cylinders and their boundary operators}\label{s:cylinders}

On a cylinder of length $T$ let us prescribe the two end values $f_-,f_+$. To vary the energy in \eqref{e:boundary_energy} we need the normal derivatives of the harmonic extension at both ends.
We shall obtain holomorphic dependence on $(T,f_-,f_+)$ on a fixed ball of traces even for $|\Imag T|$ of order $(\Real T)^2$.
In this section $p$ denotes a point of $N$. In the application to Section~\ref{s:reduction} we take $p=q_e$. Fix coordinates about $p$ in which the metric and the Christoffel symbols $\Gamma$ extend holomorphically to a complex polydisk $\cU^+$.
Take $\cU\Subset\cU^+$ a smaller polydisk about $p$. For an integer $\sigma\geq3$ write $H^s=H^s(\dS^1;\dC^{\dim N})$, $\dS^1=\dR/(2\pi\dZ)$.
By Sobolev embedding, $h(\dS^1)\subset\cU$ if $\|h-p\|_{H^\sigma}\leq\rho_*$ for some fixed small $\rho_*>0$. We take the sum norm on products and put
\begin{align}
    \eta=\eta(f_-,f_+) &=\|f_- -p\|_{H^{\sigma+1}}+\|f_+ -p\|_{H^{\sigma+1}}, \notag\\
    B_\epsilon &=\{(f_-,f_+)\in(H^{\sigma+1})^2:\eta(f_-,f_+)<\epsilon\}.
\end{align}
Throughout this section constants depend only on $\sigma$, the fixed $C_*>0$ in $Q(A,C_*)$, the coordinate domains and the metric bounds on $\cU^+$.

For real $T>0$ and real $f_-,f_+$ consider on $[0,T]\times\dS^1$ the Dirichlet problem
\begin{align}
    &u_{ss}+u_{\theta\theta}+\Gamma(u)[u_s,u_s]+\Gamma(u)[u_\theta,u_\theta]=0, \notag\\
    &u(0,\cdot)=f_-,\qquad u(T,\cdot)=f_+. \label{e:neck:harmonic_equation}
\end{align}
For the solution with small image we write
\begin{align}
    \cD(T,f_-,f_+) &=(-u_s(0,\cdot),u_s(T,\cdot)), \notag\\
    \cN(T,f_-,f_+) &=\frac12\int_{[0,T]\times \dS^1}|du|_g^2. \label{e:cylinder_boundary_operators}
\end{align}
For complex data all contractions with the metric are complex bilinear.

\begin{theorem}\label{t:cylinder}
There exist $A>1$ and $\eta_0,r,K>0$ such that for any real $T>A$ and real $(f_-,f_+)\in B_{\eta_0}$ there is a unique harmonic map
\begin{align}
    u:[0,T]\times \dS^1\to B_r(p),\qquad u(0,\cdot)=f_-,\quad u(T,\cdot)=f_+,
\end{align}
continuous up to the boundary. Moreover, the normal derivatives and the energy in \eqref{e:cylinder_boundary_operators} extend to bounded holomorphic functions of $(T,f_-,f_+)$ on $Q(A,C_*)\times B_{\eta_0}$, with
\begin{align}
    \|\cD(T,f_-,f_+)\|_{(H^\sigma)^2}\leq K\eta,\qquad
    |\cN(T,f_-,f_+)|\leq K\eta^2 .
\end{align}
\end{theorem}

\subsection{A weighted Green estimate}

For a harmonic function on a cylinder the mean is affine in $s$ and the other modes decay exponentially from the ends. Let us try integrating the quadratic term in \eqref{e:neck:harmonic_equation} along the straight segment from $0$ to $T$. Already for the first Fourier mode,
\begin{align}
    \int_{[0,T]}|e^{-s}|^2|ds|=\frac{|T|}{2\Real T}(1-e^{-2\Real T}),
\end{align}
which can grow like $\Real T$. Let us keep the path horizontal at the two ends. We can make the change in imaginary part in the middle of the cylinder where the nonconstant modes are smaller than $|T|^{-1}$.

Fix $a_0>A$, put $\ell=a_0/3$, and restrict the length to the strip
\begin{align}
    \cS_{a_0}=Q(A,C_*)\cap\{3a_0/4<\Real T<5a_0/4\}.
\end{align}
Denote by $\gamma_T^0,\gamma_T^{\mathrm{mid}},\gamma_T^1$ the successive segments of
\begin{align}
    \gamma_T:\quad 0\longrightarrow\ell\longrightarrow T-\ell\longrightarrow T.
\end{align}
Parametrize each segment affinely on $[0,1]$ by $s_T(\tau)$, so $s_T(\tau)=\ell+(T-2\ell)\tau$ on the middle segment. Notice that $\Real s_T$ is increasing and $s_T$ is holomorphic in $T$ since $\ell$ is fixed on the strip.
At the joins we match the values and the derivatives $\partial_s=(s_T')^{-1}\partial_\tau$. For $a=\Real T$, $L=|T|$ put
\begin{align}
    \omega_T(s)=e^{-\Real s}+e^{-(a-\Real s)},\quad\beta_T(s)=\omega_T(s)+L^{-1}.
\end{align}
Since $4a/15\leq\ell\leq4a/9$, for $c_*=4/15$, $K_*=\max\{3,1+C_*\}$,
\begin{align}
    |\gamma_T|\leq L+4\ell\leq3L,\quad L\leq K_*a^2,\quad c_*a\leq\Real s\leq(1-c_*)a\quad(s\in\gamma_T^{\mathrm{mid}}).
\end{align}

Let $G_T$ denote the Dirichlet inverse of $\partial_s^2+\partial_\theta^2$ and write $w_n=(2\pi)^{-1}\int_0^{2\pi}w(\theta)e^{-in\theta}\dd \theta$. For $m=|n|\geq1$ the Green kernel is
\begin{align}\label{e:Green:modes}
    G_m(s,t)= -\frac{\sinh(m s_<)\sinh(m(T-s_>))}{m\sinh(mT)},
\end{align}
where $s_<,s_>$ are the earlier and later of $s,t$ along $\gamma_T$. For $n=0$ we have
\begin{align}\label{e:Green:mean}
    G_0(s,t)=-\frac{s_<(T-s_>)}{T}.
\end{align}
Both kernels vanish at the ends. By the addition formula for $\sinh$ we have $\partial_s G_m(t^+,t)-\partial_s G_m(t^-,t)=1$ for $m\geq0$. In differentiating the integral at $t=s$ the factor $s_T'$ in $\dd t$ cancels $(s_T')^{-1}$ in $\partial_s$. Thus
\begin{align}
    (\partial_s^2-m^2)\int_{\gamma_T}G_m(s,t)F_n(t)\dd t=F_n(s),\quad m=|n|.
\end{align}
In particular both the value and the first derivative agree at the joins.

The mean itself need not decay. Its derivative is of order $L^{-1}$, while the derivatives of the other modes decay like $\omega_T$. Since \eqref{e:neck:harmonic_equation} is quadratic in the first derivatives, for continuous $H^\sigma$-valued functions on $\gamma_T$ we use the norms
\begin{align}
    \|F\|_{Z_T} &=\sup_{s\in\gamma_T}\frac{\|F(s)\|_{H^\sigma}}{\beta_T(s)^2}, \notag\\
    \|(w,v,z)\|_{X_T} &=\sup_{s\in\gamma_T}\|w(s)\|_{H^\sigma}
    +\sup_{s\in\gamma_T}\frac{\|v(s)\|_{H^\sigma}+\|z(s)\|_{H^\sigma}}{\beta_T(s)}.
\end{align}
For now $w,v,z$ are independent. Write $\|w\|_{X_T}=\|(w,w_s,w_\theta)\|_{X_T}$ when the derivatives exist, and put
\begin{align}
    \bG_T F=(G_T F,\partial_s G_T F,\partial_\theta G_T F).
\end{align}

Increase $A$ so that $e^{-2A}\leq1/2$ and $K_*a^2e^{-c_*a}\leq1$ for $a>A$. Thus $\omega_T\leq2/L$ on the middle segment and $|1-e^{-2mT}|\geq1/2$ for $m\geq1$.

\begin{lemma}\label{l:Green}
For every $a_0>A$ and $T\in\cS_{a_0}$,
\begin{align}\label{e:Green:bound}
    \|\bG_TF\|_{X_T}\leq K\|F\|_{Z_T}.
\end{align}
\end{lemma}

\begin{proof}
Write $x=\Real s$, $y=\Real t$. Since $\omega_T\leq2/L$ on the middle segment and the exponential from the opposite end is at most $1/L$ on either horizontal segment,
\begin{align}\label{e:Green:weights}
    \beta_T(t)^2\leq C\bigl(L^{-2}+\mathbf1_{\gamma_T^0}(t)e^{-2y}
    +\mathbf1_{\gamma_T^1}(t)e^{-2(a-y)}\bigr).
\end{align}
For $m\geq1$, expanding \eqref{e:Green:modes} and using $|1-e^{-2mT}|\geq1/2$ gives
\begin{align}
    |\partial_sG_m(s,t)|+m|G_m(s,t)|\leq K e^{-m|x-y|}\qquad(s\ne t).
\end{align}
Writing $\perp$ for the nonconstant modes and taking the $H^\sigma$ norm by Minkowski's inequality, we get
\begin{align}
    \|(\bG_T F)^\perp(s)\|_{(H^\sigma)^3}
    &\leq K\|F\|_{Z_T}\int_{\gamma_T}e^{-|x-y|}\beta_T(t)^2|dt| \notag\\
    &\leq C\|F\|_{Z_T}\left(\frac{|\gamma_T|}{L^2}
    +(e^{-x}+e^{x-a})\int_0^\ell e^{-y}\dd y\right)
    \leq K\beta_T(s)\|F\|_{Z_T}.
\end{align}
Indeed, on the first segment $e^{-|x-y|-2y}\leq e^{-x-y}$, and on the last we change $t$ to $T-t$.

For the mean, $|G_0|\leq CL$, $|\partial_sG_0|\leq C$ by \eqref{e:Green:mean}. Since $|\gamma_T|\leq3L$, these suffice for the term $L^{-2}$ in \eqref{e:Green:weights}.
Near the ends we use the vanishing of $G_0$. For $t=y\in[0,\ell]$ we have $G_0=-y(T-s)/T$ if $y<x$, while $y>x$ implies $s=x$ and $G_0=-s(T-y)/T$. Hence
\begin{align}
    |G_0(s,y)|\leq Cy,\qquad |\partial_sG_0(s,y)|\leq y/L+C\mathbf1_{\{y>x\}}.
\end{align}
Integrating on the first segment gives
\begin{align}
    \int_0^\ell |G_0(s,y)|e^{-2y}\dd y
    &\leq C\int_0^\infty ye^{-2y}\dd y\leq C, \notag\\
    \int_0^\ell |\partial_sG_0(s,y)|e^{-2y}\dd y
    &\leq\frac1L\int_0^\infty ye^{-2y}\dd y+C\int_x^\infty e^{-2y}\dd y
    \leq C(L^{-1}+e^{-2x}).
\end{align}
The other end gives the same bounds with $x$ replaced by $a-x$. This proves \eqref{e:Green:bound} for finite Fourier sums.

For fixed $T$ the Fourier truncations of $F$ converge uniformly in $H^\sigma$ by compactness of $F(\gamma_T)$, hence in $Z_T$ since $\beta_T\geq L^{-1}$. Passing to the limit gives the estimate and the matching of the first derivatives at the joins.
\end{proof}

\subsection{Solving the nonlinear equation}

Let $H_T$ be the componentwise harmonic extension of the boundary values and write $u=H_T+w$. Thus $w$ vanishes at both ends and
\begin{align}
    (H_T)_0(s) &=f_{-,0}+(f_{+,0}-f_{-,0})s/T, \notag\\
    (H_T)_n(s) &=\frac{\sinh(m(T-s))}{\sinh(mT)}f_{-,n} +\frac{\sinh(ms)}{\sinh(mT)}f_{+,n},\quad m=|n|\geq1.
\end{align}
As for the Green kernel, the two multipliers and their $s$ derivatives divided by $m$ are bounded by $Ce^{-m\Real s}$ and $Ce^{-m\Real(T-s)}$ respectively. Since $|s/T|\leq3$,
\begin{align}
    \|H_T-p\|_{H^\sigma}&\leq K\eta, \notag\\
    \|(H_T)_s\|_{H^\sigma}+\|(H_T)_\theta\|_{H^\sigma}&\leq K\eta\beta_T(s). \label{e:neck:interpolation_bounds}
\end{align}
Here the $H^{\sigma+1}$ norm absorbs the factor $m$ from differentiation. For $W=(w,v,z)$ put
\begin{align}
    \cR_T(W)={} & \Gamma(H_T+w)[(H_T)_s+v,(H_T)_s+v] \notag\\
    &+\Gamma(H_T+w)[(H_T)_\theta+z,(H_T)_\theta+z].
\end{align}
We are thus led to solve $W=\cT_T(W)$, where $\cT_T=-\bG_T\cR_T$. Since $\cR_T$ is quadratic in the derivatives, we expect $\|W\|_{X_T}\leq K_0\eta^2$. For the approximate solutions in Section~\ref{s:neck_expansion}, however, the bound we have uniformly in the order of truncation is only $C\eta$. We will need the error estimate on a ball of fixed radius $r_0$.

\begin{lemma}\label{l:cylinder:contraction}
There exist $K_0\geq1$ and $\eta_0,r_0>0$, independent of the strip, such that if $\eta<\eta_0$ and $T\in\cS_{a_0}$, then there is a unique $W=(w,\partial_s w,\partial_\theta w)$ satisfying
\begin{align}\label{e:neck:fixed_point}
    W=\cT_T(W),\qquad \|W\|_{X_T}\leq K_0\eta^2 .
\end{align}
We have $(H_T+w)(\gamma_T\times\dS^1)\subset\cU$. Moreover for any $\widetilde W$ with $\|\widetilde W\|_{X_T}\leq r_0$,
\begin{align}\label{e:neck:fixed_point_error}
    \|W-\widetilde W\|_{X_T}\leq 2\|\widetilde W-\cT_T(\widetilde W)\|_{X_T}.
\end{align}
\end{lemma}

\begin{proof}
By Sobolev multiplication we may take $\rho_*$ small enough that the Taylor series of $\Gamma$ and $D\Gamma$ converge uniformly on the $H^\sigma$ ball of radius $\rho_*$ about $p$.
Let $\|W\|_{X_T},\|\widetilde W\|_{X_T}\leq r$ with $K\eta+r\leq\min\{\rho_*,1\}$.
For $V=(H_T)_s+v$ and $\widetilde V=(H_T)_s+\widetilde v$, \eqref{e:neck:interpolation_bounds} gives
\begin{align}
    \|V(s)\|_{H^\sigma}&\leq C(\eta+r)\beta_T(s),\qquad
    \|(V-\widetilde V)(s)\|_{H^\sigma}\leq\beta_T(s)\|W-\widetilde W\|_{X_T}.
\end{align}
The same holds for $(H_T)_\theta+z$. In the difference of the nonlinear terms, varying $\Gamma$ leaves both differentiated factors, giving a factor $(\eta+r)^2\leq\eta+r$. Thus
\begin{align}
    \|\cR_T(W)\|_{Z_T}&\leq K(\eta+r)^2,\label{e:neck:nonlinearity_bound}\\
    \|\cR_T(W)-\cR_T(\widetilde W)\|_{Z_T} &\leq K(\eta+r)\|W-\widetilde W\|_{X_T}.\label{e:neck:nonlinearity_lipschitz}
\end{align}
Let $C_0\geq1$ bound both constants after applying \eqref{e:Green:bound}. Choose first $r_0$ small and then $\eta_0$ small so that
\begin{align}
    K\eta_0+r_0\leq\min\{\rho_*,1\},\quad C_0(\eta_0+r_0)\leq\tfrac12,\quad 2C_0\eta_0^2\leq r_0.
\end{align}
Then $H_T+w$ takes values in $\cU$ and on the closed $r_0$ ball we have
\begin{align}
    \|\cT_T(W)\|_{X_T}
    &\leq \|\cT_T(0)\|_{X_T}+\tfrac12\|W\|_{X_T}
    \leq C_0\eta^2+\tfrac12 r_0\leq r_0 .
\end{align}
Thus $\cT_T$ is a contraction of this ball into itself. Denote its fixed point by $W$. For any $\widetilde W$ in the same ball,
\begin{align}
    \|W-\widetilde W\|_{X_T}
    &\leq\|\cT_T(W)-\cT_T(\widetilde W)\|_{X_T}
         +\|\cT_T(\widetilde W)-\widetilde W\|_{X_T}\notag\\
    &\leq \tfrac12\|W-\widetilde W\|_{X_T}
         +\|\cT_T(\widetilde W)-\widetilde W\|_{X_T}.
\end{align}
This gives \eqref{e:neck:fixed_point_error}. Taking $\widetilde W=0$ gives in particular $\|W\|_{X_T}\leq2C_0\eta^2$, proving \eqref{e:neck:fixed_point} with $K_0=2C_0$.
The Green formula gives $(v,z)=(w_s,w_\theta)$ and $u_{ss}=-u_{\theta\theta}-\cR_T(W)$ in $H^{\sigma-1}$ on each segment. For real lengths and traces the iterates are real, and matching $u_s$ gives a weak solution on the cylinder, smooth in the interior by elliptic regularity.
\end{proof}

\subsection{Holomorphic dependence on the length}

To vary $T$ we first identify the spaces by pulling each segment back to $[0,1]$. Since the weights involve $|T|$ and $\Real T$, we use those at $T_0$ for all nearby $T$.

\begin{lemma}\label{l:Green:holomorphic}
Fix $T_0\in\cS_{a_0}$. Then there exists $r_{\mathrm{hol}}=r_{\mathrm{hol}}(T_0)>0$ such that, with the norms at $T_0$ fixed,
\begin{align}
    \bG_\cdot\in H^\infty\bigl(D(T_0,r_{\mathrm{hol}});\cL(Z_{T_0},X_{T_0})\bigr).
\end{align}
On the same disk the harmonic extension
\begin{align}
    (f_-,f_+)\longmapsto(H_T,\partial_s H_T,\partial_\theta H_T)
\end{align}
is a bounded holomorphic function of $T$ with values in $\cL((H^{\sigma+1})^2,X_{T_0})$.
\end{lemma}

\begin{proof}
Take $0<r_{\mathrm{hol}}<\min\{1,|T_0|/2,\dist(T_0,\partial\cS_{a_0})/2\}$. Since the parametrizations are affine, for $|T-T_0|<r_{\mathrm{hol}}$ we have on each interval
\begin{align}
    |s_T-s_{T_0}|\leq|T-T_0|,\qquad
    C^{-1}\beta_{T_0}(s_{T_0})\leq\beta_T(s_T)\leq C\beta_{T_0}(s_{T_0}).
\end{align}
Both operators are thus bounded in the fixed norms by \eqref{e:Green:bound} and \eqref{e:neck:interpolation_bounds}, separating the constant part for $H_T$.

For finite Fourier sums the formula for $H_T$ is holomorphic in $T$. In the Green formula split the integral at the parameter of $s$ to fix the order of $s,t$. On each piece the kernel and the tangent factor then depend holomorphically on $T$.
Denote either operator by $B_T$. By the uniform bound we can pass to the limit in the Fourier sums as in Lemma~\ref{l:Green}, so $B_TF$ is holomorphic for every fixed $F$. For $0<r<r_{\mathrm{hol}}$ Cauchy's formula gives
\begin{align}
    A_jF=\frac1{2\pi i}\int_{|\zeta-T_0|=r}\frac{B_\zeta F}{(\zeta-T_0)^{j+1}}\dd \zeta,\qquad
    \|A_j\|\leq C_{T_0}r^{-j}.
\end{align}
Hence $\sum_j(T-T_0)^jA_j$ converges to $B_T$ in operator norm for $|T-T_0|<r$.
\end{proof}

\begin{lemma}\label{l:cylinder:holomorphic}
On each strip the solution $u=H_T+w$, pulled back to each interval, depends holomorphically on $(T,f_-,f_+)$ with values in
\begin{align}
    C^1([0,1];H^\sigma)\cap C^0([0,1];H^{\sigma+1}).
\end{align}
On the fixed domain $Q(A,C_*)\times B_{\eta_0}$,
\begin{align}
    &\cD\in H^\infty(Q(A,C_*)\times B_{\eta_0};(H^\sigma)^2), \notag\\
    &\|\cD(T,f_-,f_+)\|\leq K\eta(f_-,f_+).
\end{align}
\end{lemma}

\begin{proof}
Near $T_0$, Lemma~\ref{l:Green:holomorphic} and Sobolev multiplication give holomorphic iterates $W_0=0$, $W_{l+1}=\cT_T(W_l)$. By norm equivalence and the contraction estimate,
\begin{align}
    \|W_{l+1}-W_l\|_{X_{T_0}}\leq K 2^{-l}\|\cT_T(0)\|_{X_T}\leq K'2^{-l}\eta^2.
\end{align}
Thus $(u,u_s,u_\theta)$ is holomorphic with values in the continuous $H^\sigma$-valued triples. On each interval $\partial_\tau u=s_T' u_s$. The graph of $(\partial_\tau,\partial_\theta)$ is closed, with graph norm equivalent to the stated norm. At either end $\beta_T\leq3$, so
\begin{align}
    \|\cD\|\leq 6\big(\|H_T-p\|_{X_T}+\|W\|_{X_T}\big)\leq C(\eta+K_0\eta^2).
\end{align}
For real $T$ in the overlap of two strips we are simply subdividing $[0,T]$ in two ways. All iterates agree in $s$, even for complex traces. The overlap is connected and contains a real interval, so $\cD$ agrees throughout it by the identity theorem. The bound is uniform over the strips covering $Q(A,C_*)$.
\end{proof}

\subsection{Uniqueness on the real cylinder}

On the cylinders cut from $u_j$ we have a small image bound, while uniqueness in the contraction argument requires an $X_T$ bound on the correction. Let us recall the argument using only the image bound, see J\"ager and Kaul \cite{JaegerKaul1979} and Theorem~4.11.1 of \cite{Jost1984}.

\begin{corollary}\label{c:cylinder:uniqueness}
For some $r>0$ and after decreasing $\eta_0$, the map $H_T+w$ of Lemma~\ref{l:cylinder:contraction} is the unique solution of \eqref{e:neck:harmonic_equation} with image in $B_r(p)$, continuous up to the boundary, for all real $T>A$ and real $(f_-,f_+)\in B_{\eta_0}$.
\end{corollary}

\begin{proof}
Let $u,v$ be two solutions in $B_r(p)$ with the same traces. In Euclidean coordinates put $F=|u-v|^2$, $H=|u-p|^2+|v-p|^2$ and $E=|Du|^2+|Dv|^2$. By \eqref{e:neck:harmonic_equation}, for $r$ small we have
\begin{align}
    \Delta H &=2E+2\langle u-p,\Delta u\rangle+2\langle v-p,\Delta v\rangle\geq (2-Cr)E\geq E, \notag\\
    |\Delta(u-v)| &\leq C\sqrt E\,|D(u-v)|+CE\sqrt F.
\end{align}
Hence
\begin{align}
    \Delta F\geq2|D(u-v)|^2-C\sqrt{EF}\,|D(u-v)|-CEF\geq-K EF.
\end{align}
Taking $B=1-KH$ and decreasing $r$ so that $1/2\leq B\leq1$, we obtain
\begin{align}
    \divergence\bigl(B^2 D(F/B)\bigr)=B\Delta F-F\Delta B\geq K(1-B)EF\geq0.
\end{align}
As $F/B$ is continuous and zero on the boundary, $F=0$ by the maximum principle. For our solution Sobolev embedding, \eqref{e:neck:interpolation_bounds} and Lemma~\ref{l:cylinder:contraction} give
\begin{align}
    \sup_{[0,T]\times \dS^1} d_N(H_T+w,p)\leq C_{\sigma,g}(K\eta_0+K_0\eta_0^2)<r
\end{align}
after decreasing $\eta_0$.
\end{proof}

\subsection{Energy from the first variation}

We can recover the energy by varying the boundary values from the constant $p$ to the given traces. In this way we integrate on a fixed interval, whatever the length of the cylinder. For $\cD=(\cD_L,\cD_R)$ put
\begin{align}
    \alpha_T(f_-,f_+)[\varphi,\psi]=\int_{\dS^1}\bigl\{ & g(f_-)(\cD_L(T,f_-,f_+),\varphi) \notag\\
    &+g(f_+)(\cD_R(T,f_-,f_+),\psi)\bigr\}\dd \theta. \label{e:neck:energy_boundary_form}
\end{align}

\begin{lemma}\label{l:cylinder:energy}
The energy $\cN$ extends holomorphically to $Q(A,C_*)\times B_{\eta_0}$ and on this domain we have
\begin{align}
    D_{f_-,f_+}\cN(T,f_-,f_+)&=\alpha_T(f_-,f_+), \notag\\
    |\cN(T,f_-,f_+)|&\leq K\eta(f_-,f_+)^2 .
\end{align}
\end{lemma}

\begin{proof}
Let $v=(f_- -p,f_+ -p)$ and $f^\lambda=(p,p)+\lambda v$. For real data we can differentiate the solution by Lemma~\ref{l:cylinder:holomorphic}. In \eqref{e:first_variation} the terms at the joins cancel, giving $D_f\cN=\alpha_T$. Since the energy at $\lambda=0$ is zero,
\begin{align}
    \cN(T,f_-,f_+)=\int_0^1\frac{d}{d\lambda}\cN(T,f^\lambda)\dd\lambda
    =\int_0^1\alpha_T(f^\lambda)[v]\dd\lambda.
\end{align}
For complex data the last integrand is holomorphic in $T,f_-,f_+$, and by Lemma~\ref{l:cylinder:holomorphic}
\begin{align}
    |\alpha_T(f^\lambda)[v]|\leq C\|\cD(T,f^\lambda)\|\eta\leq C\lambda\eta^2.
\end{align}
Thus the last integral gives the desired extension and estimate. For real $T$ the Taylor coefficients of $D_f\cN-\alpha_T$ at $(p,p)$ vanish on real directions, hence on complex directions by multilinearity. This proves the identity on $B_{\eta_0}$ and then for all $T$ by analytic continuation.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{t:cylinder}]
For real data the solution constructed in Lemma~\ref{l:cylinder:contraction} is unique by Corollary~\ref{c:cylinder:uniqueness}. The assertions about the normal derivatives and the energy follow from Lemmas~\ref{l:cylinder:holomorphic} and~\ref{l:cylinder:energy}, respectively.
\end{proof}

\section{Expansions of the neck operators}\label{s:neck_expansion}

Let us include the first Fourier mode in the example of the introduction. For end values $c_-+A\cos\theta$, $c_++B\cos\theta$ and $d=c_+-c_-$ the harmonic extension is
\begin{align}\label{e:scalar_cylinder_mode}
    v(s,\theta)=c_-+\frac{s}{T}d+ \frac{A\sinh(T-s)+B\sinh s}{\sinh T}\cos\theta.
\end{align}
The two harmonic disks are $c_-+Ar\cos\theta$ and $c_++Br\cos\theta$, with total energy $E_\infty=\frac{\pi}{2}(A^2+B^2)$. By integration by parts,
\begin{align}
    E(v)-E_\infty &=\frac12\int_0^{2\pi} [v\,\partial_s v]_{s=0}^{s=T}\dd \theta-E_\infty \notag\\
    &=\frac{\pi d^2}{T}
        +\frac{\pi}{2}\left((A^2+B^2)(\coth T-1)-\frac{2AB}{\sinh T}\right). \label{e:scalar_cylinder_energy}
\end{align}
Only the difference of the center values gives a term of order $1/T$. In the coordinates of \eqref{e:center:scaling} we have $d=Te^{-T/8}b$, so for bounded $A,B,b$,
\begin{align}\label{e:scalar_cylinder_correction}
    E(v)-E_\infty=\pi T e^{-T/4}b^2-2\pi AB e^{-T}+O(e^{-2T}).
\end{align}

For harmonic maps the trace average need not equal the center value. This is why we used the difference of the two center values as a coordinate $\xi$ in Section~\ref{s:reduction}. Here we need only that the centers agree at $\xi=0$.

Keep the notation of Section~\ref{s:cylinders} with $\sigma\geq3$ an integer and $C_*=C>0$. We write $p_*$ for the center of the target chart and $\epsilon_{\mathrm{cyl}}$ for the boundary radius of Theorem~\ref{t:cylinder}.
For a small loop $\varphi$ let $u_\varphi$ be its small harmonic extension to $D_1$ and put $c_\varphi=u_\varphi(0)$.

\begin{definition}\label{d:neck:expansion_data}
Let $P$ be a ball in a complex Banach space and $D_{r_\xi}^d=\{\xi\in\dC^d:|\xi|_\infty<r_\xi\}$, $r_\xi>0$. For $0<\eta<\epsilon_{\mathrm{cyl}}$ we consider pairs of holomorphic maps
\begin{align}
    f_\pm:D_{r_\xi}^d\times P\longrightarrow H^{\sigma+1}(\dS^1,\dC^{\dim N})
\end{align}
satisfying
\begin{align}
    &\sup_{D_{r_\xi}^d\times P} \bigl(\|f_- -p_*\|_{H^{\sigma+1}}+\|f_+ -p_*\|_{H^{\sigma+1}}\bigr)<\eta, \notag\\
    &c_{f_-(0,p)}=c_{f_+(0,p)}=:c(p)\qquad(p\in P).
\end{align}
\end{definition}

Fix a rational $\beta>0$ and put
\begin{align}
    \xi(T,b)=Te^{-\beta T}b,\qquad t=1/T.
\end{align}
Given $r_b>0$ and a concentric ball $P'\subset P$ with $d_P=\dist(P',P^c)>0$, let $P_+$ be the concentric ball of radius $\rad(P')+d_P/2$. To estimate on $\cP'$ we work on $\cP_+$, where
\begin{align}
    \cP'=P'\times D_{r_b}^d,\qquad \cP_+=P_+\times D_{2r_b}^d.
\end{align}
For $A$ large, $2r_b\sup_{T\in Q(A,C)}|Te^{-\beta T}|<r_\xi/2$. Thus for either operator in \eqref{e:cylinder_boundary_operators}, with $(\cO,Y)=(\cD,(H^\sigma)^2)$ or $(\cN,\dC)$, we can put
\begin{align}
    \cO(T,p,b)=\cO\bigl(T,f_-(\xi(T,b),p),f_+(\xi(T,b),p)\bigr).
\end{align}

The Fourier modes give integer exponents and the Taylor expansion in $\xi$ gives multiples of $\beta$. Choose $\delta=1/d_0$ with $d_0,d_0\beta\in\dN$. We use the exponent $j\in\delta\dN_0$ as index, so that $n=j/\delta$ in Section~\ref{s:expansions}. For an expansion through order $r$ write
\begin{align}
    R_r^{\cO}(T,p,b)=\cO(T,p,b)-\sum_{\substack{j\in\delta\dN_0\\j\leq r}}e^{-jT}A_j^{\cO}(1/T,p,b).
\end{align}
We take $\partial_\nu$ in the outward radial direction, using the angular variable of each trace, and extend the metric complex bilinearly.

\begin{theorem}\label{t:neck_expansion}
Let $f_\pm$ satisfy Definition~\ref{d:neck:expansion_data} with $\eta<\eta_0$, where $0<\eta_0\leq\epsilon_{\mathrm{cyl}}$ depends only on the target chart, the metric bounds, $\sigma$ and $C$. Then $\cD$ and $\cN$ admit expansions to all orders with a common $\rho>0$ such that
\begin{align}
    t^{4j/\delta}A_j^{\cO}\in H^\infty(D_\rho\times\cP';Y)\qquad(j\in\delta\dN_0).
\end{align}
At order zero we recover the two disks, independently of $t$ and $b$,
\begin{align}
    A_0^{\cD}(t,p,b) &=(\partial_\nu u_{f_-(0,p)},\partial_\nu u_{f_+(0,p)}), \notag\\
    A_0^{\cN}(t,p,b) &=E(u_{f_-(0,p)})+E(u_{f_+(0,p)}). \label{e:neck:zero_coefficients}
\end{align}
Given $r>0$, there exists $A_r>\max\{A,\rho^{-1}\}$ such that
\begin{align}\label{e:neck:expansion}
    \lim_{R\to\infty}\ \sup_{\substack{T\in Q(A_r,C),\ \Real T\geq R\\(p,b)\in\cP'}}
        e^{r\Real T}\|R_r^{\cO}(T,p,b)\|_Y=0.
\end{align}
\end{theorem}

Here $\rho$ depends only on the target chart, metric bounds, $C,\sigma,\beta,\delta,r_\xi,r_b,\eta$ and $d_P$. The coefficient bounds may depend also on $j$ and the threshold $A_r$ on $r$.

Why is $\rho$ independent of $j$? A Taylor term of degree $k$ on one disk may give a pole of order $k$ on the other. We will solve the Jacobi equation on a disk independent of the pole order. There remains an affine function of $s$ to be matched, for which we invert the same matrix $TI+M_L+M_R$ at every order.

\subsection{Local Jacobi inverses on a fixed spatial domain}

Write $q=e^{-T}$, with $q^\mu=e^{-\mu T}$ also for nonintegral $\mu$. The coordinate $z'$ on the right disk is $q/z$ on the left. Since integrating $1/z$ already gives a logarithm, we allow both poles and logarithms.

In this section $J=D\tau(u)$, so $J=-J_u$ for a real harmonic disk in the convention of \eqref{e:jacobi_formula}. We take $z,w$ independent, with $w=\bar z$ on the real disk.
Let $A,B,C$ be holomorphic matrices, uniformly bounded on $D_{R_+}^2$ and holomorphic in the parameters. Put
\begin{align}
    J=4\partial_z\partial_w+A(z,w)\partial_z+B(z,w)\partial_w+C(z,w).
\end{align}

\begin{definition}\label{d:Laurent_log}
Write $L=\log(zw)$ and fix a branch on a simply connected subset of $\{zw\ne0\}$. On the cylinder we take $L=-2s$. We consider Laurent series with logarithms of the form
\begin{align}
    F=\sum_{h=0}^H L^h z^{-N_{\mathrm{pole}}}w^{-N_{\mathrm{pole}}} F_h(z,w) =\sum_{a,b,h} c_{abh}z^aw^b L^h,
\end{align}
where $H,N_{\mathrm{pole}}\in\dN_0$ and $F_h\in\cO(D_R^2;\dC^m)$ for a common $R>0$. Put
\begin{align}
    \ord_{\mathrm{rad}}F=\min_{c_{abh}\ne0}(a+b),\qquad \deg_L F=\max_{c_{abh}\ne0}h,
\end{align}
with $\ord_{\mathrm{rad}}0=+\infty$ and $\deg_L0=-\infty$.
\end{definition}

\begin{lemma}\label{l:singular_jacobi_inverse}
There is an $R\in(0,R_+)$ depending only on $R_+$ and the bounds for $A,B,C$ on $D_{R_+}^2$ such that $J$ has a right inverse $\cR_J$ on the series of Definition~\ref{d:Laurent_log} in $D_R^2$. For every such $F$,
\begin{align}
    \ord_{\mathrm{rad}}(\cR_JF)\geq\ord_{\mathrm{rad}}F+2,\qquad
    \deg_L(\cR_JF)\leq\deg_LF+2.
\end{align}
If the coefficients and $F$ depend holomorphically on parameters, so does $\cR_JF$.
\end{lemma}

\begin{proof}
The estimate we need for a primitive should be independent of both $N=N_{\mathrm{pole}}$ and $H$. For $0<r<R$ put
\begin{align}
    \|F\|_{(r)}=\sum_{a,b\geq-N,\ h\geq0}|c_{abh}|r^{a+b+2N}h!2^h.
\end{align}
Since $\partial_z L=1/z$, we can take
\begin{align}
    I_z(z^aw^bL^h)=
    \begin{cases}
        z^{a+1}w^b\displaystyle\sum_{j=0}^h
        \frac{(-1)^jh!L^{h-j}}{(h-j)!(a+1)^{j+1}},& a\ne-1,\\
        w^bL^{h+1}/(h+1),&a=-1.
    \end{cases}.
\end{align}
The weight $h!2^h$ cancels the factorials and gives for $P=z^aw^bL^h$,
\begin{align}
    \frac{\|I_zP\|_{(r)}}{\|P\|_{(r)}}=
    \begin{cases}
        r\displaystyle\sum_{j=0}^h\frac{2^{-j}}{|a+1|^{j+1}},&a\ne-1,\\
        2r,&a=-1
    \end{cases}
    \ \leq 2r.
\end{align}
The same bound holds for $I_w$. Writing $Av_z=(Av)_z-A_zv$ and similarly for $Bv_w$, put $D=C-A_z-B_w$ and solve
\begin{align}
    v&=\tfrac14 I_zI_wF+\cK_rv,\notag\\
    \cK_rv&=-\tfrac14\{I_w(Av)+I_z(Bv)+I_zI_w(Dv)\}.
\end{align}
Indeed, applying $4\partial_z\partial_w$ gives $Jv=F$. Let $M$ bound $A,B,C$ on $D_{R_+}^2$. By Cauchy's estimate,
\begin{align}
    |A|_r:=\sum_{a,b\geq0}\|A_{ab}\|r^{a+b}
     &\leq M(1-r/R_+)^{-2},\notag\\
    |A_z|_r &\leq (M/R_+)(1-r/R_+)^{-3}.
\end{align}
Since $\|Av\|_{(r)}\leq|A|_r\|v\|_{(r)}$, for $r\leq R_+/2$ we get
\begin{align}
    \|\cK_r\|\leq\tfrac r2(|A|_r+|B|_r)+r^2|D|_r \leq4Mr+M(4+16/R_+)r^2.
\end{align}
Fix $R\leq R_+/2$ so the last bound is less than $1/2$. For $r<R$ we have $\|F\|_{(r)}<\infty$ and
\begin{align}\label{e:jacobi_local_norm}
    \cR_JF=\tfrac14\sum_{l\geq0}\cK_r^l I_zI_wF,\quad \|\cR_JF\|_{(r)}\leq2r^2\|F\|_{(r)}.
\end{align}
Each integration increases one exponent by one and multiplication by holomorphic coefficients decreases neither. Thus
\begin{align}
    \ord_{\mathrm{rad}}(\cK_r^l I_zI_wF)\geq\ord_{\mathrm{rad}}F+2+l.
\end{align}
Thus only finitely many terms enter any given coefficient in \eqref{e:jacobi_local_norm}, independently of $r$. Moreover we gain a logarithm only in passing from exponent $-1$ to $0$, which happens at most once in each variable. After clearing the poles we have locally uniform convergence on $D_R^2$ for each power of $L$, hence also holomorphic dependence on the parameters.
\end{proof}

To prescribe the outer trace we add a regular Jacobi field, again on a fixed disk.

\begin{lemma}\label{l:regular_jacobi_extension}
After decreasing $R$ in Lemma~\ref{l:singular_jacobi_inverse} once, with the same dependence, every regular solution of $Jv=0$ on $D_R$ has a holomorphic extension $\widetilde v$ to $D_R^2$. For $0<\rho<r<R$ and $\sigma>1/2$,
\begin{align}
    \sup_{D_\rho^2}|\widetilde v|\leq 2C_\sigma\|v(re^{i\cdot})\|_{H^\sigma(\dS^1)}.
\end{align}
Here $\widetilde v(z,\bar z)=v(z)$, and the extension depends holomorphically on bounded holomorphic families of coefficients and traces.
\end{lemma}

\begin{proof}
Let $\cH_r$ denote harmonic extension from $\partial D_r$. For $a,b\geq0$ we have
\begin{align}
    \cH_r(z^aw^b)&=r^{2\min(a,b)}z^{(a-b)_+}w^{(b-a)_+},\notag\\
    |\cH_r(z^aw^b)|_r&=r^{a+b}=|z^aw^b|_r.
\end{align}
Thus $|\cH_r v|_r\leq |v|_r$. Starting with the harmonic extension $H_h$ of $h=v(re^{i\cdot})$, we can preserve the trace at each step by solving
\begin{align}
    \widetilde v=H_h+(I-\cH_r)\cK_r\widetilde v.
\end{align}
Take $R$ so small that $2\|\cK_r\|\leq1/2$ for $r<R$. By the Neumann series $\widetilde v$ depends holomorphically on the data and
\begin{align}
    |\widetilde v|_r\leq2|H_h|_r=2\sum_n|h_n|\leq2C_\sigma\|h\|_{H^\sigma}.
\end{align}
Applying $4\partial_z\partial_w$ gives $J\widetilde v=0$. On the real disk $v_*=\widetilde v-v$ is therefore a Jacobi field with zero trace. In the Hermitian norm we have
\begin{align}
    \Delta|v_*|^2 &=2|Dv_*|^2+2\Real\langle\Delta v_*,v_*\rangle\geq-C|v_*|^2,\notag\\
    |v_*(z)|^2 &\leq \tfrac C4(r^2-|z|^2)\sup_{D_r}|v_*|^2,
\end{align}
where we used comparison in the second line. For $CR^2<4$ this gives $v_*=0$. The extensions for different $r$ thus agree on the real disk and hence on their common bidisk.
\end{proof}

\subsection{Harmonic disks with Sobolev boundary data}

Although the trace has only Sobolev regularity, near the center we need a fixed bidisk of holomorphy. To get this, let us move the center by a diffeomorphism supported in the interior. Write $s_0=\sigma+3/2$ and $D=D_1$.
For $c$ in a fixed smaller target polydisk about $p_*$ put $\cB_c(\eta)=\{f:\|f-c\|_{H^{\sigma+1}}<\eta\}$.

\begin{lemma}\label{l:cap_analyticity}
There are $\eta_c,r_c,R_c>0$ independent of $c$ such that each $f\in\cB_c(\eta_c)$ bounds a unique harmonic disk $u_f\in B_{r_c}^{H^{s_0}(D)}(c)$. The solution and its extension at the center satisfy
\begin{align}
    (u,\partial_\nu u)&\in H^\infty(\cB_c(\eta_c);H^{s_0}(D)\times H^\sigma), \notag\\
    u^\dC&\in H^\infty(\cB_c(\eta_c)\times D_{R_c}^2;\dC^{\dim N}).
\end{align}
Here $u(f)=u_f$ and $u^\dC(f,z,\bar z)=u_f(z)$ for $|z|<R_c$. We write $u_f^\dC=u^\dC(f,\cdot,\cdot)$.
\end{lemma}

\begin{proof}
Take $\chi\in C_c^\infty(D)$ equal to one near $0$ and put $\Phi_a(x)=x+\chi(x)a$. For $|a|\|D\chi\|_\infty<1/2$,
\begin{align}
    h_a=(D\Phi_a)^{\mathsf t}D\Phi_a,\qquad
    |\det D\Phi_a|=|1+D\chi\cdot a|\geq1/2.
\end{align}
Thus the coefficients of $\tau_{h_a}$ are holomorphic in $a$ as smooth multipliers. As in Lemma~\ref{l:matching}, on the $H^{s_0}$ scale the map
\begin{align}
    (a,u)\longmapsto(\tau_{h_a}(u),\tr u)\in H^{s_0-2}(D)\times H^{\sigma+1}
\end{align}
is holomorphic near $(0,c)$, with derivative $(\Delta,\tr)$ in $u$ at $(0,c)$. The implicit function theorem gives a solution $v(a,f)$ on uniform balls by compactness of the closed smaller target polydisk. Put $u_f=v(0,f)$. Shrinking the balls and using the trace estimate and perturbation of $\Delta_D$ gives
\begin{align}
    \|\partial_\nu u_f\|_{H^\sigma}\leq C\|u_f-c\|_{H^{s_0}}\leq C'\|f-c\|_{H^{\sigma+1}},
    \quad\|J_{f,D}^{-1}\|\leq2\|\Delta_D^{-1}\|
\end{align}
for the zero-trace restriction $J_{f,D}$ of $D\tau(u_f)$.

For small real $a$, $\Phi_a$ is the identity near $\partial D$ and its pullback is uniformly bounded on $H^{s_0}$. Thus
\begin{align}
    \tau_{h_a}(u_f\circ\Phi_a)&=\tau(u_f)\circ\Phi_a=0,\qquad \tr(u_f\circ\Phi_a)=f,\notag\\
    \|u_f\circ\Phi_a-c\|_{H^{s_0}}&\leq C\|u_f-c\|_{H^{s_0}}\leq C'\eta_c.
\end{align}
For $\eta_c$ small, uniqueness gives $v(a,f)=u_f\circ\Phi_a$ even for complex $f$. Now $u_f(a)=v(a,f)(0)$, and it is the right hand side that we can complexify on a fixed bidisk,
\begin{align}
    u_f^{\dC}(z,w)=v\left(\left(\frac{z+w}{2},\frac{z-w}{2i}\right),f\right)(0).
\end{align}
Since $v(a,c)=c$, Cauchy's estimate in $f$ gives $|u_f^{\dC}-c|\leq C\|f-c\|_{H^{\sigma+1}}$ on smaller balls. At $(z,w)=(e^{-s+i\theta},e^{-s-i\theta})$,
\begin{align}
    \partial_s=-z\partial_z-w\partial_w,\qquad
    \partial_\theta=i(z\partial_z-w\partial_w).
\end{align}
Each derivative of positive order thus carries at least one factor $z$ or $w$. By Cauchy's estimate in $z,w$,
\begin{align}\label{e:compact_disk_bound}
    \|u_f^{\dC}-c\|_{H^\sigma}+e^{\Real s}\|D_{s,\theta}u_f^{\dC}\|_{H^\sigma}
    \leq C\|f-c\|_{H^{\sigma+1}}\quad(e^{-\Real s}<R_c/4).
\end{align}
On the remaining real collar $R_c/4\leq e^{-s}\leq1$ this follows for $u_f$ by the uniform trace estimate.
\end{proof}

Fix $R_+<\min\{R_c,1\}$. By Lemma~\ref{l:cap_analyticity} we may decrease $\eta_c$ so $u_f^\dC(D_{R_+}^2)$ stays in a fixed inner target polydisk. There the coefficients of $J=D\tau(u_f)$ and derivatives of $\Gamma$ along $u_f^\dC$ are uniformly bounded at each order. Fix $R<R_+$ as in Lemmas~\ref{l:singular_jacobi_inverse} and~\ref{l:regular_jacobi_extension}.

Suppose now that we are given $h\in H^{\sigma+1}$ on $\partial D$ and a forcing term $F$ on $D\setminus\{0\}$ with $F\in H^{s_0-2}(D\setminus D_{R/2})$ and
\begin{align}
    F(z)=\sum_{l=0}^H(\log|z|^2)^l z^{-N_{\mathrm{pole}}}\bar z^{-N_{\mathrm{pole}}}F_l(z,\bar z)\qquad(0<|z|<R),
\end{align}
where $F_l\in\cO(D_R^2;\dC^{\dim N})$. Near zero we have the solution $P=\cR_JF$. We want to keep its singular terms and prescribe $h$ on $\partial D$.

For $0<r<R$ and $U$ with holomorphic factors $U_h$ as in Definition~\ref{d:Laurent_log}, write
\begin{align}
    \|U\|_r=\sum_{h=0}^{H}\sup_{D_r^2}|U_h| +\|U\|_{H^{\sigma+3/2}(D\setminus D_{R/2})}.
\end{align}
We fix the common pole bound $N_{\mathrm{pole}}$ for the coefficient under consideration.

\begin{lemma}\label{l:cap_jacobi_correction}
For $F,h$ as above there is a solution $U$ on $D\setminus\{0\}$ with
\begin{align}
    &JU=F,\qquad U|_{\partial D}=h,\qquad \partial_\nu U\in H^\sigma, \notag\\
    &U(z)=P(z)+W(z,\bar z)\quad(0<|z|<R),\qquad W\in\cO(D_R^2;\dC^{\dim N}).
\end{align}
For fixed pole orders and logarithmic degree, we can take $U$ linear in $(F,h)$ and holomorphic in the boundary value $f$ of the harmonic disk.
\end{lemma}

\begin{proof}
Take $\chi\in C_c^\infty(D_R)$ equal to one near $\overline D_{R/2}$. Set $U=\chi P+w$, where
\begin{align}
    Jw=F_{\mathrm{reg}}=(1-\chi)F-[J,\chi]P,\quad \tr w=h.
\end{align}
For a given $r<R$ choose
\begin{align}
    \max\{r,R/2\}<r_1<r_2<r_3<R,\quad\supp\chi\subset D_{r_1}.
\end{align}
On $\supp[J,\chi]\subset\{R/2\leq |z|<r_1\}$ Cauchy's estimate controls the derivatives of $P$ by $\|P\|_{(r_2)}$. Thus by \eqref{e:jacobi_local_norm} and Lemma~\ref{l:cap_analyticity},
\begin{align}
    \|P\|_{(r_2)} &\leq2r_2^2\|F\|_{(r_2)}\leq C\sum_l\sup_{D_{r_3}^2}|F_l|,\notag\\
    \|w\|_{H^{s_0}(D)}
     &\leq C\bigl(\|F_{\mathrm{reg}}\|_{H^{s_0-2}(D)}+\|h\|_{H^{\sigma+1}}\bigr)\notag\\
     &\leq C\bigl(\|F\|_{H^{s_0-2}(D\setminus D_{R/2})}+\|P\|_{(r_2)}+\|h\|_{H^{\sigma+1}}\bigr).
\end{align}
Now $U-P$ agrees with $w$ near zero and with $w-P$ at $r_1$, and solves the homogeneous equation throughout $D_R$. Lemma~\ref{l:regular_jacobi_extension} at $r_1$ and the trace estimate on $\partial D$ give
\begin{align}\label{e:compact_cap_bounds}
    \|U\|_r+\|\partial_\nu U\|_{H^\sigma} \leq C\bigl(\|w\|_{H^{s_0}(D)}+\|P\|_{(r_2)}\bigr).
\end{align}
The constants may depend on the radii and the fixed pole and logarithmic orders. The operations are holomorphic in the disk data and linear in $(F,h)$.
\end{proof}

On a constant disk one can change the slope by $v$ while preserving the trace by adding $sv$, $s=-\log|z|$. On a nonconstant disk this may also change the constant term.

\begin{lemma}\label{l:neck:logarithmic_response}
Let $J_L,J_R$ be the Jacobi operators of the two disks. For $i=L,R$ there is a matrix solution $\Psi_i$ of $J_i\Psi_i=0$ on $D\setminus\{0\}$, vanishing on $\partial D$, such that
\begin{align}
    \Psi_L(s) &=sI+M_L+O((1+s)e^{-s}), \notag\\
    \Psi_R(s') &=s'I+M_R+O((1+s')e^{-s'}). \label{e:cap_logarithmic_responses}
\end{align}
Here $s=-\log|z|$, $s'=-\log|z'|$ and the errors are uniform in the angular variables. Both $\Psi_i$ and $M_i\in\dC^{m\times m}$, $m=\dim N$, depend holomorphically on the disk parameters.
\end{lemma}

\begin{proof}
Set $\Psi_0=-\frac12\log(zw)I$. Then
\begin{align}
    J\Psi_0=-\frac{A}{2z}-\frac{B}{2w} -\frac{C}{2}\log(zw).
\end{align}
Let $P+W$ be the solution of Lemma~\ref{l:cap_jacobi_correction} with forcing $-J\Psi_0$ and zero trace. Then $P=\cR_J(-J\Psi_0)$ has radial order at least one and logarithmic degree at most one. Indeed only the $z$ integration can introduce a logarithm in $A/z$, only the $w$ integration in $B/w$ and neither in $C\log(zw)$. Thus
\begin{align}
    \Psi&=\Psi_0+P+W\notag\\
    &=sI+O((1+s)e^{-s})+W(0)+O(e^{-s}).
\end{align}
This gives \eqref{e:cap_logarithmic_responses} with $M=W(0)$. Uniformity and holomorphic dependence follow from \eqref{e:compact_cap_bounds}.
\end{proof}

\subsection{Construction of the exponential coefficients}

Which singular terms should we prescribe, say on the left disk? In the coordinates $z=e^{-s+i\theta}$, $z'=q/z=e^{-(T-s)-i\theta}$ and $w'=q/w$, put $x=e^{-s}$, $y=e^{-(T-s)}$. A term of order $\mu$ and radial degree $k$ on the left has order $\nu=\mu+k$ on the right, since
\begin{align}
    xy=q,\qquad q^\mu x^k=x^\nu y^\mu=q^\nu y^{-k}.
\end{align}
Record both orders by $\cI=\{(\mu,\nu)\in(\delta\dN_0)^2:\nu-\mu\in\dZ\}$. For fixed $T=1/t$ treat $x^\delta,y^\delta$ as formal variables. The coefficient $P$ of $x^\nu y^\mu$ is a finite Fourier sum in $\theta$, polynomial in $s$, since the Laurent exponents are bounded below with fixed sum. As
\begin{align}
    \partial_s(x^\nu y^\mu P)=x^\nu y^\mu\bigl((\mu-\nu)P+\partial_s P\bigr),
\end{align}
differentiation preserves the pair of indices, whereas multiplication adds pairs. In particular at most $(\mu+\nu)/\delta$ nonconstant factors enter this coefficient in an analytic composition about $c(p)$.

Let $\mu$ index rows and $\nu$ columns. Here is the case $j=1$, $\delta=1/2$, with stars for known entries and dashes outside $\cI$,
\begin{align}
    \begin{array}{c|cccccc}
        \mu\backslash\nu &0&1/2&1&3/2&2&5/2\\ \hline
        0   & * & - & * & - & * & -\\
        1/2 & - & * & - & * & - & *\\
        1   & * & - & D & - & L & -\\
        3/2 & - & * & - & \cdot & - & \cdot\\
        2   & * & - & R & - & \cdot & -\\
        5/2 & - & * & - & \cdot & - & \cdot
    \end{array}
\end{align}
Solving on the left gives row $1$, on the right column $1$. Notice that every term of negative radial degree in row $1$ already occurs in an earlier column. If we preserve these entries in solving the two equations, only $D$ remains to be matched. The same holds at any step $j$, even in the presence of logarithms, since for $L'=-2(T-s)$,
\begin{align}\label{e:neck:coordinates}
    q^\mu z^aw^bL^h=q^{\mu+a+b}(z')^{-a}(w')^{-b}(-2T-L')^h.
\end{align}

Absorb the fixed rotation $\vartheta_{e,*}$ of Section~\ref{s:reduction} into the angular coordinate on the child disk. Thus $s'=T-s$, $\theta'=-\theta$ and $\check f_+(\xi,p)(\theta')=f_+(\xi,p)(-\theta')$. Compare coefficients and normal derivatives in $\theta$. In Cartesian coordinates
\begin{align}
    \tau(v)=\Delta v+\sum_{k=1}^2\Gamma(v)[\partial_{y_k}v,\partial_{y_k}v].
\end{align}
Row and column zero are the harmonic disks $U_0=u_{f_-(0,p)}$, $V_0=u_{\check f_+(0,p)}$. Write $J_L=D\tau(U_0)$, $J_R=D\tau(V_0)$. Denote the coefficient of $x^\nu y^\mu$ in $q^\mu U_\mu$ by $[U_\mu]_\nu$ and in $q^\nu V_\nu$ by $[V_\nu]_\mu$, writing both in $(s,\theta)$ by \eqref{e:neck:coordinates}. We take $[q^j]$ in powers of $q^\delta$ at fixed $T=1/t$.

We can already fix the radius in $t$. By Lemma~\ref{l:neck:logarithmic_response}, for $\eta<\eta_c$ take
\begin{align}
    B=\max\{1,\sup_{\cP_+}\|M_L+M_R\|\},\qquad 0<4\rho B<1.
\end{align}
Then for $0<|t|<2\rho$,
\begin{align}\label{e:neck:corner_inverse}
    (TI+M_L+M_R)^{-1}=t(I+t(M_L+M_R))^{-1},\qquad
    \|(I+t(M_L+M_R))^{-1}\|\leq2.
\end{align}

The powers of $T$ in \eqref{e:neck:coordinates} suggest writing the logarithms in terms of $tL$. In fact,
\begin{align}
    tL=-2-tL',\quad \partial_z(tL)^h=htz^{-1}(tL)^{h-1}\quad(h\geq1),
\end{align}
so we introduce no poles in $t$ either in changing disks or in differentiating.

\begin{proposition}\label{p:neck:coefficients}
There are $U_j,V_j$ on the two punctured disks, $j\in\delta\dN$, satisfying on the left
\begin{align}
    J_LU_j &=F_j:=-[q^j]\tau\!\left(\sum_{\mu<j}q^\mu U_\mu\right), \notag\\
    U_j|_{\partial D} &=h_j:=[q^j]f_-(Tq^\beta b,p), \label{e:neck:disk_eq}
\end{align}
and the analogous equations for $(J_R,V,\check f_+)$ on the right. Near the centers each coefficient has an expansion as in Definition~\ref{d:Laurent_log}. In $x,y$ the series $\sum q^\mu U_\mu$, $\sum q^\nu V_\nu$ have only nonnegative indices and agree to all orders,
\begin{align}
    [U_\mu]_\nu=[V_\nu]_\mu\qquad\text{for all }(\mu,\nu)\in\cI.
\end{align}
Put $n_0=0$ and $n_j=4j/\delta-2$ for $j>0$. Then $t^{n_j}(U_j,V_j)$ is holomorphic on $D_{2\rho}\times\cP_+$ and for each $0<r<R$,
\begin{align}
    \sup_{D_{2\rho}\times\cP_+} \bigl(\|t^{n_j}U_j\|_r+\|t^{n_j}V_j\|_r\bigr)<\infty.
\end{align}
\end{proposition}

\begin{proof}
We construct row $j$ and column $j$ together, proving inductively the outer Sobolev bound and the expansion
\begin{align}\label{e:compact_scaled_log}
    t^{n_j}U_j=z^{-N}w^{-N}\sum_{h=0}^{n_j}(tL)^h B_{j,h},\quad
    B_{j,h}\in H^\infty(D_{2\rho}\times\cP_+\times D_r^2;\dC^m)
    \quad(0<r<R),
\end{align}
and similarly for $V_j$, with $N$ depending on $j$. For $j=0$ use Lemma~\ref{l:cap_analyticity} and the equality of the centers.

Assume we have constructed all rows and columns of order less than $j$. On the left, separating off $J_LU_j$ leaves
\begin{align}
    F_j=-\sum_{l=2}^{j/\delta}\frac1{l!}
    \sum_{\substack{\mu_i\in\delta\dN\\\sum_i\mu_i=j}}
    D^l\tau(U_0)[U_{\mu_1},\ldots,U_{\mu_l}].
\end{align}
By induction $F_j$ belongs to $H^{s_0-2}$ on the outer annulus and has finite pole and logarithmic orders at zero. The terms of $U_j$ of negative radial degree $k$ are already prescribed by column $\nu=j+k<j$. Their sum is
\begin{align}
    P_j=\sum_{\substack{\nu<j\\(j,\nu)\in\cI}} x^{\nu-j}[V_\nu]_j,
\end{align}
a finite Laurent sum with logarithms by \eqref{e:neck:coordinates}. We claim that
\begin{align}
    \ord_{\mathrm{rad}}(F_j-J_LP_j)\geq-2.
\end{align}
Indeed, on the cylinder the two equations are the same,
\begin{align}
    x^2\tau_L(u)=u_{ss}+u_{\theta\theta}+\Gamma(u)[u_s,u_s]+\Gamma(u)[u_\theta,u_\theta]=y^2\tau_R(u).
\end{align}
A term of radial degree $k<-2$ in $F_j-J_LP_j$ would give an entry $(j,\nu)$ in the cylinder equation with $\nu=j+k+2<j$. Negative indices cannot occur. If $0\leq\nu<j$, this entry uses only $\mu'\leq j,\nu'\leq\nu$. The two disks agree on this rectangle, by induction for $\mu'<j$ and by the choice of $P_j$ for $\mu'=j$. Since column $\nu$ solves the equation on the right, we have
\begin{align}
    [x^\nu y^j]\bigl(q^j x^2(J_LP_j-F_j)\bigr)
     &=[x^\nu y^j]\Bigl(y^2\tau_R\Big(\sum_{\ell\leq\nu}q^\ell V_\ell\Big)\Bigr)=0. \label{e:neck:lower_rows}
\end{align}
This gives the claim, since the radial degree $a+b$ and the frequency $a-b$ determine $a,b$ and the equality holds as polynomials in $s=-L/2$.

By Lemmas~\ref{l:singular_jacobi_inverse} and~\ref{l:cap_jacobi_correction} we can therefore take $U_j=P_j+W_j$ with
\begin{align}
    J_LW_j&=F_j-J_LP_j,\qquad \tr W_j=h_j-\tr P_j,\notag\\
    \ord_{\mathrm{rad}}W_j&\geq\min\{0,2+\ord_{\mathrm{rad}}(F_j-J_LP_j)\}=0.
\end{align}
Thus $W_j$ leaves the earlier columns unchanged. Solving on the right in the same way gives $V_j$ agreeing with the earlier rows.

It remains to match $P=[U_j]_j-[V_j]_j$. In the nonlinear term an entry $(j,j)$ occurs only with factors of order $(0,0)$, so at least one derivative falls on the constant $c(p)$. All other products agree. Subtracting at $x^jy^j=q^j$ gives, with $P_n$ the Fourier coefficients of $P$,
\begin{align}
    (\partial_s^2+\partial_\theta^2)P=0,\qquad P_n''-n^2P_n=0.
\end{align}
Since $P_n$ is polynomial in $s$, only the mean survives and $P=c_0+c_1s$. Adding $\Psi_Lv_L$ and $\Psi_Rv_R$ to $U_j$ and $V_j$, respectively, changes the difference to
\begin{align}
    P+(sI+M_L)v_L-((T-s)I+M_R)v_R
       &=c_0+M_Lv_L-(TI+M_R)v_R\notag\\
       &\quad+s(c_1+v_L+v_R).
\end{align}
By \eqref{e:neck:corner_inverse} this vanishes if we take
\begin{align}
    v_L &=-(I+t(M_L+M_R))^{-1}\bigl(t c_0+(I+tM_R)c_1\bigr), \notag\\
    v_R &=-c_1-v_L. \label{e:compact_corner_solution}
\end{align}
The matrix is independent of $j$. The two fields vanish on the outer circle and by \eqref{e:cap_logarithmic_responses} have nonnegative radial order, so the traces and all earlier entries are unchanged.

Let us check the powers of $t$ in \eqref{e:compact_scaled_log}. The Jacobi inverse may introduce two logarithms. We have two powers of $t$ to spare since $P_j$ comes from earlier columns and each product in $F_j$ contains at least two factors of positive order. Indeed,
\begin{align}
    2+\max_{\nu<j}n_\nu&\leq n_j,\notag\\
    2+\sum_{i=1}^l n_{\mu_i}&=4j/\delta-2l+2\leq n_j\qquad(\mu_i>0,\ \sum_i\mu_i=j,\ l\geq2).
\end{align}
Hence $t^{n_j-2}P_j$ and $t^{n_j-2}(F_j-J_LP_j)$ are polynomials in $tL$ of degree at most $n_j-2$. Here we used $tL'=-2-tL$ in $P_j$ and $\partial_z(tL)=t/z$ in the equation. Their coefficient bounds follow by Cauchy's estimate on a slightly larger bidisk, increasing $N$ if necessary. On the outer annulus use Sobolev multiplication in $H^{s_0}$ for $P_j$ and in $H^{s_0-2}$ for the forcing.

For each summand $(tL)^h B$ of $t^{n_j-2}(F_j-J_LP_j)$, including the spatial poles in $B$, Lemma~\ref{l:singular_jacobi_inverse} gives
\begin{align}
    \cR_{J_L}(L^h B)&=\sum_{k=0}^{h+2}L^k B_k,\notag\\
    t^2\cR_{J_L}((tL)^h B)&=\sum_{k=0}^{h+2}t^{h+2-k}(tL)^k B_k.
\end{align}
Indeed the operator $\cR_{J_L}$ is independent of $t$. Since $h+2-k\geq0$, \eqref{e:jacobi_local_norm} gives the desired bounds on every smaller bidisk. As for the trace, $h_j=0$ unless $j=m\beta$. In this case $t^m h_j=[\zeta^m]f_-(\zeta b,p)$, so by Cauchy's estimate
\begin{align}\label{e:compact_trace_coeff}
    \sup_{\cP_+}\|t^m h_j\|_{H^{\sigma+1}}\leq\eta(2r_b/r_\xi)^m, \quad m\leq j/\delta\leq n_j.
\end{align}
Applying \eqref{e:compact_cap_bounds} to $t^{n_j}(F_j-J_LP_j,h_j-\tr P_j)$ bounds the outer norm and the regular correction. The latter contributes only to $h=0$ in \eqref{e:compact_scaled_log}.

Finally, before matching, $t^{n_j}P$ is a polynomial in $ts$ with bounded holomorphic coefficients since $t(T-s)=1-ts$. Its two coefficients are $t^{n_j}c_0$ and $t^{n_j-1}c_1$. Hence by \eqref{e:compact_corner_solution},
\begin{align}
    \max_{i=L,R}|t^{n_j-1}v_i|
    \leq C\bigl(|t^{n_j}c_0|+|t^{n_j-1}c_1|\bigr).
\end{align}
Thus $t^{n_j-1}v_i$ is bounded and holomorphic, leaving exactly one factor of $t$ for the logarithm in $\Psi_i$. This proves \eqref{e:compact_scaled_log}. For each $j$ we have used only finitely many intermediate radii between $r$ and $R$. In particular the same open bidisk and the same $D_{2\rho}$ work at every order.
\end{proof}

For the normal derivatives put
\begin{align}
    A_j^{\cD}=(\partial_\nu U_j,\partial_\nu V_j)|_{\partial D},
\end{align}
using $\theta$ on the right as well. By reflection and uniqueness $V_0(z')=u_{f_+(0,p)}(\overline{z'})$ on the real disk. This gives \eqref{e:neck:zero_coefficients} for $\cD$ since reflection preserves the outward derivative.

\begin{lemma}\label{l:neck:linear_pole_bound}
With the choice of $\rho$ in \eqref{e:neck:corner_inverse}, for every $j\in\delta\dN_0$,
\begin{align}
    t^{4j/\delta}A_j^{\cD}\in H^\infty(D_\rho\times\cP';(H^\sigma)^2).
\end{align}
\end{lemma}

\begin{proof}
Apply the normal trace estimate $H^{\sigma+3/2}\to H^\sigma$ on the outer annulus to $t^{n_j}U_j,t^{n_j}V_j$ in Proposition~\ref{p:neck:coefficients}, observing that $n_j\leq4j/\delta$.
\end{proof}

\subsection{Remainders on the quadratic length domain}

Even the single term $qx^{-1}=y$ is of order $e^{-\Real T}$ on a fixed left collar and equals one at the right end. We will truncate by rows on the left and by columns on the right. In estimating the error there are two cancellations. On each side the terms of order $<M$ cancel in the equation. In the middle the two sums themselves agree on the entire rectangle $\mu,\nu<M$.

On the contour of Section~\ref{s:cylinders} write $D=(\partial_s,\partial_\theta)$, $\Res(v)=\Delta v+\cR(v)$ with $\cR$ as in \eqref{e:neck:harmonic_equation}. We take $c=2/5$. The estimates below are uniform in the strip containing $T$.

\begin{lemma}\label{l:neck:finite_approximation}
There are $\eta_{\mathrm{app}}>0$ and $C_{\mathrm{app}}<\infty$, depending only on the cylinder and disk estimates, with the following property. If $0<\eta<\eta_{\mathrm{app}}$, then for each $M\in\delta\dN$ one can find $u^{[M]}$ with end values $f_\pm(\xi(T,b),p)$ satisfying
\begin{align}
    \|u^{[M]}-p_*\|_{X_T} &\leq C_{\mathrm{app}}\eta, \notag\\
    \sup_{\gamma_T}\|\Res(u^{[M]})\|_{H^\sigma} &\leq K_M(1+|T|)^{k_M}e^{-cM\Real T}
\end{align}
on $Q(A_M,C)\times\cP'$, for some $A_M>\max\{A,\rho^{-1}\}$, $K_M>0$ and $k_M\in\dN_0$.
\end{lemma}

\begin{proof}
Put $a=\Real T$, $x_0=\Real s$ and
\begin{align}
    u_L^{[M]}=\sum_{\mu<M}q^\mu U_\mu,\quad u_R^{[M]}=\sum_{\nu<M}q^\nu V_\nu,\quad
    \widetilde u^{[M]}=\chi_T u_L^{[M]}+(1-\chi_T)u_R^{[M]},
\end{align}
where $\chi_T=\chi(x_0/a)$ with $\chi$ smooth, equal to one on $[0,9/20]$ and zero on $[11/20,1]$. Use each sum on the support of its cutoff, taking the real disks on the horizontal segments. Since $4/15\leq\ell/a\leq4/9<9/20$, the transition region $\cT$ lies on the middle segment. On this whole segment
\begin{align}
    \max\{|x|,|y|\}\leq e^{-4a/15}<\tfrac14\min\{R,R_c\}.
\end{align}
The lifts $L=-2s$, $L'=-2(T-s)$ agree with the real logarithms at the respective joins. Thus the values and first $s$ derivatives match across each join and \eqref{e:neck:coordinates} holds along the entire middle segment, however often the path winds.

On $\supp\chi_T$ the distance $a-x_0$ from the opposite end controls the whole row. More precisely, for $0<\mu<M$,
\begin{align}\label{e:neck:positive}
    \|q^\mu U_\mu\|_{H^\sigma}+\|D(q^\mu U_\mu)\|_{H^\sigma}\leq K_M(1+|T|)^{k_M}e^{-\mu(a-x_0)}.
\end{align}
To see this, write $k=u+v$, $n=u-v$ and let $N$ bound the pole orders. By Proposition~\ref{p:neck:coefficients} each monomial in this row satisfies
\begin{align}
    q^\mu z^uw^vL^h
      &= y^\mu x^{\mu+k}e^{in\theta}(-2s)^h,
      \qquad \mu+k\geq0,\quad |n|\leq k+2N.
\end{align}
Let $c_{uvh}$ be the corresponding Laurent coefficients of $U_\mu$. The sum over columns $\mu+k\geq d$ satisfies, for $d\geq0$, $|x|\leq R/2$ and $0\leq\mu<M$,
\begin{align}\label{e:neck:radial_tail}
    &\sum_{\mu+k\geq d}(1+|k|+|n|)^{\sigma+1}|c_{uvh}|\,|x|^{\mu+k}\notag\\
    &\quad\leq C_{M,d}|x|^d\sum_{u,v,h}|c_{uvh}|(3R/4)^{k+2N}
        \leq C'_{M,d}(1+|T|)^{k_M}|x|^d.
\end{align}
Here $(2/3)^{k+2N}$ absorbs the polynomial in the first inequality, and the second follows by Cauchy's estimate at $7R/8$ and Proposition~\ref{p:neck:coefficients}. Taking $d=0$ gives \eqref{e:neck:positive} since $|s|\leq3|T|$ and $|y|=e^{-(a-x_0)}$. For $|x|>R/2$ use the trace estimate on the real collar.

By itself \eqref{e:neck:positive} gives only the decay of the first positive row. To see the cancellation in the equation, let us multiply row $\mu$ by $\lambda^{\mu/\delta}$, so that the power of $\lambda$ records the order of each product. Put
\begin{align}
    P(\lambda)=\sum_{\mu<M}\lambda^{\mu/\delta}q^\mu U_\mu,\qquad R_a=e^{c\delta a}.
\end{align}
On $\supp\chi_T$ we have $a-x_0\geq9a/20$, so for $|\lambda|\leq R_a$,
\begin{align}
    |\lambda|^{\mu/\delta}e^{-\mu(a-x_0)}
     &\leq e^{-(9/20-c)\mu a}=e^{-\mu a/20},\notag\\
    \sum_{k=0}^1\|D^k(P(\lambda)-U_0)\|_{H^\sigma}
     &\leq K_M(1+|T|)^{k_M}\sum_{0<\mu<M}e^{-\mu a/20}\notag\\
     &\leq C_M(1+|T|)^{k_M}e^{-\delta a/20}.
\end{align}
For $U_0-p_*$ the left hand side is at most $C_{\mathrm{cap}}\eta$ by \eqref{e:compact_disk_bound}. Take $\eta_{\mathrm{app}}\leq\min\{\eta_c,\epsilon_{\mathrm{cyl}},\rho_*/(4C_{\mathrm{cap}})\}$, then $A_M$ large enough that the last error is below $\rho_*/4$, using $|T|\leq a+Ca^2$. Thus $\cR(P(\lambda))$ is holomorphic and uniformly bounded in $H^\sigma$ for $|\lambda|\leq R_a$.

For $j=l\delta<M$ we now have by \eqref{e:neck:disk_eq},
\begin{align}
    [\lambda^l]\Res(P)=q^j e^{-2s}[q^j]\tau(u_L^{[M]})=0\qquad(l<M/\delta),
\end{align}
also on the middle segment with the chosen lift of $L$. As $\Delta P$ has degree $<M/\delta$ in $\lambda$, Cauchy's estimate gives for $R_a\geq2$,
\begin{align}
    \Delta P(\lambda)&=-\sum_{l<M/\delta}\lambda^l[\lambda^l]\cR(P),\notag\\
    \|\Res(u_L^{[M]})\|_{H^\sigma}
     &=\left\|\sum_{l\geq M/\delta}[\lambda^l]\cR(P)\right\|_{H^\sigma}
     \leq C\sum_{l\geq M/\delta}R_a^{-l}\leq 2Ce^{-cMa}.
\end{align}
The first identity also gives continuity of $\Delta P$ up to the end circle in $H^\sigma$, since only first derivatives occur on the right. The same argument applies on the other disk.

On $\cT$ we have absolute convergence by \eqref{e:neck:radial_tail}. Subtracting entry by entry and using Proposition~\ref{p:neck:coefficients} gives
\begin{align}
    v=u_L^{[M]}-u_R^{[M]}
        =\sum_{\mu<M,\ \nu\geq M}x^\nu y^\mu[U_\mu]_\nu
        -\sum_{\nu<M,\ \mu\geq M}x^\nu y^\mu[V_\nu]_\mu.
\end{align}
On $\cT$ we have $x_0,a-x_0\geq9a/20$. Taking $d=M$ in \eqref{e:neck:radial_tail} we get
\begin{align}
    \|v\|_{H^\sigma}+\|Dv\|_{H^\sigma} \leq K_M(1+|T|)^{k_M}(|x|^M+|y|^M) \leq 2K_M(1+|T|)^{k_M}e^{-9Ma/20}.
\end{align}
Write $\widetilde u=u_R+\chi_T v$, suppressing $[M]$. Since $s_T$ is affine on $\cT$ and $|(\Real s_T)'/s_T'|\leq1$, we have $|\partial_s^k\chi_T|\leq a^{-k}\|\chi^{(k)}\|_\infty$ for $k=1,2$. Computing the error gives
\begin{align}
    \Res(\widetilde u)-\chi_T\Res(u_L)-(1-\chi_T)\Res(u_R)
     &=2(\partial_s\chi_T)v_s+(\partial_s^2\chi_T)v\notag\\
     &\quad+\cR(\widetilde u)-\cR(u_R)\notag\\
     &\quad-\chi_T\bigl(\cR(u_L)-\cR(u_R)\bigr).
\end{align}
By Sobolev multiplication the right hand side is bounded in $H^\sigma$ by $C(\|v\|_{H^\sigma}+\|Dv\|_{H^\sigma})$. This suffices since $9/20>c$.

At either end we have so far prescribed only the Taylor polynomial of degree $m-1$ in $\zeta=Te^{-\beta T}$, where $m=\lceil M/\beta\rceil$. Let $H_T^{\mathrm{err}}$ be the harmonic extension of the missing data. For $h=2r_b|\zeta|/r_\xi<1/2$, by \eqref{e:compact_trace_coeff} and \eqref{e:neck:interpolation_bounds},
\begin{align}
    \|\tr H_T^{\mathrm{err}}\|_{(H^{\sigma+1})^2}
     &\leq\eta\sum_{k\geq m}h^k\leq2\eta h^m,\notag\\
    \|H_T^{\mathrm{err}}\|_{X_T}
     &\leq C\eta h^m\leq C_M\eta |T|^m e^{-m\beta a}.
\end{align}
Increase $A_M$ so that this is below $\rho_*/4$. Adding $H_T^{\mathrm{err}}$ to $\widetilde u^{[M]}$ changes only the nonlinear term, by at most $C\eta h^m$. Thus for $u^{[M]}=\widetilde u^{[M]}+H_T^{\mathrm{err}}$, since $m\beta\geq M$,
\begin{align}\label{e:neck:residual}
    \sup_{\gamma_T}\|\Res(u^{[M]})\|_{H^\sigma}\leq K_M(1+|T|)^{k_M}e^{-cMa}.
\end{align}

For the $X_T$ bound we have to keep the constant independent of $M$. By \eqref{e:compact_disk_bound}, the derivatives of $U_0,V_0$ already carry the weights $e^{-x_0},e^{-(a-x_0)}\leq\beta_T$. For the other terms, including $(\partial_s\chi_T)v$, it suffices to use $\beta_T^{-1}\leq |T|\leq a+Ca^2$. Thus by \eqref{e:neck:positive} and the estimates above,
\begin{align}
    \|u^{[M]}-p_*\|_{X_T}\leq B\eta+C_M(1+a)^{d_M}e^{-c\delta a},
\end{align}
with $B$ independent of $M$. For fixed $\eta$ increase $A_M$ once more, making the last term at most $\eta$. This gives $C_{\mathrm{app}}=B+1$ at every order.
\end{proof}

Since $C_{\mathrm{app}}$ is independent of $M$, the same contraction estimate of Section~\ref{s:cylinders} applies at every order.

\begin{lemma}\label{l:neck:exact_remainder}
There exists $\eta_{\cD}>0$ such that if $\eta<\eta_{\cD}$ then for every $r>0$,
\begin{align}
    \|R_r^{\cD}(T,p,b)\|_{(H^\sigma)^2}=o(e^{-r\Real T})\qquad(\Real T\to\infty)
\end{align}
uniformly on $Q(A_r,C)\times\cP'$ for some $A_r>\max\{A,\rho^{-1}\}$.
\end{lemma}

\begin{proof}
Choose $M\in\delta\dN$ with $cM>r$ and put $h=u^{[M]}-H_T$, $\widetilde W=(h,h_s,h_\theta)$. Use $\eta_{\mathrm{fp}},r_0$ for the radii in Lemma~\ref{l:cylinder:contraction}. By \eqref{e:neck:interpolation_bounds} and Lemma~\ref{l:neck:finite_approximation},
\begin{align}
    \|\widetilde W\|_{X_T}\leq(C_{\mathrm{app}}+C_{\mathrm{int}})\eta\leq r_0
\end{align}
provided $\eta_{\cD}\leq\min\{\eta_{\mathrm{app}},\eta_{\mathrm{fp}},r_0/(C_{\mathrm{app}}+C_{\mathrm{int}})\}$ independently of $M$.
Since $h$ vanishes at both ends and its first derivatives match at the joins, $h=G_T\Delta h$. Indeed the difference has affine mean with zero end values, and $\sinh(mT)\ne0$ rules out the modes $m\geq1$. Consequently
\begin{align}
    \widetilde W-\cT_T(\widetilde W)=\bG_T\bigl(\Delta h+\cR(u^{[M]})\bigr)=\bG_T\Res(u^{[M]}).
\end{align}
By \eqref{e:neck:fixed_point_error}, \eqref{e:Green:bound} and \eqref{e:neck:residual}, with $a=\Real T$,
\begin{align}
    \|u-u^{[M]}\|_{X_T}
     &\leq 2\|\bG_T\Res(u^{[M]})\|_{X_T}
     \leq 2K\|\Res(u^{[M]})\|_{Z_T}\notag\\
     &\leq 2K|T|^2\sup_{\gamma_T}\|\Res(u^{[M]})\|_{H^\sigma}\notag\\
     &\leq K_M(1+|T|)^{k_M+2}e^{-cMa}=o(e^{-ra}).
\end{align}
At the two ends the normal derivatives of $\widetilde u^{[M]}$ give exactly the terms of order $j<M$. Thus by the trace correction in Lemma~\ref{l:neck:finite_approximation} and Proposition~\ref{p:neck:coefficients}, for $m=\lceil M/\beta\rceil$,
\begin{align}
    \|R_r^{\cD}\| &\leq C\|u-u^{[M]}\|_{X_T}+C\|H_T^{\mathrm{err}}\|_{X_T}
     +\sum_{r<j<M}e^{-ja}\|A_j^{\cD}\|\notag\\
     &\leq o(e^{-ra})+C_M|T|^m e^{-m\beta a}+\sum_{r<j<M}C_j |T|^{n_j}e^{-ja}
     =o(e^{-ra}),
\end{align}
since $m\beta\geq M$, $cM>r$ and $|T|\leq a+Ca^2$.
\end{proof}

\subsection{Energy expansion from boundary variation}

Let us integrate the expansion of $\cD$. Along the straight path in Lemma~\ref{l:cylinder:energy} the disk centers may separate even at $\xi=0$, bringing back the $1/T$ term of \eqref{e:scalar_cylinder_energy}. We therefore take a straight line in the coordinates of \eqref{e:center:disk}.

\begin{lemma}\label{l:neck:energy_expansion}
There exists $\eta_0>0$ such that for $\eta<\eta_0$ the energy $\cN$ has an expansion on the same domains as $\cD$, with term of order zero given by \eqref{e:neck:zero_coefficients} and
\begin{align}
    &t^{4j/\delta}A_j^{\cN}\in H^\infty(D_\rho\times\cP';\dC)\qquad(j\in\delta\dN_0), \notag\\
    &R_r^{\cN}=o(e^{-r\Real T})\qquad(\Real T\to\infty).
\end{align}
For every $r>0$ the remainder estimate is uniform on $Q(A_r,C)\times\cP'$.
\end{lemma}

\begin{proof}
Write $\sC(\varphi)=(c_\varphi,\varphi^\perp)$ as in \eqref{e:center:disk}. For each of the two traces $\varphi=f_\pm(\xi,p)$ put
\begin{align}
    \varphi_\lambda=\sC^{-1}\bigl(p_*+\lambda(c_\varphi-p_*), \lambda\varphi^\perp\bigr).
\end{align}
At $\xi=0$ both centers are now $p_*+\lambda(c(p)-p_*)$ for every $\lambda$. On $D_{r_\xi}^d\times P\times D_2$ the pair of traces has norm at most $C_0\eta$ relative to $p_*$, since $\sC$ and its inverse have bounded derivatives on smaller balls. Choose $C_0\eta_0<\eta_{\cD}$.

We may include $\lambda$ among the bounded parameters. Indeed $P\times D_2$ is a ball in the rescaled maximum norm, and the concentric ball of relative radius $\theta$ contains $P'\times[0,1]$ if $\max\{\rad(P')/\rad(P),1/2\}<\theta<1$. Thus one choice of $\rho$ in \eqref{e:neck:corner_inverse} works along the whole path, including the original pair at $\lambda=1$.

Evaluate at $\xi=Tq^\beta b$. By \eqref{e:neck:energy_boundary_form} and Lemma~\ref{l:cylinder:energy},
\begin{align}
    \cN(T,p,b)=\int_0^1 \alpha_T(f_{-,\lambda},f_{+,\lambda})
        [\partial_\lambda f_{-,\lambda},\partial_\lambda f_{+,\lambda}]\dd \lambda.
\end{align}
To expand the integrand $I_\lambda$ put, for $V=(V_-,V_+)$,
\begin{align}
    B_\lambda(\zeta)[V]=\sum_{\pm}\int_{\dS^1} g(f_{\pm,\lambda}(\zeta b,p))
        \bigl(V_\pm,\partial_\lambda f_{\pm,\lambda}(\zeta b,p)\bigr) \dd \theta.
\end{align}
By Cauchy's estimate in $\lambda$ on $D_2$, $\|\partial_\lambda f_{\pm,\lambda}\|_{H^{\sigma+1}}\leq C\eta$ along $[0,1]$. Applying the estimate in $\zeta$ on $|\zeta|<r_\xi/(2r_b)$ gives, for $B_{\lambda,m}=[\zeta^m]B_\lambda$,
\begin{align}
    \sup_{\substack{0\leq\lambda\leq1\\(p,b)\in\cP'}} \|B_{\lambda,m}\|_{((H^\sigma)^2)^*}\leq C\eta(2r_b/r_\xi)^m.
\end{align}
Writing $A_{\ell,\lambda}^{\cD}$ for the coefficients of the normal derivatives along the path, we obtain from $I_\lambda=B_\lambda(Te^{-\beta T})[\cD_\lambda]$
\begin{align}
    [I_\lambda]_j=\sum_{\substack{\ell\in\delta\dN_0,\ m\in\dN_0\\\ell+m\beta=j}}
        t^{-m}B_{\lambda,m}[A_{\ell,\lambda}^{\cD}(t,p,b)].
\end{align}
At $j=0$ the first variation on the two disks gives
\begin{align}
    [I_\lambda]_0=\frac{d}{d\lambda} \bigl(E(u_{f_{-,\lambda}(0,p)})+E(u_{f_{+,\lambda}(0,p)})\bigr).
\end{align}
This holds also for complex traces by holomorphy. Integrating $[I_\lambda]_j$ from zero to one defines $A_j^{\cN}$ and gives \eqref{e:neck:zero_coefficients}, since both disks are constant at $\lambda=0$. The pole order is at most $4\ell/\delta+m\leq4j/\delta$ for every summand, with uniform bounds after clearing poles.

To estimate the remainder, expand $\cD_\lambda$ through order $r$. In the term of order $\ell\leq r$ we need only the Taylor polynomial of $B_\lambda$ through degree $m_\ell-1$, where
\begin{align}
    m_\ell=\lfloor (r-\ell)/\beta\rfloor+1,\qquad \ell+m_\ell\beta>r.
\end{align}
Indeed, putting $a=\Real T$, $\zeta=Te^{-\beta T}$ and $h=2r_b|\zeta|/r_\xi<1/2$, we have
\begin{align}
    \left|I_\lambda-\sum_{j\leq r}q^j[I_\lambda]_j\right|
    &\leq \|B_\lambda(\zeta)\|\|R_{r,\lambda}^{\cD}\|
      +\sum_{\ell\leq r}e^{-\ell a}\|A_{\ell,\lambda}^{\cD}\|
        \sum_{m\geq m_\ell}|\zeta|^m\|B_{\lambda,m}\|\notag\\
    &\leq 2C\eta\left(\|R_{r,\lambda}^{\cD}\|
      +\sum_{\ell\leq r}e^{-\ell a}\|A_{\ell,\lambda}^{\cD}\|h^{m_\ell}\right).
\end{align}
By Lemmas~\ref{l:neck:linear_pole_bound} and~\ref{l:neck:exact_remainder}, integration gives
\begin{align}
    e^{ra}|R_r^{\cN}|
    &\leq o(1)+C_r\sum_{\ell\leq r}|T|^{4\ell/\delta+m_\ell}
        e^{-(\ell+m_\ell\beta-r)a}\longrightarrow0
\end{align}
uniformly on $\cP'$, since $|T|\leq a+Ca^2$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{t:neck_expansion}]
Choose $\eta_0$ and $\rho$ as in Lemma~\ref{l:neck:energy_expansion}. Lemmas~\ref{l:neck:linear_pole_bound} and~\ref{l:neck:exact_remainder} give the result for $\cD$ at $\lambda=1$, and Lemma~\ref{l:neck:energy_expansion} gives it for $\cN$. For each $r$ take the larger of the two thresholds $A_r$.
\end{proof}

\section{Comparison of the two disk centers}\label{s:centers}

Let us compare the image of the middle circle with the center of the disk spanning the left end of the cylinder. Write $p_0=u(T/2,0)$. If we cut $u$ off to $p_0$ near the middle circle and subtract the disk, the difference $w$ vanishes at $s=0$ and tends to $p_0-v(0)$ at infinity.

In particular we cannot assume $w\in L^2$. We will first bound its Dirichlet energy. To recover the constant at infinity we then integrate the equation against $s$. This is where we lose a factor of $T$ in the estimate used in \eqref{e:center:sequence}.

\subsection{The small harmonic disks}

Use Euclidean norms in the target chart and let $D=(\partial_s,\partial_\theta)$, $\Delta=\partial_s^2+\partial_\theta^2$. For a disk $v$ write $\widehat v(s,\theta)=v(e^{-s+i\theta})$ and $p=v(0)$. Fix coordinate domains $\cU\Subset\cU^+$ and $0<\gamma<1$. The constants in the next lemma depend only on these domains, the metric bounds and $\gamma$.

\begin{lemma}\label{l:small_disk}
There are $\epsilon_H,r_H,C_H>0$ with the following property. If $a\in\cU$ and $\|f-a\|_{C^{2,\gamma}}\leq\epsilon\leq\epsilon_H$, then $f$ has a unique harmonic extension $v$ in $B_{r_H}^{C^{2,\gamma}}(a)$. It satisfies
\begin{align}
    \|v-a\|_{C^{2,\gamma}(\overline D_1)}&\leq C_H\epsilon, \notag\\
    |\widehat v(s,\theta)-p|+|D\widehat v(s,\theta)|&\leq C_H\epsilon e^{-s}\;(s\geq0).
\end{align}
\end{lemma}

\begin{proof}
At the constant $a$ the linearization of $(\tau,\tr)$ is the Schauder isomorphism $(\Delta,\tr)$ from $C^{2,\gamma}(\overline D_1)$ to $C^{0,\gamma}(\overline D_1)\times C^{2,\gamma}(\partial D_1)$.
Thus the first estimate follows as in Lemma~\ref{l:cap_analyticity} by the implicit function theorem, uniformly since $\cU\Subset\cU^+$. For $z=e^{-s+i\theta}$ we have
\begin{align}
    |\widehat v(s,\theta)-v(0)|+|D\widehat v(s,\theta)|
        &\leq C|z|\,\|\nabla_z v\|_\infty\leq C\epsilon e^{-s}.
\end{align}
\end{proof}

\subsection{Comparison with the middle circle}

Take concentric coordinate balls $\cU\Subset\cU^+$ with metric bounds on $\cU^+$. Lemma~\ref{l:conformal_neck_decay} gives the following decay with $\alpha=1/2$. Once we have this decay we no longer need conformality.

\begin{theorem}\label{t:centers}
Given $\alpha>0$ and $C_1,C_2,C_3>0$, there are $\epsilon_0,C>0$ depending only on these constants, the target chart and the metric bounds, with the following property. Let $T\geq4$ and suppose $u:[0,T]\times \dS^1\to\cU$ is harmonic with
\begin{align}\label{e:centers:decay}
    |D^k u(s,\theta)|\leq C_k\epsilon\bigl(e^{-\alpha s}+e^{-\alpha(T-s)}\bigr) \qquad(k=1,2,3)
\end{align}
for some $\epsilon\leq\epsilon_0$. Let $v_L,v_R$ be the small harmonic disks with traces $u(0,\cdot),u(T,\cdot)$, respectively. Then for $p_L=v_L(0)$, $p_R=v_R(0)$ and $p_0=u(T/2,0)$ we have
\begin{align}
    |p_L-p_0|+|p_R-p_0|\leq C\epsilon(1+T)e^{-\alpha T/2}.
\end{align}
The same estimate holds for the sum of the two Riemannian distances.
\end{theorem}

\begin{proof}
Put $L=T/2$. By reflection it suffices to estimate $|p_L-p_0|$. By \eqref{e:centers:decay} at $s=0,T$,
\begin{align}
    \|u(s,\cdot)-u(s,0)\|_{C^{2,1/2}}
        \leq C\|\partial_\theta u(s,\cdot)\|_{C^2}\leq C_*\epsilon.
\end{align}
Taking $C_*\epsilon_0\leq\epsilon_H$ gives both disks by Lemma~\ref{l:small_disk}. Write $V=\widehat v_L$.

For $s\leq L$ let $U=p_0+\chi_L(u-p_0)$, where $\chi_L(s)=\chi(s-L)$, $0\leq\chi\leq1$, $\chi=1$ on $(-\infty,-1]$ and $\chi=0$ on $[0,\infty)$. Extend $U$ by $p_0$ for $s\geq L$. Integrating from $(L,0)$ in $I_L=[L-1,L]\times\dS^1$ gives
\begin{align}
    \|u-p_0\|_{C^1(I_L)}\leq C\sup_{I_L}|Du|\leq C\epsilon e^{-\alpha L}.
\end{align}
In particular $|DU|\leq C\epsilon e^{-\alpha s}$. The error $R=\Delta U+\Gamma(U)[DU,DU]$ is supported on $I_L$, where
\begin{align}
    R &=\chi_L''(u-p_0)+2\chi_L'u_s
       +\Gamma(U)[DU,DU]-\chi_L\Gamma(u)[Du,Du], \notag\\
    \|R\|_\infty+\|R\|_2 &\leq C\epsilon e^{-\alpha L}.
\end{align}
Put $w=U-V$ and $\beta=\min\{1,\alpha\}$. By Lemma~\ref{l:small_disk}, $|DV|\leq C\epsilon e^{-s}$. Thus $Dw\in L^2$ and
\begin{align}
    w(0,\theta)=0,\qquad w(s,\theta)=p_0-p_L+O(\epsilon e^{-s})\quad(s\geq L).
\end{align}
Since $w(s,\theta)=\int_0^s w_s(t,\theta)\dd t$, we have
\begin{align}
    \|w(s)\|_{2,\dS^1}^2 &\leq s\|Dw\|_2^2, \notag\\
    \|e^{-\beta s}w\|_2^2 &\leq\|Dw\|_2^2\int_0^\infty s e^{-2\beta s}\dd s=\frac{1}{4\beta^2}\|Dw\|_2^2. \label{e:centers:trace}
\end{align}

For small $\epsilon_0$ both maps lie in the convex chart $\cU^+$. Subtracting the equations gives
\begin{align}
    \Delta w-R &=(\Gamma(V)-\Gamma(U))[DV,DV]-\Gamma(U)[Dw,DU+DV], \notag\\
    |\Delta w-R| &\leq C\epsilon e^{-\beta s}|Dw|+C\epsilon^2 e^{-2\beta s}|w|.
\end{align}
Let us pair this equation with $w$ on $[0,S]\times\dS^1$. For $S\geq L$ we have $w_s(S)=-V_s(S)$, so by \eqref{e:centers:trace}
\begin{align}
    \left|\int_{\dS^1} w(S)\cdot w_s(S)\dd\theta\right|
     &\leq C\epsilon\sqrt S e^{-S}\|Dw\|_2\longrightarrow0,\notag\\
    \|w\|_{L^2(I_L)}^2 &\leq \int_{L-1}^L s\dd s\,\|Dw\|_2^2\leq L\|Dw\|_2^2.
\end{align}
Letting $S\to\infty$ and using the weighted bound in \eqref{e:centers:trace} we obtain
\begin{align}
    \|Dw\|_2^2 &\leq \|R\|_2\|w\|_{L^2(I_L)}
        +C\epsilon\|e^{-\beta s}w\|_2\|Dw\|_2 +C\epsilon^2\|e^{-\beta s}w\|_2^2 \notag\\
    &\leq \sqrt L\|R\|_2\|Dw\|_2 +C(\epsilon/\beta+\epsilon^2/\beta^2)\|Dw\|_2^2.
\end{align}
Choosing $C(\epsilon_0/\beta+\epsilon_0^2/\beta^2)\leq1/2$ gives
\begin{align}
    \|Dw\|_2\leq 2\sqrt L\|R\|_2.
\end{align}

The bound for $\|w(s)\|_{2,\dS^1}$ grows with $s$, so we cannot let $s\to\infty$ in \eqref{e:centers:trace}. For the average of $w$ we may integrate the equation once more. Indeed,
\begin{align}
    \int_0^\infty\!\!\int_{\dS^1}s|\Delta w-R|\dd \theta\dd s &\leq C\epsilon\|se^{-\beta s}\|_2
          \bigl(\|Dw\|_2+\epsilon\|e^{-\beta s}w\|_2\bigr) \notag\\
    &\leq C\epsilon\left(\frac{\pi}{2\beta^3}\right)^{1/2}
            \left(1+\frac{\epsilon}{2\beta}\right)\|Dw\|_2.
\end{align}
Thus $s\Delta w\in L^1$ since $R$ has compact support. Integrating by parts, using $w(0,\theta)=0$ and $S|w_s(S,\theta)|\leq C\epsilon S e^{-S}$ for $S\geq L$, gives
\begin{align}
    \int_0^\infty\!\!\int_{\dS^1}s\Delta w\dd \theta\dd s
        &=\lim_{S\to\infty}\int_{\dS^1}[sw_s-w]_{s=0}^{s=S}\dd\theta
        =2\pi(p_L-p_0).
\end{align}
Combining the last two estimates, we get
\begin{align}
    2\pi|p_L-p_0|
     &\leq \int_{I_L}s|R|\dd \theta\dd s+C_\beta\epsilon\|Dw\|_2 \notag\\
     &\leq (\sqrt{2\pi}\,L+2C_\beta\epsilon\sqrt L)\|R\|_2
     \leq C_\beta L\epsilon e^{-\alpha L}.
\end{align}
Reflection $s\mapsto T-s$ gives the bound for $p_R$. The straight segments from $p_0$ to the centers lie in $\cU^+$, so
\begin{align}
    d_N(p_i,p_0)\leq \left(\sup_{\cU^+}\|g\|_{\mathrm{op}}\right)^{1/2}|p_i-p_0|\;(i=L,R).
\end{align}
\end{proof}

For the conformal cylinders in Lemma~\ref{l:conformal_neck_decay} we take $\alpha=1/2$. Comparing the two centers through $p_0$ and rescaling gives \eqref{e:center:sequence}.

\section{Curve selection and the gradient estimate}\label{s:gradient}

Let us return to the reduced energy $e(T,p)$. In Section~\ref{s:completion} we needed the following fact. If the set
\begin{align}
    \{(T,p):de(T,p)=0,\quad e(T,p)\ne E_*\}
\end{align}
contains a sequence with $\min_i T_i\to\infty$ and $p\to0$, it contains a curve with the same limits. We have no control on the relative sizes of the $T_i$.

\subsection{Curve selection at infinity}

As in Section~\ref{s:completion} write $X=(X_1,\ldots,X_n)$ for the lengths, $n\geq1$. Let $\sG$ be a finite collection of functions $G(X,u)$ having compatible expansions as in Definition~\ref{d:compatible} and real on real arguments.
Take a common domain $Q(A',C')^n$ with $A'>A$, $0<C'<C$. For each $G$ restrict $u$ to a closed real box in the interior of its parameter domain. The box and $\delta_G$ may depend on $G$.

In eliminating even one bounded variable we may have to introduce inequalities. Recall, for instance, that $b^2=G(X,p)$ has a solution in $[-1,1]$ precisely when $0\leq G(X,p)\leq1$. We consider finite systems $\cS(X,p)$ of equations and inequalities formed using the $G$, the field operations and restricted real-analytic functions.
Here a restricted real-analytic function is analytic near a closed box and extended by zero from that box. We allow Boolean combinations and quantifiers over bounded boxes. Write $p$ for the free bounded variables and fix a polydisk $P\subset\dC^d$ for them.
The arguments $u$ of an individual $G$ may also involve quantified variables. We include in $\cS$ all domain restrictions on the $G$, the nonvanishing of denominators and the conditions
\begin{align}
    X\in(A',\infty)^n,\qquad p\in P'\cap\dR^d,
\end{align}
where $P'\Subset P$ is a smaller polydisk.

\begin{theorem}\label{t:curve_selection}
Suppose $\cS$ has a sequence of solutions $(X^{(m)},p_m)$ with
\begin{align}
    \min_i X_i^{(m)}\longrightarrow\infty,\qquad p_m\longrightarrow p_0.
\end{align}
Then there is a real-analytic curve of solutions $\gamma(s)=(X(s),p(s))$, $s>s_0$, such that
\begin{align}
    \min_i X_i(s)\longrightarrow\infty,\qquad p(s)\longrightarrow p_0 \qquad\text{as }s\to\infty.
\end{align}
Moreover, we may choose $\gamma$ so that each of its coordinates is monotone.
\end{theorem}

In Corollary~\ref{c:critical_value} a differentiable curve in $dF=0$, $F\ne A_0(p_0)$ sufficed. Let us give an application where we also need the monotonicity. In fact, as we will see in Section~\ref{s:selection_proof}, we can make any prescribed finite list of scalar expressions in the free variables of $\cS$ monotone along $\gamma$ for large $s$.

\subsection{A gradient estimate uniform in the neck lengths}

For two spheres Rupflin \cite[Sections~3--5]{RupflinLow2025} studied how the energy varies with the gluing parameters. On a tree, lengthening all the necks at unit speed may lead to cancellation in the first variation.

For $F$ as in Definition~\ref{d:compatible}, Proposition~\ref{p:partial_limits} gives $|X_i\partial_{X_i}F|\leq C/X_i$. Thus the derivative decays exponentially in $\log X_i$. For the reduced energy we already have exponential decay in $X_i$. Accordingly, for each $i$ we allow either choice
\begin{align}
    x_i&=\log X_i, & D_i&=X_i\partial_{X_i}, \notag\\
    x_i&=c_iX_i,   & D_i&=c_i^{-1}\partial_{X_i},
\end{align}
where $c_i>0$ is fixed. In both cases $D_i=\partial_{x_i}$ with $p$ and the other lengths held fixed. We assume that
\begin{align}\label{e:decay_in_x}
    |D_i F|\leq M e^{-x_i}.
\end{align}
For the reduced energy we will take $x_i=cT_i$ with $0<c<1/8$, see \eqref{e:length_decay_unweighted}.

Fix $E_*\in\dR$ and set $f=F-E_*$. To decrease $|f|$ we may lengthen just the necks for which $D_i|f|<0$. Thus for $f\ne0$ put
\begin{align}\label{e:decreasing_lengths}
    \cD_x f:=\max_{I\subset\{1,\ldots,n\}}\left(-\sum_{i\in I}D_i|f|\right)=\sum_{i=1}^n[-\sgn(f)D_i F]_+,
\end{align}
where $[b]_+=\max\{b,0\}$. At $f=0$ we set $\cD_x f=0$.

Let us first consider one length $x$ with no parameter $p$. Suppose $f(x)\to0$ and $L\cD_x f<|f|$ for all $x\geq x_0$ and some $L>1$. Then $f$ does not vanish there and
\begin{align}
    -(\log|f|)'&\leq\frac{\cD_x f}{|f|}<\frac1L.\label{e:one_length_log}
\end{align}
Integrating \eqref{e:one_length_log} from $x_0$ to $x$ and \eqref{e:decay_in_x} from $x$ to infinity gives
\begin{align}\label{e:one_length_contradiction}
    0<|f(x_0)|e^{-(x-x_0)/L}\leq |f(x)| \leq\int_x^\infty |F'(t)|\dd t\leq Me^{-x},
\end{align}
which is impossible for large $x$ since $L>1$. On the curve given by Theorem~\ref{t:curve_selection} the lengths need not be comparable. We stop when $|f|$ first reaches $e^{-H}$ and compare each length separately with $H$.

To control the variation in $p$ we use the limiting function $A_0(p)=\lim_{\min_i X_i\to\infty}F(X,p)$. On a compact box $B\Subset P\cap\dR^d$ we assume that for some $a>0$,
\begin{align}\label{e:terminal_linear_gradient}
    \|\nabla A_0(p)\|_1\geq a|A_0(p)-E_*|\;(p\in B).
\end{align}
If $p_0$ is a critical point of $A_0$ and $E_*=A_0(p_0)$, then for any given $a>0$ we can take $B$ sufficiently small about $p_0$ by \eqref{e:Loj_linear}.

\begin{theorem}\label{t:gradient}
Let $F$ have compatible expansions as in Definition~\ref{d:compatible} and be real on real arguments. Suppose \eqref{e:terminal_linear_gradient} holds on $B$ and \eqref{e:decay_in_x} holds for $p\in B$ and all lengths sufficiently large.
Given $L>1$ and $\kappa>a^{-1}$, there is $R>A$ depending only on $F,B,E_*$, the choice of coordinates and the constants in the assumptions, including $L,\kappa$, such that for $\min_iX_i>R$ and $p\in B$,
\begin{align}\label{e:gradient}
    |f|\leq\max\bigl\{L\cD_x f,\ \kappa\|\nabla_p F\|_1\bigr\}.
\end{align}
\end{theorem}

\begin{proof}
For $n=0$ the estimate follows from \eqref{e:terminal_linear_gradient}. Suppose it fails for $n\geq1$. By compactness we can find $z_m=(X^{(m)},p_m)$ with $\min_i X_i^{(m)}\to\infty$ and $p_m\to p_*$ in $B$ such that at each $z_m$,
\begin{align}\label{e:gradient:strict}
    \max\{L\cD_x f,\ \kappa\|\nabla_pF\|_1\}<|f|.
\end{align}
Wherever \eqref{e:gradient:strict} holds, $f\ne0$ and we have
\begin{align}
    r_i=\frac{[-\sgn(f)D_iF]_+}{|f|},\quad \sum_i r_i<L^{-1}.
\end{align}
For $x_i'\geq0$ the lengths contribute at most $\sum_i r_ix_i'$ to $(-\log|f|)'$. Estimating this by $L^{-1}\max_i x_i'$ would leave us to integrate a maximum which may switch from one neck to another.

To integrate in each $x_i$ separately, let us bound the $r_i$ before choosing the curve. Pass to a further subsequence with $r_i(z_m)\to\ell_i$ and $\sgn f(z_m)=\sigma$. Since $\sum_i\ell_i\leq L^{-1}$ we can take
\begin{align}\label{e:gradient:eta}
    \eta_i=\ell_i+\frac{1-L^{-1}}{2n},\quad \sum_i\eta_i\leq\tfrac12(1+L^{-1})<1.
\end{align}
For all large $m$ the points $z_m$ satisfy
\begin{align}
    p\in B,\quad \kappa\|\nabla_pF\|_1<\sigma f,\quad
    -\sigma\partial_{X_i}F<\eta_i\sigma f
    \begin{cases}
        X_i^{-1}& (x_i=\log X_i),\\
        c_i& (x_i=c_iX_i).
    \end{cases}
\end{align}
We wrote $r_i<\eta_i$ in terms of $F$, its derivatives and $X_i^{-1}$, so that no logarithm enters the system. By Lemma~\ref{l:compatible_derivatives} we can apply Theorem~\ref{t:curve_selection} to these inequalities. We get a curve $\gamma=(X,p)$ with $p\to p_*$ and $\min_i X_i\to\infty$ along which $\sigma f>0$ and $r_i<\eta_i$.
Choose $s_1$ large enough that \eqref{e:decay_in_x} holds for $s\geq s_1$. Each coordinate of $\gamma$ is monotone, so
\begin{align}\label{e:monotone_coordinates}
    x_i'\geq0,\qquad \int_{s_1}^\infty\|p'(t)\|_1\dd t=\|p_*-p(s_1)\|_1.
\end{align}

Along $\gamma$ we have $(F,\nabla_pF)\to(A_0,\nabla A_0)(p_*)$ by \eqref{e:partial_limit_estimate}. Letting $s\to\infty$ in $\kappa\|\nabla_p F\|_1<|f|$ and using \eqref{e:terminal_linear_gradient} gives
\begin{align}
    a|A_0(p_*)-E_*|\leq\|\nabla A_0(p_*)\|_1 \leq\kappa^{-1}|A_0(p_*)-E_*|.
\end{align}
Since $a>\kappa^{-1}$, we have $A_0(p_*)=E_*$. Thus $h=-\log|f\circ\gamma|\to\infty$ and
\begin{align}
    h' &=-\frac{\langle\nabla_pF,p'\rangle}{f} -\sum_i\frac{D_iF}{f}\,x_i' \notag\\
    &\leq\kappa^{-1}\|p'\|_1+\sum_i r_i x_i'. \label{e:gradient:log}
\end{align}
The first term is integrable by \eqref{e:monotone_coordinates}. For the others fix $H>\max\{h(s_1),\max_i x_i(s_1)\}$ and stop at the first $s_H>s_1$ with $h(s_H)=H$. Up to this time $|f|\geq e^{-H}$ and \eqref{e:decay_in_x} gives
\begin{align}\label{e:gradient:ratio}
    r_i(t)\leq\min\{\eta_i,M e^{h(t)-x_i(t)}\}\leq\min\{\eta_i,M e^{H-x_i(t)}\}.
\end{align}
We use $\eta_i$ up to $x_i=H$. Beyond $H$ the whole contribution is at most $M$, however far $x_i$ travels. Indeed $x_i'\geq0$, so
\begin{align}
    \int_{s_1}^{s_H} r_i(t)x_i'(t)\dd t &\leq\int_{x_i(s_1)}^H\eta_i\dd x +M\int_H^\infty e^{H-x}\dd x \notag\\
    &=\eta_i(H-x_i(s_1))+M.
\end{align}
Summing and integrating \eqref{e:gradient:log} gives
\begin{align}
    H-h(s_1)\leq \kappa^{-1}\|p_*-p(s_1)\|_1 +\sum_i\bigl(\eta_i(H-x_i(s_1))+M\bigr).
\end{align}
Dividing by $H$ and letting $H\to\infty$ gives $1\leq\sum_i\eta_i$, contrary to \eqref{e:gradient:eta}.
\end{proof}

Let us see why we allowed a logarithmic change of variables. Even for an expansion with only the term of order zero, $T\partial_T$ cannot in general be replaced by $\partial_T$. Take $F(T,p)=p^2(p-T^{-1})^2$ in Definition~\ref{d:compatible}. At $p=1/(2T)$ we have
\begin{align}
    \partial_p F=0,\ \frac{F}{|\partial_T F|}=\frac{1/(16T^4)}{1/(4T^5)}=\frac{T}{4}.
\end{align}
For the reduced energy the term of order zero is independent of $1/T_i$. This is where we can use $\partial_{T_i}$ directly. Denote \eqref{e:decreasing_lengths} in the $T_i$ variables by $\cD_T$. The constant $8$ below comes from the choice $d_i=T_i e^{-T_i/8}b_i$.

\begin{corollary}\label{c:unweighted_reduced}
Let $e$ be the reduced energy of Theorem~\ref{t:reduction} and put $f=e-\sum_v E(\omega_v)$. Given $L>8$ and $\epsilon>0$, there are $r,R>0$ depending on the fixed tree, the reduction, $L$ and $\epsilon$ such that for real $p\in B_r(0)$ and $\min_i T_i>R$,
\begin{align}\label{e:unweighted_reduced}
    |f|\leq\max\bigl\{L\cD_T f,\ \epsilon\|\nabla_pe\|_1\bigr\}.
\end{align}
\end{corollary}

\begin{proof}
Take $a>\epsilon^{-1}$. By \eqref{e:reduction:limit} and \eqref{e:Loj_linear}, \eqref{e:terminal_linear_gradient} holds on a small closed box about $0$. For $S=\{i\}$, $e^S$ is independent of $T_i$ and only $T_i$ occurs on the right of \eqref{e:reduction:exponential_comparison}.
Fix $L^{-1}<c<\delta=1/8$. For large real $T_i$, Cauchy's estimate applied to $e-e^S$ gives
\begin{align}
    |\partial_{T_i}e| &\leq \sup_{|z-T_i|=1}|e(T_1,\ldots,z,\ldots,T_n,p)-e^S| \notag\\
    &\leq C(2+T_i)^4e^{-\delta(T_i-1)}\leq M_c e^{-cT_i}. \label{e:length_decay_unweighted}
\end{align}
The strict inequality $c<\delta$ allows us to absorb the polynomial. For $x_i=cT_i$ we have $|D_ie|\leq c^{-1}M_c e^{-x_i}$ and $\cD_x f=c^{-1}\cD_T f$. Apply Theorem~\ref{t:gradient} with $cL>1$ and $\kappa=\epsilon$.
\end{proof}

\begin{remark}
Suppose $f\ne0$ and $\epsilon\|\nabla_pe\|_1<|f|$. If we lengthen the necks in $I=\{i:\partial_{T_i}|f|<0\}$ at unit speed and leave the others fixed, then
\begin{align}
    \left.\frac{d}{dt}\right|_{t=0}|f(T+t\mathbf1_I,p)|
        =\sum_{i\in I}\partial_{T_i}|f| =-\cD_T f\leq -L^{-1}|f(T,p)|,
\end{align}
where $\mathbf1_I$ is the indicator vector of $I$. To see what can happen if we lengthen all the necks together, take $F=e^{-X_1}-e^{-2X_2}$. Along $X_1=2X_2-\log 2$ we have
\begin{align}
    (\partial_{X_1}+\partial_{X_2})F=0,\ F=e^{-2X_2}>0.
\end{align}
A bound in terms of the tension field would also require estimates for the induced variations of the maps.
\end{remark}

To see why the argument requires $L>1$ in Theorem~\ref{t:gradient} and $L>8$ in Corollary~\ref{c:unweighted_reduced}, observe that for $X>8$,
\begin{align}
    F=X^{-1}-X^{-2} &\quad\Longrightarrow\quad |F|/|XF'|=(X-1)/(X-2)>1, \notag\\
    F=Xe^{-X/8} &\quad\Longrightarrow\quad |F|/|F'|=(1/8-1/X)^{-1}>8.
\end{align}
Thus even a polynomial factor in \eqref{e:length_decay_unweighted} can prevent us from taking the endpoint. Whether $8$ is sharp for harmonic spheres is a separate question.

\subsection{Decomposition of the length variables}

Let us return to Theorem~\ref{t:curve_selection}. It is tempting to put $q=e^{-X}$ and use ordinary analytic curve selection at $q=0$. Already the term $X^m e^{-jX}=q^j(-\log q)^m$, $m,j$ positive integers, fails to be analytic there.
Related questions of selection and elimination arise for transition maps of planar analytic vector fields and for generalized power series, see \cite{KaiserRolinSpeissegger,RolinServi}. In one variable, fields of differentiable germs determined by their expansions were constructed in \cite{Speissegger,GalalKaiserSpeissegger}.

To compare $e^{-aX}$ and $e^{-bX}$ we need to know which linear combinations of the lengths stay bounded. As before, $u\gg v$ means $v/u\to0$.

\begin{lemma}\label{l:length_decomposition}
Let $X^{(m)}\in(0,\infty)^n$ with $\min_i X_i^{(m)}\to\infty$. After passing to a subsequence we can write
\begin{align}\label{e:length_decomposition}
    X=\bA\tau+b,\qquad \tau_1\gg\cdots\gg\tau_r\longrightarrow\infty,\qquad |b|\leq C,
\end{align}
where $1\leq r\leq n$ and $\bA=(a_{ij})$ is a fixed $n\times r$ matrix with $a_{ij}\geq0$ and $\sum_j a_{ij}>0$ for each $i$.
\end{lemma}

\begin{proof}
Start with $Y=X$. If $Y$ is unbounded, pass to a subsequence on which $M=\max_iY_i\to\infty$ and $Y/M\to a$. We have $a\geq0$, $\max_i a_i=1$. Subtracting $Ma$ would give an error $o(M)$ of either sign. To keep all coordinates nonnegative we take
\begin{align}
    \tau=\min_{a_i>0}Y_i/a_i,\quad Y'=Y-\tau a\geq0,\quad \tau/M\to1,\quad Y'/M\to0.
\end{align}
Indeed $Y_i/(Ma_i)\to1$ whenever $a_i>0$. Passing to a subsequence fixes a minimizing index. Thus one more coordinate vanishes identically, and the next scale is at most $\max_iY'_i=o(\tau)$. Repeating with $Y'$ gives in at most $n$ steps the columns $a$ of $\bA$ and a bounded remainder $b$. No row vanishes since every $X_i\to\infty$.
\end{proof}

For a fixed row vector $a$, \eqref{e:length_decomposition} now gives $aX=O(1)$ if and only if $a\bA=0$. Otherwise the first nonzero entry of $a\bA$ gives the eventual sign of $aX$.

For instance, if $X_1=m^2$ and $X_2=m^2+m$, then
\begin{align}\label{e:two_scales}
    \binom{X_1}{X_2}=
    \begin{pmatrix}
        1&0\\
        1&1
    \end{pmatrix}\binom{m^2}{m}.
\end{align}
Here $X_2/X_1\to1$ but $e^{-X_2}/e^{-X_1}=e^{-m}$ involves the slower scale $m$. Even the bounded shift in \eqref{e:length_decomposition} matters. For $R=e^V+O(1)$ it determines the sign of $1/R-e^{-V}=(e^V-R)/(Re^V)$, see Section~\ref{s:extension}.

\section{Expansions along curves}\label{s:hierarchies}

Suppose first that the lengths are given functions of $u$. For instance, take the two lengths $u$ and $u+\log u$ and consider
\begin{align}
    p e^{-u}-e^{-(u+\log u)}=0.
\end{align}
For fixed $p$ there is at most one solution. If we allow $p$ to vary, dividing by $e^{-u}$ gives $p=e^{-\log u}$ for every $u>0$. Thus a coefficient in the expansion in $e^{-u}$ may itself have an expansion in a slower variable.

Given solutions $(u_i,p_i)$ with $u_i\to\infty$ and $p_i$ bounded, we would like to solve for $p=p(u)$ for all large $u$. Once $p$ is eliminated, each function of $u$ will either vanish identically or have a sign determined by its first nonzero coefficient. For the elimination we need Weierstrass division with a radius independent of the dividend. See Theorems~\ref{t:curve:division} and~\ref{t:curve:analytic}.

We identify functions agreeing for all large $u$. Throughout, the polydisks in the bounded parameters are fixed.

\subsection{Complex domains and uniqueness}

Vanishing of the expansion gives decay faster than every exponential on the real axis. We need domains wide enough for uniqueness which still allow the changes of variables below.

Write $\Pi_a=\{z\in\dC:\Real z>a\}$ and let $\log_j$ denote the $j$-fold iterate of the principal logarithm. Put $R_0=2$ and $R_{j+1}=e^{R_j}$. For $k\geq1$, $p>1$ and $x>R_k$, set
\begin{align}\label{e:log_domains}
    B_{k,p}(x)=\left(\prod_{j=1}^{k-1}\log_j x\right)(\log_k x)^p.
\end{align}
For $b>0$ and $A\geq R_k$ we consider the domains
\begin{align}\label{e:logarithmic_horn}
    \cH_{k,p,b,A}=\{x+iy\in\dC:x>A,\ |y|<b x B_{k,p}(x)\}.
\end{align}
We call any smaller domain of this form a restriction of $\cH=\cH_{k,p,b,A}$.

\begin{lemma}\label{l:iterated_common_domains}
Given $\cH_i=\cH_{k_i,p_i,b_i,A_i}$, $1\leq i\leq n$, and an integer $K>\max_i k_i$, we have for all sufficiently large $A_*\geq R_K$,
\begin{align}
    \cH_{K,2,1,A_*}\subset\bigcap_{i=1}^n\cH_i.
\end{align}
Moreover, given $\cH_{k,p,b,A}$ and $C>0$ we have for all sufficiently large $A_C\geq A$,
\begin{align}
    \cH_{k,p,b,A_C}\subset Q(A,C).
\end{align}
\end{lemma}

\begin{proof}
Both assertions follow from \eqref{e:logarithmic_horn}, since for $K>k_i$ and $p_i>1$,
\begin{align}
    \frac{B_{K,2}(x)}{B_{k_i,p_i}(x)}
    =\frac{(\log_K x)^2\prod_{k_i<j<K}\log_j x}
    {(\log_{k_i} x)^{p_i-1}}\longrightarrow0,
    \qquad \frac{bB_{k,p}(x)}{x}\longrightarrow0.
\end{align}
\end{proof}

For uniqueness we map a half-plane into $\cH$ preserving linear growth on the real axis.

\begin{lemma}\label{l:halfplane}
Given $\cH$ as in \eqref{e:logarithmic_horn}, there are $a=a(k,p,b,A)\geq A$ and $f\in\cO(\Pi_a)$ with
\begin{align}
    f(\Pi_a)\subset\cH,\qquad x\leq f(x)\leq 2x\quad(x>a).
\end{align}
\end{lemma}

\begin{proof}
Put $B=B_{k,p}$ and $t_0=R_k$. For $w$ near the imaginary axis we would like to increase $\Real w$ by order $|w|/B(|w|)$. On $\Pi_0$ let
\begin{align}
    g(w)=\int_{t_0}^\infty\frac{w}{w+t}\frac{\dd t}{B(t)}.
\end{align}
Since $|w+t|\geq\max\{|w|,t\}$ and
\begin{align}
    \int_{t_0}^\infty\frac{\dd t}{tB(t)}=\frac{(\log_k t_0)^{1-p}}{p-1}<\infty,
\end{align}
$g$ is holomorphic and $g(w)=o(|w|)$ uniformly by dominated convergence. On the other hand, writing $r=|w|$, we have for $r>t_0$
\begin{align}
    \Real g(w)&=\int_{t_0}^\infty\frac{r^2+t\Real w}{|w+t|^2}\frac{\dd t}{B(t)}
    \geq\int_r^{2r}\frac{\dd t}{9B(t)}
    \geq\frac{r}{9B(2r)}.
\end{align}
Fix $\lambda>72/b$ and put $f(w)=w+\lambda g(w)$. For $r$ large, $\Real f(w)\geq\Real w+q$ with $q=\lambda r/(18B(r))$. Since $\log q\sim\log r$ we have $B(q)\sim B(r)$, and hence
\begin{align}
    b\Real f(w)B(\Real f(w))\geq bqB(q)\geq b\lambda r/36>2r\geq|f(w)|.
\end{align}
Thus $f(\Pi_a)\subset\cH$ for $a$ large. On the real axis $0<g(x)=o(x)$.
\end{proof}

\begin{lemma}\label{l:horn_uniqueness}
Let $F\in H^\infty(\cH)$. If
\begin{align}
    \lim_{x\to\infty}e^{Nx}|F(x)|=0\qquad\text{for all }N>0,
\end{align}
then $F\equiv0$.
\end{lemma}

\begin{proof}
For $f$ given by Lemma~\ref{l:halfplane} put $G(w)=F(f(a+1+w))$. Then $G$ is bounded on $\Pi_{-1}$. Since $f(x)\geq x$, $G_N(w)=e^{Nw}G(w)$ is bounded on both the positive real and the imaginary axes. Its growth is at most $O(e^{N|w|})$, so Phragm\'en--Lindel\"of in the two right quadrants gives $M_N=\|G_N\|_{\Pi_0}<\infty$, as in Lemma~24.37(2) of \cite{IlyashenkoYakovenko2008}.

To remove the dependence on $N$, use $|G_N(iy)|=|G(iy)|$ and the maximum principle on the right half-disk of radius $R$ to get
\begin{align}
    \frac{|G_N(w)|}{|1+\epsilon w|}\leq\max\left\{\sup_{y\in\dR}|G(iy)|,\frac{M_N}{\epsilon R}\right\}
    \qquad(\epsilon>0).
\end{align}
Let first $R\to\infty$ and then $\epsilon\downarrow0$. Thus $|G(w)|\leq e^{-N\Real w}\|G\|_\infty$ on $\Pi_0$ for every $N$, and the lemma follows by the identity theorem.
\end{proof}

\subsection{Ordered variables and expansions}

For $x_0=u$ and $x_1=\log u$, given $\cH_1$ we have $\log(\cH_0)\subset\cH_1$ after restriction, since $|\Imag\log x_0|<\pi/2$ and $\Real\log x_0\to\infty$.
Moreover $|x_0|=O((\Real x_0)^2)$ by Lemma~\ref{l:iterated_common_domains}. Hence $\Real x_1=o(\Real x_0)$ and $|e^{-\epsilon x_0}|=o(|e^{-x_1}|)$ for every $\epsilon>0$.

\begin{definition}\label{d:admissible}
Let $\Phi=(\phi_0,\ldots,\phi_L)$ be real analytic on $(a,\infty)$ with
\begin{align}
    \phi_0\gg\phi_1\gg\cdots\gg\phi_L\gg1,\qquad \phi_j'(u)>0\quad(0\leq j\leq L).
\end{align}
Write $x_j=\phi_j(u)$. We say that $\Phi$ is admissible if, given $j<L$ and domains $\cH_{j+1},\ldots,\cH_L$, we can choose a domain $\cH_j$ on which the changes of variables
\begin{align}
    x_\ell=\tau_{j\ell}(x_j),\qquad \tau_{j\ell}=\phi_\ell\circ\phi_j^{-1},\quad j<\ell\leq L,
\end{align}
extend holomorphically with $\tau_{j\ell}(\cH_j)\subset\cH_\ell$ and
\begin{align}\label{e:curve:domains}
    \inf_{\cH_j\cap \Pi_A}\Real\tau_{j\ell}(z)\longrightarrow\infty,\qquad
    \sup_{\cH_j\cap \Pi_A}\frac{\Real\tau_{j\ell}(z)}{\Real z}\longrightarrow0
    \qquad(A\to\infty).
\end{align}
\end{definition}

Fix an admissible $\Phi$. In expanding in $x_j$ we allow dependence on slower variables, starting with constant coefficients at $j=L$. On $\Omega$ write
\begin{align}
    R=o(e^{-s\Real z})\quad\Longleftrightarrow\quad \lim_{A\to\infty}\sup_{z\in\Omega\cap \Pi_A} e^{s\Real z}\|R(z)\|=0.
\end{align}

\begin{definition}\label{d:expansion_space}
For a complex Banach space $E$ put $\sH_{L+1}^\Phi(E)=E$. For $0\leq j\leq L$ we say $f\in\sH_j^\Phi(E)$ if $f$ is holomorphic on some $\cH_j$, $\|f(x_j)\|\leq Ce^{C\Real x_j}$ there, and
\begin{align}\label{e:curve:expansion}
    f\sim\sum_{\lambda\in\la}a_\lambda e^{-\lambda x_j},\qquad a_\lambda\in\sH_{j+1}^\Phi(E).
\end{align}
Here $\la\subset\dR$ consists of the rates with $a_\lambda\ne0$. We require
\begin{align}
    \#\{\lambda\in\la:\lambda\leq s\}<\infty\qquad(s\in\dR),
\end{align}
and, for each $s\in\dR$, a restriction $\cH_{j,s}$ of $\cH_j$ on which all the terms with $\lambda\leq s$ are defined and
\begin{align}\label{e:curve:remainder}
    \left\|f-\sum_{\lambda\leq s}a_\lambda e^{-\lambda x_j}\right\|=o(e^{-s\Real x_j}).
\end{align}
For $j<L$ we evaluate $a_\lambda$ at $x_{j+1}=\tau_{j,j+1}(x_j)$. We omit $\Phi$ from the notation when it is fixed.
\end{definition}

Notice that $\cH_{j,s}$ may depend on $s$. For $E=H^\infty(D)$ the same polydisk $D$ must work at every order and every level.

We have $\sH_{j+1}(E)\subset\sH_j(E)$ by taking just rate zero. Indeed for $s<0$ the growth bound at level $j+1$ and \eqref{e:curve:domains} give \eqref{e:curve:remainder}.

\begin{lemma}\label{l:curve:leading}
The expansion \eqref{e:curve:expansion} of $f\in\sH_j(E)$ is unique and determines $f$. Moreover, if $f\ne0$, then for some $\lambda_j,\ldots,\lambda_L\in\dR$ and $0\ne v\in E$ we have on a restriction $\cH_j$,
\begin{align}\label{e:curve:leading}
    m=\exp\left(-\sum_{\ell=j}^L\lambda_\ell\phi_\ell\right),\qquad \lim_{A\to\infty}\sup_{\cH_j\cap \Pi_A}\|f/m-v\|=0.
\end{align}
For every continuous multilinear $T:E_1\times\cdots\times E_r\to Z$,
\begin{align}
    T(\sH_j(E_1),\ldots,\sH_j(E_r))\subset\sH_j(Z).
\end{align}
\end{lemma}

\begin{proof}
We argue by downward induction. Suppose first that all coefficients vanish. Although the domain in \eqref{e:curve:remainder} depends on $s$, on the real axis we have
\begin{align}
    \|f(x)\|=o(e^{-sx})\qquad\text{for every }s>0.
\end{align}
For $C$ large, $e^{-Cx_j}f$ is bounded on the original $\cH_j$. Applying Lemma~\ref{l:horn_uniqueness} to $\ell(e^{-Cx_j}f)$ for each $\ell\in E^*$ gives $f=0$.

Otherwise let $\lambda_*$ be the least rate. By induction $a_{\lambda_*}/m_*\to v\ne0$ for a monomial $m_*$ in the slower variables, with $m_*=1$ if $j=L$. As $m_*$ may tend to zero, we estimate the remainder through a slightly higher order $s>\lambda_*$, still below all other rates. Writing $x=\Real x_j$, we have by \eqref{e:curve:domains} and \eqref{e:curve:remainder} on a common restriction,
\begin{align}
    \log|m_*|&=-\sum_{\ell>j}\lambda_\ell\Real\tau_{j\ell}(x_j)=o(x), \notag\\
    \left\|\frac{f}{e^{-\lambda_*x_j}m_*}-\frac{a_{\lambda_*}}{m_*}\right\|
    &=o\!\left(e^{-(s-\lambda_*)x}/|m_*|\right)\longrightarrow0.
\end{align}
This proves \eqref{e:curve:leading}. Applied to the difference of two expansions of $f$ it rules out a first nonzero coefficient.

For a multilinear $T$, choose $C>0$ so that each $f_i=O(e^{Cx})$ and all rates are $\geq-C$. Given $s$, write $f_i=P_i+R_i$ by truncating at $S>\max\{0,s+(r-1)C\}$. Then $P_i=O(e^{Cx})$ and
\begin{align}
    &\|T(f_1,\ldots,f_r)-T(P_1,\ldots,P_r)\| \notag\\
    &\quad\leq\sum_i\|T(P_1,\ldots,P_{i-1},R_i,f_{i+1},\ldots,f_r)\|
    \leq C_T e^{(r-1)Cx}\sum_i\|R_i\|=o(e^{-sx}).
\end{align}
In expanding $T(P_1,\ldots,P_r)$ the terms of rate $\lambda>s$ are $O(e^{-\lambda x+o(x)})$. If $\sum_i\lambda_i=\lambda\leq s$, then each $\lambda_i\leq s+(r-1)C<S$. Thus by induction the coefficient is independent of the truncation and is given by
\begin{align}
    c_\lambda=\sum_{\lambda_1+\cdots+\lambda_r=\lambda} T(a_{1,\lambda_1},\ldots,a_{r,\lambda_r})\in\sH_{j+1}(Z).
\end{align}
\end{proof}

\begin{theorem}\label{t:curve:composition}
Let $E,Z$ be complex Banach spaces. If $f\in\sH_j(E)$ tends to $v$ on the real axis and $\Theta:B_{r_\Theta}^E(v)\to Z$ is holomorphic, $r_\Theta>0$, then $\Theta\circ f\in\sH_j(Z)$.
\end{theorem}

\begin{proof}
Taylor expansion about $v$ alone would not suffice. Indeed $f-v$ may decay more slowly than every $e^{-\delta x_j}$, $\delta>0$. We expand instead about the whole coefficient $a_0$ of rate zero, taking $a_0=0$ if this rate is absent.

We argue by downward induction. The assertion is clear for constants. For $f\ne v$ the first nonzero exponent $\lambda_i$ of the leading monomial $m$ of $f-v$ is positive. Thus on a restriction, by \eqref{e:curve:domains} and \eqref{e:curve:leading},
\begin{align}
    \log|m|=-(\lambda_i+o(1))\Real x_i\longrightarrow-\infty,\qquad f\longrightarrow v.
\end{align}
Thus $f$ has no negative rates. For $\delta>0$ below all the positive rates we have by \eqref{e:curve:remainder}
\begin{align}
    h=f-a_0=o(e^{-\delta\Real x_j}),\qquad a_0\longrightarrow v.
\end{align}
Choose $3r<r_\Theta$ so that $M=\sup_{B(v,3r)}\|\Theta\|<\infty$. On a further restriction $\|a_0-v\|+\|h\|<r$. For $s\geq0$ take $K\delta>s$. By Cauchy's estimate along the line through $a_0$ in the direction $h$,
\begin{align}
    \left\|\Theta(f)-\sum_{\nu<K}\frac{D^\nu\Theta(a_0)}{\nu!}[h^\nu]\right\|
    \leq2M\left(\frac{\|h\|}{2r}\right)^K=o(e^{-s\Real x_j}).
\end{align}
By induction $D^\nu\Theta(a_0)$ belongs to $\sH_{j+1}$ with values in the space of multilinear maps. By Lemma~\ref{l:curve:leading} the $\nu$th term has only rates $\geq\nu\delta$. This gives the expansion through $s$. For $s<0$ boundedness suffices.
\end{proof}

For real germs \eqref{e:curve:leading} determines the eventual sign. Put
\begin{align}
    K_j(\Phi) &=\{f\in\sH_j^\Phi(\dC): f(u)\in\dR \text{ for all sufficiently large }u\}, \notag\\
    K &=K_0(\Phi),\qquad K^\circ=\{f\in K:\limsup_{u\to\infty}|f(u)|<\infty\}. \label{e:iterated_real_field}
\end{align}
Here we evaluate at $x_j=\phi_j(u)$ and abbreviate $K_j(\Phi)$ by $K_j$.

\begin{corollary}\label{c:curve:real_closed}
Each $K_j$, ordered by eventual positivity, is real closed. In particular,
\begin{align}
    K_{>0}=\{g^2:g\in K^\times\},\quad P\in K[t],\ \deg P\text{ odd}\ \Longrightarrow\ \exists b\in K:\ P(b)=0.
\end{align}
Every nonzero $f\in K$ has a fixed nonzero sign for large $u$, and every $f\in K^\circ$ has a finite limit.
\end{corollary}

\begin{proof}
It suffices to treat $K$, since we may start at $\phi_j$. By \eqref{e:curve:leading} we have $f/m\to c\in\dR^\times$ for $0\ne f\in K$ and a positive monomial $m$.
This gives the sign and, for bounded $f$, the limit since then $m\to0$ or $m=1$. Applying Theorem~\ref{t:curve:composition} to $t\mapsto 1/t$ near $c$ gives $1/f=m^{-1}(f/m)^{-1}\in K$.

Order $\Gamma=\dR^{L+1}$ lexicographically. The iterated support is well ordered, since in any nonempty subset we can minimize the successive exponents in turn. The coefficients are real by conjugation and uniqueness. Hence Lemma~\ref{l:curve:leading} embeds $K$ in $\dR((\Gamma))$. For the least exponent valuation $v$, with $v(0)=+\infty$, we have
\begin{align}
    v(K^\times)=\Gamma,\quad \{v\geq0\}=K^\circ,\quad
    K^\circ/\{v>0\}\xrightarrow[\ [f]\mapsto\lim f\ ]{\ \simeq\ }\dR
\end{align}
since all monomials occur.

Let $P(t)=\sum_{i=0}^m a_it^i\in K^\circ[t]$ and $\bar a_i=\lim a_i$. If $b$ is a simple real root of $\sum_i\bar a_i t^i$, the implicit function theorem gives a holomorphic root $\theta$ near $\bar a$ with $\theta(\bar a)=b$, real on real arguments. Thus by Theorem~\ref{t:curve:composition},
\begin{align}
    \theta(a)\in K^\circ,\qquad P(\theta(a))=0,\qquad \lim \theta(a)=b.
\end{align}
Hence $v$ is henselian. Its value group is divisible and its residue field real closed, so Theorem~10.18 of \cite{KuhlmannValuation} applies.
\end{proof}

\subsection{Division and evaluation in bounded parameters}

For bounded parameters $p\in P_r^n=\{p\in\dC^n:|p|_\infty<r\}$ take $E=H^\infty(P_r^n)$ in Definition~\ref{d:expansion_space} and write
\begin{align}\label{e:curve:family}
    \cA_\Phi(P_r^n)=\sH_0^\Phi\big(H^\infty(P_r^n)\big).
\end{align}
For $0\ne F\in\cA_\Phi(P_R^n)$ write $v(F)$ for the lexicographically least exponent tuple with nonzero coefficient and $m_F$ for its monomial. Put $v(0)=+\infty$. Lemma~\ref{l:curve:leading} gives
\begin{align}
    \widetilde F=F/m_F\longrightarrow P\ne0\qquad\text{in }H^\infty(P_R^n).
\end{align}

Write $p=(p',z)$. We want to fix the radius of division before the dividend is given. For this we choose a circle for $P(0,z)$. Even if a multiple zero splits as $u,p'$ vary, we can still compute the symmetric functions of the nearby zeros on this circle.

\begin{theorem}\label{t:curve:division}
Let $0\ne F\in\cA_\Phi(P_R^n)$ and suppose its leading coefficient $P$ satisfies
\begin{align}
    \partial_z^jP(0,0)=0\quad(0\leq j<s),\qquad \partial_z^sP(0,0)\ne0
\end{align}
for some integer $s\geq0$. Then there exists $0<r=r(F,R)<R$ such that on $P_r^n$ we can write
\begin{align}
    F=m_FUW,\qquad W=z^s+\sum_{i<s}w_i(p')z^i,
\end{align}
where $U,U^{-1}\in\cA_\Phi(P_r^n)$ and $w_i\in\cA_\Phi(P_r^{n-1})$.

With this choice of $r$, for any $m\geq n$ and $G\in\cA_\Phi(P_R^m)$ there exist unique $Q,R_G\in\cA_\Phi(P_r^m)$ satisfying
\begin{align}
    G=FQ+R_G,\quad\deg_z R_G<s.
\end{align}
If $v(F)=0$, then $\min\{v(Q),v(R_G)\}\geq v(G)$.
\end{theorem}

\begin{proof}
Take $0<\rho'<\rho<R$ with $P(0,z)\ne0$ for $0<|z|\leq\rho$. Since $\widetilde F\to P$ in $H^\infty(P_R^n)$, taking $r_0$ small and then restricting the domain in $x_0$ gives
\begin{align}
    \sup_{\substack{|p'|_\infty<r_0\\ |z|\in\{\rho',\rho\}}}
    |\widetilde F(p',z)-P(0,z)|<\tfrac12\min_{|z|\in\{\rho',\rho\}}|P(0,z)|.
\end{align}
Thus by Rouch\'e's theorem all $s$ zeros $\xi_i$ in $|z|<\rho$, counted with multiplicity, lie in $|z|<\rho'$. Let $W(z)=\prod_i(z-\xi_i)$. By Newton's identities its coefficients are polynomials in
\begin{align}
    \sum_{i=1}^s\xi_i^\nu=\frac{1}{2\pi i}\int_{|\zeta|=\rho}
    \zeta^\nu\frac{\partial_\zeta\widetilde F(p',\zeta)}{\widetilde F(p',\zeta)}\dd \zeta
    \quad(1\leq\nu\leq s).
\end{align}
The integrals depend holomorphically on $\widetilde F$ near $P$, since the denominator is bounded away from zero and $|\partial_\zeta\widetilde F|\leq C\|\widetilde F\|_R$ on the circle.

Let us first divide by $W$. Suppressing the other variables and integrating over $|\zeta|=\rho$, put
\begin{align}
    Q_W(G)(z) &=\frac{1}{2\pi i}\int \frac{G(\zeta)}{W(\zeta)(\zeta-z)}\dd \zeta, \notag\\
    R_G(z) &=\frac{1}{2\pi i}\int \frac{G(\zeta)}{W(\zeta)} \frac{W(\zeta)-W(z)}{\zeta-z}\dd \zeta. \label{e:curve:contour}
\end{align}
By Cauchy's formula $G=WQ_W(G)+R_G$ on $|z|<\rho$, and the divided difference gives $\deg_zR_G<s$. In particular $R_{\widetilde F}=0$, since it vanishes at the $s$ zeros of $W$ with their multiplicities. Hence $\widetilde F=WU$ with $U=Q_W(\widetilde F)$.

Notice that $|W|\geq(\rho-\rho')^s$ on the circle. Thus $U$ tends on smaller disks to the corresponding unit $U_0$ for $P$. Fix $0<r<\min(r_0,\rho)$ with $u_*=\inf_{P_r^n}|U_0|>0$, so that eventually $\|1/U\|_r\leq 2/u_*$.

Now let $G\in\cA_\Phi(P_R^m)$, $m\geq n$. For $G\ne0$ put $G_*=G/m_G$. The same lower bound for $|W|$ in \eqref{e:curve:contour} gives
\begin{align}
    \|Q_W(G_*)\|_r&\leq\frac{\rho}{(\rho-\rho')^s(\rho-r)}\|G_*\|_R,\notag\\
    \|R_{G_*}\|_r&\leq\|G_*\|_r+(r+\rho')^s\|Q_W(G_*)\|_r.
\end{align}
These estimates are independent of $m$. The integrals are holomorphic in $(\widetilde F,G_*)$ near the limiting pair in the supremum norms. Applying Theorem~\ref{t:curve:composition} to the above formulas and to inversion near $U_0$ gives the expansions of the $w_i$, of $U^{\pm1}$ and of
\begin{align}
    Q=\frac{m_G}{m_FU}Q_W(G_*),\qquad R_G=m_G R_{G_*}.
\end{align}
Only the restriction in $x_0$ may depend on $G$. If $v(F)=0$, then $m_F=1$ and both $Q/m_G$ and $R_G/m_G$ are bounded, as desired. For $G=0$ take $Q=R_G=0$.

For uniqueness suppose $\widetilde F(m_FQ)+R=0$ with $\deg_zR<s$. If $\gamma=\min\{v(m_FQ),v(R)\}<\infty$, taking the coefficient of exponent $\gamma$ gives
\begin{align}
    P(m_FQ)_\gamma+R_\gamma=0,\qquad \deg_zR_\gamma<s.
\end{align}
By Weierstrass uniqueness at the origin both coefficients vanish, contrary to the choice of $\gamma$.
\end{proof}

Write $\widehat F$ for the iterated coefficient series. To see that evaluation at $q$ commutes with taking expansions, we interpret it as division with remainder by $z-q$.

\begin{lemma}\label{l:curve:evaluation}
Let $D_0,D'$ be polydisks, $H\in\sH_j(H^\infty(D_0\times D'))$ and $q\in K_j^m$ with $q\to q_0\in D_0$. For every $s>0$ with $q_0+\overline{P_s^m}\subset D_0$ we have
\begin{align}
    H(q+h,\cdot) &\in\sH_j(H^\infty(P_s^m\times D')), \notag\\
    \widehat{H(q+h,\cdot)} &=\widehat H(\widehat q+h,\cdot). \label{e:curve:Taylor}
\end{align}
\end{lemma}

\begin{proof}
Put $d=q-q_0$ and choose $\delta>0$ with $q_0+\overline{P_{s+2\delta}^m}\subset D_0$. For $h\in P_s^m$ and $|d|_\infty,|z|_\infty<\delta$ write
\begin{align}
    H(q_0+h+z,\cdot)-H(q+h,\cdot) &=\sum_i(z_i-d_i)Q_i(z,h,\cdot), \notag\\
    Q_i &=\int_0^1\partial_iH(q+h+\theta(z-d),\cdot)\dd \theta.
\end{align}
The segment stays in $q_0+P_{s+\delta}^m$. Thus Cauchy's formula in the first $m$ variables gives holomorphic dependence on $(H,d)$ in the supremum norms without shrinking $D'$. Applying Theorem~\ref{t:curve:composition} to $(H/m_H,d)$ and restoring $m_H$ proves the first assertion and gives expansions of the $Q_i$ as well. Here we may assume $H\ne0$.

Translation by $h+z$ about $q_0$ acts coefficientwise by bounded linearity. Taking expansions in the first identity gives
\begin{align}
    \widehat H(q_0+h+z,\cdot)-\widehat{H(q+h,\cdot)}
    =\sum_i(z_i-\widehat d_i)\widehat Q_i(z,h,\cdot).
\end{align}
Since each $\widehat d_i$ is zero or has positive valuation, $z_i-\widehat d_i$ has leading part $z_i$.
We may set $z_i=\widehat d_i$ successively by division in the full system of Hahn series, see Remark~3.1.4(iv) of \cite{CluckersLipshitz2011} and Example~2.1.4(2) of \cite{NguyenStoutVermeulen} applied to real and imaginary parts. This gives
\begin{align}
    \widehat H(q_0+h+\widehat d,\cdot)=\widehat{H(q+h,\cdot)}
\end{align}
coefficientwise on the entire $P_s^m\times D'$.
\end{proof}

\subsection{Equations along a sequence}

Let us return to the equations at $u_i\to\infty$. If $p_i=p(u_i)$ for some $p\in K^m$, any equation satisfied along this sequence holds in $K$ by the sign property. In general we cannot interpolate the $p_i$, nor do we need to. We need only one solution in $K$.

Fix a nonprincipal ultrafilter $\uf$ on $\dN$. We will regard the given sequence as a single solution in a larger field.

\begin{definition}\label{d:restricted}
For $n\geq0$ and $\rho>0$ put
\begin{align}
    B_{n,\rho}=\{\widehat F:F\in\cA_\Phi(P_R^n)\text{ for some }R>\rho,\ F\text{ real}\}.
\end{align}
We call $F$ real if it takes real values on the prescribed closed real box for all large $u$. Extend its restriction to the box by zero. We allow formulas in finitely many such functions, field operations, $<$, $=$, logical operations and quantifiers over the field. We set $0^{-1}=0$.

Given $u_i\to\infty$, define
\begin{align}
    M=\dR^\dN/\uf,\qquad \ev:K\to M,\qquad f\mapsto[f(u_i)].
\end{align}
Thus $[a_i]=[b_i]$ exactly when $\{i:a_i=b_i\}\in\uf$, and $[a_i]<[b_i]$ exactly when $\{i:a_i<b_i\}\in\uf$. Functions and field operations are evaluated coordinatewise, with arbitrary values at the finitely many indices where a representative is undefined.
\end{definition}

Write $K\models\varphi(a)$ if $\varphi(a)$ holds in $K$. For $\varphi$ asserting existence of a solution, $[p_i]$ gives one in $M$ and the following theorem gives one in $K$.

\begin{theorem}\label{t:curve:analytic}
The rings $(B_{n,\rho})$ form a real Weierstrass system in the sense of \cite[Definition~3.1.1]{CluckersLipshitz2011}, as formulated in \cite[Definition~2.1.1]{NguyenStoutVermeulen}. Moreover $\ev:K\to M$ is an elementary embedding, i.e., for every formula $\varphi$ and $a\in K^q$,
\begin{align}
    K\models\varphi(a) \Longleftrightarrow M\models\varphi(\ev(a)).
\end{align}
In either field every definable subset of the line is a finite union of points and intervals.
\end{theorem}

\begin{proof}
By Lemma~\ref{l:curve:leading} we identify $\widehat F$ with its germ $F$. Its support is well ordered as in Corollary~\ref{c:curve:real_closed}. All coefficients are holomorphic on the same $P_R^n$, $R>\rho$, and have real Taylor coefficients by conjugation. For $n=0$ this gives the image of $K$ in $\dR((\Gamma))$.

Clearly the rings contain the polynomials. Restriction, insertion and permutation of variables and extraction of coefficients act termwise by bounded linearity on $H^\infty$. For derivatives we decrease $R$ slightly. For affine changes use, with $|a|_\infty<\rho$ and $t>0$,
\begin{align}
    a+tP_r^n\subset P_R^n\quad\text{for}\quad (\rho-|a|_\infty)/t<r<(R-|a|_\infty)/t.
\end{align}
For changes of variables about a complex center we also use the conjugate center. Indeed, writing $F_\pm=F(x\pm iy)$ for $x,y$ real, on smaller disks we have
\begin{align}
    (\Real F_+,\Imag F_+)=((F_++F_-)/2,(F_+-F_-)/(2i)).
\end{align}
Thus we obtain real families, and finitely many such disks cover any prescribed compact subset.

For division normalize $v(F)=0$ by a monomial in $B_{0,\rho}$. The radius $R>\rho$ of a representative of $\widehat G$ may depend on $G$. We therefore first restrict all the representatives to $P_\rho^m$. By Theorem~\ref{t:curve:division}, for any $0<\rho'<r(F,\rho)$ we obtain
\begin{align}
    \widehat G=\widehat F\widehat Q+\widehat R_G,\quad
    \widehat Q,\widehat R_G\in B_{m,\rho'},\qquad
    \min\{v(Q),v(R_G)\}\geq v(G).
\end{align}
Reality follows by conjugation and uniqueness, and coefficient extraction preserves the bound for $R_G$. Uniqueness for germs gives uniqueness for the series.

Rescale the boxes to $[-1,1]^n$ as in \cite[Definition~3.4.1]{CluckersLipshitz2011}. Evaluation in $K$ was treated in Lemma~\ref{l:curve:evaluation}. In $M$ we must allow arbitrary sequences $p_i$. This is where we use uniqueness in $H^\infty$. For any formal identity $I=0$ involving arithmetic, coordinates, extra arguments or affine changes on a box $B$, it gives
\begin{align}
    \sup_{p\in B}|I(u,p)|=0\qquad(u>A_I).
\end{align}
Hence for every $[p_i]\in B(M)$,
\begin{align}
    \{i:I(u_i,p_i)=0\}\supset\{i:u_i>A_I\}\cap\{i:p_i\in B\}\in\uf.
\end{align}
This also gives independence of representatives.

By Corollary~\ref{c:curve:real_closed}, $\ev$ is an ordered field embedding. Comparing the coordinates of $a\in K^m$ with the endpoints of $B$, we see that $a(u)$ eventually stays in $B$ or eventually stays outside. In the first case $\ev$ respects evaluation by Lemma~\ref{l:curve:evaluation}, in the second by zero extension.

This verifies Definition~3.2.3 of \cite{CluckersLipshitz2011}. Both fields are real closed, $K$ by Corollary~\ref{c:curve:real_closed} and $M$ by \L{}o\'s's theorem. Theorem~3.4.3 of \cite{CluckersLipshitz2011} now gives the assertion on subsets of the line and, by quantifier elimination, the elementarity of $\ev$.
\end{proof}

Write $\varphi_u$ for the formula over $\dR$ obtained by evaluating the representatives at $u$, with zero extension off their boxes. Allowing arbitrary sequences $p_i$ gives the following uniformity in $p$.

\begin{lemma}\label{l:initial_identities}
For every formula $\varphi$ there exist a quantifier-free formula $\psi$ and $A=A(\varphi)$ such that
\begin{align}
    \varphi_u(p)\Longleftrightarrow\psi_u(p)\quad(u>A,\ p\in\dR^m).
\end{align}
\end{lemma}

\begin{proof}
Take $\psi$ given by quantifier elimination. If there were $u_i\to\infty$ and $p_i$ for which $\varphi_{u_i}(p_i)$ and $\psi_{u_i}(p_i)$ disagree, then by \L{}o\'s's theorem $\varphi$ and $\psi$ would disagree at $[p_i]$ in $M$, a contradiction.
\end{proof}

\subsection{Differentiation on a curve}

For monotonicity in Theorem~\ref{t:curve_selection} we would like to apply the sign property to $f'$.

\begin{lemma}\label{l:curve:derivatives}
Let $D_j=(\phi_j')^{-1}d/du$. If $\phi_0'\in K_0$ and $\phi_{j+1}'/\phi_j'\in K_{j+1}$ for $0\leq j<L$, then
\begin{align}
    D_j\sH_j(E)\subset\sH_j(E),\qquad \frac{d}{du}\sH_0(E)\subset\sH_0(E).
\end{align}
For $0<r<R$ and every multi-index $\beta$,
\begin{align}
    \partial_p^\beta\cA_\Phi(P_R^n) \subset\cA_\Phi(P_r^n).
\end{align}
In particular each $f\in K$ is constant or strictly monotone on $(a_f,\infty)$ for some $a_f\in\dR$.
\end{lemma}

\begin{proof}
Differentiating a single term of \eqref{e:curve:expansion} for $j<L$ gives
\begin{align}
    D_j(ae^{-\lambda x_j}) =\left(-\lambda a+\frac{\phi_{j+1}'}{\phi_j'}D_{j+1}a\right)e^{-\lambda x_j}.
\end{align}
The coefficient belongs to $\sH_{j+1}(E)$ by downward induction. At $j=L$ we have just $-\lambda a$.

Let $R_s$ be the remainder on $\cH_{k,p,b,A}$. Its domain has width $w(x)=bxB_{k,p}(x)$ with $w(x-1)/w(x)\to1$. Thus for $x_j\in\cH_{k,p,b/2,A'}$, $x=\Real x_j$ and $A'$ large,
\begin{align}
    |\Imag x_j|+1<w(x)/2+1<w(x-1).
\end{align}
Cauchy's estimate gives
\begin{align}
    e^{sx}\|D_jR_s(x_j)\|\leq e^{|s|}\sup_{|\zeta-x_j|=1}e^{s\Real\zeta}\|R_s(\zeta)\|=o(1).
\end{align}
Applied to $f$ on its original domain this also gives the growth bound on a fixed restriction. Now $d/du=\phi_0'D_0$, and $\partial_p^\beta$ is bounded from $H^\infty(P_R^n)$ to $H^\infty(P_r^n)$. For $f\in K$ apply Corollary~\ref{c:curve:real_closed} to $f'\in K$.
\end{proof}

\subsection{Inverses and slower asymptotic variables}

Suppose the new length is $T=h(X)$ with $\log h(X)\sim aX$, $a>0$. On the real axis we have $X\sim a^{-1}\log T$. To retain the old expansions we need to invert $h$ for complex $T$, with $X$ in a prescribed domain.

\begin{lemma}\label{l:curve:inverse}
Let $X=\phi_0$ and let $0<h\in K$ have least rate $-a<0$ in \eqref{e:curve:expansion}. For $h_X=h\circ\phi_0^{-1}$ there are $A,C$ depending only on $h,\Phi$ and a holomorphic $\psi$ on $\Pi_A$ such that
\begin{align}
    h_X(\psi(T))=T,\qquad \sup_{T\in\Pi_A}|\Imag\psi(T)|\leq C.
\end{align}
Uniformly as $\Real T\to\infty$ in $\Pi_A$,
\begin{align}\label{e:curve:inverse}
    \psi(T)=a^{-1}\log T+o(|\log T|).
\end{align}
In particular, given $\cH_X,\cH_T$ there is $A'=A'(h,\Phi,\cH_X,\cH_T)$ such that
\begin{align}
    \psi(\Pi_{A'})\subset\cH_X,\qquad \Real\psi(T)\leq C_{\cH_T}\log\Real T \quad(T\in\cH_T\cap \Pi_{A'}).
\end{align}
\end{lemma}

\begin{proof}
By \eqref{e:curve:leading} on a suitable $\cH_0$,
\begin{align}
    h_X(X)=e^{aX+g(X)},\quad g=\log c-\sum_{j>0}\lambda_j\tau_{0j}+\log(1+\epsilon),
\end{align}
where $c>0$, $\epsilon\to0$ and the logarithm is principal. By \eqref{e:curve:domains} we have $\Real g=o(\Real X)$. To invert $aX+g(X)$ we need an estimate on $g$ itself near the real axis. For $x$ large, $g(x)$ is real and $D(x,x/2)\subset\cH_0$. By Borel--Carath\'eodory applied to $g-g(x)$ and Cauchy's estimate,
\begin{align}
    \sup_{D(x,x/4)}|g|&\leq |g(x)|+2\sup_{D(x,x/2)}\Real(g-g(x))=o(x), \notag\\
    \sup_{D(x,x/8)}|g'|&\leq\frac{8}{x}\sup_{D(x,x/4)}|g|=o(1).
\end{align}
For $w=\log T$, put $x=\Real w/a$. On $|X-x|=x/8$ we have for $\Real T$ large
\begin{align}
    |aX+g(X)-w-a(X-x)|\leq |g(X)|+\pi/2<ax/8.
\end{align}
Hence by Rouch\'e's theorem $aX+g(X)=w$ has exactly one root $\psi(T)$ in this disk, counted with multiplicity. Its local continuation stays in the moving disk for nearby $T$, giving a single holomorphic function on $\Pi_A$, real on the real axis.

Now $\psi-w/a=-g(\psi)/a=o(x)$. To estimate the imaginary part integrate $g'$ along the vertical segment from $\Real\psi$ to $\psi$. Since $g(\Real\psi)$ is real,
\begin{align}
    a|\Imag\psi|\leq\frac\pi2+|g(\psi)-g(\Real\psi)|\leq\frac\pi2+\frac a2|\Imag\psi|.
\end{align}
Consequently $|\Imag\psi|\leq\pi/a$. Since $\Real\psi\sim a^{-1}\log|T|$, $\psi(\Pi_{A'})\subset\cH_X$ for large $A'$. The last bound follows from $|T|=O((\Real T)^2)$ on $\cH_T$ by Lemma~\ref{l:iterated_common_domains}.
\end{proof}

For a slower length $1\ll g(T)\ll T$, even $g=T/\log T$, a bound on $|g|$ near the imaginary axis tells us little about $\Real g$. We use the sign of $\Imag(g(T)/T)$.

\begin{lemma}\label{l:curve:slower_domains}
Let $H$ be a field of real germs at $+\infty$ ordered by eventual positivity, with $T\in H$ and $dH/dT\subset H$. Suppose each $f\in H$ extends holomorphically to some $\Pi_{a_f}$, and whenever $f$ has a finite limit on the real axis it has the same limit uniformly as $\Real T\to\infty$ there. Assume further that
\begin{align}
    f\in H,\ f(T)\to\infty \Longrightarrow \exists k\geq1:\ \frac{\log_kT}{f(T)}\longrightarrow0.
\end{align}
Let $g_1,\ldots,g_q\in H$ satisfy $1\ll g_i(T)\ll T$ on the real axis. Given domains $\cH_i$, we can choose a common domain $\cH$ with $g_i(\cH)\subset\cH_i$ and
\begin{align}
    \inf_{T\in\cH\cap \Pi_A}\Real g_i(T)\longrightarrow\infty,
        \ \sup_{T\in\cH\cap \Pi_A}\frac{\Real g_i(T)}{\Real T}\longrightarrow0 \quad(A\to\infty).
\end{align}
\end{lemma}

\begin{proof}
Write $z=re^{i\theta}=x+iy$ with $|\theta|<\pi/2$. If $0<f\in H$ and $Tf'/f\to\rho\in\dR$, integration along the circle from $r$ to $z$ gives
\begin{align}\label{e:curve:angular}
    \frac{f(z)}{f(r)} =\exp\left(i\int_0^\theta\frac{re^{it}f'(re^{it})}{f(re^{it})}\dd t\right) =\exp(i\rho\theta+o(1)).
\end{align}
Indeed $f$ and $1/f$ are holomorphic on a common half-plane and $\Real(re^{it})\geq x$ on the arc, so the error is uniform as $x\to\infty$.

Fix $g=g_i$. Each element of $H$ is eventually monotone since its derivative has an eventual sign. Hence $g$ increases and $g/T$ decreases for large real $T$. In particular
\begin{align}
    0\leq\frac{Tg'}{g}\leq1,\qquad \rho=\lim_{T\to\infty}\frac{Tg'}{g}\in[0,1].
\end{align}
For $\rho<\rho'<1$, integrating $g'/g\leq\rho'/T$ gives $g(r)=O(r^{\rho'})$. On any domain \eqref{e:logarithmic_horn}, $r=x^{1+o(1)}$. Thus by \eqref{e:curve:angular} and $\cos(\rho\theta)\geq\cos(\rho\pi/2)>0$,
\begin{align}
    c_\rho g(r)\leq\Real g(z)\leq |g(z)|\leq 2g(r)=o(x).
\end{align}
This gives both limits and places $g(z)$ in $\cH_i$ since $|\Imag g|/\Real g$ stays bounded.

For $\rho=1$ we lose the lower bound near the imaginary axis. Put $q=g/T$, $v=-Tq'$. On the real axis
\begin{align}
    q\downarrow0,\qquad v>0,\qquad \frac vq=1-\frac{Tg'}g\longrightarrow0.
\end{align}
In \eqref{e:curve:angular} the exponent of $q$ is zero. We claim the same for $v$. Since $v\to0$, the extended limit $\eta$ of $Tv'/v$ is nonpositive. If $\eta<0$, l'H\^opital's rule gives
\begin{align}
    \lim_{T\to\infty}\frac qv
    =\lim_{T\to\infty}\frac{q'}{v'}
    =\lim_{T\to\infty}\frac{-v}{Tv'}
    =-\frac1\eta<\infty,
\end{align}
with limit zero if $\eta=-\infty$. This contradicts $v/q\to0$.

Applying \eqref{e:curve:angular} to $v$ we obtain
\begin{align}
    \Imag q(z)&=\Imag\int_0^\theta ire^{it}q'(re^{it})\dd t
    =-\int_0^\theta\Real v(re^{it})\dd t
    =-\theta v(r)(1+o(1)).
\end{align}
Thus $0\leq-y\Imag q(z)\leq 2|y|v(r)$ since $y\theta\geq0$. Using $\Real g=x\Real q-y\Imag q$ and $q(z)/q(r)\to1$ gives
\begin{align}\label{e:curve:slower_real_part}
    \tfrac12xq(r)\leq\Real g(z)\leq 2xq(r)+2|y|v(r),\qquad |\Imag g(z)|\leq2rq(r).
\end{align}

How small must we take the domain to have $|y|v(r)=o(x)$? The growth assumption applied to $1/q$ gives $q=o(\ell)$ with $\ell=1/\log_k T$ for some $k$. We would like to differentiate this estimate.

Although the logarithms need not belong to $H$, on the real axis we can adjoin any real $h$ with $h'\in H$. Indeed for a monic polynomial over $H$,
\begin{align}
    \frac{d}{dT}\left(h^m+\sum_{i<m}a_i h^i\right)
    =mh'h^{m-1}+\sum_{i<m}a_i'h^i+\sum_{1\leq i<m}ia_ih'h^{i-1}.
\end{align}
The right hand side has lower degree in $h$. By induction it vanishes or has fixed nonzero sign eventually. The polynomial evaluated at $h$ is therefore eventually monotone and has an eventual sign. Restoring the leading coefficient and taking quotients gives an ordered differential field $H(h)$.

Adjoin $\log T,\ldots,\log_k T$ successively. Then $q'/\ell'$ has an extended limit by monotonicity. Since $\ell'=-1/(TB_{k,2}(T))$, l'H\^opital's rule gives
\begin{align}
    \lim_{T\to\infty}v(T)B_{k,2}(T)=\lim_{T\to\infty}\frac{q'}{\ell'}=\lim_{T\to\infty}\frac q\ell=0.
\end{align}
For $\cH_i=\cH_{k_i,p_i,b_i,A_i}$ take $K>\max\{k,k_i\}$ and $B=B_{K,2}$. By Lemma~\ref{l:iterated_common_domains}, $B(r)v(r)\to0$. On $\cH_{K,2,1,A}$ we have $r/x\leq2B(r)$. Moreover $\log q(r)=o(\log r)$ by integrating $q'/q=o(1/T)$. Hence by \eqref{e:curve:slower_real_part},
\begin{align}
    \frac{\Real g(z)}x &\leq 2q(r)+4B(r)v(r)\longrightarrow0, \notag\\
    \Real g(z)&\geq xq(r)/2=r^{1+o(1)}\longrightarrow\infty, \notag\\
    \frac{|\Imag g(z)|}{\Real g(z)}&\leq 4r/x\leq8B(r)=o(B_{k_i,p_i}(\Real g(z))).
\end{align}
In the last equality we used $\log\Real g(z)\sim\log r$. Take a common restriction for the finitely many $g_i$.
\end{proof}

\subsection{Adding finitely many unbounded functions}

Suppose $h_1,h_2\in K$ tend to infinity. Even if $h_1/h_2\to1$, $e^{-h_1}/e^{-h_2}$ may involve a new scale $h_1-h_2\to\infty$, as in \eqref{e:two_scales}. For bounded $b=h_1-h_2$, however, $e^{-b}\in K$ by Theorem~\ref{t:curve:composition}. Let us separate off the bounded terms.

Let $\Phi$ be admissible and satisfy the derivative assumptions of Lemma~\ref{l:curve:derivatives}. Assume in addition that
\begin{align}\label{e:variable_support}
    \phi_j\in K,\ \supp\widehat\phi_j\subset\{\gamma\in\dR^{L+1}:\gamma<0\} \quad(0\leq j<L),
\end{align}
where the order is lexicographic, and that for some integer $N\geq1$,
\begin{align}\label{e:curve:invariant}
    \lim_{U\to\infty}\frac{\log_N\phi_0(U)}{\phi_L(U)}=0.
\end{align}
Recall that a monomial grows at infinity precisely when its exponent tuple is negative. Put
\begin{align}\label{e:curve:growing}
    \cU=\{f\in K:\supp\widehat f\subset\{\gamma<0\}\}.
\end{align}
Notice that we do not require $\phi_L\in K$. For instance, if $\Phi=(U,\log U)$, we have $U=e^{\log U}\in K$ without assuming $\log U\in K$.

Use $U$ for the real argument and $u$ for an element of $K$. For $0<u\in\cU$ put $j(u)=\min\{j:v_j(u)\ne0\}$, where $v(u)=(v_0(u),\ldots,v_L(u))$.

\begin{lemma}\label{l:curve:projection}
Keeping the terms with negative exponent tuples defines a real-linear projection $\pi^-$ onto $\cU$, given by finitely many coefficient operations. Moreover,
\begin{align}
    K=\cU\oplus K^\circ,\quad\ker\pi^-=K^\circ.
\end{align}
For $0\ne u\in\cU$ we have $|u|\to\infty$. If $u>0$ then
\begin{align}\label{e:curve:growth}
    u\in K_{j(u)},\qquad \frac{\log u}{\phi_{j(u)}}\longrightarrow a(u)>0.
\end{align}
If $0<u,v\in\cU$ and $v=O(u)$, then $j(v)\geq j(u)$, with equality for comparable $u,v$.
\end{lemma}

\begin{proof}
For a negative first entry all slower exponents are allowed. We need only continue expanding the coefficient of rate zero. Starting with $\pi_{L+1}^-=0$ put
\begin{align}
    \pi_j^-(f)=\sum_{\lambda<0}a_\lambda e^{-\lambda\phi_j}+\pi_{j+1}^-(a_0).
\end{align}
Each sum is finite. Hence $\pi^-=\pi_0^-$ retains precisely the negative tuples in finitely many operations, even though the $a_\lambda$ may have infinite support. By \eqref{e:curve:leading} the kernel is $K^\circ$ and $|u|\to\infty$ for $0\ne u\in\cU$.

For $0<u\in\cU$ put $j=j(u)$. Any tuple in the support with a nonzero entry before $j$ would precede $v(u)$. Thus up to level $j-1$ we have only rate zero, giving $u\in K_j$ by uniqueness. Taking logarithms in \eqref{e:curve:leading} we obtain
\begin{align}
    \log u=-\sum_{\ell=j}^L v_\ell(u)\phi_\ell+O(1)
    =\big(-v_j(u)+o(1)\big)\phi_j.
\end{align}
In particular $u\gg\phi_L$. If $j(v)<j(u)$ then $\log v/\log u\to\infty$, which is impossible when $v=O(u)$.
\end{proof}

\begin{lemma}\label{l:ordered_generators}
Given $0<v_1,\ldots,v_q\in\cU$, $q\geq1$, the real span of $\phi_0,\ldots,\phi_{L-1},v_1,\ldots,v_q$ has a basis $u_0,\ldots,u_{M-1}$ containing $\phi_0,\ldots,\phi_{L-1}$ with
\begin{align}
    u_0\gg\cdots\gg u_{M-1}\gg\phi_L.
\end{align}
We may take $u_j'>0$ for all large $U$, with $u_0$ comparable to $\max(\phi_0,v_1,\ldots,v_q)$. In this basis the first nonzero coefficient of each $v_i$ is positive.
\end{lemma}

\begin{proof}
Adjoin the $v_i$ successively. Starting with $w=v_i$ compare $w$ with each basis element $u$ in order. If $|w|\gg u$, insert $|w|$ just before $u$. Otherwise by \eqref{e:curve:leading} we can subtract the multiple
\begin{align}
    c=\lim_{U\to\infty}w/u,\qquad w-cu=o(u).
\end{align}
Continue with this difference unless it vanishes. At the end append the absolute value of any nonzero remainder, which dominates $\phi_L$ by \eqref{e:curve:growth}.

The first nonzero summand in any linear combination dominates the others. Thus we have a basis and the asserted signs. Its first member changes only if $v_i$ dominates it, which gives the bound for $u_0$, also when $L=0$ since $v_i\gg\phi_0$. By Lemma~\ref{l:curve:derivatives} we have $u_j'>0$ eventually as $u_j\to\infty$.
\end{proof}

For $v_i=\pi^-(h_i)$ the preceding lemma gives the order of the new variables on the real axis. What remains is to express the slower variables as holomorphic functions of each $u_i$ on the domains in Definition~\ref{d:admissible}.

\begin{theorem}\label{t:curve:enlargement}
Let $\Phi$ be admissible and satisfy the derivative assumptions of Lemma~\ref{l:curve:derivatives} and \eqref{e:variable_support}--\eqref{e:curve:invariant}. Given $h_1,\ldots,h_q\in K$ tending to infinity, $q\geq1$, we can enlarge $\Phi$ to a list $\Psi=(u_0,\ldots,u_M)$ satisfying the same assumptions, with $u_M=\phi_L$, such that
\begin{align}\label{e:curve:triangular}
    h_i=c_i u_{a_i}+\sum_{a_i<\ell<M}d_{i\ell}u_\ell+b_i,\qquad c_i>0,
\end{align}
where $0\leq a_i<M$, $d_{i\ell}\in\dR$ and $b_i\in K^\circ$. Moreover, for some $C\geq1$ and $A$ depending only on $\Phi,h_1,\ldots,h_q$,
\begin{align}\label{e:curve:top_bound}
    C^{-1}\max(\phi_0,h_1,\ldots,h_q)\leq u_0\leq C\max(\phi_0,h_1,\ldots,h_q)\quad(U>A).
\end{align}
Writing $u_{i(j)}=\phi_j$, we have
\begin{align}
    \sH_j^\Phi(E)&\subset\sH_{i(j)}^\Psi(E) &&(0\leq j\leq L), \notag\\
    u_i,\ u_i^{-1}&\in K_{i+1}(\Psi) &&(0\leq i<M).
\end{align}
\end{theorem}

\begin{proof}
Write $h_i=v_i+b_i$ with $v_i=\pi^-(h_i)$. Since $b_i$ is bounded, $v_i/h_i\to1$. Applying Lemma~\ref{l:ordered_generators} to the $v_i$ and appending $\phi_L$ gives the list $\Psi$ with \eqref{e:curve:triangular} and \eqref{e:curve:top_bound}.

Fix $i<M$ and put $u=u_i$. To use $T=u$ as a variable, take $j=j(u)$ and $X=\phi_j$. Indeed by \eqref{e:curve:growth},
\begin{align}
    u\in K_j,\qquad \log u\sim aX,\quad a=a(u)>0 .
\end{align}
All the $u_k$ with $i<k<M$ belong to this same $K_j$ since $j(u_k)\geq j$. Thus it suffices to invert $u$ as a function of $X$. Applying Lemma~\ref{l:curve:inverse} to $(\phi_j,\ldots,\phi_L)$ gives $X=\psi_u(T)$.

Let $H_u=\{f\circ\psi_u:f\in K_j\}$, viewing $f$ as a function of $X$. This is an ordered differential field containing $T$. Indeed by Lemma~\ref{l:curve:derivatives},
\begin{align}
    u\circ\psi_u=T,\ \frac{d}{dT}(f\circ\psi_u)=\left(\frac{D_jf}{D_ju}\right)\circ\psi_u.
\end{align}
For $f\in K_j$ choose a domain $\cH_j$ on which $f$ is holomorphic, with uniform convergence if $f$ has a finite real limit, as in the proof of Theorem~\ref{t:curve:composition}. By Lemma~\ref{l:curve:inverse}, $\psi_u$ maps a half-plane into $\cH_j$ with $\Real\psi_u(T)\to\infty$ uniformly. Thus $f\circ\psi_u$ has the required extension and limit.

If $f\to+\infty$, its first nonzero exponent is negative. Hence on the real axis by \eqref{e:curve:invariant} and \eqref{e:curve:inverse},
\begin{align}
    f\gg\phi_L\gg\log_N\phi_j,\quad \psi_u(T)\sim a^{-1}\log T \quad\Longrightarrow\quad f\circ\psi_u\gg\log_{N+1}T.
\end{align}
We can therefore apply Lemma~\ref{l:curve:slower_domains} in $H_u$ to all the $u_k\circ\psi_u$, $i<k<M$, since $1\ll u_k\circ\psi_u\ll T$. This gives \eqref{e:curve:domains} on a common restriction.

We have left out $\phi_L$ since it need not belong to $K$. For this variable we already have $\tau=\tau_{jL}\circ\psi_u$, where $\tau_{LL}=\id$. Given a domain for $\phi_L$, use admissibility of $\Phi$ to choose a domain for $X$ mapping into it and restrict the half-plane of $\psi_u$ accordingly. On a common domain in $T$ we obtain
\begin{align}
    \Real\tau(T)\to\infty,\quad
    \frac{\Real\tau(T)}{\Real T}
    =\frac{\Real\tau(T)}{\Real\psi_u(T)}
    \frac{\Real\psi_u(T)}{\Real T}
    =O\!\left(\frac{\log\Real T}{\Real T}\right)\to0.
\end{align}
Indeed the first factor is one if $j=L$ and tends to zero otherwise, while $\Real\psi_u(T)=O(\log\Real T)$ there. This verifies Definition~\ref{d:admissible}.

To keep an old expansion we insert rate zero at every new variable. Indeed $u_M=\phi_L$, and assuming the inclusion at $j+1$ the coefficients at level $j$ belong to
\begin{align}
    \sH_{j+1}^\Phi(E)\subset\sH_{i(j+1)}^\Psi(E)\subset\sH_{i(j)+1}^\Psi(E),
\end{align}
since $\sH_{k+1}^\Psi\subset\sH_k^\Psi$. Through any given order only finitely many terms occur, so the same remainder estimate holds on a common restriction in $\phi_j=u_{i(j)}$. This proves the inclusion at $j$.

Returning to $u=u_i$ and $j=j(u)$, notice that $u\gg\phi_j$ since $\log u\sim a\phi_j$. Thus $i(j)>i$ and
\begin{align}
    u,\ u^{-1}\in K_j(\Phi)\subset K_{i(j)}(\Psi)\subset K_{i+1}(\Psi).
\end{align}
Since inserting zeros preserves the signs of the exponent tuples we also have \eqref{e:variable_support}. For the derivative condition let $v=u_{i+1}$. We have seen that $v\in K_j(\Phi)$ unless $i+1=M$. Even in this last case $D_jv\in K_j(\Phi)$, since
\begin{align}
    D_j\phi_L=\prod_{k=j}^{L-1}\frac{\phi_{k+1}'}{\phi_k'}\in K_j(\Phi)
\end{align}
with empty product one. Thus in both cases
\begin{align}
    \frac{u_{i+1}'}{u_i'}=\frac{D_jv}{D_ju}\in K_{i+1}(\Psi),\qquad
    u_0'\in K_0(\Phi)\subset K_0(\Psi).
\end{align}
Finally $\log u_0=O(\phi_0)$, so $\log_{N+1}u_0=o(\phi_L)$, giving \eqref{e:curve:invariant}.
\end{proof}

\begin{lemma}\label{l:curve:triangular_change}
Let $\Phi$ be admissible, $X=\phi_j$ and $x=\Real X$. For every $v=c\phi_j+\sum_{\ell>j}d_\ell\phi_\ell$ with $c>0$, $d_\ell\in\dR$, there is a common complex domain in $X$ on which
\begin{align}
    \Real v=cx+o(x),\qquad |v|=o(x^2).
\end{align}
In particular, for each $A,C>0$ there is $R=R(\Phi,v,A,C)$ such that $v\in Q(A,C)$ for $x>R$ on this domain.
\end{lemma}

\begin{proof}
By \eqref{e:curve:domains}, $\Real\phi_\ell=o(x)$ for $\ell>j$ on a common restriction. On its prescribed domain each $\phi_\ell$, $\ell\geq j$, satisfies $|\phi_\ell|=o((\Real\phi_\ell)^2)$ by \eqref{e:logarithmic_horn}. Summing gives both estimates and hence $|\Imag v|/(\Real v)^2\to0$.
\end{proof}

\subsection{Restriction of compatible families and bounded shifts}

In \eqref{e:curve:triangular} we will keep the bounded shifts $b_i$ free until all the lengths have been expanded. For this we need the same reciprocal disk for every translated coefficient. Denote by $k$ the constant $K$ of Definition~\ref{d:compatible}, so $q_i(X_i)=X_i^k e^{-\delta X_i}$.

\begin{lemma}\label{l:translations}
Suppose $G$ has compatible expansions on $Q(A,C)^n\times P$ with reciprocal disk $D_\rho$. For $B>0$, $0<C'<C$ and $P'\Subset P$ we can choose $A'=A'(A,C,C',B)$ and $r=r(\rho,B)>0$ so that
\begin{align}
    \widetilde G(X,p,b)=G(X+b,p),\qquad (X,p,b)\in Q(A',C')^n\times P'\times P_B^n
\end{align}
has compatible expansions with the same $\delta,k$ and reciprocal disk $D_r$ for all coefficients and all subsets of lengths.
\end{lemma}

\begin{proof}
Choose $A'$ so that $x-B>A$ and $C'x^2+B<C(x-B)^2$ for $x>A'$. Thus $Q(A',C')+D_B\subset Q(A,C)$. Fix $0<r<\min\{[2(1+B)]^{-1},\rho/2\}$. For $|t_i|<r$ the translated reciprocal satisfies
\begin{align}
    s_i=\frac{t_i}{1+b_it_i},\quad |1+b_it_i|\geq\tfrac12,\quad |s_i|\leq2r<\rho.
\end{align}
At $t_i=X_i^{-1}$ we have
\begin{align}
    q_i(X_i+b_i)=q_i(X_i)e^{-\delta b_i}(1+b_it_i)^k.
\end{align}
On the whole reciprocal disk put
\begin{align}
    \cM^S_\alpha(t_S,b) &=\prod_{i\in S}e^{-\delta\alpha_i b_i}(1+b_it_i)^{k\alpha_i}, \notag\\
    \widetilde C^S_\alpha &=\cM^S_\alpha C^S_\alpha(s_S,X_{S^c}+b_{S^c},p).
\end{align}
In expanding in $I$ we keep $t_S$ free. At $t_I=X_I^{-1}$,
\begin{align}
    q_I(X_I)^\gamma\cM^{S\cup I}_{(\alpha,\gamma)}
    =\cM^S_\alpha q_I(X_I+b_I)^\gamma,\qquad s_I=(X_I+b_I)^{-1}.
\end{align}
Subtracting the finite sums gives
\begin{align}
    \widetilde R^{S,I}_{\alpha,N}=\cM^S_\alpha R^{S,I}_{\alpha,N}(s_S,X_{S^c}+b_{S^c},p).
\end{align}
Choose $\widetilde A_N>\max\{A',r^{-1}\}$ so that $Q(\widetilde A_N,C')+D_B\subset Q(A_N,C)$. Since $W(X_i+b_i)\leq(1+B)W(X_i)$,
\begin{align}
    \|\widetilde R^{S,I}_{\alpha,N}\|
    \leq C_N e^{\delta B|\alpha|}(1+Br)^{k|\alpha|}(1+B)^{d_N}
    \sum_{i\in I}e^{\delta N_iB}W(X_i)^{d_N}e^{-\delta N_i\Real X_i}.
\end{align}
Thus we can fix the reciprocal disk before choosing $S,I,\alpha,N$.
\end{proof}

Let $\Phi$ be as in Theorem~\ref{t:curve:enlargement}. Consider a curve of lengths $X_i=h_i(U)$ and parameters $p(U)$ with
\begin{align}
    h_i\in K_0(\Phi),\quad h_i(U)\to\infty,\qquad p\in K_0(\Phi)^d,\quad p(U)\to p_\infty.
\end{align}
Take a finite collection $\sG$ of compatible families $G(X,p,z)$ with $p_\infty$ interior to the common parameter domain. We may include finitely many derivatives and partial limits. We keep $z\in D$ free, in particular for reciprocals to be substituted later.

\begin{theorem}\label{t:curve:restriction}
Let $\Psi$ be obtained from $\Phi$ by adjoining $h_1,\ldots,h_n$ as in Theorem~\ref{t:curve:enlargement}, with $\Psi=\Phi$ if $n=0$. Then for each polydisk $D'\Subset D$,
\begin{align}
    G(h(U),p(U),\cdot)\in\sH_0^\Psi\big(H^\infty(D')\big)\qquad(G\in\sG).
\end{align}
Here $D'$ is common to all the coefficients at every order. Moreover, the largest variable $\psi_0$ of $\Psi$ satisfies, for $C=C(\Phi,h)$ and $A=A(\Phi,h,p,\sG,D,D')$,
\begin{align}
    \psi_0(U)\leq C\max(\phi_0(U),h_1(U),\ldots,h_n(U))\quad(U>A).
\end{align}
\end{theorem}

\begin{proof}
In $\Psi=(u_0,\ldots,u_M)$ write $h_i=v_i+b_i$ as in \eqref{e:curve:triangular}. Here $v_i=c_i u_{a_i}+w_i$, where $w_i$ is a linear combination of strictly slower entries other than $u_M$. By Theorem~\ref{t:curve:enlargement},
\begin{align}
    u_\ell\in K_{\ell+1}(\Psi)\subset K_{a_i+1}(\Psi) \quad(a_i\leq\ell<M),\quad v_i^{\pm1}\in K_{a_i+1}(\Psi).
\end{align}
For the moment let $p,b$ vary freely in polydisks about their limits. By Lemmas~\ref{l:translations} and~\ref{l:curve:triangular_change}, $G(X+b,p,z)$ is compatible on quadratic domains containing the $v_i$.

Consider any partial coefficient for which the remaining lengths all have $a_i\geq j$. We claim that after substituting $v_i$ for these lengths we get an element of $\sH_j^\Psi$, in the supremum norm over the free variables including the earlier reciprocals. For $j=M$ there are no lengths left, so this is \eqref{e:expansion:coeff}.

Assume the claim at $j+1$. We must expand together all the lengths with $a_i=j$. Denote this set of indices by $I$. If $I$ is empty we simply take rate zero. Otherwise, writing $x_j=u_j$ and suppressing the earlier indices, we get for the term at $\alpha$
\begin{align}
    e^{-\rho_\alpha x_j}a_\alpha,\qquad
    \rho_\alpha=\delta\sum_{i\in I}c_i\alpha_i,
\end{align}
where
\begin{align}\label{e:curve:row}
    a_\alpha=\left(\prod_{i\in I}v_i^{k\alpha_i}e^{-\delta\alpha_iw_i}\right)
        C^I_\alpha((1/v_i)_{i\in I},v_{I^c},\cdot).
\end{align}
By induction the last factor, with the reciprocals still free, belongs to $\sH_{j+1}^\Psi$ on a common reciprocal disk. The point is that even for $a_i=j$ we have $1/v_i\in K_{j+1}(\Psi)$. Since $1/v_i\to0$, \eqref{e:curve:Taylor} permits the substitution without shrinking any earlier disk. Each $e^{-\delta\alpha_iw_i}$ is a monomial in the slower variables, giving $a_\alpha\in\sH_{j+1}^\Psi$.

To compute through rate $s\geq0$ take $\delta c_iN_i>s+1$ for $i\in I$. Then $\rho_\alpha\leq s$ implies $\alpha_i\leq s/(\delta c_i)<N_i$. For $x=\Real x_j$ we have $\Real v_i=c_ix+o(x)$ and $|v_i|=O(x^2)$ by Lemma~\ref{l:curve:triangular_change}.
Thus on a common restriction for this finite rectangle we have $\Real v_i>A_N$, $\delta N_i\Real v_i\geq(s+1/2)x$ and by \eqref{e:expansion:error},
\begin{align}
    \|R_N\| &\leq C_N\sum_{i\in I}(1+|v_i|)^{d_N}e^{-\delta N_i\Real v_i} \notag\\
    &\leq C'_N(1+x)^{2d_N}e^{-(s+1/2)x}=o(e^{-sx}).
\end{align}
The remaining terms in the rectangle with $\rho_\alpha>s$ are $O(e^{-\rho_\alpha x+o(x)})$ by \eqref{e:curve:domains}. Collecting equal rates proves the claim. For $s<0$ use boundedness.

Only the domain in $x_j$ had to be restricted with $s$. Thus we may substitute $(b(U),p(U))$ by \eqref{e:curve:Taylor} keeping $D'$ fixed. The bound on $\psi_0$ follows from \eqref{e:curve:top_bound}.
\end{proof}

\subsection{The field for the first length}

For a single length $U$ the coefficients depend on $U^{-1}=e^{-\log U}$. Thus we start with $\Phi_0=(U,\log U)$, $U>e^2$. To add the next length in Section~\ref{s:extension} we need to control a whole family by one Taylor coefficient.

\begin{theorem}\label{t:initial_hierarchy}
The list $\Phi_0$ satisfies the hypotheses of Theorem~\ref{t:curve:enlargement} and has exponent group $\dR\mathbin{\mathrm{lex}}\dR$. For a polydisk $D$ centered at zero, possibly of dimension zero, let $0\ne F\in\sH_0^{\Phi_0}(H^\infty(D))$. Then there is a Taylor coefficient $F_\alpha$ such that for $C=C(F,D)$ and all large $U$,
\begin{align}
    e^{-CU}\leq |F_\alpha(U)|\leq e^{CU},\qquad \|F(U,\cdot)\|_D\leq C|F_\alpha(U)|.
\end{align}
\end{theorem}

\begin{proof}
On every domain \eqref{e:logarithmic_horn}, $|\Imag\log U|<\pi/2$ and $\Real\log U=\log|U|\to\infty$ with $\log|U|=o(\Real U)$. Thus $\log U$ eventually lies in any prescribed domain for the slower variable. The other conditions follow from
\begin{align}
    U=e^{\log U}\in\cU,\quad U'=1,\quad (\log U)'=e^{-\log U},\quad\log_2U=o(\log U).
\end{align}
By \eqref{e:curve:leading}, $F/m\to P\ne0$ in $H^\infty(D)$ for $m=e^{-\lambda U}U^{-\mu}$. Choose $\alpha$ with $[z^\alpha]P\ne0$. By Cauchy's formula on a fixed smaller polydisk,
\begin{align}
    F_\alpha/m\to[z^\alpha]P,\quad \|F\|_D/|F_\alpha|\to\|P\|_D/|[z^\alpha]P|.
\end{align}
Since $|\log m|=O(U)$ this proves both estimates.
\end{proof}

\subsection{Critical values with one unbounded scale}\label{ss:one_scale}

For one neck we take its length as $U$. More generally, for lengths $c_iU+\beta_i$ with $c_i>0$ fixed, we may take $\Psi=\Phi_0$ in Theorem~\ref{t:curve:restriction}. By Lemma~\ref{l:translations} the bounded shifts $\beta_i$ can be kept free, just like $p$.

\begin{corollary}\label{c:one_scale}
Let $(T^{(j)},p_j)$ be real critical points of the reduced energy $e$ in Theorem~\ref{t:reduction}, with $p_j\to0$. Suppose there are $c\in(0,\infty)^{|\cE|}$ and $U_j\to\infty$ such that
\begin{align}\label{e:one_scale}
    T^{(j)}=cU_j+\beta^{(j)},\qquad\sup_j|\beta^{(j)}|<\infty.
\end{align}
Then $e(T^{(j)},p_j)=A_0(0)$ for all large $j$.
\end{corollary}

\begin{proof}
Put $E_*=A_0(0)$. By \eqref{e:reduction:limit} and \eqref{e:Loj_linear} take a small closed box $B$ about $0$ on which $|A_0-E_*|\leq\|\nabla A_0\|_1$. Let $B_\beta$ be a closed box about $0$ containing all the $\beta^{(j)}$. We claim that for all large $U$,
\begin{align}
    (\beta,p)\in B_\beta\times B,\qquad de(cU+\beta,p)=0
    \quad\Longrightarrow\quad e(cU+\beta,p)=E_*.
\end{align}
By Lemma~\ref{l:compatible_derivatives} and the observation above, $e$ and its first derivatives at $(cU+\beta,p)$ belong to $\cA_{\Phi_0}$ on a polydisk containing the box, after rescaling the bounded variables.

Let us first prove the implication in $K_0(\Phi_0)$. Any pair of germs satisfying the hypotheses gives a curve $\gamma(U)=(cU+\beta(U),p(U))$ of critical points for all large $U$. Along this curve
\begin{align}
    (e\circ\gamma)'=\sum_i\partial_{T_i}e(\gamma)(c_i+\beta_i')+\langle\nabla_p e(\gamma),p'\rangle=0.
\end{align}
We need not have $p(U)\to0$. However $p(U)\in B$ and $\nabla_p e(\gamma)=0$, so by \eqref{e:partial_limit_estimate},
\begin{align}
    |e(\gamma)-E_*|&\leq |e(\gamma)-A_0(p)|+\|\nabla A_0(p)-\nabla_p e(\gamma)\|_1 \notag\\
    &\leq C\sum_i(c_iU+\beta_i)^{-1}\longrightarrow0.
\end{align}
Hence $e\circ\gamma\equiv E_*$. By Theorem~\ref{t:curve:analytic} the universal assertion holds in $M$ for every sequence $U_i\to\infty$ and every nonprincipal $\uf$. By \L{}o\'s's theorem it therefore holds for all large real $U$, since otherwise we could take a sequence of exceptions. Now use \eqref{e:one_scale} and $p_j\to0$.
\end{proof}

\section{Adding a faster length}\label{s:extension}\label{s:faster}

In Corollary~\ref{c:one_scale} we could vary the lengths by bounded shifts. Let us see what happens for $X_1=m^2$, $X_2=m^2+m$ in \eqref{e:two_scales}. Since $X_2/X_1\to1$, \eqref{e:one_scale} would give $c_1=c_2$ and hence $X_2-X_1=O(1)$.
Here the difference is $m$. In writing $e^{-X_2}=e^{-m^2}e^{-m}$ we have already treated $e^{-m}$ as a coefficient. Thus we adjoin the slower scale $m$ first.

Suppose the lengths already considered are bounded by $CV$ and the next length $R$ satisfies $R/V\to\infty$ along the sequence. Even the sign of $1/R-e^{-V}$ is undetermined, since $R$ may approach $L=e^V$ from either side. For $|R-L|\leq1$ we keep $v=R-L$ as a bounded parameter and write
\begin{align}
    \frac1R-e^{-V}=-\frac{v}{L(L+v)}.
\end{align}
Thus the difference occurs at order zero in $e^{-L}$, however small $v$ may be. On the other hand, if $d=|R-L|>1$ and $R\geq1$, we have
\begin{align}\label{e:reciprocal_strip_distance}
    \left|\frac{1}{R}-\frac{1}{L}\right|=\frac{d}{RL}\geq\frac{d}{R(R+d)}>\frac{1}{R(R+1)}\geq\frac{1}{2R^2}.
\end{align}
For a general coefficient $h(x,1/R)$, Lemma~\ref{l:endpoint_powers} bounds $|h(x,t)|$, wherever nonzero, from below by a positive element of the preceding field $K$ times a power of the distance from $t$ to a finite set.
Taking for $L$ in \eqref{e:reciprocal_strip_distance} the reciprocals of the positive points of this set gives \eqref{e:base_unary_bounds} if $|R-L|>1$ along the sequence for every positive $L\in K$.

Write $Z=L$ in the first case and $Z=R$ in the second. If $e^{-\lambda Z}h$ is the first nonzero term of a scalar $F$, we shall obtain
\begin{align}\label{e:extension:relative_error}
    \left|\frac{F}{e^{-\lambda Z}h}-1\right| \leq C(1+Z)^m e^{-\delta Z+bV}<\tfrac12 \quad(Z>\max\{M_0V,B\})
\end{align}
by taking $M_0>2b/\delta$ and then $B$ large. Thus $F$ has the sign of $h$. In solving $de=0$, however, the leading coefficient may vanish at the very $p$ we seek. We must keep a whole disk in $p$.

\subsection{The parameter domains}

Write $x_j$ for the parameters already chosen and fix $\uf$ as in Definition~\ref{d:restricted}. A condition holds along the sequence if it holds on a set of indices in $\uf$. We may thus impose finitely many such conditions simultaneously.
If $|R_j-L(x_j)|\leq1$ along the sequence for some $L\in K_{>0}$, we keep $x_j$ and leave $v$ free. Otherwise we adjoin $t_j=1/R_j$ to $x_j$.

\begin{definition}\label{d:retained}
Start with an interval $(A,\infty)$. Adjoining a bounded parameter leaves the domain $D$ unchanged. For an independent reciprocal $t$ replace $D$ by
\begin{align}
    \Omega_{a,b}(D)=\{(x,t):x\in D,\ a(x)<t<b(x)\}
\end{align}
where $a<b$ are analytic representatives of elements of the preceding field. We call $D$ a \emph{retained domain} if $\{j:x_j\in D\}\in\uf$. A refinement of $D$ is a retained subdomain of the same form. We identify functions agreeing on a common refinement.
\end{definition}

Notice that each of these domains is connected, since $\Omega_{a,b}(D)$ is the image of $D\times(0,1)$ under $(x,\theta)\mapsto(x,(1-\theta)a(x)+\theta b(x))$. For the bounded parameters $p$ we write
\begin{align}
    P_r^m=\{p\in\dC^m:|p|_\infty<r\},\qquad \|F(x,\cdot)\|_r=\sup_{p\in P_r^m}\|F(x,p)\|.
\end{align}
We allow $m=0$. By rescaling the coordinates we may also take disks of different radii. On a closed polydisk we always assume holomorphy in a neighborhood.

To eliminate $p$ we divide the series of the $F(x,p)$, though we are given solutions only at $x_j$. Let us describe both evaluations, following Section~3.1 of \cite{CluckersLipshitz2011} for the series.

For an ordered abelian group $\Gamma$, denote by $\dR((\Gamma))$ the Hahn field and by $\cA_{m,r}((\Gamma))$ the ring of series
\begin{align}\label{e:Hahn_series}
    F=\sum_{\gamma\in\Gamma} F_\gamma(p)T^\gamma
\end{align}
with well-ordered support, where the $F_\gamma$ are real power series in $m$ variables of radius greater than $r$. Write $\cA((\Gamma))$ for the system of these rings. For the valuation and the Gauss norm we use
\begin{align}
    \nu(F)&=\min\supp F,\qquad \nu(0)=+\infty,\\
    \|F\|_{\mathrm{G}}\leq\|G\|_{\mathrm{G}}&\Longleftrightarrow\nu(F)\geq\nu(G).
\end{align}
Thus $\|F\|_{\mathrm{G}}=1$ if and only if $\nu(F)=0$. The sign of a nonzero scalar is the sign of its first coefficient. As for $K^\circ$ above, a superscript $\circ$ denotes nonnegative valuation and $\circ\circ$ denotes positive valuation. When $\nu(F)=0$, we say that $F$ is regular of order $s$ in $z$ if $F_0(z,0)=z^s u(z)$ with $u(0)\ne0$.

For evaluation at $x_j$ we use the field $M=\dR^\dN/\uf$ as in Definition~\ref{d:restricted}. Thus for a scalar $a$ we have
\begin{align}\label{e:extension:interpretations}
    \ev(a)=[a(x_j)]\in M,
\end{align}
where the values at exceptional indices can be chosen arbitrarily. We write $\lim_{\uf}y_j=y$ if $\{j:y_j\in O\}\in\uf$ for every neighborhood $O$ of $y$. For fixed real $x$ write $\cR_x$ for the real field in which we evaluate each function at $x$ and extend it by zero off its box.
As in Theorem~\ref{t:curve:analytic}, $K\preccurlyeq_{\cD}M$ means that every formula in the families $\cD$ with parameters in $K$ has the same truth value in the two fields.

\subsection{The induction hypotheses}\label{ss:base}

For the lengths $H_1,\ldots,H_k$ already chosen, let $K$ denote the field of real scalar germs and $\cD=(\cD_{m,r})$ the corresponding families in $m$ bounded variables, so that $\cD_{0,r}=K$. We assume that $V,H_1,\ldots,H_k\in K$ satisfy
\begin{align}
    \max_i H_i\leq CV,\quad V\geq1,\qquad \lim_{\uf}\min\{V,H_1,\ldots,H_k\}(x_j)=+\infty.
\end{align}
We take as induction hypotheses the properties proved for the first length in Section~\ref{s:hierarchies}. Let us point out why curves already enter these hypotheses. We will cover an open set in the length parameters $x$ by curves, leaving the bounded variables $p$ free. We need the whole family to show that the expansions determine the functions.
Once we have solved for $p$ on a common domain, one curve there will suffice.

\begin{definition}\label{d:base}
We say that $(K,\cD)$ satisfies the induction hypotheses at scale $V$ if for every finite list $\sL$ of constructions, including their inputs, and every finite collection of retained domains $D,D_1,\ldots,D_q$, there is a common refinement
\begin{align}
    D_{\sL}\subset D\cap\bigcap_i D_i
\end{align}
on which the following hold. We prescribe all the disks before choosing the refinement $D_{\sL}$.

\begin{enumerate}[label=\textup{(\arabic*)},ref=\arabic*]
    \item\label{i:scalar_signs} The field $K\supset\dR$ satisfies the real closedness criteria of Corollary~\ref{c:curve:real_closed}, and $\cD$ is an analytic system as in Theorem~\ref{t:curve:analytic}, with division radius depending only on the divisor and the original radius.
    For some divisible ordered abelian group $\Gamma$ we have
    \begin{align}
        &\iota:K\hookrightarrow\dR((\Gamma)), \notag\\
        &\ev(a)=[a(x_j)]\quad(\ev(K)\preccurlyeq_{\cD} M). \label{e:base:embeddings}
\end{align}
    Here $\iota$ preserves the order and the evaluation of the families in $\cD$ represented by series in $\cA((\Gamma))$. For $L=K,M$, every definable subset of $L$ is a finite union of points and intervals with endpoints in $L\cup\{-\infty,+\infty\}$.

    All domain and branch conditions in $\sL$ hold on $D_{\sL}$. For every $a\in\sL\cap K$ we have
    \begin{align}\label{e:extension:real_signs}
        a\in C^\omega(D_{\sL}),\qquad \sgn a(x)=\sgn_K a\quad(x\in D_{\sL}).
    \end{align}
    This includes the case $a=0$.

    \item\label{i:disk_bounds} Let $F$ be a family in the list and $0<r_-<r<r_+$ inside its disk. Then $F\in C^\omega(D_{\sL};H^\infty(P_r))$. At each fixed complex center $p^*$ the real and imaginary parts of $F(p^*+u+iv)$ belong locally to the system in $(u,v)$ and have definable graphs.
    For each bounded tuple $a\in K^m$ in a closed inner box there is an $s>0$ such that
    \begin{align}\label{e:base:substitution}
        h\longmapsto F(a+h)\in\cO(P_s),\quad (F(a+h))_{\mathrm{form}}=F_{\mathrm{form}}(\iota(a)+h).
    \end{align}
    The list may also contain any prescribed derivatives $\partial_p^\alpha F$ and Taylor coefficients $[p^\alpha]F=(\partial_p^\alpha F)(\,\cdot\,,0)/\alpha!$. For some $C=C(\sL)>0$ we have on $D_{\sL}$
    \begin{align}
        e^{-CV} &\leq |a|\leq e^{CV}\quad(0\ne a\in\sL\cap K), \notag\\
        \|F\|_{r_+} &\leq e^{CV}. \label{e:base_height_bounds}
    \end{align}
    Moreover, for some $N=N(F,r)$ and $C=C(F,r)$,
    \begin{align}\label{e:base:jet}
        \|F\|_r\leq C\max_{|\alpha|\leq N}|[p^\alpha]F|.
    \end{align}

    For division write $p=(z,p')$ and fix a disk $D_z$ with
    \begin{align}
        X=\overline{D_z}\times\overline{P_s}\Subset P_r,\quad \Sigma=\partial D_z\times\overline{P_s}.
    \end{align}
    In translated coordinates we use $z-z_0$ at the center $z_0$. Suppose that for a nonvanishing Taylor coefficient $c=[p^\alpha]F$ and constants $C,\eta>0$,
    \begin{align}
        \sup_{x\in D_{\sL}}\|F(x,\cdot)/c(x)\|_r&\leq C, \notag\\
        \inf_{\substack{x\in D_{\sL}\\p\in\Sigma}} |F(x,p)/c(x)|&\geq\eta. \label{e:uniform_divisor_circle}
\end{align}
    Then for each $g$ in the system defined on a neighborhood of $X$, we can prepare $F$ and divide $g$ by $F$ in the system on interior disks. Write
    \begin{align}\label{e:base:division}
        F=UW,\ g=FQ+R\quad(\deg_z R<\deg_z W).
    \end{align}
    The monic polynomial $W$ has exactly the zeros of $F$ in $D_z$, counted with multiplicity, and $U$ has no zeros there. The factors, quotient and remainder are real for real data and conjugation-invariant circles.

    \item\label{i:fiber_tests} Given a formula $\varphi(p)$, there are a quantifier-free formula $\psi(p)$ and a finite list $\sL_\varphi$ such that
    \begin{align}\label{e:base:tests}
        \cR_x\models\varphi(p)\ \Longleftrightarrow\ \cR_x\models\psi(p)
            \qquad(x\in D_{\sL_\varphi},\ p\in P_{\varphi,x}).
    \end{align}
    Here $P_{\varphi,x}$ denotes the whole prescribed fiber over $x$. Thus the choice of the domain in $x$ is independent of $p$, also when we describe intervals, order roots or impose the conditions for division.
    We require that the analytic identities used in the elimination hold on the prescribed complex disks and that the scalar comparisons satisfy \eqref{e:extension:real_signs}.

    \item\label{i:curve_restriction} There are real analytic curves $\gamma:I_\gamma\to D_{\sL}$, with $I_\gamma$ unbounded above, such that
    \begin{align}
        D_{\sL} &=\bigcup_\gamma\gamma(I_\gamma), \notag\\
        \min\{V,H_1,\ldots,H_k\}(\gamma(u)) &\longrightarrow+\infty \quad(u\to+\infty). \label{e:base:curves}
    \end{align}
    For each $\gamma$ there exist $u_\gamma,C_\gamma$ and a list $\Phi_\gamma$ satisfying the hypotheses of Theorem~\ref{t:curve:enlargement} such that for all $F\in\sL$,
    \begin{align}\label{e:base:restriction}
        F(\gamma(\cdot),\cdot)\in \sH_0^{\Phi_\gamma}(H^\infty(P_r)),
            \ W_\gamma(u)\leq C_\gamma V(\gamma(u))\quad(u>u_\gamma).
    \end{align}
    Here $W_\gamma$ is the largest variable in the list. In particular the restrictions of listed scalars and their derivatives belong to $K_0(\Phi_\gamma)$ by Lemma~\ref{l:curve:derivatives}.
\end{enumerate}
\end{definition}

For $F\ne0$ choose $c_*=[p^{\alpha_*}]F$ of largest modulus along $\uf$ among the coefficients in \eqref{e:base:jet}. If all were zero in $K(i)$, they would vanish simultaneously on one refinement by finiteness, giving $F=0$.
By \eqref{e:extension:real_signs} applied to the differences of squared moduli, $c_*$ remains a maximizing coefficient on a refinement. For $G=F/c_*$ this gives
\begin{align}
    r_-^{|\alpha_*|}\leq\|G\|_{r_-}\leq\|G\|_r\leq C,
\end{align}
where the first inequality is Cauchy's estimate. Thus if $\sN$ denotes the family of these $G$, Montel's theorem gives
\begin{align}\label{e:base:normalization}
    \overline{\sN}^{\|\cdot\|_{r_-}}\Subset H^\infty(P_{r_-})\setminus\{0\},\qquad
    \lim_{\uf}\frac{F(x_j,\cdot)}{c_*(x_j)}\in\overline{\sN}.
\end{align}
The coefficient in \eqref{e:uniform_divisor_circle} need not be this maximizing coefficient.

\begin{proof}[Verification for the first length]
Take $V=H_1=U$ with the initial list $(U,\log U)$. A single interval $(A,\infty)$ works for the finite list, so $\gamma(u)=u$ gives (\ref{i:curve_restriction}). We have (\ref{i:scalar_signs}) by Theorems~\ref{t:initial_hierarchy} and~\ref{t:curve:analytic} and (\ref{i:fiber_tests}) by Lemma~\ref{l:initial_identities}.

To check (\ref{i:disk_bounds}) use the holomorphic representatives of Theorem~\ref{t:initial_hierarchy}. For $F\ne0$ a single Taylor coefficient controls $\|F\|_{r_+}$ for all large $U$. Taking $N$ to be its order gives \eqref{e:base:jet}, and the bounds on this coefficient give \eqref{e:base_height_bounds}. Substitution follows from \eqref{e:curve:Taylor}.
At a complex center $p^*$ take $2s<r-|p^*|_\infty$. Both $p^*+u+iv$ and $\overline{p^*}+u-iv$ map $P_s\times P_s$ into $P_r$, so each pullback has operator norm at most one. Pairing the two pullbacks as in Theorem~\ref{t:curve:analytic} gives the real and imaginary parts.

For division write $F/m\to P\ne0$ in $H^\infty(P_r)$ as in Theorem~\ref{t:initial_hierarchy}. The coefficient $c=[p^\beta]F$ prescribed in \eqref{e:uniform_divisor_circle} may be different, but $\|F/m\|_r\leq C|c/m|$. Thus with $c_0=[p^\beta]P$,
\begin{align}
    |c_0|=\lim_{U\to\infty}|c/m|\geq C^{-1}\|P\|_r>0,\quad \inf_\Sigma|P|\geq\eta|c_0|.
\end{align}
By compactness $P$ is bounded away from zero on a collar of $\Sigma$ of some width $d>0$, and the same holds for $F/m$ for large $U$.
By Rouch\'e's theorem the zero count $l$ is locally constant on the connected parameter set and hence constant. Each zero is at least $d$ from the circle, so the monic polynomial $W$ with these zeros satisfies $\inf_\Sigma |W|\geq d^l$.
Using the lower bound for $F/m$ in the Newton sums and that for $W$ in \eqref{e:curve:contour} gives \eqref{e:base:division} as in Theorem~\ref{t:curve:division}.
\end{proof}

For each sentence $\chi$ over $K$ and each prescribed domain there is a refinement $D'$ such that
\begin{align}\label{e:retained_sentence}
    K\models\chi \Longrightarrow \cR_x\models\chi\quad(x\in D').
\end{align}
Indeed, (\ref{i:fiber_tests}) reduces $\chi$ to finitely many scalar signs, including the tests for boxes and denominators. These are constant on a refinement $D'$. Since $\{j:x_j\in D'\}\in\uf$, the truth value there agrees with that in $M$ by \L{}o\'s's theorem and in $K$ by \eqref{e:base:embeddings}.

For the length $R$ we now distinguish the two cases suggested by the comparison of $1/R$ with $e^{-V}$.

\begin{definition}\label{d:fast_variable}
Suppose $R_j/V(x_j)\to\infty$ along $\uf$. For $L\in K_{>0}$ put
\begin{align}
    I_L=\{j:|R_j-L(x_j)|\leq1\}.
\end{align}
We say that $R$ is \emph{dependent} if $I_L\in\uf$ for some $L\in K_{>0}$. In this case put $A=K$ and
\begin{align}
    Z=L,\quad R=L+v\quad(v\text{ bounded}).
\end{align}
Thus $|v_j|\leq1$ on $I_L$ and $(Z/V)(x_j)\geq (R_j-1)/V(x_j)\to\infty$ there along $\uf$.

We say that $R$ is \emph{free} if $I_L\notin\uf$ for every $L\in K_{>0}$. In this case put
\begin{align}\label{e:free_definable_closure}
    t_*=[1/R_j]\in M,\ A=\operatorname{dcl}_{\cD}(K,t_*).
\end{align}
Thus $a\in A$ if and only if $a$ is the unique solution in $M$ of some formula with parameters in $K\cup\{t_*\}$. For every finite $S\subset K_{>0}$,
\begin{align}\label{e:excluded_unit_strips}
    \bigcap_{b\in S}\{j:|R_j-1/b(x_j)|>1\}\in\uf.
\end{align}
In particular $t_*\notin K$. Use $Z=R=1/t$ on retained domains
\begin{align}\label{e:free_reciprocal_domain}
    \Omega_{a,b}(D)=\{(x,t):x\in D,\ a(x)<t<b(x)\},\ 0\leq a<b\leq (M_0V)^{-1}.
\end{align}
Here $a,b\in K$. In both cases put $q=e^{-Z}$. The two constraints
\begin{align}
    Z>M_0V,\ Z>B
\end{align}
will always be imposed with $M_0,B>0$ independent of the order of expansion.
\end{definition}

In the free case we can intersect any finite number of retained intervals. In fact, by (\ref{i:scalar_signs}) we may order their endpoints on a common refinement of the base. Since each interval contains $t_*$ in $M$, their intersection is the retained band with endpoints
\begin{align}\label{e:common_band}
    a_{i_-}(x)=\max_i a_i(x)<\min_i b_i(x)=b_{i_+}(x).
\end{align}

More generally, suppose that a finite conjunction $\chi(t)$ over $K$ holds at $t_*$. We may include in $\chi$ the above interval conditions and $0<t<\min(1/B,1/(M_0V))$. In $K$ the solution set is a finite union of points and intervals. By elementarity the same description holds in $M$.
Since $t_*\notin K$, it lies in an open interval $(a,b)$ of this set with $a,b\in K$. Applying \eqref{e:retained_sentence} to the assertion that $\chi$ holds for every $t\in(a,b)$, we have
\begin{align}
    &\{j:(x_j,1/R_j)\in\Omega_{a,b}(D)\}\in\uf, \notag\\
    &\cR_x\models\chi(t)\;\bigl((x,t)\in\Omega_{a,b}(D)\bigr). \label{e:interval_selection}
\end{align}
For $Z=L$ apply \eqref{e:retained_sentence} directly. We refer to these two procedures as retaining a base test.

In passing from $K$ to $A$ we will have to substitute infinitesimals of $A$ into the old coefficient functions. By Lemmas~\ref{l:base_branches} and~\ref{l:embedding} below, $K\preccurlyeq_{\cD}A$ and the embedding of $K$ extends to $A\hookrightarrow\dR((G))$ for a divisible ordered group $G$. With this identification put
\begin{align}\label{e:localized}
    A^{\circ\circ}=A\cap\dR((G))^{\circ\circ}.
\end{align}
For $\alpha>0$ we use the following families on the disk of radius $\alpha$,
\begin{align}\label{e:localized_analytic_system}
    \cE_{m,\alpha}=\{aF(p,\epsilon): a\in A,\ F\in\cD_{m+n,\alpha},\ \epsilon\in(A^{\circ\circ})^n,\ n\geq0\}.
\end{align}
Here the $m$ variables $p$ remain free, and only the last $n$ arguments of $F$ are evaluated.

\subsection{Expansions in the new length}

Though $Z/V\to\infty$ along the sequence, the curves used for uniqueness may satisfy only $Z>M_0V$. Once we choose $M_0$ we must be able to expand to arbitrary order without increasing it.

Let $D$ be a retained domain, $r_{\mathrm{act}}>0$ and $\la\subset\dR$ with $\#(\la\cap(-\infty,J))<\infty$ for every $J\in\dR$. Suppose that $F,C_\rho\in C^\omega(D;H^\infty(P_s))$ for all $s<r_{\mathrm{act}}$ and $\rho\in\la$. We write
\begin{align}
    F &\sim\sum_{\rho\in\la}q^\rho C_\rho,\quad q=e^{-Z}, \notag\\
    \nu_q(F) &=\min\{\rho:C_\rho\ne0\}. \label{e:fast_expansion}
\end{align}
We set $\min\varnothing=+\infty$. At this stage $\nu_q$ refers to the given expansion. In particular $\nu_q(q^\sigma F)=\sigma+\nu_q(F)$ for every $\sigma\in\dR$.

\begin{definition}\label{d:fast_expansion}
We make the following assumptions on the expansions \eqref{e:fast_expansion} of the initial families.
\begin{enumerate}
    \item On the same domain $D$, for every $\rho\in\la$ and $J\in\dR$ we have, in the norm of $P_{r_{\mathrm{act}}}$,
    \begin{align}
        \|C_\rho\| &\leq A_\rho e^{(a_1\rho+a_0)V} (1+Z)^{a_1\rho+a_0}, \notag\\
        \left\|F-\sum_{\rho<J}e^{-\rho Z}C_\rho\right\|
            &\leq A_J(1+Z)^{m_J}e^{-(\kappa J-\eta)Z+c_0V}, \quad\kappa>0. \label{e:fast:remainder}
    \end{align}
    The domain and the constants $a_0,a_1,\kappa,\eta,c_0$ depend only on the family and the disk. Only $A_\rho,A_J,m_J$ may vary with the indices.

    \item\label{i:slower_coefficients} In the free case each coefficient $C_\rho(x,t,p)$ has a graph definable over $K$ on $\Omega_{a,b}(D)\times P_{r_{\mathrm{act}}}$. For each permitted $t=\tau(x)$ with $\tau\in K$ there is $\widetilde C_{\rho,\tau}\in\cD$ with
    \begin{align}
        C_\rho(x,\tau(x),p)=\widetilde C_{\rho,\tau}(x,p)\;(p\in P_{r_{\mathrm{act}}}).
    \end{align}
    Write $C_\rho^{\mathrm{form}}=\sum_\gamma c_{\rho,\gamma}(p)T^\gamma$. There is a radius $r_{\mathrm{form}}>0$ independent of $\rho,\gamma$ such that
    \begin{align}
        C_\rho^{\mathrm{form}}\in\cE,\ c_{\rho,\gamma}\in\cO(P_{r_{\mathrm{form}}}) \quad(\rho,\gamma).
    \end{align}
    We also require that locally about each $p^*\in P_{r_{\mathrm{act}}}$ the same expression give both the function and its series. Namely, there is a $G_{\rho,p^*}$ of the form \eqref{e:localized_analytic_system} with scalar arguments in $A$, allowing real and imaginary parts, such that
    \begin{align}
        C_\rho(x,t,p^*+w)&=G_{\rho,p^*}(x,t,w) &&(|w|_\infty<s_{\rho,p^*}), \notag\\
        (G_{\rho,p^*})_{\mathrm{form}}&\in\cE+i\cE. \label{e:translated_base_expression}
\end{align}
    At $p^*=0$ the formal series is $C_\rho^{\mathrm{form}}$. While $s_{\rho,p^*}>0$ and the refinement may depend on $(\rho,p^*)$, the radii $r_{\mathrm{act}}$ and $r_{\mathrm{form}}$ are common to all $\rho$.

    If $R=L+v$, the coefficients are families in $\cD$ on a common disk, with no argument $t$. In either case these conditions also hold for any prescribed finite collection of derivatives, for additional bounded variables and for the real and imaginary parts as in Definition~\ref{d:base}.

    \item\label{i:restriction_curves} Fix finitely many initial families. In the free case consider any further retained interval and include its endpoints $a,b$ in the list for the preceding scale. In the dependent case include $L$. For each corresponding covering curve $\gamma$ define
    \begin{align}\label{e:cell:curves}
        \sigma=
        \begin{cases}
            (\gamma,t_\theta\circ\gamma),\ t_\theta=(1-\theta)a+\theta b,
                & 0<\theta<1\text{ fixed, free case},\\
            \gamma,&\text{dependent case}.
        \end{cases}
    \end{align}
    We assume Theorem~\ref{t:curve:enlargement} applies with $Z\circ\sigma$ and the original lengths in question among the $h_i$. For the enlarged list $\Phi_\sigma=(u_0,\ldots,u_M)$, this gives
    \begin{align}
        Z\circ\sigma=c u_i+\sum_{i<\ell<M}d_\ell u_\ell+b_0,\ c>0.
    \end{align}
    Here $b_0$ is bounded in the curve field. If $W_\sigma$ is the largest variable of $\Phi_\sigma$, we require for each of the given families
    \begin{align}
        &F(\sigma(\cdot),\cdot)\in \sH_0^{\Phi_\sigma}(H^\infty(P_{r_{\mathrm{act}}})), \notag\\
        &W_\sigma\leq C_\sigma(Z\circ\sigma)
\end{align}
    for $u>u_\sigma$, where $u_\sigma$ may depend on the finite list.
\end{enumerate}
\end{definition}

Starting with $\cD$, the scalars in $A$, the initial families and $q^\sigma$ for $\sigma\in\dR$, we construct the system at scale $Z$ by finitely many applications of the following operations.
\begin{enumerate}
    \item Sums, products, reciprocals of nonzero scalars and extraction of Taylor coefficients.
    \item Adjoining coordinate functions or unused variables and making fixed affine changes of variables into the given disks.
    \item Preparation and division on cylinders satisfying \eqref{e:uniform_divisor_circle}.
    \item Taking the $i$th distinct real root, in increasing order, of a nonzero polynomial over the scalars already obtained.
    \item Substituting a bounded scalar tuple $a$ in the form $a+h$, leaving $h$ free on a disk about zero whose closure lies in the domain of substitution.
\end{enumerate}
We use real and imaginary parts for complex operations and take inner disks and common refinements for each finite list. Put
\begin{align}
    \cD_Z &=\{F:\ F\text{ is a real family constructed as above}\}, \notag\\
    K_Z &=\{F\in\cD_Z:\ F\text{ has no free bounded variable}\}. \label{e:operations}
\end{align}
We identify germs on common refinements as in Definition~\ref{d:retained}.

\begin{theorem}\label{t:extension}
Suppose $(K,\cD)$ satisfies the induction hypotheses of Definition~\ref{d:base} at scale $V$. Let $R$ be as in Definition~\ref{d:fast_variable} and suppose the initial families satisfy Definition~\ref{d:fast_expansion}. Then $(K_Z,\cD_Z)$ satisfies the same induction hypotheses at scale
\begin{align}
    Z=\begin{cases}
        R=1/t &\text{in the free case},\\
         L &\text{if } R=L+v,\text{ with }v\text{ a bounded parameter}.
    \end{cases}
\end{align}
Each $F\in\cD_Z$ satisfies \eqref{e:fast:remainder} on one parameter disk for all orders, and
\begin{align}
    \bigl[C_\rho(F)=0\ \ \forall\rho\bigr] \Longrightarrow F\equiv0\quad\text{on its connected domain}.
\end{align}
\end{theorem}

In proving Theorem~\ref{t:extension} we will see that even in a single division each quotient enters the next dividend. Losing a little radius each time may leave no common disk for the remainders.
We do all the divisions on one circle in Section~\ref{s:uniform_division} and finish the proof in Section~\ref{s:extension_proof}. First we estimate the coefficients as functions of $1/R$.

\subsection{Bounds in terms of the distance to the endpoints}

We will use the following elementary observation when we pass to the enlarged system. Let $T$ be the theory of real closed fields with the prescribed real analytic structure (Definition~3.2.3 of \cite{CluckersLipshitz2011}), the ordered scalar diagram and zero values off the boxes.
Suppose that for every finite list of analytic identities, scalar signs and domain conditions in the axioms there is a common refinement on which they hold, each identity on its entire cube.

\begin{lemma}\label{l:finite_fragment_transfer}
For every sentence $\psi$,
\begin{align}
    T\vdash\psi \Longrightarrow \exists D_\psi\text{ retained}\ \ \forall x\in D_\psi: \quad \cR_x\models\psi.
\end{align}
\end{lemma}

\begin{proof}
Take a common refinement for the finitely many axioms used in the proof of $\psi$. Each $\cR_x$ there satisfies these axioms since the identities hold on whole cubes and the functions are zero outside.
\end{proof}

Consider a coefficient $h(x,t)$ in the free case. We want to apply \eqref{e:reciprocal_strip_distance} at the finitely many endpoints in the $t$ variable. For this we need a lower bound by a power of the distance to an endpoint. By translating, we may take the endpoint to be zero.
\begin{lemma}\label{l:endpoint_powers}
If the graph of $f:(0,b)_K\to K_{>0}$ is given by a formula over $K$,
\begin{align}
    \exists N\in\dN_{\geq1}\ \exists\delta\in(0,b)_K\quad \forall s\in(0,\delta)_K:\quad f(s)>s^N.
\end{align}
For a definable $h:X\to K$, $X\subset[0,b]_K$, $0<b\leq1$, there exist a finite $D\subset[0,b]_K$ containing $0,b$, an $a\in K_{>0}$ and an integer $N\geq1$ such that
\begin{align}\label{e:endpoint_distance_bound}
    \min\{|h(t)|,|h(t)|^{-1}\}\geq a\,\dist(t,D)^N\;(t\in X,\ h(t)\ne0).
\end{align}
\end{lemma}

\begin{proof}
Put $\Delta=\dQ\oplus_{\mathrm{lex}}\Gamma$, with the rational coordinate first, $H=\dR((\Gamma))$ and $\cH=\dR((\Delta))$. Then
\begin{align}\label{e:elementary_hahn_chain}
    K\preccurlyeq_{\cD} H \preccurlyeq_{\cD}\cH.
\end{align}
In fact both Hahn fields are real closed by divisibility of $\Gamma$ and $\Delta$ (Section~3.1 of \cite{CluckersLipshitz2011}).
The named functions agree on $K$ by Definition~\ref{d:base}(\ref{i:scalar_signs}) and on $H$ because the same power series substitutions compute their values in $\cH$ (Example~2.1.4(2) of \cite{NguyenStoutVermeulen}). The assertion follows by quantifier elimination (Theorem~3.4.3 of \cite{CluckersLipshitz2011}).

Take $z=T^{(1,0)}$. As the first coordinate of $\nu(a)$ is zero for $a\in K^\times$, we have $0<z<a$ for all $a\in K_{>0}$. By \eqref{e:elementary_hahn_chain}, $f_{\cH}(z)>0$. If $\nu(f_{\cH}(z))=(r,\gamma)$, choose an integer $N>\max\{r,0\}$. Then
\begin{align}
    \nu(f_{\cH}(z)/z^N)=(r-N,\gamma)<(0,0) \Longrightarrow f_{\cH}(z)>z^N.
\end{align}
Over $K$ the set $\{s\in(0,b)_K:f(s)>s^N\}$ is a finite union of points and intervals. In $\cH$ the same description holds with the same endpoints. Since no positive endpoint can lie below or equal to $z$, the interval containing $z$ starts at zero.

For the second assertion partition $X^*=\{t\in X:h(t)\ne0\}$ into points and open intervals of continuity of $h$. Take for $D$ the points, all endpoints and $0,b$. With $d(t)=\dist(t,D)$ and $u(t)=\min\{|h(t)|,|h(t)|^{-1}\}$ put
\begin{align}
    m(s)=\min\bigl(\{1\}\cup\{u(t):t\in X^*,\ d(t)\geq s\}\bigr).
\end{align}
For $s>0$ we are taking a minimum on finitely many closed bounded subintervals of continuity. Thus $m(s)>0$ by the definable extreme value theorem. Also $m$ is definable and nondecreasing. By the first assertion choose $N,\delta$ with $m(s)>s^N$ for $0<s<\delta$. For $d=d(t)>0$ we obtain
\begin{align}
    u(t)\geq m(d)\geq
    \begin{cases}
        d^N,&d<\delta,\\
        m(\delta/2),&d\geq\delta
    \end{cases}
    \quad\geq m(\delta/2)d^N,
\end{align}
where we used $d,m(\delta/2)\leq1$. At the points of $D$ the assertion is immediate.
\end{proof}

In the free case take finitely many definable unary functions $h$ over $K$ defined and nonzero at $t_*$. Apply the lemma on their domains in $[0,1]$ and let $b_j$ list all positive points of the resulting sets $D_h$.

\begin{lemma}\label{l:reciprocal}
On a retained domain with $R\geq1$ and $|R-1/b_j|>1$ for $1\leq j\leq s$, there are $C>0$ and $N\in\dN$, depending on the finite list, such that
\begin{align}\label{e:base_unary_bounds}
    e^{-CV}(1+R)^{-N}\leq |h(x,1/R)|\leq e^{CV}(1+R)^N \quad(h\text{ in the list}).
\end{align}
\end{lemma}

\begin{proof}
By \eqref{e:interval_selection} retain \eqref{e:endpoint_distance_bound}, $h\ne0$ and \eqref{e:excluded_unit_strips} for the whole list. For $b_j\in D_h\setminus\{0\}$ take $L=1/b_j$ in \eqref{e:reciprocal_strip_distance}. Since $R\geq1$, we get
\begin{align}
    \dist(1/R,D_h)&=\min\biggl\{\frac1R,\min_{b_j\in D_h\setminus\{0\}}\Big|\frac1R-b_j\Big|\biggr\}
    \geq\frac{1}{2R^2},\\
    \min\{|h|,|h|^{-1}\}
    &\geq a_h\dist(1/R,D_h)^{N_h}\geq e^{-C_hV}(2R^2)^{-N_h}
\end{align}
by \eqref{e:base_height_bounds}. Thus we can take $N=2\max_h N_h$ and $C=\max_h(C_h+N_h\log 2)$ since $V\geq1$.
\end{proof}

In the dependent case $A=K$, so \eqref{e:base_height_bounds} gives \eqref{e:base_unary_bounds} with $Z=L$ in place of $R$ and $N=0$. We use this convention below.

\subsection{Base algebraic branches and parameter embeddings}

\begin{lemma}\label{l:base_branches}
For $A$ in \eqref{e:free_definable_closure},
\begin{align}
    K\preccurlyeq_{\cD} A\preccurlyeq_{\cD} M.
\end{align}
For a finite list $\sL$ of elements of $A$, including the coefficients of prescribed polynomial factors and inverses of nonzero resultants, there is a common retained domain $D$ such that
\begin{align}
    a\in C^\omega(D),\ e^{-CV}(1+R)^{-N}\leq |a|\leq e^{CV}(1+R)^N \quad(0\ne a\in\sL).
\end{align}
All identities and operation domains of the list hold on $D$.
\end{lemma}

\begin{proof}
Let $A_{\mathrm{fin}}$ be obtained from $K,t_*$ by field operations, the named functions and taking ordered real roots of polynomials. All these operations are definable, so $A_{\mathrm{fin}}\subset A$. Conversely, $A_{\mathrm{fin}}$ is real closed by Corollary~\ref{c:curve:real_closed} and inherits the analytic identities on the boxes. By Theorem~3.4.3 of \cite{CluckersLipshitz2011},
\begin{align}
    A_{\mathrm{fin}}\preccurlyeq_{\cD}M,\qquad
    A=\operatorname{dcl}_{\cD}(K,t_*)\subset A_{\mathrm{fin}}.
\end{align}
Indeed the unique solution in $M$ of a formula over $K,t_*$ must lie in $A_{\mathrm{fin}}$. This proves the claimed chain since $K\preccurlyeq_{\cD}M$.

Thus each entry of $\sL$ is a finite expression. Their intermediate values are definable functions of $t$, so we may retain the conditions at $t_*$ by \eqref{e:interval_selection}. For a restricted function keep the argument in the interior of its box, on the same face, or outside. Use the holomorphic extension in the first two cases and zero in the last.

To allow for multiple roots of $P$ we pass to $S=P/\gcd(P,\partial_Y P)$. In the Euclidean algorithm we keep the degrees fixed and the denominators nonzero. For the square-free polynomial $S$ we retain also the conditions
\begin{align}
    \operatorname{lc}(S)\operatorname{disc}(S)\ne0,\qquad \#\{y\in\dR:S(y)=0\}=s.
\end{align}
By the implicit function theorem the real roots $y_1<\cdots<y_s$ of $S$ are locally analytic. Their order identifies the branches on overlaps. To keep the multiplicity $m_i$ in $P$ impose
\begin{align}
    \partial_Y^j P(y_i)=0\quad(0\leq j<m_i),\qquad
    \partial_Y^{m_i}P(y_i)\ne0.
\end{align}
For a complex root take its two real algebraic coordinates and impose both parts of the equation. Only finitely many tests occur, so Lemma~\ref{l:reciprocal} gives the bounds on a common refinement.
\end{proof}

It remains to extend the embedding to $A$ without changing the series of any element of $K$. For a structure $B$ name each of its elements and write
\begin{align}\label{e:diagram}
    \ElDiag(B)=\{\varphi(b):B\models\varphi(b),\ b\in B^n,\ n\geq0\}.
\end{align}
Suppose $\iota_K:K\to H=\dR((\Gamma))$ preserves order and the named analytic functions, and $\cD\subset\cA((\Gamma))$.

\begin{lemma}\label{l:embedding}
For every $K\preccurlyeq_{\cD}A$, there are a divisible ordered group $G$ and a compatible ordered analytic embedding
\begin{align}
    \iota_A:A\hookrightarrow\dR((G)),\ \iota_A|_K=\iota_K.
\end{align}
\end{lemma}

\begin{proof}
Give $H$ its full system $\cB^*=\cA((\Gamma))$ and identify the names for $k\in K$ and $\iota_K(k)\in H$ in
\begin{align}\label{e:embedding_diagrams}
    \ElDiag_{\cD}(A) \ \cup\ \ElDiag_{\cB^*}(H).
\end{align}
Let $\phi(a,k)$ be a finite conjunction from the first diagram, where $k\in K^n$ and $a$ lists the other names. By elementarity and \eqref{e:elementary_hahn_chain},
\begin{align}
    A\models\exists y\,\phi(y,k)
    \ \Longrightarrow\ K\models\exists y\,\phi(y,k)
    \ \Longrightarrow\ H\models\exists y\,\phi(y,\iota_K(k)).
\end{align}
Thus $H$ realizes every finite part of \eqref{e:embedding_diagrams}. By compactness there is a common model $N$.

The full system is rich since $\dR(\Gamma)\subset\cB^*_0=H$. Let $G$ be the natural value group of $N$, identifying $\gamma\in\Gamma$ with the value of $T^\gamma$. By Theorem~3.1.3 of \cite{NguyenStoutVermeulen} and its proof, $N$ embeds analytically in $\dR((G))$ by a map which on $\cB^*_0$ is the natural inclusion.
Thus in the composition
\begin{align}
    A\hookrightarrow N\hookrightarrow\dR((G))
\end{align}
each $k\in K$ has exactly its original series. Since $N$ is real closed, $v(a)=n v(a^{1/n})$ for $a>0$ and $n\geq1$, proving divisibility of $G$.
\end{proof}

For later use, let $f$ have valuation zero with $f_0$ regular of order $s$. An identity of Hahn series with holomorphic coefficients gives
\begin{align}\label{e:least_rate_division}
    h=fQ+R,\quad \deg_z R<s \quad\Longrightarrow\quad \min\{\nu(Q),\nu(R)\}\geq\nu(h).
\end{align}
Indeed, suppose $\beta=\min\{\nu(Q),\nu(R)\}<\nu(h)$. Comparing coefficients at $\beta$ gives
\begin{align}
    0=h_\beta=f_0Q_\beta+R_\beta,\qquad \deg_zR_\beta<s.
\end{align}
By ordinary Weierstrass uniqueness $Q_\beta=R_\beta=0$ as germs and hence on the connected disk, contradicting the choice of $\beta$. Taking $h=0$ gives uniqueness.

\begin{lemma}\label{l:localized_analytic_system}
The rings \eqref{e:localized_analytic_system} satisfy the real Weierstrass system axioms with $\cE_0=A$. In particular,
\begin{align}
    \cE_{m,\alpha}\subset\cA_{m,\alpha}((G))
\end{align}
with the original radius $\alpha$ after specialization. Fix $\alpha>0$ and a divisor $f\in\cE_{n,\alpha}$ with $\nu(f)=0$ and regular degree $s$. There is $r=r(f,\alpha)>0$ such that every $h\in\cE_{m,\alpha}$, $m\geq n$, has unique quotient $Q$ and remainder $R$ on $P_r$ satisfying
\begin{align}
    h &=fQ+R,\ \deg_zR<s, \notag\\
    \max\{\|Q\|_{\mathrm{G}},\|R\|_{\mathrm{G}}\} &\leq\|h\|_{\mathrm{G}}.
\end{align}
The radius is independent of $h$ and its number of extra variables.
\end{lemma}

\begin{proof}
For the substitution $y=\epsilon$ on the original disk see Definition~3.2.2 of \cite{NguyenStoutVermeulen}. We follow Lemmas~3.2.3--3.2.4 of \cite{NguyenStoutVermeulen}, keeping track of the scalar factor in \eqref{e:localized_analytic_system}.

To add $aF(p,\epsilon)$ and $bH(p,\eta)$ take $c=\max\{|a|,|b|\}>0$ unless both scalars vanish. Subtracting the real residues $r,s$ of $a/c,b/c$ leaves infinitesimals $\delta,\delta'\in A$, so
\begin{align}
    \frac{aF(p,\epsilon)+bH(p,\eta)}{c}=(r+\delta)F(p,\epsilon)+(s+\delta')H(p,\eta).
\end{align}
The right hand side is one specialization in $(\epsilon,\eta,\delta,\delta')$. For a product use $FH$ in separate sets of auxiliary variables. Permutations and extraction of Taylor coefficients can also be made before specializing.
For $t>0$, $|p_0|_\infty<\alpha$, specialize $F(tp+p_0,ty)$ at $y=\epsilon/t$ to keep the radius $(\alpha-|p_0|_\infty)/t$. The embedding gives $\cE_0=A$.
To normalize a nonzero $f$, choose $i$ with $[p^i]f_{\nu(f)}\ne0$. Then $\nu([p^i]f)=\nu(f)$, so division by this scalar gives valuation zero.

We know the regular degree $s$ of $f=aF(p,\epsilon)$ only after specialization. To divide in $\cD$ we need this order with $y$ still free. By the strong Noetherian property (Theorem~3.2.2 of \cite{CluckersLipshitz2011}), on a disk depending on $F$,
\begin{align}\label{e:finite_noetherian_representation}
    F(p,y)=\sum_{i\in J} p^iF_i(y)U_i(p,y),\ |J|<\infty.
\end{align}
Here $F_i=[p^i]F$ and $\nu(U_i)=0$. Observe that all the $aF_i(\epsilon)$ are bounded, even if $a$ is large. Indeed
\begin{align}
    \nu\bigl(aF_i(\epsilon)\bigr)=\nu([p^i]f)\geq\nu(f)=0,
\end{align}
so we may write $aF_i(\epsilon)=r_i+\delta_i$ with $r_i\in\dR$ and $\nu(\delta_i)>0$. Replace just these infinitesimals by new variables, setting
\begin{align}\label{e:raw_normalized_divisor}
    g(p,y,\zeta)=\sum_{i\in J}p^i(r_i+\zeta_i)U_i(p,y).
\end{align}
Then $g(p,\epsilon,\delta)=f$. Since $\nu(U_i)=0$, any term containing $y$ or $\zeta$ has positive valuation after substitution. Hence
\begin{align}
    g_0(p,0,0)=f_0(p),\quad g_0(z,0,0,0)=z^s u(z),\quad u(0)\ne0.
\end{align}
We can now divide in $\cD$. For $h=bH(p,\eta)$ keep $y,\zeta$ and the argument $w$ of $H$ free and write
\begin{align}
    H(p,w)=g(p,y,\zeta)\widetilde Q+\widetilde R,\ \deg_z\widetilde R<s.
\end{align}
The representation of $f$ fixes $g$ and the radius in \eqref{e:finite_noetherian_representation}, taken at most $\alpha$. In the division axiom (Definition~2.1.1(2) of \cite{NguyenStoutVermeulen}) the remaining variables of $H$, including $w$, count as extra variables. Thus neither $H$ nor the length of $\eta$ affects the output radius. On this disk set
\begin{align}
    (Q,R)=b(\widetilde Q,\widetilde R) \big|_{(y,\zeta,w)=(\epsilon,\delta,\eta)}.
\end{align}
The terms of least valuation in $bH$ may cancel at $w=\eta$. Apply \eqref{e:least_rate_division} to $h=fQ+R$ after substitution to get $\min\{\nu(Q),\nu(R)\}\geq\nu(h)$ and uniqueness. The same bound holds for each Taylor coefficient in $z$.
\end{proof}

\section{Uniform bounds and division on a fixed contour}\label{s:uniform_division}

Suppose we divide $G$, holomorphic near $\overline D_r$, by $W_h(z)=z^2-h$. For $0<|h|<r^2/2$ the linear remainder $R_h$ is determined by the values of $G$ at $\pm\sqrt h$. In particular
\begin{align}
    R_h'(0)=\frac{G(\sqrt h)-G(-\sqrt h)}{2\sqrt h}.
\end{align}
As the zeros come together we lose a factor $|h|^{-1/2}$ if we estimate the two values separately. On the other hand, we have
\begin{align}\label{e:quadratic_circle}
    |W_h(\zeta)|\geq r^2-|h|>r^2/2\quad (|\zeta|=r,\ |h|<r^2/2).
\end{align}
Thus it is more convenient to use Cauchy's formula and write
\begin{align}\label{e:quadratic_remainder}
    R_h(z)=\frac{1}{2\pi i}\int_{|\zeta|=r} G(\zeta)\frac{\zeta+z}{\zeta^2-h}\dd \zeta.
\end{align}
Indeed $W_h$ divides $G-R_h$, see \eqref{e:division:remainder} below. Now \eqref{e:quadratic_circle} gives $\|R_h\|_r\leq4\|G\|_r$ independently of the distance between the roots. We can even set $h=0$ in the integral to get
\begin{align}\label{e:quadratic_double}
    R_0(z)=G(0)+G'(0)z.
\end{align}
In Theorem~\ref{t:extension} even the maximum of the divisor on the circle may tend to zero. Can we divide out a scalar and obtain \eqref{e:quadratic_circle} on some fixed circle? We shall see that we can take the scalar to be one of finitely many Taylor coefficients.

\subsection{Normalization by a Taylor coefficient}

We first bound the number of zeros on complex lines. Recall that a holomorphic function on a disk is $N$-valent if each value has at most $N$ distinct preimages there, see Definition~2.2 of \cite{BatenkovYomdin}.

Throughout this subsection the admissible real parameters $a$ and the graph of $F$ are definable over $K$ on a retained base domain. We may include in $a$ the free reciprocal and any bounded real arguments.

\begin{lemma}\label{l:valence}
Let $F(a,\cdot)$ be holomorphic on $D_{r_+}$. Then for any $0<r<r_+$ there exist $N=N(F,r,r_+)\geq1$ and a refinement such that for every admissible $a$ with $F(a,\cdot)$ nonconstant,
\begin{align}\label{e:valence}
    \#\{z\in D_r:F(a,z)=c\}\leq N\qquad\text{for all }c\in\dC .
\end{align}
\end{lemma}

\begin{proof}
Include in the parameter set the condition that $F(a,z_1)\ne F(a,z_2)$ for some $z_1,z_2\in D_{r_+}$. In real coordinates put
\begin{align}
    Y(a,c)=\{z\in D_r:F(a,z)=c\}.
\end{align}
By the identity theorem each point of $Y(a,c)$ is isolated. Thus by \L{}o\'s's theorem and \eqref{e:base:embeddings},
\begin{align}
    K\models\forall a,c\ \forall z\in Y(a,c)\ \exists s>0,\quad
    Y(a,c)\cap D(z,s)=\{z\}.
\end{align}
Decompose $Y$ over $(a,c)$ into $N$ cells in $K$. Each nonempty fiber of a cell is a point, being a discrete cell. We can now apply \eqref{e:retained_sentence} to the single assertion that no fiber contains $N+1$ distinct points.
\end{proof}

Applying Lemma~\ref{l:valence} to $F(a,\zeta u)$, with $u$ as one of the parameters, gives the same $N$ on all complex lines through the origin. This gives the following estimate in terms of the Taylor polynomial of degree $N$.

\begin{lemma}\label{l:finite_jet}
Let $F(a,\cdot)$ be holomorphic on $P_{r_+}^m$ and fix $0<r<R<r_+$. Then there exist $N=N(F,R,r_+)$ and $C=C(N,m,r,R)$ such that on a refinement we have
\begin{align}\label{e:finite_jet}
    \|F(a,\cdot)\|_r\leq C\max_{|\alpha|\leq N}|[p^\alpha]F(a,p)|
\end{align}
for every admissible $a$. In particular $F(a,\cdot)\equiv0$ if and only if $[p^\alpha]F(a,p)=0$ for all $|\alpha|\leq N$.
\end{lemma}

\begin{proof}
For $m=0$ take $N=0$, $C=1$. Otherwise write
\begin{align}
    F(a,\zeta u)&=\sum_{j\geq0} b_j(a,u)\zeta^j,\qquad |u|_\infty\leq1,\notag\\
    b_j(a,u)&=\sum_{|\alpha|=j}u^\alpha [p^\alpha]F(a,p).
\end{align}
By Lemma~\ref{l:valence} the nonconstant restrictions are $N$-valent on $D_R$. We may count multiplicities here. In fact, surround the preimages of $c$ by disjoint disks in $D_R$ and perturb $c$ to a nearby regular value. A zero of order $d$ gives $d$ distinct zeros in its disk by Rouch\'e's theorem. Hence by Biernacki's estimate (Theorem~2.1 of \cite{BatenkovYomdin}),
\begin{align}\label{e:biernacki_estimate}
    |b_j|R^j\leq \left(\frac{A(N)j}{N}\right)^{2N} \max_{1\leq k\leq N}|b_k|R^k,\ j>N.
\end{align}
The same inequality holds for constant restrictions. Putting $M=\max_{|\alpha|\leq N}|[p^\alpha]F(a,p)|$ we obtain
\begin{align}
    \max_{0\leq k\leq N}|b_k|R^k
    &\leq M\max_{0\leq k\leq N}\binom{k+m-1}{m-1}R^k,\notag\\
    \sup_{|\zeta|<r}|F(a,\zeta u)|
    &\leq \sum_{j\geq0}|b_j|R^j(r/R)^j\notag\\
    &\leq C(N,m,R) M\left(1+\sum_{j>N} j^{2N}(r/R)^j\right)\leq C(N,m,r,R)M.
\end{align}
Taking the supremum over $u$ proves \eqref{e:finite_jet}.
\end{proof}

Let us return to the choice of a circle. By \eqref{e:finite_jet}, dividing by a largest coefficient of degree at most $N$ gives a uniformly bounded family. Moreover the limit of this family cannot vanish identically, since one of its Taylor coefficients is $1$.

\begin{lemma}\label{l:normalization}
Let $F$ be as in Lemma~\ref{l:finite_jet} and assume that some Taylor coefficient of $F$ is nonzero in $A(i)$. Then on a refinement we can choose a nonvanishing coefficient $c=[p^{\alpha_*}]F$, $|\alpha_*|\leq N$, with the following properties.
\begin{enumerate}
    \item We have $\|F/c\|_r\leq 2C$, and $G=\lim_{\uf}F/c$ exists on inner disks with $[p^{\alpha_*}]G=1$. For any $0<r_c<r$ and $\epsilon>0$, finitely many conditions on the Taylor coefficients suffice to give $\|F/c-G\|_{r_c}<\epsilon$.
    \item If $m>0$, there exist real coordinates $p=ze+p'$, a circle $\gamma$ about $0$ and $s,\eta>0$ such that
    \begin{align}
        \inf_{\gamma\times\overline P_s}|(F/c)(ze+p')|\geq\eta .
    \end{align}
    On each slice $p'\in\overline P_s$ there are precisely $\ord_0 G$ zeros inside $\gamma$, counted with multiplicity.
\end{enumerate}
The refinement may be taken common to any finite collection of such families.
\end{lemma}

\begin{proof}
Put $a_\alpha=[p^\alpha]F$. By \eqref{e:finite_jet} some $a_\alpha$ with $|\alpha|\leq N$ is nonzero in $A(i)$. Among these finitely many coefficients choose $c=a_{\alpha_*}$ of largest modulus along $\uf$. Since the coefficients are definable by difference quotients, on a refinement we have
\begin{align}
    |a_\alpha|<2|c|\quad (|\alpha|\leq N),\qquad
    \|F/c\|_r\leq C\max_{|\alpha|\leq N}|a_\alpha/c|\leq 2C.
\end{align}
Montel's theorem gives the limit $G$ on inner disks, with $[p^{\alpha_*}]G=1$. For $m=0$ we have $F/c=1$. Otherwise Cauchy's estimate gives
\begin{align}
    \|F/c-G\|_{r_c}
    &\leq\sum_{|\alpha|\leq k_0}r_c^{|\alpha|}|a_\alpha/c-[p^\alpha]G|
     +4C\sum_{j>k_0}\binom{j+m-1}{m-1}(r_c/r)^j.
\end{align}
Choose $k_0$ so that the tail is less than $\epsilon/2$. The first sum tends to zero along $\uf$, so we need only impose that this finite sum be less than $\epsilon/2$.

Write $\ell=\ord_0 G=\min\{|\alpha|:[p^\alpha]G\ne0\}$ and let $G_\ell$ be its homogeneous part of degree $\ell$. Choose a real unit vector $e$ with $G_\ell(e)\ne0$, so $G(ze)=z^\ell(G_\ell(e)+O(z))$.
Take a small circle $\gamma$ about $0$ enclosing no other zero and put $4\eta=\min_\gamma|G(ze)|$. First choose $s$ small by continuity and then use the preceding tests with $\epsilon=\eta$ to get
\begin{align}
    |(F/c)(ze+p')-G(ze)| \leq\|F/c-G\|_{r_c}+|G(ze+p')-G(ze)|<2\eta
\end{align}
on $\gamma\times\overline P_s\subset P_{r_c}$. Thus $|F/c|>2\eta$ there, and Rouch\'e's theorem gives the zero count. For finitely many $F$ we impose all the tests at once.
\end{proof}

\subsection{Division on a fixed contour}

The contour integral \eqref{e:quadratic_remainder} is quite useful for estimates. To describe the graph of the remainder, however, we only have to require that $(g-R)/f$ be bounded near every zero of $f$.

At each division fix the number $d$ of zeros, counted with multiplicity. We allow as outputs of a contour operation the polynomial coefficients, the unit, the quotient and any prescribed derivatives.

\begin{lemma}\label{l:division:graph}
Let $\cT$ be a finite composition of these operations. There is a formula $\Theta_{\cT}$ over its named inputs such that, whenever the input identities and inequalities hold,
\begin{align}
    \Theta_{\cT}(a,y) \Longleftrightarrow a\in\Dom\cT\ \wedge\ y=\cT(a).
\end{align}
Here $a$ includes the parameters and the bounded variables, and $\Dom\cT$ is the domain of the composition.
\end{lemma}

\begin{proof}
Fix a transverse slice over the disk $D$. The boundary condition on the closed cylinder can be expressed by quantifying over a positive lower bound. For $u,v$ holomorphic near $\overline D$ with $v\ne0$ on $\partial D$ write
\begin{align}
    u\preceq_D v \Longleftrightarrow \exists c>0\ \forall z\in D:\ c|u(z)|\leq|v(z)|.
\end{align}
Thus $u/v$ is bounded off the zeros of $v$, or equivalently extends holomorphically across them. Write $W(z)=\prod_{j=1}^d(z-r_j)$ with $r_j\in D$, repetitions allowed, and require
\begin{align}
    W\preceq_D f &\quad\text{and}\quad f\preceq_D W, \notag\\
    R\in\dC[z]_{<d} &\quad\text{and}\quad g-R\preceq_D f. \label{e:division:bounded}
\end{align}
The first line says that $W$ and $f$ have the same zeros in $D$ with the same multiplicities. By the second, two remainders differ by a multiple of $W$ of degree $<d$ and hence agree. For existence put
\begin{align}\label{e:division:remainder}
    R(z)=\frac{1}{2\pi i}\int_{\partial D} \frac{g(\zeta)}{W(\zeta)} \frac{W(\zeta)-W(z)}{\zeta-z}\dd \zeta.
\end{align}
The divided difference is a polynomial of degree $<d$ in $z$, zero if $d=0$. Cauchy's formula yields
\begin{align}
    g(z)-R(z)=\frac{W(z)}{2\pi i}\int_{\partial D} \frac{g(\zeta)}{W(\zeta)(\zeta-z)}\dd \zeta\;(z\in D).
\end{align}
The unit $f/W$ and quotient $(g-R)/f$ are given at the zeros by continuous extension. For example the latter takes the value $y$ at $w$ exactly when
\begin{align}
    &\forall\epsilon>0\ \exists\delta>0\ \forall z\in D, \notag\\
    &\quad |z-w|<\delta\ \wedge\ f(z)\ne0 \ \Longrightarrow\ |g(z)-R(z)-yf(z)|<\epsilon |f(z)|.
\end{align}
Use difference quotients for the derivatives and quantify over the intermediate values to obtain $\Theta_{\cT}$. The order of the $r_j$ is immaterial since $W$ and all subsequent outputs are unique.
\end{proof}

For the estimates fix $X=\overline D\times\overline P_s$ and $\Sigma=\partial D\times\overline P_s$.
Write $\cA(X)$ for the Banach algebra of continuous functions on $X$ holomorphic in its interior, with the supremum norm. Let $\cP_{<d}$ be its closed subspace of polynomials of degree $<d$ in $z$, including $\cP_{<0}=\{0\}$.

\begin{lemma}\label{l:division:holomorphic}
Let $f$ be holomorphic near $X$ with $|f|\geq\eta>0$ on $\Sigma$. Suppose $f(\cdot,p')$ has $d$ zeros in $D$ counting multiplicities for each $p'\in\overline P_s$. Then
\begin{align}
    L_f:\cA(X)\times\cP_{<d}\longrightarrow\cA(X),\qquad (Q,R)\longmapsto fQ+R
\end{align}
is an isomorphism of Banach spaces. For $v$ near $f$ in $\cA(X)$, $L_v^{-1}g$ depends holomorphically on $(v,g)$, and the preparation polynomial and unit depend holomorphically on $v$.
\end{lemma}

\begin{proof}
Let $W$ be the monic polynomial of the enclosed zeros. Its coefficients are holomorphic near $\overline P_s$ by the argument principle and Newton's identities, as in Theorem~\ref{t:curve:division}. By \eqref{e:division:remainder},
\begin{align}
    \|R\|_X
    &\leq \rad(D)\sup_{\substack{(z,p')\in X\\\zeta\in\partial D}}
    \left|\frac{W(\zeta,p')-W(z,p')}{(\zeta-z)W(\zeta,p')}\right|\|g\|_X
    \leq C_f\|g\|_X.
\end{align}
Indeed the divided difference is a polynomial and $\inf_\Sigma|W|>0$. Even at $p'\in\partial P_s$ the slice $g(\cdot,p')$ is holomorphic in $D$, being a uniform limit of interior slices. Hence $Q=(g-R)/f$ extends across the zeros on every slice. For $z\in D$ we have
\begin{align}
    Q(z,p')=\frac{1}{2\pi i}\int_{\partial D}
    \frac{g(\zeta,p')-R(\zeta,p')}{f(\zeta,p')(\zeta-z)}\dd\zeta.
\end{align}
This gives joint continuity up to the transverse boundary. Near $\Sigma$ use $Q=(g-R)/f$ directly. By the maximum principle,
\begin{align}
    \|Q\|_X=\|Q\|_\Sigma\leq\eta^{-1}(\|g\|_X+\|R\|_X)
    \leq\eta^{-1}(1+C_f)\|g\|_X.
\end{align}
Together with uniqueness this proves bounded invertibility.

To vary $f$, put $B_h(Q,R)=L_f^{-1}(hQ)$. In the sum norm we have
\begin{align}
    L_{f+h}&=L_f(I+B_h),\qquad \|B_h\|\leq\|L_f^{-1}\|\|h\|_X,\notag\\
    L_{f+h}^{-1}&=\sum_{k\geq0}(-B_h)^kL_f^{-1}\qquad(\|L_f^{-1}\|\|h\|_X<1).
\end{align}
For preparation put $(Q_v,R_v)=L_v^{-1}(z^d)$. Since $\deg(z^d-W)<d$, uniqueness gives $R_f=z^d-W$ and $Q_f=W/f$. Thus $Q_f$ has no zero on $X$. For $v$ near $f$, $Q_v$ remains invertible and $vQ_v=z^d-R_v$ has $d$ zeros on each slice by Rouch\'e's theorem. The unit is $1/Q_v$.
\end{proof}

\subsection{Perturbation estimates on common domains}

To expand $\Phi(f,g)=L_f^{-1}g$ one might first truncate the expansions of $f$ and $g$. But even if $H+\Delta$ lies in the domain of $\Phi$, a partial sum $H+P$ need not. We first take the Taylor polynomial of $\Phi$ at $H$ and then substitute $P$.

Let $\Phi$ be holomorphic between Banach spaces near a compact set $S$ containing the range of $H$. Suppose $\Delta$ satisfies \eqref{e:fast:remainder} with coefficients $C_\rho$ and support $\la\subset[\delta,\infty)$, $\delta>0$.
Write $\la^+$ for the finite sums of elements of $\la$, including the empty sum $0$ even if $\la=\varnothing$.

\begin{lemma}\label{l:perturbation}
Let $B_0=\Phi(H)$ and for $\rho\in\la^+$, $\rho>0$, put
\begin{align}
    B_\rho=\sum_{\substack{1\leq k\leq \rho/\delta\\ \rho_1+\cdots+\rho_k=\rho,\ \rho_j\in\la}}
        \frac{D^k\Phi(H)[C_{\rho_1},\ldots,C_{\rho_k}]}{k!}.
\end{align}
Then the $B_\rho$ satisfy the coefficient bounds in \eqref{e:fast:remainder}. Moreover there exist $M,B>0$ such that on $Z\geq\max\{MV,B\}$ we have, for every $J\in\dR$,
\begin{align}
    \left\|\Phi(H+\Delta)-\sum_{\substack{\rho\in\la^+\\\rho<J}}q^\rho B_\rho\right\|\leq C_J e^{-JZ/2}.
\end{align}
Here $C_J$ may depend on $J$, while $M$ and $B$ are fixed.
\end{lemma}

\begin{proof}
By compactness, Cauchy's estimate on complex lines and polarization give $\|D^k\Phi(H)\|/k!\leq CK^k$ uniformly on $S$, with $K\geq1$. To make $K\|\Delta\|$ small we use \eqref{e:fast:remainder} at just one order.
Take $J_0>0$ with $\kappa J_0-\eta\geq\delta$. With $a_0,a_1,c_0$ nonnegative, put $b_1=\max\{a_1J_0+a_0,c_0\}$ and $m=\max\{b_1,m_{J_0}\}$. Since all rates are at least $\delta$,
\begin{align}\label{e:perturbation:first}
    \|\Delta\|\leq \left(A_{J_0}+\sum_{\rho<J_0}A_\rho\right) (1+Z)^m e^{-\delta Z+b_1V}=:C(1+Z)^m e^{-\delta Z+b_1V}.
\end{align}
For fixed $\rho>0$ the sum defining $B_\rho$ is finite since $k\delta\leq\rho$ and $\la\cap[\delta,\rho]$ is finite. For each product $T$ the exponent in \eqref{e:fast:remainder} adds up to $a_1\rho+ka_0\leq a'\rho$, $a'=a_1+a_0/\delta$. Thus
\begin{align}\label{e:perturbation:coeff}
    \|B_\rho\|\leq\sum_T\|T\|\leq D_\rho e^{a'\rho V}(1+Z)^{a'\rho}.
\end{align}
We now choose the domain, once for all orders. Take $M$ large and then $B$ large so that for $Z\geq B$,
\begin{align}
    \frac{b_1}{M}+\frac{\log(CK)+m\log(1+Z)}{Z}
    &<\frac{\delta}{2},\qquad
    \frac{a'}{M}+\frac{a'\log(1+Z)}{Z}<\frac12 .
\end{align}
Here we may enlarge $C$ so that $CK\geq1$. For $Z\geq MV$ and $Z\geq B$ it follows from \eqref{e:perturbation:first} and \eqref{e:perturbation:coeff} that
\begin{align}\label{e:perturbation:products}
    K\|\Delta\|&\leq e^{-\delta Z/2}<1/2,\notag\\
    e^{-\rho Z}\sum_T\|T\|&\leq D_\rho e^{-\rho Z/2}\quad(\rho\in\la^+,\ \rho>0),\notag\\
    e^{-\rho Z}\|C_\rho\|&\leq A_\rho e^{-\rho Z/2}\quad(\rho\in\la).
\end{align}
The sum of norms will be useful since truncation may keep only some of the products at a given rate.
Keeping $M,B$ fixed, let $J>0$ and take $k>2J/\delta$, $J'\geq J$ with $\kappa J'-\eta-c_0/M>J+1$. For $P=\sum_{\rho<J'}q^\rho C_\rho$ we have
\begin{align}
    \|P\|&\leq\sum_{\rho<J'} A_\rho,\quad
    \|\Delta-P\|\leq A_{J'}(1+Z)^{m_{J'}}e^{-(J+1)Z}\leq C_J e^{-JZ}.
\end{align}
Let $T_k$ be the Taylor polynomial of $\Phi(H+\cdot)$ at $0$ through order $k$. On the ball of radius $1+\sum_{\rho<J'}A_\rho$ its Lipschitz constant is uniform in $H$. Thus
\begin{align}
    \|\Phi(H+\Delta)-T_k(P)\| &\leq \|\Phi(H+\Delta)-T_k(\Delta)\|+\|T_k(\Delta)-T_k(P)\| \notag\\
    &\leq 2C(K\|\Delta\|)^{k+1}+C_{k,J'}\|\Delta-P\|\leq C'_J e^{-JZ}.
\end{align}
A product of rate $<J$ has fewer than $J/\delta$ factors and each rate is $<J\leq J'$. Thus all such products occur in $T_k(P)$.
Let $I$ be the finite set of rates $\rho\geq J$ retained in $T_k(P)$. By \eqref{e:perturbation:products},
\begin{align}\label{e:perturbation:error}
    \left\|\Phi(H+\Delta)-\sum_{\rho<J}q^\rho B_\rho\right\|
    \leq C'_J e^{-JZ}+\sum_{\rho\in I}D_\rho e^{-\rho Z/2}\leq C''_J e^{-JZ/2}.
\end{align}
For $J\leq0$ use boundedness near $S$.
\end{proof}

\subsection{Expansion of the quotient and remainder}

\begin{remark}\label{r:induction}
To divide by $F\ne0$ we first have to find a nonzero coefficient of $F$. Thus we prove the next three lemmas together by induction on the number of operations, applying Lemma~\ref{l:zero_expansion} to the divisor at the preceding step.
For now we omit ordered roots and bounded substitutions from \eqref{e:operations}. Both will follow from division in Section~\ref{s:extension_proof}.
\end{remark}

If we were only interested in the coefficient of order $\rho$, we could shrink the disk after each division, since only finitely many earlier orders enter. We want the remainder estimates at all orders on a fixed disk. The observation we use is that after normalization the divisor in each of these divisions is the same function $H$.

\begin{lemma}\label{l:division_expansion}
Let $F$ be as in Remark~\ref{r:induction}. Then there exist a retained domain $D$ and an $r>0$ such that \eqref{e:fast_expansion} and \eqref{e:fast:remainder} hold on $D\times P_r$ at every order, and
\begin{align}
    F,\ C_\rho\in C^\omega(D;H^\infty(P_s))\qquad(0<s<r,\ \rho\in\la).
\end{align}
For each $\rho$ the graph of $C_\rho$ on $D\times P_r$ is definable over the base functions. On any prescribed inner disk we have the following.
\begin{enumerate}
    \item In the free case $D=\Omega_{a,b}(D_0)$, and $C_\rho$ specializes at $t=\tau(x)$ as in Definition~\ref{d:fast_expansion}(\ref{i:slower_coefficients}).
    \item In the dependent case $C_\rho$ belongs to the base families.
\end{enumerate}
The formula defining the graph and the refinement for a specialization may depend on $\rho$.
\end{lemma}

\begin{proof}
A base family or an $a\in A$ has just the term of order zero, with the required bound given by \eqref{e:base_height_bounds} or \eqref{e:base_unary_bounds}. At $t=\tau\in K$ the graph defining $a$ gives a unique element of $K$ by elementarity and \eqref{e:retained_sentence}.
For $q^\lambda$ we can take $\kappa=1$, and for the initial families the assertion is part of Definition~\ref{d:fast_expansion}.

Let $0\ne h\in A(i)$. Applying \eqref{e:base_unary_bounds} to $|h|^2$ gives $|h|^{\pm1}\leq e^{CV}(1+Z)^N$. Write $S_J$ for the remainder of $F$ at order $J$. On dividing by $q^\lambda h$, we have
\begin{align}
    C_\sigma(F/(q^\lambda h))&=C_{\sigma+\lambda}(F)/h,\notag\\
    \|q^{-\lambda}S_{J+\lambda}/h\|
    &\leq A_{J+\lambda}(1+Z)^{m_{J+\lambda}+N}
    e^{-(\kappa J-\eta-(1-\kappa)\lambda)Z+(c_0+C)V}.
\end{align}
Thus we can keep $a_1$ in \eqref{e:fast:remainder} and replace $a_0$ by $a_0+a_1\lambda+\max\{C,N\}$. We include $|h|^2>0$ among the conditions for specialization. Multiplication by $q^\lambda h$ follows as well.

For a finite sum take $\rho_0<0$ below all the supports. Increasing $a_0$ on $[\rho_0,0]$ allows us to use $\max_i a_{1,i}$. For the remainders take $\kappa=\min_i\kappa_i$ and note that
\begin{align}
    S_{i,J}=S_{i,J'},\qquad
    -\kappa_i J'\leq-\kappa J+(\kappa_i-\kappa)|\rho_0|,\qquad J'=\max\{J,\rho_0\}.
\end{align}

Consider a nonzero input $F$. By Lemma~\ref{l:zero_expansion} at the preceding step there is a first $\lambda$ with $C_\lambda\not\equiv0$, and some Taylor coefficient of $C_\lambda$ is nonzero in $A(i)$. Here we use definability of derivatives. On a prescribed inner disk Lemmas~\ref{l:finite_jet} and~\ref{l:normalization} give
\begin{align}
    a &=q^\lambda h,\quad h=[p^{\alpha_*}]C_\lambda,\quad f=F/a=H+\Delta,\quad H=C_\lambda/h, \notag\\
    \|H\|_r &\leq 2C,\quad [p^{\alpha_*}]H=1,\quad \|\Delta\|_r\leq C'(1+Z)^m e^{-\delta Z+bV}. \label{e:fast_normalization}
\end{align}
Indeed the remaining rates are bounded below by some $\delta>0$. Subtracting $H$ leaves the remainders at positive cutoffs unchanged, so \eqref{e:perturbation:first} applies. At nonpositive cutoffs the remainder is $\Delta$ itself. In particular $\Delta\to0$ along $\uf$ since $Z/V\to\infty$.
Taking $c_*=[p^{\alpha_*}]F$ and retaining $Z>\max(MV,B)$ with $M>2b/\delta$ and $B$ large, we obtain
\begin{align}
    |c_*/a-1|\leq r^{-|\alpha_*|}\|\Delta\|_r<1/2.
\end{align}
Thus the germ is nonzero. For scalars $H=1$ and we recover \eqref{e:extension:relative_error}. In general the $H$ have compact closure on smaller disks.

For products and scalar reciprocals we apply Lemma~\ref{l:perturbation} to multiplication on the normalized families and to inversion near $1$. At any given rate the product and the geometric series for the reciprocal involve only finite sums.
Fixed pullbacks and extraction of Taylor coefficients are bounded linear operations on inner disks. In particular for $r_1<r_2$,
\begin{align}
    \|\partial^\beta F\|_{r_1}\leq \beta!(r_2-r_1)^{-|\beta|}\|F\|_{r_2}.
\end{align}
These operations preserve graphs and specializations, as does coefficientwise conjugation with reflection of the arguments. The same estimates hold for remainders.

Let us now divide by $F$. Take $r_0<r$ in \eqref{e:fast_normalization} and put $H_*=\lim_{\uf}H$ on $P_{r_0}$. Lemma~\ref{l:normalization} gives a cylinder $X\Subset P_{r_0}$ with $\inf_\Sigma|H_*|>0$.

We also need the case of a prescribed circle in Lemma~\ref{l:division_radius}. The coefficient $c$ in \eqref{e:uniform_divisor_circle} may differ from $c_*$. Write $C_0$ and $b_0>0$ for the bounds on $\|F/c\|_{r_0}$ and $\inf_\Sigma|F/c|$ respectively. By Cauchy's estimate and $f\to H_*$ along $\uf$,
\begin{align}
    \tfrac12\leq|c_*/a|&=|[p^{\alpha_*}](F/c)|\,|c/a|
     \leq C_0 r_0^{-|\alpha_*|}|c/a|,\notag\\
    \inf_\Sigma|H_*|&=\lim_{\uf}\inf_\Sigma |(F/c)(c/a)|
     \geq b_0 r_0^{|\alpha_*|}/(2C_0).
\end{align}
Thus in either case we can fix $0<4\eta\leq\inf_\Sigma|H_*|$. By the finite Taylor tests for $H$ and \eqref{e:fast_normalization}, on a refinement
\begin{align}\label{e:fast_contour_choice}
    \|H-H_*\|_X<\eta,\qquad \|\Delta\|_{r_0}<\eta.
\end{align}
By Rouch\'e's theorem $H$ and $f$ have the same number $d$ of zeros as $H_*$ on each slice. On $\Sigma$ we have $|H|\geq3\eta$, $|f|\geq2\eta$. Since $1/2<|c_*/a|<3/2$,
\begin{align}
    \|F/c_*\|_{r_0}\leq2\|f\|_{r_0},\qquad
    \inf_\Sigma|F/c_*|\geq\tfrac23\inf_\Sigma|f|\geq4\eta/3.
\end{align}
This gives \eqref{e:uniform_divisor_circle} with a Taylor coefficient of $F$ itself.

Now let $G\ne0$ be the dividend and normalize $G=bg$ in the same way, writing $g_0$ for the leading term of $g$. It suffices to divide $g$ by $f$, since $g=fQ+R$ gives $G=F(bQ/a)+bR$.
The bounds on a larger disk give compact closure of the pairs $(H,g_0)$ in $\cA(X)^2$. Each limiting divisor extends past $X$ with the same boundary lower bound and zero count.
Applying Lemmas~\ref{l:division:holomorphic} and~\ref{l:perturbation} to $\Phi(v,w)=L_v^{-1}w$ near this compact set gives \eqref{e:perturbation:coeff} and
\begin{align}
    \left\|(Q,R)-\sum_{\rho<J}q^\rho(Q_\rho,R_\rho)\right\|\leq C_J e^{-JZ/2}.
\end{align}
To identify the coefficients, substitute $v=f-H$ and $w=g-g_0$ into the Taylor identity $L_{H+v}\Phi(H+v,g_0+w)=g_0+w$. Both increments have only positive rates. Comparing terms of rate $\rho$ and using $f_0=H$ gives
\begin{align}
    G_\rho &=g_\rho-\sum_{\sigma>0}f_\sigma Q_{\rho-\sigma}, \notag\\
    (Q_\rho,R_\rho) &=L_H^{-1}G_\rho. \label{e:division:recursion}
\end{align}
Missing coefficients are zero. At rate zero we divide $g_0$ by $H$. At each subsequent rate only the dividend changes, so with the same $K_1=\sup_H\|L_H^{-1}\|<\infty$ we have
\begin{align}
    \|Q_\rho\|_X+\|R_\rho\|_X
        \leq K_1\left(\|g_\rho\|_X+ \sum_{0<\sigma\leq\rho}\|f_\sigma\|_X\|Q_{\rho-\sigma}\|_X\right).
\end{align}
For fixed parameters $Q_\rho=(G_\rho-R_\rho)/H$ extends across the circle since $H$ does not vanish there. Holomorphic dependence in $\cA(X)$ gives real-analytic dependence on the parameters. At each rate the recursion involves finitely many divisions, so Lemma~\ref{l:division:graph} gives the graphs.

For the specialization $t=\tau$ the base division \eqref{e:base:division} gives $Q_\rho$ only in the interior. How can we use this quotient on the circle at the next step? Fix the rate $\rho$ and an inner cylinder. As $H$ is bounded on a larger disk, we can choose $\delta_0>0$ so that
\begin{align}
    \inf_{\substack{(z,p')\in X\\\dist(z,\partial D)<\delta_0}} |H(z,p')|
    \geq\inf_\Sigma|H|-\delta_0\sup_X|\partial_z H|\geq 2\eta.
\end{align}
Only finitely many divisions occur up to rate $\rho$. Choose that many successively smaller circles in this collar and decrease the transverse radius slightly each time, keeping the inner cylinder fixed. Each quotient is defined past the next circle. Since $[p^{\alpha_*}]H=1$, the same normalization works throughout.

The remainders agree, as their difference has degree $<d$ and vanishes at all $d$ zeros with multiplicities. Hence the quotients agree as well on the smaller disk. This gives the specialization. The argument in the dependent case is identical. Only the identification of a given coefficient used the smaller circles. The estimates hold on $X$.

For preparation of $f$ divide $z^d$ by $f$. Write $W=z^d-R=fQ$ and $U=1/Q$. By compactness and continuity $Q_0=W_0/H$ is uniformly bounded above and away from zero on $X$, since it is zero-free even for limiting data. Apply the same perturbation lemma to the preparation map. Its unit coefficients satisfy
\begin{align}
    &U_0=1/Q_0, \notag\\
    &U_\rho=-U_0\sum_{0<\sigma\leq\rho}Q_\sigma U_{\rho-\sigma} \quad(\rho>0). \label{e:unit_rate_recurrence}
\end{align}
Since $U_0$ is the preparation unit of $H$, base division gives its specializations. For $F=af$ the polynomial is unchanged and the unit becomes $aU$. All tests used in this step concern the inputs.
\end{proof}

\subsection{Uniqueness from the coefficients and interpolation}

Recall that an identity in $A(i)$ holds on some refinement. If we have one such identity for each Taylor coefficient, we cannot simply intersect the corresponding domains, since a countable intersection need no longer be retained. For a single coefficient $C$ we get around this by Lemma~\ref{l:finite_jet}. For $F$ we will use the estimates at all orders along each covering curve.

\begin{lemma}\label{l:zero_expansion}
Let $C$ be a coefficient family and $F$ a family as in Remark~\ref{r:induction}, with connected parameter domains $D_C,D_F$, respectively. Then
\begin{enumerate}
    \item If $[p^\alpha]C=0$ in $A(i)$ for every $\alpha$, then $C\equiv0$ on $D_C\times P_r^m$.
    \item If $C_\rho(F)\equiv0$ for every $\rho$, then $F\equiv0$ on $D_F\times P_r^m$.
\end{enumerate}
\end{lemma}

\begin{proof}
On a fixed inner disk, Lemma~\ref{l:finite_jet} reduces the first assertion to the finitely many identities $[p^\alpha]C=0$ for $|\alpha|\leq N$. Impose these on one refinement by \eqref{e:interval_selection} or \eqref{e:retained_sentence}, and use analytic continuation on $D_C\times P_r^m$. In particular we may argue separately for each $C_\rho(F)$.

For the second assertion retain the conditions in the construction of $F$, including those on the normalizing scalars, and take $Z>\max(M_0V,B)$ with $M_0,B$ large. In the free case include both endpoints in the list for the base curves. Their lifts $\sigma$ in \eqref{e:cell:curves} cover the band as $0<\theta<1$ varies, even if $a=0$. In the dependent case include $L$ and take the base curves themselves. We claim that for each $\sigma$, with $E$ the corresponding Banach space,
\begin{align}
    F\circ\sigma\in\sH_0^{\Phi_\sigma}(E),\qquad W_\sigma(u)\leq C_\sigma Z(\sigma(u))\quad(u>u_\sigma). \label{e:curve_restriction_finite}
\end{align}

Let us see first why this suffices. Assume $C_\rho(F)\equiv0$ for every $\rho$ and fix one such curve $\sigma$. By Lemma~\ref{l:curve:leading}, if $F\circ\sigma$ is a nonzero germ there exist $v\ne0$ and real exponents $\lambda_i$ such that for all large $u$,
\begin{align}
    \|F\circ\sigma\|\geq \tfrac12\|v\|\exp\left(-\sum_i|\lambda_i|W_\sigma\right)
    \geq e^{-C'_\sigma Z},
\end{align}
where the last inequality follows from \eqref{e:curve_restriction_finite}. On the other hand $F$ itself is the remainder at every order. Taking $\kappa J>C'_\sigma+1+\eta+c_0/M_0$ and using $V<Z/M_0$ in \eqref{e:fast:remainder} gives
\begin{align}
    \|F\circ\sigma\|
    \leq A_J(1+Z)^{m_J}e^{-(\kappa J-\eta-c_0/M_0)Z}
    =o(e^{-C'_\sigma Z}).
\end{align}
Thus $F\circ\sigma$ vanishes on a tail. Even the order $J$ may depend on $\sigma$, so these tails need not cover an open set. By analyticity we have vanishing on the full intervals $I_\sigma$, whose images do cover an open set. Hence $F\equiv0$ on $D_F\times P_r^m$.

It remains to verify \eqref{e:curve_restriction_finite}. On $\sigma$ we have $Z=1/t_\theta$ or $Z=L$, so $Z$ belongs to the old curve field. Enlarge the list by Theorem~\ref{t:curve:enlargement} as in Definition~\ref{d:fast_expansion}(\ref{i:restriction_curves}). This gives the claim for the initial families.
For the old lengths and $Z$ the bound follows from \eqref{e:curve:top_bound} and $\max(W_\gamma,H_1,\ldots,H_k)=O_\gamma(V)$. By \eqref{e:curve:triangular}
\begin{align}
    Z &=c u_a+\sum_{a<\ell<M}d_\ell u_\ell+b, \notag\\
    q^\lambda &=e^{-\lambda b} \exp\left(-\lambda c u_a-\lambda\sum_{a<\ell<M}d_\ell u_\ell\right).
\end{align}
Here $b$ is bounded and has a limit by Lemma~\ref{l:curve:leading}. Hence the two factors belong to the enlarged field by Theorem~\ref{t:curve:composition} and the monomial condition, respectively.

For $A$ use Lemma~\ref{l:base_branches} and \eqref{e:curve:Taylor} on each box, taking zero outside. To take an ordered root, factor the polynomial over the complexification of the real closed curve field. By Lemma~\ref{l:curve:leading} the imaginary parts of the roots and the differences of real roots have fixed signs for large $u$, so the prescribed branch is in the same field.

Arithmetic and bounded linear operations preserve \eqref{e:curve_restriction_finite}. For division the point is to check that the limiting divisor on the curve still has no zero on $\Sigma$. In the notation of Lemma~\ref{l:division_expansion}, we may suppose $G\ne0$. The normalizing factors $a,b$ and their inverses restrict to the complexified curve field. By induction for $F,G$ and \eqref{e:fast_normalization}, with $M_0$ chosen as in \eqref{e:extension:relative_error}, we have along $\sigma$
\begin{align}
    (f,g)\circ\sigma &=(F/a,G/b)\circ\sigma\in\sH_0^{\Phi_\sigma}(\cA(X)^2), \notag\\
    \|f-H\|_X+\|g-g_0\|_X &\leq C(1+Z)^N e^{-\delta Z/2}\longrightarrow0.
\end{align}
Thus $(f,g)\circ\sigma$ is bounded and has a norm limit by Lemma~\ref{l:curve:leading}. By the last estimate this limit lies in the compact closure of the pairs $(H,g_0)$, so the limiting divisor is bounded away from zero on $\Sigma$.
Apply Theorem~\ref{t:curve:composition} to the holomorphic maps in Lemma~\ref{l:division_expansion} and restore the scalar factors to get \eqref{e:curve_restriction_finite}.
\end{proof}

\begin{lemma}\label{l:covering_curves}
Fix finitely many constructions as in Remark~\ref{r:induction}, retained domains and prescribed scalar signs at the sequence. Then there is a common refinement $D$ realizing these data such that
\begin{align}
    D=\bigcup_\gamma\gamma(I_\gamma),
\end{align}
where each $I_\gamma$ is connected and unbounded above, and the curves satisfy Definition~\ref{d:base}(\ref{i:curve_restriction}) at scale $Z$.
\end{lemma}

\begin{proof}
A scalar with zero expansion vanishes by Lemma~\ref{l:zero_expansion}. Otherwise \eqref{e:fast_normalization} gives \eqref{e:extension:relative_error}, reducing its sign to that of the first coefficient $h\in A$. Take common $M_0,B$ for our finite list.
The signs of the $h$, the domain conditions and the tests giving \eqref{e:fast_contour_choice} can be imposed together by \eqref{e:common_band} and \eqref{e:interval_selection}, or by \eqref{e:retained_sentence} if $Z=L$.
We may now choose the covering curves of the base, including the endpoints or $L$ in the list. The preceding proof gives \eqref{e:curve_restriction_finite} simultaneously for all the prescribed families, with $Z>M_0V\to\infty$ on each curve. This completes the induction of Remark~\ref{r:induction}.
\end{proof}

\section{Completion of the extension theorem}\label{s:extension_proof}

When dividing $g$ by $f$ in Section~\ref{s:uniform_division} we used the same circle at every order. Can we choose it before $g$ is given? In Theorem~\ref{t:extension} even the number of variables in $g$ is arbitrary.

Suppose $f$ is regular of order $s$ in $z$. We will see that, up to a nonzero constant, the limit used to choose the circle is just the leading coefficient of the joint series of $f$. A small circle about $0$ will then enclose exactly $s$ zeros.

\subsection{Algebraic roots and bounded substitution}

In Remark~\ref{r:induction} we postponed taking ordered roots and substituting bounded parameters. Both operations are already implicit in division. Indeed, if $f$ has a single simple zero in the disk, the remainder of $g$ is the value of $g$ at this zero. In particular, taking $g(z)=z$ recovers the zero.

Let $B$ denote the real scalar germs constructed so far. Two representatives $g_1,g_2$ of the same germ have the same expansion, since at the first rate $\mu$ where they differ, \eqref{e:extension:relative_error} would give
\begin{align}
    0=|g_1-g_2|\geq\tfrac12 q^\mu |C_\mu(g_1)-C_\mu(g_2)|>0
\end{align}
on a refinement. Conversely, a germ with zero expansion vanishes by Lemma~\ref{l:zero_expansion}. Hence $B$ is an ordered field, with the sign determined by the first nonzero coefficient.

\begin{lemma}\label{l:fast:real_closed}
The field $B$ is real closed. Moreover, letting $v(g)=\nu_q(g)$ for $g\ne0$ and $v(0)=+\infty$, we have a convex valuation on $B$ with
\begin{align}
    v(B^\times)=\dR,\qquad \cO_v/\mathfrak m_v=A.
\end{align}
\end{lemma}

\begin{proof}
The first terms of the expansions give
\begin{align}
    v(gh)=v(g)+v(h),\qquad v(g+h)\geq\min\{v(g),v(h)\},\qquad v(q^\lambda)=\lambda.
\end{align}
If $0<g\leq h$, then $v(g)\geq v(h)$, since otherwise $g-h$ would have positive first coefficient. Thus $\cO_v$ is convex. The map $C_0$ on $\cO_v$ fixes $A$ and has kernel $\{v>0\}$.

To check that $v$ is henselian, let $b\in A$ be a simple root of the reduction of a monic polynomial $P\in\cO_v[Y]$ of degree $n$. We may assume $P(b)\ne0$. Since $v(P'(b))=0$, the Newton correction $h=-P(b)/P'(b)$ has positive valuation. In the coordinate $Y=b+h(1+w)$ we have
\begin{align}
    g(w)&=\frac{P(b+h(1+w))}{hP'(b)}
          =w+\sum_{j=2}^n c_j(1+w)^j,\notag\\
    c_j&=\frac{P^{(j)}(b)h^{j-1}}{j!\,P'(b)},\qquad v(c_j)\geq (j-1)v(h)>0.
\end{align}
By \eqref{e:perturbation:first} we may thus require
\begin{align}
    \|g-w\|_{3/4}\leq\sum_{j=2}^n |c_j|(7/4)^j<1/4.
\end{align}
In particular $|g|>1/4$ on $|w|=1/2$ and $|[w]g-1|<1/3$ by Cauchy's estimate, so \eqref{e:uniform_divisor_circle} holds with $[w]g$. By Rouch\'e's theorem $g$ has one zero $\eta$ in $D_{1/2}$, necessarily real. As observed above, $\eta$ is the remainder on dividing $w$ by $g$, whence $\eta\in B$. Now
\begin{align}
    P(b+h(1+\eta))=0,\qquad v(h(1+\eta))\geq v(h)>0
\end{align}
by convexity. This proves the lifting assertion. Since $A$ is real closed by Lemma~\ref{l:base_branches} or the base hypotheses, and the value group is divisible, Prestel's criterion (Theorem~10.18 of \cite{KuhlmannValuation}) gives the lemma.
\end{proof}

\begin{corollary}\label{c:fast:roots}
Let $P\in B(i)[Y]$ be a monic polynomial of degree $n$. Then there exist $r_1,\ldots,r_n\in B(i)$ satisfying \eqref{e:fast:remainder} such that on a common refinement
\begin{align}
    P(Y)=\prod_{j=1}^n(Y-r_j)
\end{align}
pointwise. On this same refinement the distinct real roots can be taken in increasing order with constant multiplicities.
\end{corollary}

\begin{proof}
Factor $P$ over $B(i)$ and realize the coefficient identities on one refinement by Lemma~\ref{l:zero_expansion}. The factors have the required expansions by Lemma~\ref{l:division_expansion}. Writing $r_j=u_j+iv_j$, apply Lemma~\ref{l:covering_curves} to the $v_j$ and the differences $u_i-u_j,v_i-v_j$. Their signs tell us which roots are real, which coincide and in what order the real roots occur.
\end{proof}

For a linear divisor $z-a-h$ the same observation allows us to vary $a$ in a whole box while keeping $h$ free.

\begin{lemma}\label{l:substitution}
Let $F$ be a family in $m$ bounded variables and $Q$ a compact real box in the open polydisk of $F$. Then there exists $r=r(F,Q)>0$ such that for any $a\in Q(K_Z)$,
\begin{align}
    h\longmapsto F(a+h),\qquad h\in P_r,
\end{align}
is obtained by the operations in Remark~\ref{r:induction} and satisfies \eqref{e:fast:remainder} with $h$ free. Here the refinement may depend on $a$.
\end{lemma}

\begin{proof}
We argue by induction on the construction of $K_Z$. For an algebraic root divide by the leading coefficient and apply Corollary~\ref{c:fast:roots}. At a substitution we may therefore take $a\in B^m$, retaining $a\in Q$ by Lemma~\ref{l:covering_curves}.

Let $R_i$ be the radii for $F$, $q_i=\sup_{u\in Q}|u_i|$ and $m\geq1$. Choose $r,\rho_i,\eta>0$ with
\begin{align}
    q_i+2r<\rho_i<R_i,\qquad m\eta<\min\{r/2,\min_i(R_i-\rho_i)\}.
\end{align}
Starting with $F_0=F$, divide successively on $|z_j|=\rho_j$,
\begin{align}
    F_{j-1}&=(z_j-a_j-h_j)Q_j+F_j,\notag\\
    F_j&= F(a_1+h_1,\ldots,a_j+h_j,z_{j+1},\ldots,z_m).
\end{align}
Indeed, at step $j$ allow $|h|_\infty\leq r+\eta_j$ and $|z_i|\leq\rho_i+\eta_j$ for $i>j$, where $\eta_j=(m-j+\tfrac12)\eta$. The dividend is defined past this cylinder since $\eta_{j-1}-\eta_j=\eta$ for $j>1$, and for $j=1$ we are inside the original polydisk. On the circle
\begin{align}
    |z_j-a_j-h_j|\geq\rho_j-q_j-r-m\eta>r/2.
\end{align}
Thus \eqref{e:uniform_divisor_circle} holds with coefficient $1$, and evaluating at the zero gives the formula for $F_j$. Since $\eta_m=\eta/2$, Lemma~\ref{l:division_expansion} applies to $F_m$ on $P_r$ with the same $r$ for all $a\in Q(K_Z)$.
\end{proof}

Taking $h=0$ shows that $K_Z=B$. Thus the three lemmas of Remark~\ref{r:induction} apply to all the constructions in \eqref{e:operations}.

\subsection{Common radii for the extended coefficient series}

Put $G^\sharp=\dR\mathbin{\mathrm{lex}}G$, comparing the fast orders first. There are only finitely many fast orders below each cutoff, each with well-ordered slow support, so the joint support is well ordered.
To see why this matters, consider division by $p-q$. In the ring of arbitrary power series in $p$ over the scalar Hahn field,
\begin{align}
    (p-q)^{-1}=-\sum_{j\geq0}q^{-j-1}p^j
\end{align}
so on dividing $1$ by $p-q$ we could take either $0$ or $1$ as remainder. The support on the right is excluded since the exponents $(-j-1,0)$ have no least element.

There is a small point concerning the disk of convergence. All the $C_\rho$ are defined on the same disk, whereas in passing to their series at $p^*$ the radii $s_{\rho,p^*}$ in \eqref{e:translated_base_expression} may go to zero with $\rho$. We will compare these series on overlaps. Since we will also have to divide near the complex zeros of a divisor, let us first recall how to do complex division in a real system.

Write $\cB^{\dC}=\cB+i\cB$ for any system $\cB$ satisfying the axioms for $\cD$.

\begin{lemma}\label{l:complex_division}
Let $f\in\cB^{\dC}_{n,\alpha}$ with $\nu(f)=0$ and $f_0(z,0)=z^s u(z)$, $u(0)\ne0$. Then there exists $r=r(f,\alpha)>0$ such that for any $m\geq n$ and $g\in\cB^{\dC}_{m,\alpha}$ there are unique $Q,R\in\cB^{\dC}_{m,r}$ satisfying
\begin{align}
    g &=fQ+R,\qquad \deg_zR<s, \notag\\
    \max\{\|Q\|_{\mathrm{G}},\|R\|_{\mathrm{G}}\} &\leq\|g\|_{\mathrm{G}}.
\end{align}
If the real and imaginary parts in doubled real variables belong to the system, we may first translate to any complex center in their common domain.
\end{lemma}

\begin{proof}
Denote by $\overline f$ the coefficientwise conjugate of $f$. We can divide by $h=f\overline f$ in the real system. For $s=0$ this suffices since $1/f=\overline f/h$. For $s>0$ the remainder has degree less than $2s$, and we want to get rid of the terms of degree $s,\ldots,2s-1$. To this end divide the real and imaginary parts of $g,f,fz,\ldots,fz^{s-1}$ by $h$. Thus
\begin{align}
    g=hq+R_*,\qquad fz^j=hA_j+M_j\quad(0\leq j<s),\qquad \deg_z R_*,\deg_z M_j<2s.
\end{align}
Let $T=([z^{s+i}]M_j)_{0\leq i,j<s}$.
At exponent zero with the other variables set equal to zero,
\begin{align}
    (M_j)_0(z,0)&\equiv z^{s+j}u(z)\pmod {z^{2s}},\notag\\
    (T_0(0))_{ij}&=
    \begin{cases}
        [z^{i-j}]u,&i\geq j,\\
        0,&i<j.
    \end{cases}
\end{align}
It follows that $d=\det T$ has $d_0(0)=u(0)^s\ne0$. Degree-zero division by $d\overline d$ gives $T^{-1}=\operatorname{adj}(T)\overline d/(d\overline d)$ on a disk independent of $g$. Thus
\begin{align}
    (S_j)_{j<s} &=T^{-1}([z^{s+i}]R_*)_{i<s},\quad R=R_*-\sum_{j<s}S_jM_j, \notag\\
    g &=R+f\left(\sum_{j<s}S_jz^j+\overline f\left(q-\sum_{j<s}S_jA_j\right)\right).
\end{align}
Now $\deg_zR<s$ by construction. The estimate and uniqueness follow from \eqref{e:least_rate_division}. At a complex center $a+ib$ apply this argument to $B(a+z,b)$, where $B(u,v)$ combines the real and imaginary parts at $u+iv$. The identity holds first for real $z$ and then coefficientwise by holomorphy.
\end{proof}

To compare the series at different centers let $D$ be the difference of two expressions \eqref{e:translated_base_expression} on a common small real box $J$. If the functions agree on a refinement, then at each $w\in J$ we have
\begin{align}
    0=\iota_A(D(w))=\sum_\gamma D_\gamma(w)T^\gamma,
\end{align}
so each $D_\gamma$ vanishes on $J$ and hence by holomorphy on the disk. Conversely, if the series vanishes then Hahn substitution gives $A\models\forall w\in J\ D(w)=0$.
Writing the scalar parameters as in Lemma~\ref{l:base_branches}, we transfer this single sentence by $A\preccurlyeq_{\cD}M$ and \eqref{e:interval_selection} or \eqref{e:retained_sentence}. Thus one refinement gives equality throughout $J$ and hence on the complex disk.

Complex constants are allowed in this argument. In doubled coordinates $B(u,v)=E(u+iv)$ the identities
\begin{align}
    \partial_u^\alpha\partial_v^\beta B(0,0)=i^{|\beta|}\partial_w^{\alpha+\beta}E(0)
\end{align}
pass to series by Taylor extraction, so evaluation at a real pair gives formal evaluation at its complex point. We also allow $w=M_1v+\epsilon$ with fixed complex $M_1$ and infinitesimal $\epsilon\in A(i)^m$. Successive degree-one divisions in $\cE+i\cE$ by Lemmas~\ref{l:localized_analytic_system} and~\ref{l:complex_division} give
\begin{align}
    E(w)=R(v)+\sum_j\bigl(w_j-(M_1v)_j-\epsilon_j\bigr)Q_j(w,v), \quad R\in\cE+i\cE.
\end{align}
In the series we first translate by $\epsilon$ using Lemma~\ref{l:localized_analytic_system} and then set the translated variable equal to $M_1v$. Thus $R(v)=E(M_1v+\epsilon)$.
For the functions themselves we transfer the identity on a small box and retain a bound on $|\epsilon|_\infty$ small enough to make the same substitution on an inner disk in $v$.

\begin{lemma}\label{l:overlaps}
Suppose for each $\rho$ that $C_\rho$ has a representation \eqref{e:translated_base_expression} near every point of $P_R$. Then for any $0<r<R$ the local series agree on overlaps in $P_r$ and give a single series
\begin{align}
    C_\rho^{\mathrm{form}}=\sum_{\gamma\in G} c_{\rho,\gamma}(p)T^\gamma,\qquad c_{\rho,\gamma}\in\cO(P_r),
\end{align}
with well-ordered support. In particular the disk $P_r$ is independent of $\rho$.
\end{lemma}

\begin{proof}
Fix $\rho$ and a point $p$ in an overlap. The two expressions for $C_\rho$ agree on a common refinement along $\uf$, so evaluation at $p$ gives the same element of $A(i)$. Hence
\begin{align}
    \sum_\gamma c^i_{\rho,\gamma}(p)T^\gamma =\sum_\gamma c^j_{\rho,\gamma}(p)T^\gamma.
\end{align}
Comparing coefficients, with missing terms taken to be zero, gives the assertion on overlaps. A finite cover of $\overline P_r$ gives holomorphic coefficients supported in a finite union of well-ordered sets.
The cover may depend on $\rho$. By the identity theorem no nonzero coefficient is lost on restriction.
\end{proof}

Recall that in \eqref{e:fast_normalization} we chose a circle by looking at the limit $H_*$ of $H$ along $\uf$. For division of the series it is the coefficient $H_0$ of $T^0$ which enters. The normalization by a Taylor coefficient gives the following identification.

\begin{lemma}\label{l:leading_divisor}
Let $H$ be a family at the preceding scale with $\|H\|_{r_1}\leq C$ and $[p^{\alpha_*}]H=1$. Suppose on $P_{r_0}$, $0<r_0<r_1$, the Taylor coefficients of its formal series are $\iota_A([p^\alpha]H)$. Then
\begin{align}
    \nu(H)=0,\qquad H_0=H_*=\lim_{\uf}H\quad\text{on }P_{r_0}.
\end{align}
\end{lemma}

\begin{proof}
Put $b_\alpha=[p^\alpha]H$. By Cauchy's estimate
\begin{align}
    |b_\alpha|\leq C r_1^{-|\alpha|},\qquad \nu(b_\alpha)\geq0,\qquad b_{\alpha_*}=1.
\end{align}
Any negative exponent of $H$ would occur in some $b_\alpha$, while $b_{\alpha_*}=1$ excludes positive valuation. By Montel's theorem the limit is uniform on $P_{r_0}$. Taking residues of the $b_\alpha$ and using Cauchy's formula gives
\begin{align}
    [p^\alpha]H_0=[T^0]\iota_A(b_\alpha)
    =\lim_{\uf}[p^\alpha]H=[p^\alpha]H_*.
\end{align}
Without the normalization, boundedness still gives $\nu(H)\geq0$. If $|H(0)|$ is bounded away from zero, the same argument gives $H_0(0)\ne0$.
\end{proof}

\subsection{Comparison of actual and formal division}

Let $X=\overline D\times\overline P_s$ be the cylinder in Lemma~\ref{l:division_expansion}, and $H$ the normalized leading divisor. Suppose for a moment that all the coefficients in \eqref{e:division:recursion} had series up to the circle. We could then use \eqref{e:division:remainder} at each step. The trouble is that the quotient at one step occurs in the next dividend, and we only know its series in the interior of $X$.

Recall how little we needed to determine the remainder for $z^2-h$ in \eqref{e:quadratic_double}. When the two roots come together, the value and the first derivative at $0$ still determine the remainder. Similarly, near a zero of multiplicity $m_i$ of $H_*$ we will divide by a monic polynomial of degree $m_i$. This gives $m_i$ conditions on the remainder whether or not the zero splits.

\begin{lemma}\label{l:local_remainders}
Let $H$ have local expressions \eqref{e:translated_base_expression} on the larger disk used for normalization and let $\psi\in\cA(X)$. Write
\begin{align}
    (Q,R)=L_H^{-1}\psi,\qquad \psi=HQ+R .
\end{align}
If $\psi$ has local expressions \eqref{e:translated_base_expression} in the interior of $X$, then so do $Q$ and $R$.
\end{lemma}

\begin{proof}
Fix $p'_*\in P_s$ and put $w=p'-p'_*$. By Lemmas~\ref{l:overlaps} and~\ref{l:leading_divisor}, the leading coefficient of the series of $H$ is $H_*=\lim_{\uf}H$. Since $H_*\ne0$ on $\Sigma$ by \eqref{e:fast_contour_choice}, we may write $z_1,\ldots,z_l$ for the distinct zeros of $H_*(\cdot,p'_*)$ in $D$, with multiplicities $m_i$ and $\sum_i m_i=d$.

Let us first work near $z_i$. Write $\zeta=z-z_i$, so that $H_*(z_i+\zeta,p'_*)=\zeta^{m_i}u_i(\zeta)$ with $u_i(0)\ne0$. Applying Lemmas~\ref{l:localized_analytic_system} and~\ref{l:complex_division} to the germs in $\cE+i\cE$, we have
\begin{align}
    \zeta^{m_i}=H A_i+B_i,\quad \psi=H Q_i+R_i,\quad \deg_\zeta B_i,\deg_\zeta R_i<m_i.
\end{align}
Taking exponent zero in the first identity is legitimate since $\nu(A_i),\nu(B_i)\geq0$. At $w=0$ this gives
\begin{align}
    (B_i)_0(\zeta,0)=\zeta^{m_i}\big(1-u_i(\zeta)(A_i)_0(\zeta,0)\big).
\end{align}
The left hand side has degree less than $m_i$. Hence $(B_i)_0(\zeta,0)=0$ and $(A_i)_0(0,0)=1/u_i(0)$. In particular $A_i$ is a unit by degree-zero division, and
\begin{align}
    W_i=\zeta^{m_i}-B_i=HA_i,\qquad (W_i)_0(z,0)=(z-z_i)^{m_i}.
\end{align}
Realize both identities and $A_i A_i^{-1}=1$ on a common refinement. Take disjoint closed disks $\overline D_i\Subset D$ about the $z_i$ in these neighborhoods and put $\Gamma'=\partial D\cup\bigcup_i\partial D_i$. By continuity in $w$ and the finite Taylor tests for $H$, for all sufficiently small $w$ we may require
\begin{align}
    \sup_{\Gamma'}|H(z,p'_*+w)-H_*(z,p'_*)| <\min_{\Gamma'}|H_*(z,p'_*)|.
\end{align}
By Rouch\'e's theorem $H$ has $m_i$ zeros in $D_i$, precisely those of $W_i$ since $A_i$ is a unit. The count on $\partial D$ is $d$, so there are no other zeros.

We now have a polynomial $R_i$ near each $z_i$. In order that $(\psi-R)/H$ extend across the zeros in $D_i$, it suffices to have $W_i\mid(R-R_i)$, since $W_i=HA_i$. Thus, over the ring $\sC$ of $\cE+i\cE$ germs in $w$, we are led to solve
\begin{align}\label{e:interpolation}
    \deg_z R<d,\qquad R\equiv R_i\pmod{W_i}\quad(1\leq i\leq l).
\end{align}
Consider the map between free $\sC$-modules of rank $d$,
\begin{align}
    \mathcal L:\sC[z]_{<d}\longrightarrow\bigoplus_i\sC[z]_{<m_i},
    \qquad S\longmapsto(S\bmod W_i)_i .
\end{align}
Since the $W_i$ are monic, the matrix entries are polynomials in their coefficients and have nonnegative valuation. At exponent zero and $w=0$,
\begin{align}
    S\in\ker\mathcal L_0(0)
    \quad\Longrightarrow\quad
    \prod_i(z-z_i)^{m_i}\mid S,\qquad \deg_z S<\sum_i m_i=d .
\end{align}
Thus $S=0$. By degree-zero division $\det\mathcal L$ is a unit. Solving \eqref{e:interpolation} and using $W_i=HA_i$ gives near $z_i$
\begin{align}
    R-R_i&=W_i T_i,\notag\\
    \psi-R&=HQ_i-W_iT_i=H(Q_i-A_iT_i).
\end{align}
Transfer these finitely many identities to a common transverse disk, repeating the boundary test if the $D_i$ have to shrink. Thus $(\psi-R)/H$ extends across every zero, agreeing with $Q_i-A_iT_i$ near $z_i$.
By \eqref{e:division:bounded} this identifies the contour remainder. Elsewhere $H_*\ne0$ and degree-zero division gives the quotient directly. This also covers $d=0$, when $R=0$.
\end{proof}

In applying the lemma to \eqref{e:division:recursion}, notice that we are free to shrink the neighborhood of an individual zero as often as we wish. At each order the conclusion holds on the full interior of $X$.

\begin{lemma}\label{l:formal_division}
Let $F$ be constructed on $P_R^m$ by the operations in \eqref{e:operations}. Then each $C_\rho(F)$ has the local representations \eqref{e:translated_base_expression}. For any $0<r<R$ the correspondence
\begin{align}
    F\longmapsto\widehat F=\sum_{\rho,\gamma} c_{\rho,\gamma}(p)T^{(\rho,\gamma)}
    \in\cA_{m,r}((G^\sharp))+i\cA_{m,r}((G^\sharp))
\end{align}
commutes with these operations and with conjugation. In particular, if $g=fQ+R$ is a contour division and $d$ is the number of zeros inside the circle, counted with multiplicity, then in the interior of the cylinder
\begin{align}
    \widehat g=\widehat f\,\widehat Q+\widehat R,\qquad \deg_z\widehat R<d.
\end{align}
If $f$ is regular of order $d$ at $0$, this is the Weierstrass division at $0$.
\end{lemma}

\begin{proof}
For the initial families this is \eqref{e:translated_base_expression}. We have already discussed affine changes and the use of complex coordinates. Sums and products are clear, and for differentiation we take a Taylor coefficient in a free increment. To invert a nonzero scalar, write it as $q^\lambda h(1+\epsilon)$ as in \eqref{e:fast_normalization}. In $q^{-\lambda}h^{-1}\sum_{k\geq0}(-\epsilon)^k$ only finitely many terms enter at each rate.

Consider division as in \eqref{e:division:recursion}. We divide $g_0$ by $H$ and at each subsequent rate $\rho$ divide $G_\rho$ by the same $H$. Since only quotients of lower order occur in $G_\rho$, Lemma~\ref{l:local_remainders} gives local expressions for $Q_\rho,R_\rho$ inductively throughout the interior of $X$. By Lemma~\ref{l:overlaps}, on any inner cylinder,
\begin{align}
    \widehat g_\rho=\widehat H\,\widehat Q_\rho+\widehat R_\rho+
      \sum_{0<\sigma\leq\rho}\widehat f_\sigma\widehat Q_{\rho-\sigma}.
\end{align}
Multiplying by $T^{(\rho,0)}$ and summing gives the joint identity.

For uniqueness it suffices to look at the first exponent $\beta$ at which two divisions differ. By Lemma~\ref{l:leading_divisor},
\begin{align}
    H_*\,\delta Q_\beta+\delta R_\beta=0,\qquad \deg_z\delta R_\beta<d.
\end{align}
On each slice the polynomial $\delta R_\beta$ vanishes at the $d$ zeros of $H_*$ counted with multiplicity, whence $\delta R_\beta=\delta Q_\beta=0$. For regular order $d$ at $0$, uniqueness holds already for germs by \eqref{e:least_rate_division}.

For preparation, $Q_0=W_0/H$ is uniformly bounded above and away from zero by the proof of Lemma~\ref{l:division_expansion}. Thus Lemma~\ref{l:leading_divisor} allows degree-zero division by $Q_0$ at every center. Use \eqref{e:unit_rate_recurrence} at higher rates and restore the scalar factors. Real data give real series by uniqueness under conjugation. The factorization in Corollary~\ref{c:fast:roots} passes to the series, with the order of real roots determined by the signs of their differences.

Finally let us return to $F(a+h)$ in Lemma~\ref{l:substitution}. If we expand at $a_*+h$, where $a_*=\lim_{\uf}a$, infinitely many terms may enter at the same rate, since all powers of $a-a_*$ may have fast order zero. We therefore expand at $a_0+h$, where
\begin{align}
    a_0=C_0(a)\in A^m,\qquad \epsilon=a-a_0.
\end{align}
By convexity in Lemma~\ref{l:fast:real_closed} we have $\nu_q(a_j)\geq0$, so $\nu_q(\epsilon_j)>0$ and $\epsilon\to0$ along $\uf$ by \eqref{e:perturbation:first}. Thus $a_0-a_*$ is infinitesimal in the slow field. For $h$ near any interior point $h_*$ we get $C_\rho(a_0+h)$ by using \eqref{e:translated_base_expression} at $a_*+h_*$ with increment $(a_0-a_*)+(h-h_*)$.

We claim that
\begin{align}\label{e:substitution:coeff}
    C_\lambda(F(a+h))=\sum_{\rho,\alpha}
    \frac{(\partial^\alpha C_\rho)(a_0+h)}{\alpha!}
    [q^{\lambda-\rho}]\epsilon^\alpha .
\end{align}
Indeed at the $j$th division of Lemma~\ref{l:substitution}, writing $z=z_j$, $b=a_{0,j}+h_j$, we have an identity of fast series
\begin{align}
    F_{j-1}=(z-b-\epsilon_j)Q_j+F_j,\qquad \partial_z F_j=0.
\end{align}
Retaining $|\epsilon|_\infty<r/4$ gives $\rho_j-|b|>r/4$. Thus the coefficients in this identity are holomorphic near $b$ and we can make the formal substitution
\begin{align}
    \sum_\rho q^\rho L_\rho(z)\longmapsto
    \sum_\rho q^\rho\sum_{k\geq0}\frac{\partial_z^k L_\rho(b)}{k!}\epsilon_j^k .
\end{align}
For $\epsilon_j\ne0$ only $\rho\leq\lambda$ and $k\leq(\lambda-\rho)/\nu_q(\epsilon_j)$ enter at rate $\lambda$, and for $\epsilon_j=0$ only $k=0$ enters. These sums being finite at each rate, the substitution preserves products by Leibniz's rule. In particular it sends $z-b-\epsilon_j$ to zero and fixes $F_j$. Repeating in the $m$ variables gives \eqref{e:substitution:coeff}. Applying $\iota_A$ to the Taylor coefficients of this finite sum gives the asserted formal substitution with $h$ free.
\end{proof}

\subsection{Division radius and quantifier elimination}

Let $r_{\mathrm{act}}$ and $r_{\mathrm{form}}$ be common radii for the estimates and the formal coefficients respectively. Put
\begin{align}
    \cD_{Z,n,\alpha}=\{F\in\cD_Z:\min(r_{\mathrm{act}}(F),r_{\mathrm{form}}(F))>\alpha\}.
\end{align}
For germs we have
\begin{align}\label{e:series_detect_equality}
    F=0 \Longleftrightarrow \widehat F=0.
\end{align}
Indeed Lemma~\ref{l:formal_division} gives
\begin{align}
    \iota_A\bigl([p^\alpha] C_\rho(F)\bigr) =\sum_\gamma \bigl([p^\alpha]c_{\rho,\gamma}\bigr)T^\gamma.
\end{align}
If $\widehat F=0$, injectivity of $\iota_A$ and both parts of Lemma~\ref{l:zero_expansion} give $F=0$. If $\widehat F\ne0$, its leading coefficient function has a nonzero Taylor coefficient. By Lemma~\ref{l:covering_curves} the corresponding scalar has real or imaginary part of fixed nonzero sign on a refinement.

\begin{lemma}\label{l:division_radius}
Let $f\in\cD_{Z,n,\alpha}$ have joint valuation zero and be regular of order $s$ in $z$. There exists $r=r(f,\alpha)>0$, independent of the number of additional variables, such that for any $m\geq n$ and $g\in\cD_{Z,m,\alpha}$ there are unique $Q,R\in\cD_{Z,m,r}$ satisfying
\begin{align}
    g &=fQ+R,\qquad \deg_zR<s, \notag\\
    \max\{\|Q\|_{\mathrm{G}},\|R\|_{\mathrm{G}}\} &\leq\|g\|_{\mathrm{G}}.
\end{align}
\end{lemma}

\begin{proof}
By \eqref{e:series_detect_equality} and Lemma~\ref{l:zero_expansion} the slow series detects the vanishing of each $C_\rho(f)$. Thus the first fast order of $f$ is zero and $\nu(C_0(f))=0$. Normalize $C_0(f)=hH$ on an inner disk of $P_\alpha$ as in \eqref{e:fast_normalization}. By Lemma~\ref{l:leading_divisor},
\begin{align}
    \nu(H)=0,\qquad \nu(h)=0,\qquad H_*=f_0/h_0,\quad h_0\ne0.
\end{align}
In particular $H_*(z,0)$ has order $s$ at the origin. Choose $r_0,b>0$ within the normalization disk so that $H_*(z,0)$ is nonzero for $0<|z|\leq r_0$ and
\begin{align}
    \sup_{|z|=r_0,\ |p'|_\infty\leq b}|H_*(z,p')-H_*(z,0)| <\tfrac12\min_{|z|=r_0}|H_*(z,0)|.
\end{align}
By \eqref{e:fast_contour_choice} and Rouch\'e's theorem this circle is admissible for $f$ and encloses $s$ zeros. Put $r=\min\{r_0,b\}/4$.

Notice that nothing in this choice changes on adjoining variables to $f$. Thus for any $m\geq n$ and $g\in\cD_{Z,m,\alpha}$ we can apply Lemmas~\ref{l:division_expansion} and~\ref{l:formal_division} on $D_{r_0}\times P_b^{m-1}\Subset P_\alpha^m$, which contains $\overline P_{2r}^m$. Both radii are at least $2r$, though the bounds and refinement may depend on $g,m$. Uniqueness and the norm estimate, including the estimate on the coefficients of $R$, follow from \eqref{e:least_rate_division} and \eqref{e:series_detect_equality}.
\end{proof}

For curve selection we will use quantifier elimination with $p$ free. In particular, we need one domain which works for all $p$ in a given fiber.

\begin{lemma}\label{l:analytic_structure}
The field $K_Z$ is real closed and the rings $\cD_Z$ satisfy the axioms for $\cD$. Moreover the following hold.
\begin{enumerate}
    \item There are ordered analytic embeddings
    \begin{align}
        \iota_Z:K_Z\hookrightarrow\dR((G^\sharp)),\qquad \ev:K_Z\hookrightarrow M .
    \end{align}
    The embedding $\ev$ is elementary. In either $K_Z$ or $M$ every definable subset of the line is a finite union of points and intervals.
    \item If $\psi$ is obtained from $\varphi$ by quantifier elimination, there exists a retained domain $D$ such that for each $x\in D$,
    \begin{align}
        \cR_x\models\varphi(p)\ \Longleftrightarrow\ \cR_x\models\psi(p)
        \qquad\text{for all }p\in P_x ,
    \end{align}
    where $P_x$ is the prescribed fiber over $x$.
\end{enumerate}
\end{lemma}

\begin{proof}
Since $K_Z=B$, real closedness follows from Lemma~\ref{l:fast:real_closed}. By \eqref{e:series_detect_equality} we may check the ring axioms on the series, as in Theorem~\ref{t:curve:analytic}. For the coordinates, arithmetic operations, permutations, adjoining variables and taking coefficients the strict inequalities for the radii are immediate. For $p\mapsto b+tp$ with $t>0$ take $|b|_\infty<\alpha<R<\min(r_{\mathrm{act}},r_{\mathrm{form}})$. The new radius $(R-|b|_\infty)/t$ is strictly larger than $(\alpha-|b|_\infty)/t$.
For the real and imaginary parts we pair the pullbacks by $p^*+u+iv$ and $\overline{p^*}+u-iv$ as in the verification following Definition~\ref{d:base} and take a finite cover of each closed inner disk. For a nonzero family choose a Taylor coefficient nonzero in the leading term. Dividing by this coefficient gives valuation zero.
Lemma~\ref{l:division_radius} gives regular division.

The group $G^\sharp$ is divisible. On scalars define
\begin{align}
    \iota_Z(a)=\sum_\rho T^{(\rho,0)}\iota_A(C_\rho(a)).
\end{align}
At each fast rate convolution is finite. For $a\ne0$ the sign of the first coefficient is the sign of $a$ by \eqref{e:extension:relative_error} and is preserved by $\iota_A$. Thus $\iota_Z$ is an ordered field embedding extending $\iota_A$. On a closed inner cube Lemma~\ref{l:formal_division} and \eqref{e:substitution:coeff} give
\begin{align}
    \widehat{F(a+h)} &=\sum_\rho T^{(\rho,0)}\sum_\alpha
    \frac{(\partial^\alpha C_\rho^{\mathrm{form}})(\iota_A(a_0)+h)}{\alpha!}
    \,\iota_Z(\epsilon)^\alpha \notag\\
    &=\widehat F(\iota_Z(a)+h),\qquad \epsilon=a-a_0.
\end{align}
In particular evaluation agrees on the entire cube including its faces. Off the cube the two restricted symbols both evaluate to zero since the embedding preserves order.

For the full parameter sequence $\xi_j$ put $\ev(b)=[b(\xi_j)]$ and use
\begin{align}
    F_M([a_j])=[F(\xi_j,a_j)]
\end{align}
with the same zero convention. For any finite list of identities in Definition~3.2.3 of \cite{CluckersLipshitz2011} impose the domain, sign and branch conditions on one refinement by Lemma~\ref{l:covering_curves}.
Let $I$ be the difference of the two sides of one such identity on a cube $J$. Since $\widehat I=0$, by \eqref{e:series_detect_equality} the germ of $I$ vanishes. Analytic continuation on $J$ gives
\begin{align}
    \{j:\forall y\in J,\ I(\xi_j,y)=0\}\in\uf .
\end{align}
In particular the same indices work for every choice of $y_j\in J$. Thus the identity holds at $[y_j]$ in $M$, giving the analytic structure on $M$. By the sign property and Lemma~\ref{l:substitution}, $\ev$ preserves order and the named functions.

Both fields being real closed, Theorem~3.4.3 of \cite{CluckersLipshitz2011} gives the assertion about subsets of the line and quantifier elimination, hence elementarity of $\ev$. In that proof the strong axiom of Definition~3.1.2 is used only for the full system on a Hahn field.

To see why we get the whole fiber in the second assertion, let $b$ denote the parameters in the scalar diagram. By quantifier elimination and first-order completeness there is a finite proof of the single sentence
\begin{align}
    \forall p\,\bigl(p\in P_b\Rightarrow (\varphi(p,b)\leftrightarrow\psi(p,b))\bigr).
\end{align}
We just verified the finitely many analytic identities in this proof on whole cubes. Hence Lemma~\ref{l:finite_fragment_transfer} applies with the universal quantifier still in place.
For a true sentence, for example one specifying an interval or an ordered root, retain also the comparisons of the closed terms in its quantifier-free equivalent as in \eqref{e:retained_sentence}.
\end{proof}

We can now repeat the argument of Lemma~\ref{l:finite_jet} at the new scale. In particular the exponential bound on scalars gives the same bound on every inner polydisk.

\begin{lemma}\label{l:fast:growth}
For any $0\ne g\in K_Z$ there is a $C=C(g)>0$ such that on a retained domain
\begin{align}\label{e:fast:scalar}
    e^{-CZ}\leq |g|\leq e^{CZ}.
\end{align}
Let $F\in\cD_Z$ and let $0<r_-<r<r_+$ lie inside its common disk. Then for some $N=N(F,r)$, $C=C(F,r)$ and $C'=C'(F,r_+)$ we have on a refinement
\begin{align}
    \|F\|_r\leq C\max_{|\alpha|\leq N}|[p^\alpha]F|,\qquad \|F\|_{r_+}\leq e^{C'Z}.
\end{align}
If $F\ne0$, a maximizing coefficient along $\uf$ gives \eqref{e:base:normalization}. For bounded $K_Z$-tuples in a closed inner box we have \eqref{e:base:substitution}.
\end{lemma}

\begin{proof}
For a nonzero scalar write $g=q^\lambda h(1+r)$ as in \eqref{e:extension:relative_error}. On $Z\geq\max\{V,1\}$ we have by \eqref{e:base_unary_bounds}
\begin{align}
    \bigl|\log|g|\bigr| \leq|\lambda|Z+CV+N\log(1+Z)+\log 2\leq C'Z.
\end{align}
In view of Lemma~\ref{l:analytic_structure}, Lemmas~\ref{l:valence} and~\ref{l:finite_jet} apply with $K_Z$ in place of $K$. This gives the first estimate for $F$. Applying it once more with $r_+$ in place of $r$ and using \eqref{e:fast:scalar} for the finitely many nonzero coefficients, we obtain
\begin{align}
    \|F\|_{r_+}\leq C_+\max_{|\alpha|\leq N_+}|[p^\alpha]F|
    \leq C_+ e^{C_* Z}\leq e^{C'Z}.
\end{align}
If $F\ne0$ choose a maximizing coefficient $c_*=[p^{\alpha_*}]F$ for the first estimate along $\uf$, as after \eqref{e:base:jet}. By Cauchy's estimate we have on a refinement
\begin{align}
    r_-^{|\alpha_*|}\leq\|F/c_*\|_{r_-}\leq\|F/c_*\|_r\leq C.
\end{align}
Now \eqref{e:base:normalization} follows from Montel's theorem.
Finally \eqref{e:base:substitution} follows from \eqref{e:substitution:coeff} as in the proof of Lemma~\ref{l:analytic_structure}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{t:extension}]
Fix a finite list as in Definition~\ref{d:base}. By Lemmas~\ref{l:division_expansion} and~\ref{l:zero_expansion} the expansions hold at all orders on one disk and determine the functions uniquely.
Lemmas~\ref{l:analytic_structure} and~\ref{l:fast:growth}, together with \eqref{e:fast_contour_choice} for the prescribed circles, give (\ref{i:scalar_signs})--(\ref{i:fiber_tests}).

For (\ref{i:curve_restriction}) add to our list the finitely many sign and domain conditions used above. Lemma~\ref{l:covering_curves} gives a common refinement covered by curves with $W_\gamma\leq C_\gamma Z$. The preceding lengths tend to infinity on each of these curves and $H_i\leq CV<CZ$ since we can retain $Z>V$.
\end{proof}

\begin{remark}\label{r:extension:scope}
In Section~\ref{s:selection_proof} we apply Theorem~\ref{t:extension} from the slowest scale to the fastest, checking Definition~\ref{d:fast_expansion} at each step for the corresponding original lengths.
In the dependent case the bounded shift remains free. The free reciprocals in the coefficients are those of the original lengths already expanded.
\end{remark}

\section{Curve selection for the neck lengths}\label{s:selection_proof}

Let us return to Theorem~\ref{t:curve_selection}. In the application to the energy we want to keep the two conditions
\begin{align}
    de(T,p)=0,\qquad e(T,p)\ne E_*
\end{align}
as we pass from a sequence to a curve. For lengths $T_i=c_i U+\beta_i$ we saw in Corollary~\ref{c:one_scale} that we could solve for the bounded shifts $\beta_i$ together with $p$. We will do the same here, except that the unbounded part of $T_i$ may now involve several scales.

\subsection{Fixing the limit of the bounded parameters}

By Lemma~\ref{l:length_decomposition}, after passing to a subsequence of $(X^{(m)},p_m)$ in Theorem~\ref{t:curve_selection} we can write
\begin{align}
    X=\bA\tau+b,\qquad \tau_1\gg\cdots\gg\tau_r\longrightarrow\infty.
\end{align}
In Corollary~\ref{c:one_scale} it sufficed to keep $p$ in a small fixed box, since the gradient inequality for $A_0$ then gave the critical value. Here we want $p$ to converge to $p_0$. To this end we introduce one more length $U$, growing more slowly than $\tau_r$, and require $U|p-p_0|_\infty\leq1$. On the given sequence take
\begin{align}\label{e:selection:U}
    U_m=\min\left\{\sqrt{\tau_r^{(m)}}, \frac{1}{|p_m-p_0|_\infty+1/m}\right\}.
\end{align}
Then $U_m\to\infty$, $\tau_r^{(m)}/U_m\geq\sqrt{\tau_r^{(m)}}\to\infty$ and $U_m|p_m-p_0|_\infty\leq1$.

Fix a nonprincipal ultrafilter $\uf$ on this subsequence. For each $\tau_j$ we will choose $c_j$ with $|\tau_j-c_j|\leq1$ along $\uf$. Including the errors $\tau_j-c_j$ in the bounded shift, we have on a set in $\uf$ the exact representation
\begin{align}
    \beta &=b+\bA(\tau-c),\quad X=\bA c+\beta, \notag\\
    |\beta|_\infty &<B_\beta:=2+\sup_m|b^{(m)}|_\infty+\max_i\sum_j a_{ij}. \label{e:selection:shift}
\end{align}
As in Section~\ref{s:gradient}, $u$ denotes the bounded arguments of $G\in\sG$, including any quantified variables. We translate only the lengths, leaving $\beta$ and $u$ free. Write $\widehat G$ for this translated function and reserve $\widetilde G$ for its restriction to $Y=\bA c(x)$. Thus
\begin{align}\label{e:selection:translation}
    \widehat G(Y,\beta,u)=G(Y+\beta,u),\ |\beta|_\infty<B_\beta+1.
\end{align}
By Definition~\ref{d:compatible} and Lemma~\ref{l:translations} the translated expansions have the same $\delta_G,K$ on a common domain with reciprocal radius $0<r_0\leq1$ and $Q(A_*,C_*)+D_{B_\beta+1}\subset Q(A',C')$.
Cover the closed boxes for $(\beta,u)$ by finitely many polydisks centered at real points and relatively compact in these domains. We may average each coefficient with its conjugate reflection to make it real on real arguments. Indeed, since $\widehat G$ is real there, the new remainder $(R(z)+\overline{R(\bar z)})/2$ still satisfies \eqref{e:expansion:error}.

\subsection{The coefficients at a fixed scale}

When several lengths involve the same scale $Z$, we have to collect all terms giving the same power of $e^{-Z}$. Fix $G$ and put $\delta=\delta_G$. Let $F_\nu=C^S_\nu$ be a coefficient in the expansion of $\widehat G$ in the lengths indexed by $S$. Suppose that for some nonempty $I\subset S^c$ we have
\begin{align}\label{e:grouped:lengths}
    Y_i=a_i Z+D_i,\ 0\leq D_i\leq C_D V\quad(i\in I),
\end{align}
where the $a_i$ are positive constants and $D_i,V$ are functions on the real base, with $V\geq1$. Denote the remaining arguments by $\xi=(t_S,Y_{(S\cup I)^c},\beta,u)$ and write $C_{\nu,\alpha}(\xi,t_I)=C^{S\cup I}_{(\nu,\alpha)}$, ordering the arguments accordingly. The reciprocal radius $r_0$ may be decreased to the one currently in use.
The exponents in $Z$ are
\begin{align}
    \la=\{\rho_\alpha:\alpha\in\dN_0^I\},\qquad \rho_\alpha=\delta\sum_{i\in I}a_i\alpha_i.
\end{align}
With $t=1/Z$, the new reciprocal variables are
\begin{align}\label{e:grouped:reciprocal}
    s_i(t)=\frac{t}{a_i+D_i t}=\frac{1}{Y_i}.
\end{align}
Since
\begin{align}
    e^{-\delta\sum_{i\in I}\alpha_iY_i}=e^{-\rho_\alpha Z}e^{-\delta\sum_{i\in I}\alpha_iD_i},
\end{align}
the terms in \eqref{e:expansion:mixed} with $\rho_\alpha=\rho$ combine to give
\begin{align}
    B_{\nu,\rho} &=\sum_{\rho_\alpha=\rho}\widehat B_{\nu,\alpha}, \notag\\
    \widehat B_{\nu,\alpha} &=P_\alpha C_{\nu,\alpha}(\xi,s_I(t)), \notag\\
    P_\alpha &=e^{-\delta\sum_{i\in I}\alpha_iD_i} \prod_{i\in I}Y_i^{K\alpha_i}. \label{e:grouped:coefficient_sum}
\end{align}

Put $a_*=\min_{i\in I}a_i$ and $c=K/(\delta a_*)$. Recall that in \eqref{e:expansion:error} the threshold may depend on the order. In the expansion in $Z$ we can absorb this dependence in the constant and keep the same domain at every order.

\begin{lemma}\label{l:grouped:expansion}
Fix $B$ with $a_*B>\max\{A_*,2/r_0\}$. Then for $Z>\max\{B,V\}$ we have
\begin{align}
    \|B_{\nu,\rho}\| &\leq A_{\nu,\rho}(1+Z)^{c\rho}, \notag\\
    \left\|F_\nu-\sum_{\rho<J}e^{-\rho Z}B_{\nu,\rho}\right\|
    &\leq C_{\nu,J}(1+Z)^{m_{\nu,J}}e^{-JZ} \qquad (J\in\dR). \label{e:grouped:error}
\end{align}
The constants are independent of the base point and of $\xi$.
\end{lemma}

\begin{proof}
Since $V<Z$, \eqref{e:grouped:lengths} gives, with $C_Y=\max_i a_i+C_D$,
\begin{align}
    a_*Z\leq Y_i\leq C_YZ,\ 0<s_i(t)<r_0/2.
\end{align}
In \eqref{e:grouped:coefficient_sum} the exponential in $P_\alpha$ is at most one and $K|\alpha|\leq c\rho_\alpha$. Thus
\begin{align}\label{e:grouped:coeff}
    \|\widehat B_{\nu,\alpha}\|\leq \|C_{\nu,\alpha}\|_\infty (C_Y Z)^{K|\alpha|}
        \leq \|C_{\nu,\alpha}\|_\infty C_Y^{K|\alpha|}(1+Z)^{c\rho_\alpha}.
\end{align}
Summing over $\rho_\alpha=\rho$, hence $|\alpha|\leq\rho/(\delta a_*)$, gives the first estimate.

For $J\leq0$ boundedness of $F_\nu$ suffices. For $J>0$ enclose $\{\rho_\alpha<J\}$ in the rectangle $\cR_N=\{\alpha:\alpha_i<N_i\ \forall i\}$ with $N_i=1+\lfloor J/(\delta a_i)\rfloor$. Indeed $\alpha_i\geq N_i$ implies $\rho_\alpha\geq\delta a_iN_i>J$. Since also $\delta N_iY_i>JZ$, \eqref{e:expansion:error} gives for $a_*Z>A_{\nu,N}$,
\begin{align}
    \left\|F_\nu-\sum_{\alpha\in\cR_N} e^{-\rho_\alpha Z}\widehat B_{\nu,\alpha}\right\|
        &\leq C_{\nu,N}\sum_{i\in I}(1+Y_i)^{d_{\nu,N}}e^{-\delta N_iY_i} \notag\\
    &\leq C'_{\nu,N}(1+Z)^{d_{\nu,N}}e^{-JZ}.
\end{align}
By \eqref{e:grouped:coeff} the extra terms in the rectangle satisfy
\begin{align}
    \sum_{\substack{\alpha\in\cR_N\\\rho_\alpha\geq J}} e^{-\rho_\alpha Z}\|\widehat B_{\nu,\alpha}\|
    \leq e^{-JZ}\sum_{\alpha\in\cR_N} \|C_{\nu,\alpha}\|_\infty(C_YZ)^{K|\alpha|}.
\end{align}
The threshold $A_{\nu,N}$ still depends on $J$. On $B<Z\leq R:=\max\{B,A_{\nu,N}/a_*\}$ we can afford to estimate each term separately, since
\begin{align}
    e^{JZ}\left\|F_\nu-\sum_{\rho<J}e^{-\rho Z}B_{\nu,\rho}\right\|
    \leq e^{JR}\left(\|F_\nu\|_\infty+ \sum_{\alpha\in\cR_N}\|C_{\nu,\alpha}\|_\infty(C_YR)^{K|\alpha|}\right).
\end{align}
Increasing $C_{\nu,J}$ only, we may take $m_{\nu,J}=\max\{d_{\nu,N},\max_{\alpha\in\cR_N}K|\alpha|\}$ throughout.
\end{proof}

Evaluate the remaining lengths in $\xi$ at the slower scales and write $w$ for the bounded arguments. We use $\dK$ for the field to distinguish it from the integer $K$ in the expansion. Suppose $(\dK,\cD)$ satisfies Definition~\ref{d:base} at scale $V$ and $Z$ is as in Definition~\ref{d:fast_variable}.
Assume $D_i,e^{-\delta D_i}\in\dK$ and $C_{\nu,\alpha}(w,t_I)\in\cD$ on common disks, with the reciprocals still free. We use $A,\cE$ as in \eqref{e:localized_analytic_system}.

\begin{lemma}\label{l:grouped:coeff}
The coefficients $B_{\nu,\rho}$ in \eqref{e:grouped:coefficient_sum} satisfy Definition~\ref{d:fast_expansion}(\ref{i:slower_coefficients}) on any prescribed inner disk in $w$, independently of $\nu$ and $\rho$.
\end{lemma}

\begin{proof}
For $Z>\max\{B,V\}$ we have by \eqref{e:grouped:reciprocal}
\begin{align}
    0<s_i(t)=\frac{t}{a_i+tD_i}\leq\frac1{a_*Z}
    <\min\left\{\frac1{a_* V},\frac{r_0}2\right\}.
\end{align}
Hence $s_i(t_*)$ is infinitesimal in $A$ and $s_i(\tau)$ is infinitesimal in $\dK$ for every permitted $\tau\in\dK$. In the dependent case take $t_*=1/L$. Since $s_I(t)$ stays in the reciprocal disk, \eqref{e:grouped:coefficient_sum} gives the graph over $\dK$ in the free case, using $Y_i=a_i/t+D_i$ and powers of $e^{-\delta D_i}$. In the series we have
\begin{align}
    (\widehat B_{\nu,\alpha})_{\mathrm{form}}
    =(P_\alpha)_{\mathrm{form}} (C_{\nu,\alpha})_{\mathrm{form}}(w,s_I(t_*)_{\mathrm{form}})\in\cE.
\end{align}
Rescale the chosen $w$ disk and a fixed reciprocal disk to unit polydisks. By Lemma~\ref{l:localized_analytic_system} specializing the infinitesimal arguments preserves the full radius in $w$, independently of $\nu,\alpha$.

For $t=\tau$ or $1/L$ we need the corresponding family in $\cD$. Apply \eqref{e:base:division} with $f_i=\zeta_i-s_i(t)$. Indeed
\begin{align}
    [\zeta_i]f_i=1,\qquad
    \|f_i\|_{r_0}\leq 3r_0/2,\qquad \inf_{|\zeta_i|=3r_0/4}|f_i|\geq r_0/4.
\end{align}
For any dividend $H$ the remainder is independent of $\zeta_i$ and
\begin{align}
    H=f_i Q_i+R_i,\qquad R_i=H|_{\zeta_i=s_i(t)} .
\end{align}
Thus $|I|$ divisions suffice. As in Lemma~\ref{l:substitution}, choose successively smaller radii between $r_0$ and $3r_0/4$ for the unused reciprocals and between the original and prescribed radii for $w$.
The refinement for membership in $\cD$ may depend on the indices and specialization. Formula \eqref{e:grouped:coefficient_sum} holds on the original domain.

For \eqref{e:translated_base_expression} first translate $w$, taking real and imaginary parts at complex centers, and use \eqref{e:base:substitution} at the base specializations. As $P_\alpha$ and $s_I$ are independent of $w$,
\begin{align}
    \partial_w^\mu B_{\nu,\rho}
    =\sum_{\rho_\alpha=\rho}P_\alpha\,(\partial_w^\mu C_{\nu,\alpha})(w,s_I(t)).
\end{align}
The sum is finite at each rate.
\end{proof}

\subsection{Adjoining the scales from the slowest to the fastest}

Put $\ell(i)=\min\{k:a_{ik}>0\}$, which exists since each row sum is positive. Adjoining $c_r,\ldots,c_1$ in this order we can evaluate $Y_i=\sum_k a_{ik}c_k$ as soon as we reach $c_{\ell(i)}$. For $I_j=\{i:\ell(i)=j\}$ put
\begin{align}\label{e:first_contributing_scale}
    E_{j+1}=E_j\sqcup I_j,\ E_j=\{i:\ell(i)<j\}.
\end{align}
At step $j$ we substitute for the reciprocals indexed by $I_j$ and leave $t_{E_j}$ free. Notice that even when $I_j=\varnothing$ we may still need to adjoin $c_j$. In \eqref{e:two_scales}, for instance, $Y_1=c_1$, $Y_2=c_1+c_2$ and $I_2=\varnothing$, yet
\begin{align}
    e^{-\delta(\alpha_1Y_1+\alpha_2Y_2)} =e^{-\delta(\alpha_1+\alpha_2)c_1}e^{-\delta\alpha_2c_2}.
\end{align}
Thus we need $e^{-\delta\alpha_2c_2}$ in the preceding field before we can even write down the coefficient at scale $c_1$.

Start with $c_{r+1}=U$ and $\tau_{r+1}^{(m)}=U_m$. At step $j$ let $x_m$ be the parameter sequence at scale $V=c_{j+1}$. By \eqref{e:length_decomposition}, \eqref{e:selection:U} and the preceding step,
\begin{align}
    \frac{\tau_j^{(m)}}{V(x_m)} \geq\frac{\tau_j^{(m)}}{\tau_{j+1}^{(m)}+1}
    \longrightarrow\infty\qquad\text{along }\uf .
\end{align}
Apply Definition~\ref{d:fast_variable} to $R_m=\tau_j^{(m)}$. The new scale and parameter sequence are
\begin{align}
    (c_j,x_m^{\mathrm{new}})=
    \begin{cases}
        (1/t,(x_m,1/\tau_j^{(m)})),&\text{in the free case},\\
        (L,x_m),&\text{in the dependent case}.
    \end{cases}
\end{align}
Writing $x_m$ again for the new sequence, in both cases $|c_j(x_m)-\tau_j^{(m)}|\leq1$ along $\uf$. Thus we can use the shift in \eqref{e:selection:shift}.

\begin{proposition}\label{p:successive_lengths}
Let $c_r,\ldots,c_1$ be chosen as above. Then we may apply Theorem~\ref{t:extension} successively in this order, with distinguished lengths $(U,c_r,\ldots,c_j)$ after adjoining $c_j$. In particular, on a common retained domain the final system contains the families
\begin{align}\label{e:selection:inputs}
    \widetilde G(x,\beta,u)=G(\bA c(x)+\beta,u),\qquad G\in\sG ,
\end{align}
on each of the chosen boxes for $(\beta,u)$.
\end{proposition}

\begin{proof}
In each chart for $(\beta,u)$ fix concentric disks and reciprocal radii
\begin{align}
    P^{(0)}\Subset\cdots\Subset P^{(2r+2)},\quad 0<d_0<\cdots<d_{2r+2}<r_0,\quad \cP_k(S)=D_{d_k}^S\times P^{(k)}
\end{align}
with the innermost disks covering the boxes. Leaving $t_{E_j}$ free, we claim that after step $j$ the system contains
\begin{align}
    F_{j,\nu} &=C^{E_j}_\nu \bigl(t_{E_j},(Y_i)_{i\notin E_j},\beta,u\bigr), \notag\\
    Y_i &=\sum_{k=j}^r a_{ik}c_k\quad(i\notin E_j),
\end{align}
on $\cP_{2j}(E_j)$, with formal series on $\cP_{2j-1}(E_j)$ for every $\nu$. The two radii leave room for substitution and differentiation at the next step. The formula defines all representatives on one length domain. In checking membership in the system we intersect refinements only for the finitely many coefficients used in a given construction.

Initially $E_{r+1}$ contains all rows, so $F_{r+1,\nu}$ is bounded holomorphic and independent of $U$. This case follows from Theorem~\ref{t:initial_hierarchy} and the verification following Definition~\ref{d:base}.

Suppose we have reached $j+1$. Put $Z=c_j$ and retain $1\leq c_k\leq CV$ for $j<k\leq r+1$ by the base bounds and \eqref{e:extension:real_signs}. For $i\notin E_{j+1}$ we have $a_{ij}=0$, so none of the lengths already introduced changes. If $I_j=\varnothing$, retain $Z>\max\{M_0V,1\}$ with $M_0>1$. In this case $E_j=E_{j+1}$ and $F_{j,\nu}=F_{j+1,\nu}$ has only the term of rate zero. The remainder vanishes for $J>0$, and we still gain the powers $e^{-\sigma c_j}$ needed later.

Suppose $I_j\ne\varnothing$. For $i\in I_j$ the new lengths are $Y_i=a_{ij}Z+D_i$, where
\begin{align}
    0\leq D_i &=\sum_{k=j+1}^r a_{ik}c_k\leq CV\sum_{k=j+1}^r a_{ik}, \notag\\
    e^{-\delta D_i} &=\prod_{k=j+1}^r e^{-\delta a_{ik}c_k}\in\dK.
\end{align}
Each exponential is a power of the $q$ adjoined at step $k$. We see now why we kept the reciprocals free at the previous step. In \eqref{e:grouped:coefficient_sum} we have precisely
\begin{align}
    \widehat B_{\nu,\alpha}=P_\alpha F_{j+1,(\nu,\alpha)}
        \Bigl(t_{E_j},\bigl((a_{ij}c_j+D_i)^{-1}\bigr)_{i\in I_j}, \beta,u\Bigr).
\end{align}
Use $r_0=d_{2j+1}$ in Lemmas~\ref{l:grouped:expansion} and~\ref{l:grouped:coeff}. Since the condition $a_*B>\max\{A_*,2/d_{2j+1}\}$ is independent of $\nu,\alpha,J$, we may choose $B$ and $M_0>1$ for the finitely many inputs and retain $Z>\max\{M_0V,B\}$ by \eqref{e:interval_selection}. Then every new $Y_i>A_*$. Fix $d>0$ with
\begin{align}
    \cP_{2j}(E_j)+P_d\Subset\cP_{2j+1}(E_j).
\end{align}
Cauchy's estimate in $w=(t_{E_j},\beta,u)$ applied to \eqref{e:grouped:error} gives
\begin{align}
    \|\partial_w^\mu B_{\nu,\rho}\|_{\cP_{2j}(E_j)} &\leq\mu!d^{-|\mu|} A_{\nu,\rho}(1+Z)^{c\rho}, \notag\\
    \left\|\partial_w^\mu
    \left(F_{j,\nu}-\sum_{\rho<J}e^{-\rho Z}B_{\nu,\rho}\right)\right\|_{\cP_{2j}(E_j)} &\leq\mu!d^{-|\mu|} C_{\nu,J}(1+Z)^{m_{\nu,J}}e^{-JZ}.
\end{align}
Thus \eqref{e:fast:remainder} holds with $\kappa=1$ and $\eta=c_0=0$. At step $j+1$ the disks for the functions and their formal series had indices $2j+2$ and $2j+1$.
In the remaining variables $w$ we may thus apply Lemma~\ref{l:grouped:coeff} with indices $2j$ and $2j-1$, respectively. This gives Definition~\ref{d:fast_expansion}(\ref{i:slower_coefficients}) with radii independent of $\nu,\rho$.

In both cases let us check real analyticity in the disk norm. Near $x_*$ extend the $c_k$ holomorphically to a polydisk of radius $2h$ keeping lengths and reciprocals in their domains. Write $d_x$ for the number of parameters. For $F=F_{j,\nu}$ or $B_{\nu,\rho}$, Cauchy's estimate on any inner disk $P$ gives for $0<r'<h$,
\begin{align}
    \sum_\mu\frac{(r')^{|\mu|}}{\mu!}\|\partial_x^\mu F(x_*,\cdot)\|_P
    \leq(1-r'/h)^{-d_x}\sup_{|x-x_*|_\infty\leq h}\|F(x,\cdot)\|_P<\infty
\end{align}
by \eqref{e:expansion:coeff} and \eqref{e:grouped:coefficient_sum}.

To restrict to curves, fix finitely many families and include the slower scales in the preceding list. In the free case include also the endpoints of any further retained band, and in the dependent case include $L$. On a lift \eqref{e:cell:curves}, $Z=1/((1-\theta)a+\theta b)$ or $Z=L$. Since $\theta$ is fixed, $Z\in K_0(\Phi_\gamma)$, as is every entry of
\begin{align}
    h=\bigl(Z,c_{j+1},\ldots,c_r,U,(Y_i)_{i\notin E_j}\bigr).
\end{align}
Put $m_\gamma=\min\{c_{j+1},\ldots,c_r,U\}$ and $A_i=\sum_{k=1}^r a_{ik}>0$. By \eqref{e:base:curves}, $m_\gamma\to\infty$. Since $Z>M_0V$ and $M_0>1$, $Z>m_\gamma$. For $i\notin E_j$ we have $a_{ik}=0$ for $k<j$, so
\begin{align}
    A_i m_\gamma\leq Y_i=\sum_{k=j}^r a_{ik}c_k \leq A_i\max\{Z,CV\}.
\end{align}
Thus on this curve,
\begin{align}
    \min h\longrightarrow\infty,\quad \max h\leq C'_\gamma Z,\quad W_\gamma\leq C_\gamma V\leq(C_\gamma/M_0) Z.
\end{align}

Apply Theorem~\ref{t:curve:enlargement} to all of $h$ at once, using \eqref{e:curve:triangular} for $Z$. In any unused length the expansion consists only of the family itself at order zero.
We thus have compatibility in $h$, also for bounded derivatives by Lemma~\ref{l:compatible_derivatives}. Theorem~\ref{t:curve:restriction} on disks of indices $2j$ and $2j+1$ gives one list $\Psi$ with largest variable $W'$ and
\begin{align}
    F_{j,\nu}|_\sigma &\in\sH_0^\Psi\bigl(H^\infty(\cP_{2j}(E_j))\bigr), \notag\\
    W' &\leq C\max\{W_\gamma,\max h\}\leq C''_\gamma Z
\end{align}
by \eqref{e:curve:top_bound}. The constants and the threshold in the curve parameter may depend on the curve and on $\theta$. This proves (\ref{i:restriction_curves}) of Definition~\ref{d:fast_expansion}, and Theorem~\ref{t:extension} completes step $j$.
At $j=1$ no free reciprocal remains, since $E_1=\varnothing$. Hence $F_{1,\varnothing}=\widehat G(\bA c,\beta,u)=\widetilde G(x,\beta,u)$ throughout the prescribed boxes.
\end{proof}

\subsection{Realization of the equations on a curve}

The lengths $c_j$ are now fixed functions of $x$. What remains is to solve for $\beta$ and $p$. One could first choose a curve in $x$ and then try to solve on this curve. The sequence on which we know there are solutions, however, need not lie on the curve. We will first solve throughout a retained domain. We can then take any of its covering curves.

For monotonicity we choose the covering curves so that the scalar terms in a prescribed finite list belong, along each curve, to a common field $\dF$ of real analytic germs at infinity with
\begin{align}
    f\in\dF &\Longrightarrow f'\in\dF, \notag\\
    f\in\dF &\Longrightarrow \exists s_f,\ \exists\sigma_f\in\{-1,0,1\}:\ \sgn f(s)=\sigma_f\quad(s>s_f). \label{e:curve_field_properties}
\end{align}

\begin{lemma}\label{l:selection:curve}
Let $(\dK,\cD)$ satisfy Definition~\ref{d:base} and let $D_0$ be a retained domain. Suppose $\varphi$ is a formula over $\dK$ and $M\models\exists y\,\varphi(y)$. Then there exist $y^*\in\dK^{|y|}$ and a refinement $D\subset D_0$ such that
\begin{align}
    \cR_x\models\varphi(y^*(x))\qquad\text{for every }x\in D .
\end{align}
Given finitely many scalar terms at $y^*$, we may further refine $D$ and choose a covering curve along which these terms and the coordinates of $y^*$ belong to one field satisfying \eqref{e:curve_field_properties}.
\end{lemma}

\begin{proof}
By \eqref{e:base:embeddings}, $\ev(\dK)\preccurlyeq_{\cD}M$. Thus we can choose $y^*\in\dK^{|y|}$ with $\dK\models\varphi(y^*)$. Naming the coordinates of $y^*$, we obtain the first assertion by applying \eqref{e:retained_sentence} to the sentence $\varphi(y^*)$.

Include the prescribed terms, the coordinates of $y^*$ and their branch, box and denominator conditions in the list for \eqref{e:base:restriction}. On any covering curve $\gamma$ for this list we may take $\dF=K_0(\Phi_\gamma)$ by Corollary~\ref{c:curve:real_closed} and Lemma~\ref{l:curve:derivatives}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{t:curve_selection}]
Let $\dK$ be the field of Proposition~\ref{p:successive_lengths}. Denote by $\widetilde{\cS}(\beta,p)$ the system obtained from $\cS$ on putting $X=\bA c(x)+\beta$ and replacing $G(X,u)$ by $\widetilde G(x,\beta,u)$ as in \eqref{e:selection:inputs}, with all domain restrictions unchanged.
To write the formula over $\dK$, cover the box of each restricted analytic $f$ by finitely many closed subboxes $B_i$ on which $f$ extends holomorphically to a polydisk. Extending $f_i=f|_{B_i}$ by zero, we can write $f$ as
\begin{align}
    \sum_i f_i\prod_{k<i}(1-\mathbf1_{B_k}).
\end{align}
Indeed on an overlap only the first box containing the argument contributes. For $y=(\beta,p)$ put
\begin{align}
    \varphi(y)=\widetilde{\cS}(\beta,p) \ \wedge\ |\beta|_\infty\leq B_\beta \ \wedge\ U|p-p_0|_\infty\leq1.
\end{align}
We claim that $M\models\exists y\,\varphi(y)$. Take $D_0$ common to all the boxes and representatives in \eqref{e:selection:inputs}. It is important here that we have left the quantified variables free. Indeed, the set
\begin{align}
    T=\{m:x_m\in D_0\}\cap \bigcap_{j=1}^r\{m:|\tau_j^{(m)}-c_j(x_m)|\leq1\}
\end{align}
belongs to $\uf$. Take $\beta_m$ as in \eqref{e:selection:shift}. For $m\in T$ we have
\begin{align}
    \bA c(x_m)+\beta_m&=X^{(m)},\notag\\
    \widetilde G(x_m,\beta_m,u)&=G(X^{(m)},u)\qquad(G\in\sG)
\end{align}
for every $u$ in the prescribed box. Thus the two formulas agree on $T$ even after quantification, with the same conditions on the denominators. Since $(X^{(m)},p_m)$ solves $\cS$, by \eqref{e:selection:U} and \eqref{e:selection:shift} we obtain
\begin{align}
    \cR_{x_m}\models\widetilde{\cS}(\beta_m,p_m),\qquad
    |\beta_m|_\infty<B_\beta,\qquad U_m|p_m-p_0|_\infty\leq1 .
\end{align}
This proves the claim by \L{}o\'s's theorem.

Apply Lemma~\ref{l:selection:curve} in $D_0$ with $H=(U,c_r,\ldots,c_1)$ and the translated scalar terms in the free variables of $\cS$. Undoing the translation, the solution $(\beta^*,p^*)$ of $\varphi$ satisfies
\begin{align}
    \cS(\bA c(x)+\beta^*(x),p^*(x))\;(x\in D).
\end{align}
Take a covering curve $x=\sigma(s)$ for this list. Along the curve set $X(s)=\bA c(x)+\beta^*(x)$ and $p(s)=p^*(x)$. These solve $\cS$ since the preceding identity holds throughout $D$. By \eqref{e:base:curves} the lengths $U,c_r,\ldots,c_1$ all tend to infinity. Each row of $\bA$ has nonnegative entries and positive sum, so the two bounds in $\varphi$ give
\begin{align}
    X_i(s) &\geq\Big(\sum_{j=1}^r a_{ij}\Big) \min_{1\leq j\leq r} c_j(x)-B_\beta\longrightarrow\infty, \notag\\
    |p(s)-p_0|_\infty &\leq U(x)^{-1}\longrightarrow0.
\end{align}
Finally let $g$ be any coordinate or any one of the prescribed scalar terms along this curve. Since $g\in\dF$, \eqref{e:curve_field_properties} applied to $g'\in\dF$ shows that $g'$ either vanishes identically or has a fixed nonzero sign for all large $s$. The list is finite, so we may take the same $s_0$ for all of them. In particular the coordinates are monotone for $s>s_0$, and each $X_i$ is increasing since $X_i(s)\to\infty$.
\end{proof}

\end{document}